\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{array,longtable,booktabs}
\usepackage[margin=2.4cm]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\ifdefined\annotated\newcommand{\steps}[1]{\hspace*{\fill}{\footnotesize[\,S: \texttt{#1}\,]}}\else\newcommand{\steps}[1]{\ignorespaces}\fi
\usepackage{graphicx}
\newcommand{\st}[1]{\texttt{#1}}
\ifdefined\annotated\newcommand{\annot}[1]{#1}\else\newcommand{\annot}[1]{}\fi

\space%
\title{\Large Delocalisation of integer-valued Lipschitz functions on the square lattice at the golden weight}
\author{Leon Hostetler\\[2pt]{\normalsize Department of Physics, Indiana University Bloomington}}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
\noindent
We prove that the integer-valued height function on the square lattice whose neighbouring heights differ by at most one, with
weight $t$ for each edge on which the height changes, delocalises at $t=1/\phi$, where $\phi$ is the golden ratio.
In the physics of surface roughening this is the restricted solid-on-solid model at its self-dual point, found by den Nijs, where a rough phase was predicted.
For data on the whole boundary $\partial D$ bounded by $\ell$, the variance at a vertex $x$ of a finite domain $D$ is at least
$c\log d(x,\partial D)-4\ell^2$ with an absolute constant $c>0$, and for every $k$ a circuit on which the height is at least $k$
surrounds the box $\Lambda_n$ inside $\Lambda_{2n}\subset D$ with probability bounded below by a positive number that depends only on $k$ and $\ell$, uniformly in $D$ and in all large $n$.
We deduce that at this $t$ no Gibbs measure of the model on $\Z^2$ is invariant under two linearly independent translations.
For every $t\in(0,2^{-1/2}]$ we show that the variance and circuit bounds, and with them the absence of such Gibbs measures, follow, with constants depending on $t$, if the free energy on a
cylinder decreases at most quadratically in the tilt.
This adapts the method of Duminil-Copin, Karrila, Manolescu and Oulamara for the six-vertex model.
We then prove the quadratic bound at $t=1/\phi$, where fusion expresses the transfer matrix through two
six-vertex transfer matrices, solved by the Bethe ansatz, and show that at slope $\nu$ the free energy there is lower than at slope zero by $\frac\pi5\nu^2+O(\nu^4)$.
We prove neither a matching upper bound nor delocalisation at any other $t$.
The proof and the text were produced by AI systems under the author's direction (Appendix~\ref{app:produced}). Supplementary material: \href{https://doi.org/10.5281/zenodo.25545261}{doi:10.5281/zenodo.25545261}.
\end{abstract}
\space%
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The question}

A height function assigns an integer to every vertex of a planar graph and serves as a model of a random surface or interface.
The basic question about it is whether it is \emph{localised}, so that the height at a point far inside a domain with flat boundary data has
bounded fluctuations, or \emph{delocalised}, so that the fluctuations grow without bound with the distance to the boundary. This paper is about one of the
simplest integer-valued models: the heights at neighbouring vertices of the square lattice $\Z^2$ differ by at most one, and a configuration has weight
$t^{N}$, where $N$ is the number of edges on which the height is not constant. We call it the model of (weighted, integer-valued) \emph{Lipschitz functions}. In the physics literature on the roughening of crystal surfaces it is known as the \emph{restricted solid-on-solid (RSOS) model}, with the coupling $J=\log(1/t)$; see den Nijs~\cite[(1)]{dN85}. It is not the model of Andrews, Baxter and Forrester~\cite{ABF84} that also carries this name, as Truong and den Nijs remark~\cite[p.~L645]{TdN86}: theirs is an eight-vertex solid-on-solid model with weights given by elliptic functions, in which the heights themselves are restricted to a finite range $1\le l_i\le r-1$.
The parameter is $t\in(0,1]$. For $t=1$ all Lipschitz functions with the given boundary data are equally likely; a small $t$ favours flat surfaces.

We prove that this model is delocalised at the one value
\[
t=\frac1\phi=\frac{\sqrt5-1}2=0.618\ldots,\qquad \phi=\frac{1+\sqrt5}2 .
\]
In words, Theorem~\ref{thm:G} says the following for this $t$. If the heights are prescribed on the whole boundary $\partial D$ and are bounded there by a constant $\ell$, then the variance of the height at a vertex $x$ of
a finite domain $D$ is at least $c\log d(x,\partial D)-4\ell^2$, where $c>0$ is an absolute constant and $d$ is the graph distance;
and for every height $k$ there is, with a probability bounded below by a positive number that depends only on $k$ and $\ell$, a circuit (a closed nearest-neighbour path) around the box
$\Lambda_n=(-n,n)^2\cap\Z^2$, inside $\Lambda_{2n}$, on which the height is at least $k$. The second statement holds for all sufficiently large $n$, uniformly in $n$ and in
the finite domain $D\supset\Lambda_{2n}$.
In this paper ``delocalised'' means these two statements. The precise formulation is in Section~\ref{sec:results}.

\subsection{What was known}

\emph{Lipschitz functions on other lattices.} The model on a lattice whose vertices have degree three, or on the triangular lattice, is by now well understood in a range of
weights. Lammers~\cite[Theorem~2.5]{Lam22} proved for shift-invariant planar graphs of maximum degree three, and for a
class of convex potentials that contains the present model with $t\in[\frac12,1]$, that no shift-invariant Gibbs measure exists.
Karrila~\cite[Theorems~1.1 and~6.1]{Kar23} proved upper and lower bounds of logarithmic order for the fluctuations, for $t\in[\frac12,1]$, on the
hexagonal lattice and on other planar bi-periodic lattices of maximum degree three, with certain symmetries and faces of bounded size (his parameter is $c=1/t$).
On the triangular lattice, Glazman and Manolescu~\cite[Theorem~1.1]{GM21} proved that the variance of uniform Lipschitz functions ($t=1$) is of logarithmic order,
and Glazman and Lammers~\cite[Theorem~2]{GL25} proved this for all $t\in[2^{-1/2},1]$.
The value $1/\phi$ lies in the range of the results for degree three and outside the range of the last one.

\emph{Other integer-valued models on the square lattice.} For the height function of the six-vertex model with weights $a=b=1$ and
$1\le c\le2$, Duminil-Copin, Karrila, Manolescu and Oulamara~\cite{DKMO} proved circuits at every scale and variance bounds of logarithmic order in both directions.
For the solid-on-solid model and the discrete Gaussian model on $\Z^2$ at high temperature, Fr\"ohlich and Spencer~\cite[(1.20) and~(7.18)]{FS81} proved a lower bound of logarithmic order for the mean square of the height difference of two vertices.
Lammers and Ott~\cite[Theorems~2.5 and~2.6]{LO24} proved delocalisation for finite-valued convex Lipschitz potentials, the solid-on-solid model among them, at high temperature on every shift-invariant planar
graph of bounded degree; a constraint such as ours, which forbids large height differences, is not in that class.

\emph{Lipschitz functions on the square lattice.} Here the delocalisation of the flat surface is printed as a conjecture. After his theorem on graphs of maximum
degree three, Lammers writes that the most interesting generalisation ``would be to extend to the square lattice. We conjecture that the result
holds true on this graph, with the same requirement for $V$'' \cite[Section~4.2]{Lam22}; for the present model the requirement is $t\ge\frac12$.
Glazman and Lammers~\cite[p.~10]{GL25} write that their approach ``may apply to other integer-valued height functions, such as Lipschitz functions on the square lattice''.
Lammers~\cite[Section~1.4.4]{Lam23} notes, for uniform Lipschitz functions, that ``the delocalisation input on the square lattice is still missing''.
In the other direction, Karrila~\cite[Corollary~3.2]{Kar23} proved that on $\Z^2$, with zero boundary data, the variance is bounded when $t<\sqrt2-1$.
For non-integer slopes the question has a general answer: Sheffield~\cite[Theorem~9.1.1 and Corollary~9.1.2]{She05} proved, for a class of convex
nearest-neighbour potentials in two dimensions, that the minimal gradient phase of a given slope, inside the range of slopes that the potential admits, is unique, and that it is rough unless the slope lies in the dual lattice of the lattice of translations.
As we read it, this applies to the present model for $t\le1$. The flat surface has slope zero, which lies in the dual lattice, so that these two statements do not decide its case.

\emph{What is predicted in physics.} In the physics literature the behaviour at slope zero is regarded as understood, by arguments that are not proofs. A \emph{roughening transition} is expected between a flat phase at small $t$ and a rough phase at larger $t$, of the type described by Kosterlitz and Thouless~\cite{KT73}
(\cite[p.~L549]{dN85}; see Hasenbusch and Pinn~\cite{HP96} for references). For the discrete Gaussian model of an interface, Chui and Weeks showed by an exact duality that the roughening transition and the transition of the two-dimensional Coulomb gas are two representations of one transition~\cite[pp.~4978--4979]{CW76}. In the rough phase the mean square of the difference of two heights at distance $r$ is expected to grow like $(\pi K_G)^{-1}\log r$, with a parameter $K_G$ that depends on $t$ and equals $\pi/2$ at the transition \cite[(2) and p.~L551]{dN85}.
For the present model Luck, from strips of width up to $5$, obtained $t=0.548$; he writes that he cannot estimate the uncertainties honestly and suspects that $0.53\le t\le0.57$~\cite[p.~L-277]{Luck81}. Later den Nijs~\cite[p.~L555]{dN85} estimated the transition numerically, from strips of width up to $10$, at $J=0.633\pm0.003$, that is, $t=0.531(2)$; the error is that of a fit which assumes the Kosterlitz--Thouless form and restricts two of its parameters, and simple extrapolations in the same letter give $J$ near $0.644$, but den Nijs warns that they overlook the slow convergence expected from that theory and have an erroneously small error bar~\cite[pp.~L552--L555]{dN85}. The conjecture of Lammers quoted above concerns $t\ge\frac12$. Both estimates lie above $\frac12$, so that each differs from the conjecture on the interval between $\frac12$ and the estimate; we do not judge between them.
The value $t=1/\phi$ is on the rough side, and there den Nijs predicted the exact value $K_G=2\pi/5$ (see ``Why the golden ratio'' below).

To our knowledge, before the present work delocalisation at slope zero (flat boundary conditions) of integer-valued Lipschitz functions on the square lattice had
been proved for no finite value of $t$. For $t\le1$ and non-integer slopes, roughness of the gradient phase follows, as we read it, from Sheffield's theorem just quoted. So the logarithmic growth of the fluctuations at $t=1/\phi$ was predicted in physics~\cite{dN85,TdN86,dN90}; what is proved here is a lower bound of that order, together with the circuits.
A table of the nearest results is in Section~\ref{sec:literature}.

\subsection{The three results}

The proof has two parts that are joined by one inequality, and each part is a theorem of its own.

The first part is Theorem~\ref{thm:B}. It holds for every $t\in(0,2^{-1/2}]$. Let $\Delta_t(\alpha)$ be the \emph{tilt deficit}: the amount, per unit area, by which the free
energy on a long cylinder decreases if the height is forced to gain $2\alpha$ times the circumference on going once around.
Without further assumption the theorem bounds from below the probability of a circuit of height of order $k$ in the annulus $\Lambda_{12r}\setminus\Lambda_{6r}$, with zero data, by
$c\exp[-Cr^2\Delta_t(k/(\eta r))]$, for all integers $k\ge k_0$ and $r>2k/\eta$, with constants that do not depend on $t$, $k$ or $r$.
Under Hypothesis~\ref{hyp:Q}, that is, if $\Delta_t(\alpha)\le C_Q\alpha^2$ for all small $\alpha>0$, it follows that the model at this $t$ has circuits at every large scale and a logarithmic lower
bound on the variance, in the form given above for $t=1/\phi$ but with constants that depend on $t$.
So for $t\le2^{-1/2}$ delocalisation is reduced to an estimate on the largest eigenvalues of a transfer matrix.

The second part is Theorem~\ref{thm:A}. It concerns $t=1/\phi$ only and gives the free energy on a cylinder of circumference $W$, at every slope, up to an error of at most
$19\log\phi/W$, in terms of the solution of a linear integral equation; it also gives an exact formula for the largest eigenvalue at finite $W$ through Bethe roots.
The consequence that we need is $\Delta_{1/\phi}(\alpha)\le4C_A\alpha^2$ for $0<\alpha<\frac12$, with $C_A=20\pi\log\phi/\tan(\pi/5)<41.62$, which is Hypothesis~\ref{hyp:Q} at $t=1/\phi$.
For small slopes we also find the exact coefficient: the free energy at slope $\nu$ is lower than at slope zero by $\frac\pi5\nu^2+O(\nu^4)$, so that $\Delta_{1/\phi}(\alpha)=\frac{4\pi}5\alpha^2+O(\alpha^4)$ (Proposition~\ref{prop:smallslope}). The value $\pi/5$ is that of $K_G/2$ in the prediction of den Nijs described below; the main result does not use it.
The value was predicted by den Nijs from self-duality and confirmed numerically by him and by Noh and Kim \cite{dN85,NK97}; we are not aware of a proof in the literature. The route through a half-line integral equation is that of Yang and Yang for the homogeneous chain~\cite{YY66b}; see Section~\ref{ba:ssec:smallslope}.
Since $\phi^2=\phi+1>2$, the value $1/\phi$ is smaller than $2^{-1/2}$, and the two parts together give the main result, Theorem~\ref{thm:G}.

The theorems concern finite domains. From the second one we deduce a statement about the model on all of $\Z^2$ (Corollary~\ref{gm:cor:nogibbs}): under Hypothesis~\ref{hyp:Q} at some $t\le2^{-1/2}$, and so at $t=1/\phi$, no Gibbs measure is invariant under the translations of a rank-two sublattice of $\Z^2$. This step uses, besides the growth of the second moment for zero data, the theory of
Sheffield~\cite{She05} and arguments of Lammers~\cite{Lam22} and of Lammers and Ott~\cite{LO24}, which are adapted to the constraint $|h(u)-h(v)|\le1$ (Section~\ref{gm:sec}).
At $t=1/\phi$ this is, for the present model, the statement conjectured for the square lattice in~\cite[Section~4.2]{Lam22}; the conjecture concerns a class of potentials that contains this model for $\frac12\le t\le1$, and we obtain it at this one value of $t$ only.

\subsection{The strategy and what it owes to the six-vertex model}

The strategy of the first part is that of the paper of Duminil-Copin, Karrila, Manolescu and Oulamara on the six-vertex model~\cite{DKMO}, to which we owe the idea that makes
the proof possible: the cost of a tilt on a cylinder controls the probability of high circuits in the plane. A tilted surface must climb around the cylinder. If tilting is cheap, then an
untilted surface contains with fair probability many vertical crossings, alternately low and high; it follows that a single crossing at scale $r$ has a probability bounded below in terms
of $r^2\Delta_t$ alone; and a theory of Russo--Seymour--Welsh type~\cite{Rus78,SW78} turns the crossing into a circuit.
The order of the steps and most of the estimates are theirs as well, in the crossing theory, in the circuit argument and in the recursion that gives the variance; the corresponding statement of~\cite{DKMO} is
named at each place. What is different here is the following.
\begin{itemize}
\item \emph{Folding instead of loop reversal.} In~\cite{DKMO} a tilted configuration is compared with an untilted one by reversing loops, which rests on the ice rule. Lipschitz heights obey no such rule; we
reflect the heights at two levels instead (Lemma~\ref{lem:fold}).
\item \emph{No parity.} The six-vertex height changes by exactly one between neighbours, so that its parity is fixed by the sublattice. Here constant boundary data are admissible, pushing the
boundary costs no height, and one inequality of the circuit argument is an equality (Corollary~\ref{cor:push}, Lemma~\ref{ci:lem:switch}). In exchange, the two sides of planar duality are carried by paths of
different kinds (Lemma~\ref{lem:duality}).
\item \emph{The range of $t$.} Positive association of $|h|$, on which the pushing of boundary data rests, is available for $t\le2^{-1/2}$ (Proposition~\ref{prop:absfkg}) and is false for $2^{-1/2}<t\le1$
(Remark~\ref{tl:rem:sharp}).
\item \emph{The geometry of the crossed regions} is formulated for sets of vertices, with a notion of ``proper'' pieces in place of the ``traversing'' ones of~\cite{DKMO} (Section~\ref{sec:geo}).
\end{itemize}

The second part replaces the free energy of the homogeneous six-vertex model, which~\cite{DKMO} take from the work of Duminil-Copin, Kozlowski, Krachun, Manolescu and
Tikhonovskaia~\cite{DKKMT}. At $t=1/\phi$ the transfer matrix of Lipschitz functions is, up to normalisation, conjugation and an additive scalar, the product of two commuting
six-vertex transfer matrices restricted to a symmetric subspace (Proposition~\ref{prop:fusion}).
This is \emph{fusion}, which goes back to Kulish, Reshetikhin and Sklyanin~\cite{KRS81} (see the historical notes of~\cite{Fad96}).
The solution of the six-vertex model by the Bethe ansatz goes back to Lieb, who solved square ice~\cite{Lie67}, the $F$ model~\cite{Lie67F} and the KDP model~\cite{Lie67K}, and to Sutherland~\cite{Sut67}, who treated a family of weights that contains these three (credited so in \cite[Section~1.2]{DKKMT}). The six-vertex chain that arises here is staggered: its odd and even columns carry different weights. The results of~\cite{DKKMT} are for the homogeneous chain and cannot be quoted, and we
carry out the Bethe-ansatz analysis for the staggered one, following their plan where it carries over.

\subsection{Why the golden ratio}

The value $1/\phi$ is a distinguished point of the model in physics. Den Nijs~\cite{dN85} studied the restricted solid-on-solid model as a limiting case of the five-state clock model, in which the steps $\pm2$ are frozen out. That on this boundary of its parameter space the five-state model is equivalent to a model of solid-on-solid type with steps $0$ and $\pm1$ had been shown by Domany, Mukamel and Schwimmer~\cite[pp.~L313--L315]{DMS80}, to whom Truong and den Nijs refer for this~\cite[p.~L645]{TdN86}; for the relation of the two models den Nijs refers to~\cite{dN85b}. He found that ``[a]t one special temperature, $J_{\mathrm{SD}}=\log[(\sqrt5+1)/2]=0.4812$, the RSOS model is invariant under the
duality transformation of the five-state clock model'' \cite[p.~L551]{dN85}. With $t=e^{-J}$ this is $t=1/\phi$. From the self-duality he concluded, by renormalisation arguments, that the coefficient of the leading (sine-Gordon) correction to scaling vanishes at this point, and that the parameter of the logarithmic growth has the exact value $K_G=2\pi/5$; the mean square height difference at distance $r$ should then be close to
$\frac5{2\pi^2}\log r$ for large $r$. His computations on strips of width up to $10$ agree with this: they gave $0.628318(1)$ for $K_G/2$, against $\pi/5=0.6283185\ldots$ \cite[p.~L555]{dN85}. The point is discussed again in~\cite[pp.~436--437]{dN90}, and its parameter is used as a known exact value in~\cite[p.~13]{NK97}.

That the model is exactly soluble at this point is due to Truong and den Nijs~\cite{TdN86}. They consider the restricted solid-on-solid model with additional interactions around each face, which is a nineteen-vertex model, and the line in its parameter space on which Zamolodchikov and Fateev~\cite{ZF80} had solved that vertex model; that the vertex model is equivalent to this height model had been pointed out by Sogo, Akutsu and Abe~\cite{SAA83}, as Truong and den Nijs say~\cite[p.~L647]{TdN86}. ``The main point of this letter is the observation that the solubility line [\dots] intersects the nearest-neighbour axis [\dots] at precisely two points''
\cite[p.~L647]{TdN86}, and one of the two is the self-dual point, $t=1/\phi$; at the other one $t=\phi>1$ \cite[p.~L648]{TdN86}. That second point lies on the antiferromagnetic side $t>1$ of the model, where den Nijs had located numerically, at $J=\log(1/t)=-0.4815\pm0.0005$, a transition of Ising type inside the rough regime, the melting of closed loops of flat bonds~\cite[pp.~4785--4788]{dN85c}; Truong and den Nijs identify the two from the closeness of the values~\cite[p.~L648]{TdN86}. They place the self-dual point inside the rough phase \cite[p.~L650]{TdN86}, quote the value $2\pi/5$ of the parameter from den Nijs, and simplify a formula for the free energy that Sogo, Akutsu and Abe~\cite{SAA83} had obtained by the inversion method. The letter does not use the Bethe ansatz, does not treat the free energy as a function of the slope, and
does not claim a proof of the logarithmic growth. So the solvability from which our proof of the quadratic bound starts has been known since 1986; what we add on this side is a rigorous treatment by way of six-vertex matrices, with control of the largest eigenvalue in every sector and at every width.

In our proof the value enters through fusion. The golden ratio is not a threshold of the model as far as this paper shows; it is the point at which this fusion works. The six-vertex weights are here $a=\sin(u+\gamma)$, $b=\sin u$ and $c=\sin\gamma$, with an anisotropy $\gamma$ and a spectral parameter $u$. A vertex of the fused model is made of four
six-vertex vertices, whose spectral parameters are $v$, $v+\gamma$ (twice) and $v+2\gamma$. At the anisotropy $\gamma=\pi/5$, and with the choice $v=\gamma$, the angles that occur are $\gamma,2\gamma,3\gamma,4\gamma$, and the relation $5\gamma=\pi$
folds their sines onto the two values $\sin\gamma$ and $\phi\sin\gamma$. As a result all nineteen non-zero weights of the fused vertex take the form that a face of the height model has: a factor $t=1/\phi$
for each of the two edges counted with this face that is not flat, up to a common constant.
The height model requires in particular that two equal and two opposite steps have the same, positive weight. For the choice $v=\gamma$, and for anisotropies in $(0,\pi/2)$, that condition alone leaves only
$\gamma=\pi/5$. Two limits of this explanation should be kept in mind. The equation between the two weights has a second root, $\gamma=2\pi/5$, which is excluded only because both weights are negative there. And the argument is made for
the choice $v=\gamma$ only, so that it does not show that no other value of $t$ can be treated in a similar way. On the solvable line considered by Truong and den Nijs, $t=1/\phi$ is the only point of the present model with $t\le1$ \cite[pp.~L647--L648]{TdN86}.
The fused weights are a point of a nineteen-vertex family that Nienhuis~\cite[p.~939]{Nie90} describes as the model proposed by Zamolodchikov and Fateev~\cite{ZF80}. We could not obtain the paper~\cite{ZF80} itself; here and in Section~\ref{ba:ssec:fusion} we attribute the model to it on the authority of Nienhuis's paper and of~\cite{TdN86}.

\subsection{What is not proved}

\begin{itemize}
\item \emph{Other values of $t$.} Delocalisation is proved at $t=1/\phi$ and at no other value. For $t\in(0,2^{-1/2}]$ it is proved under Hypothesis~\ref{hyp:Q}, which we verify at $1/\phi$ only. For
$t\in(2^{-1/2},1]$, which includes the uniform case, neither part of the proof applies as it stands.
\item \emph{An upper bound.} We prove a lower bound on the variance and no upper bound.
\item \emph{Other Gibbs measures.} Corollary~\ref{gm:cor:nogibbs} excludes Gibbs measures that are invariant under two independent translations. Gibbs measures without this invariance exist, for every $t$ (Remark~\ref{gm:rem:limits}), and we do not describe them. We prove no result about gradient Gibbs measures. The conjecture quoted above is not claimed for any $t\in[\frac12,1]$ other than $1/\phi$.
\item \emph{The five-state clock model.} The present model is a limiting case of it, in which steps $\pm2$ are suppressed (see ``Why the golden ratio''). Our results say nothing about the five-state clock model itself.
\item \emph{Other lattices, scaling limits and exponents} are not treated.
\end{itemize}

\subsection{Reading this paper}

Section~\ref{sec:results} contains the exact statements, and Section~\ref{sec:overview} a guide to the proof with a map of the sections. For the result and its position in the literature,
Sections~\ref{sec:results} and~\ref{sec:literature} are enough. A reader who wants the ideas should add Section~\ref{sec:overview} and the openings of Sections~\ref{tl:sec:tools}--\ref{ba:sec:main}, each of which states what the
section proves, by what idea, and where the difficulty lies. The proof is in Sections~\ref{tl:sec:tools}--\ref{ba:sec:main} together with the appendices; for a few finite verifications by computer, for examples and for one remark that is not used, the text refers to a supplement, which is the structured proof described in Appendix~\ref{app:produced} (supplementary material, \href{https://doi.org/10.5281/zenodo.25545261}{doi:10.5281/zenodo.25545261}). The proof and the text were produced by AI systems under the direction of the author; Appendix~\ref{app:produced}
describes how they were produced and checked.
\space%
\subsection{The model and the main results}\label{sec:results}

Let $0<t\le1$, let $D\subset\Z^2$ be finite, and let $\xi:B\to\Z$ be given on a set $B\subset D$ that meets every connected component of $D$. A \emph{height function} on $D$ is a function $h:D\to\Z$ with $|h(u)-h(v)|\le1$
for all nearest neighbours $u,v\in D$, and $\xi$ is \emph{admissible} if some height function equals $\xi$ on $B$. The measure $\PP^\xi_D$ gives every height function $h$ that equals $\xi$ on $B$ a probability proportional to
$t^{N(h)}$, where $N(h)$ is the number of nearest-neighbour edges of $D$ on which $h$ is not constant (Definition~\ref{def:model}).
\steps{GB.S123.1}

We write $\partial D$ for the set of vertices of $D$ that have a nearest neighbour in $\Z^2\setminus D$, and $\mathrm{Var}^\xi_D$ for the variance under $\PP^\xi_D$. For an integer $n\ge1$ let
$\Lambda_n:=(-n,n)^2\cap\Z^2$, and let $\PP^0_{\Lambda_n}$ be the measure on $\Lambda_n$ together with its outside neighbours, with data $0$ on these neighbours. For integers $1\le n<N$ and real $k$ let
\[
O_{h\ge k}(n,N):=\{\Lambda_N\setminus\Lambda_n\text{ contains a nearest-neighbour circuit around }\Lambda_n\text{ on which }h\ge k\}
\]
(Definitions~\ref{def:model} and~\ref{def:boxes}). Finally $\phi:=(1+\sqrt5)/2$ is the golden ratio, and $d$ is the graph distance of $\Z^2$.
\steps{GB.S123.1, GB.S123.2, GB.S89.1}

\begin{theorem}[Delocalisation at the golden weight]\label{thm:G}
Let $t=1/\phi$.
\begin{enumerate}
\item[(i)] (Circuits.) For all real $k,\ell>0$ there are $c(k,\ell)>0$ and $n_1(k,\ell)$ such that
\[
\PP^\xi_D\bigl[O_{h\ge k}(n,2n)\bigr]\ \ge\ c(k,\ell)
\]
for every integer $n\ge n_1(k,\ell)$, every finite $D\subset\Z^2$ that contains $\Lambda_{2n}$, and all admissible data $\xi$ with $|\xi|\le\ell$ on $\partial D$, or on a non-empty subset of $\partial D$ that meets every connected
component of $D$.
\item[(ii)] (Variance.) There is $c>0$ such that
\[
\mathrm{Var}^\xi_D(h(x))\ \ge\ c\,\log d(x,\partial D)-4\ell^2
\]
for every finite $D\subset\Z^2$, every $x\in D$, every real $\ell\ge0$ and all admissible data $\xi$ on all of $\partial D$ with $|\xi|\le\ell$. For $x\in\partial D$ the right side is read as $-\infty$.
\end{enumerate}
\steps{GB.S89.34}
\end{theorem}
The constants in (i) depend on $k$ and $\ell$ only: the bound is uniform in the scale $n\ge n_1$, in the domain and in the data, but not in the height $k$. The constant $c$ in (ii) is absolute. The proof is completed in Section~\ref{sec:proofG}.

The proof has two parts, a general one and one that is special to $t=1/\phi$. They are joined by the following hypothesis on the model on a cylinder. For $|w|<N$ let $\Lambda_N(w)$ be the Perron eigenvalue of the transfer matrix that adds a row to a cylinder of circumference $N$, for
height functions that gain $w$ on going once around (Definition~\ref{def:cyl}, Lemma~\ref{lem:perron}). The \emph{tilt deficit} (Definition~\ref{def:tilt}) is
\[
\Delta_t(\alpha)=\limsup_{N\to\infty}\frac1N\bigl[\log\Lambda_N(0)-\log\Lambda_N(2\lceil\alpha N\rceil)\bigr],\qquad 0<\alpha<\tfrac12 .
\]
\steps{GB.S123.3, GB.S123.4, GB.S123.5}

\begin{hypothesis}[Quadratic tilt deficit, at the weight $t$]\label{hyp:Q}
There are $C_Q<\infty$ and $\alpha_0\in(0,\frac12]$ such that $\Delta_t(\alpha)\le C_Q\,\alpha^2$ for all $\alpha\in(0,\alpha_0)$.
\steps{GB.S123.5}
\end{hypothesis}

\begin{theorem}[From the tilt deficit to circuits and variance]\label{thm:B}
The following three statements hold.
\begin{enumerate}
\item[(i)] There are absolute constants $\eta,c,C>0$ and $k_0$ such that, for every $t\in(0,2^{-1/2}]$ and all integers $k\ge k_0$ and $r>2k/\eta$,
\[
\PP^0_{\Lambda_{12r}}\bigl[O_{h\ge ck}(6r,12r)\bigr]\ \ge\ c\,\exp\Bigl[-C\,r^2\,\Delta_t\Bigl(\frac{k}{\eta r}\Bigr)\Bigr].
\]
\item[(ii)] Let $t\in(0,2^{-1/2}]$ and assume Hypothesis~\ref{hyp:Q} at $t$. For all real $k,\ell>0$ there are $c(t,k,\ell)>0$ and $n_1(t,k,\ell)$ such that
\[
\PP^\xi_D\bigl[O_{h\ge k}(n,2n)\bigr]\ \ge\ c(t,k,\ell)
\]
for every integer $n\ge n_1(t,k,\ell)$, every finite $D\subset\Z^2$ that contains $\Lambda_{2n}$, and all admissible data $\xi$ with $|\xi|\le\ell$ on a non-empty set $B\subset\partial D$ that meets every connected component of $D$. More generally, $B\subset D$ may be any set that
meets every connected component of $D$ and does not meet $\Lambda_{2n-1}$.
\item[(iii)] Let $t\in(0,2^{-1/2}]$ and assume Hypothesis~\ref{hyp:Q} at $t$. There is $c(t)>0$ such that
\[
\mathrm{Var}^\xi_D(h(x))\ \ge\ c(t)\,\log d(x,\partial D)-4\ell^2
\]
for every finite $D\subset\Z^2$, every $x\in D$, every real $\ell\ge0$ and all admissible data $\xi$ on all of $\partial D$ with $|\xi|\le\ell$. For $x\in\partial D$ the right side is read as $-\infty$.
\end{enumerate}
\steps{GB.S57.47, GB.S89.7, GB.S89.22}
\end{theorem}
The constants $\eta,c,C,k_0$ in (i) do not depend on $t$, $k$ or $r$, and (i) does not use Hypothesis~\ref{hyp:Q}. In (ii) and (iii) the constants depend on $t$, through the constants of the hypothesis among others, and in (ii) also on $k$ and $\ell$; they do not depend on $n$, $D$, $x$ or $\xi$, nor in (iii) on $\ell$.
Part (i) is proved in Section~\ref{sec:proofBi}, part (ii) in Section~\ref{sec:proofBii} and part (iii) in Section~\ref{sec:proofBiii}.

The second part concerns $t=1/\phi$ only. For $W\ge2$ and $|n|\le W$ let $\Lambda_G(W,n)$ be the Perron eigenvalue of the golden transfer matrix $G_{W,n}$ (Definition~\ref{def:golden}), the transfer matrix of the model on a cylinder of circumference $W$ in a symmetric form, for height functions that gain $n$ on going once around, and let
$p_W(n):=\frac1W\log\Lambda_G(W,n)$. Put $g:=\pi/5$ and $\kappa:=\frac5{16}\phi^3$, let $t_g(u)$ be the six-vertex transfer matrix~\eqref{ba:eq:T} on $2W$ sites with anisotropy $\gamma=g$ and stagger $s=g$, and let $\Lambda_{\mathrm{BA}}(u;W,n)$ be the Bethe
eigenvalue~\eqref{ba:eq:LBA} with $\gamma=s=g$ and $M=W-|n|$ roots. The function $p:[-1,1]\to\R$ is defined in~\eqref{ba:eq:p} through the bounded solution of a linear integral equation.
\steps{GA.1, GA.2, GA.3, GA.4, GA.5}

\begin{theorem}[The free energy at the golden weight]\label{thm:A}
Let $t=1/\phi$.
\begin{enumerate}
\item[(i)] With $C_1:=19\log\phi$,
\[
\Bigl|p_W(n)-p\Bigl(\frac nW\Bigr)\Bigr|\ \le\ \frac{C_1}W\qquad\text{for all }W\ge2\text{ and }|n|\le W .
\]
The function $p$ is continuous on $[-1,1]$. If $W_i\to\infty$, $|n_i|\le W_i$ and $n_i/W_i\to\nu\in[-1,1]$, then $p_{W_i}(n_i)\to p(\nu)$; no condition on the parity of $W_i$ or $n_i$ is needed, and the limit does not depend on the sequence.
\item[(ii)] There is a constant $C_A$ with $0\le C_A<\infty$ such that $p(\nu)\ge p(0)-C_A\,\nu^2$ for every $\nu\in[-1,1]$.
\item[(iii)] For all $W\ge2$ and $|n|\le W$,
\[
\Lambda_G(W,n)=\kappa^{-W}\Bigl[\Lambda_{\mathrm{BA}}(g;W,n)\,\Lambda_{\mathrm{BA}}(2g;W,n)-\Bigl(\frac5{16}\Bigr)^W\Bigr],
\]
and for $u=g$ and $u=2g$ the number $\Lambda_{\mathrm{BA}}(u;W,n)$ is the Perron eigenvalue of $t_g(u)$ in the sector of magnetisation $S^z=|n|$, that is, with $W-|n|$ down spins.
\end{enumerate}
Consequently $\Delta_{1/\phi}(\alpha)\le4C_A\,\alpha^2$ for every $\alpha\in(0,\frac12)$, and Hypothesis~\ref{hyp:Q} holds at $t=1/\phi$ with $C_Q=4C_A$ and $\alpha_0=\frac12$.
\steps{GA.6, GA.7}
\end{theorem}
The proof gives (ii) with $C_A=20\pi\log\phi/\tan(\pi/5)<41.62$ (Proposition~\ref{ba:prop:quad}), and from now on $C_A$ denotes this number. Theorem~\ref{thm:A} is proved in Section~\ref{sec:proofA}; the consequence is Corollary~\ref{ba:cor:Q}.
\steps{GA.56}

\emph{The model on all of $\Z^2$.} A \emph{Gibbs measure} of the model is a probability measure on the height functions $h:\Z^2\to\Z$, $|h(u)-h(v)|\le1$ for nearest neighbours, under which, for every finite set $V$ and conditionally on the heights off $V$, the heights on $V$ have the law of the model with the given heights on the outside neighbours of $V$ as data (Definition~\ref{gm:def:gibbs}). The variance bound for zero data has
the following consequence.

\begin{corollary}[No shift-invariant Gibbs measure]\label{gm:cor:nogibbs}
Let $t\in(0,2^{-1/2}]$ and assume Hypothesis~\ref{hyp:Q} at $t$. Then no Gibbs measure of the model is invariant under the translations of a sublattice of $\Z^2$ of rank two. In particular, there is no such measure at $t=1/\phi$.
\end{corollary}
At $t=1/\phi$ this is, for the present model, the statement conjectured for the square lattice in~\cite[Section~4.2]{Lam22}; the conjecture concerns a class of potentials that contains this model for $\frac12\le t\le1$, and we obtain it at this one value of $t$ only. For finite-valued symmetric super-Gaussian potentials the absence of shift-invariant Gibbs measures follows from the divergence of the second moment by~\cite[Theorem~2.7]{LO24}, a class that does not contain the present model; for random Lipschitz functions Karrila~\cite[Theorem~5.3]{Kar23} proved that the laws with the boundary data $\pm1$ (in his odd-valued normalisation) either converge to a Gibbs measure or have no tight subsequence, according to whether the variance is bounded. We have not found the corollary in the literature for Lipschitz functions on $\Z^2$; the search and its limits are described in Appendix~\ref{app:produced}.
The proof is in Section~\ref{gm:sec}. In addition to the results of this paper it uses theorems of Sheffield~\cite{She05} on random surfaces and a theorem of Duminil-Copin, Raoufi and Tassion~\cite{DCRT19} on percolation in the plane, and it follows arguments of Lammers~\cite{Lam22} and of Lammers and Ott~\cite{LO24}. The corollary does not say that there is no Gibbs measure at all: the point mass on $h(x,y)=x$ is one, for every $t$, and it is invariant under the vertical translations (Remark~\ref{gm:rem:limits}).

Near slope zero the behaviour of $p$ can be determined exactly.

\begin{proposition}[The free energy at small slopes]\label{prop:smallslope}
Let $t=1/\phi$. As $\nu\to0$ and as $\alpha\downarrow0$,
\[
p(\nu)=p(0)-\frac\pi5\,\nu^2+O(\nu^4)\qquad\text{and}\qquad \Delta_{1/\phi}(\alpha)=\frac{4\pi}5\,\alpha^2+O(\alpha^4),
\]
and for every $\alpha\in(0,\frac12)$ the upper limit in the definition of $\Delta_{1/\phi}(\alpha)$ is a limit.
\end{proposition}
This is contained in Proposition~\ref{ba:prop:pi5} and Corollary~\ref{ba:cor:deficit}, which also state the error terms uniformly on $[-1,1]$ and $(0,\frac12)$ and give a version for finite width. The proposition is not used in the proof of Theorem~\ref{thm:G}, and it does not give the constant in front of the logarithm in the variance.
The number $\pi/5$ is not new: it is $\frac12K_G$ in the prediction of den Nijs~\cite[p.~L551]{dN85}, who compared it with numerical data~\cite[p.~L555]{dN85}, as did Noh and Kim~\cite[p.~13]{NK97}. Those are a renormalisation-group prediction and numerical data; we are not aware of a proof in the literature. Neither is the reduction to a half-line equation new: for the homogeneous spin-$\frac12$ chain it was used by Yang and Yang~\cite[Section~5C]{YY66b}, who then solve the equation by the Wiener--Hopf method, and for the six-vertex model with $a=b=1$, $1\le c\le2$ the second derivative of the free energy in the slope was evaluated in~\cite[Theorem~4.4]{DKLM26}; our point lies outside the range treated there, and our chain is staggered (Section~\ref{ba:ssec:smallslope}).
\space%
\section{Overview of the proof}\label{sec:overview}

This section is a guide. It contains no proof, and nothing later depends on it. It explains the route in five steps, says what each step costs, and gives a map of the sections. Throughout, a \emph{high}
path is one on which $h\ge k$ for a given $k$, or for a fixed fraction of $k$, and a \emph{low} path is one on which $h$ is small.

\subsection{The route}

\emph{Why the free energy.} One would like to show directly that a flat surface makes large excursions at every scale. No direct argument is known to us for the present model on $\Z^2$. The route
of~\cite{DKMO}, which we follow, starts from a quantity that can be computed at special points: the growth rate of the partition function on a cylinder, for height functions that gain a prescribed amount on going once around. It replaces a
question about fluctuations by a question about largest eigenvalues, at the price of the work needed to come back from the cylinder to the plane.

\emph{Step 1: a cheap tilt forces crossings.} Take a cylinder of circumference $N$ and height $M$ and a height function that gains $2L$ on going around, with $L=\lceil\alpha N\rceil$. Reflecting its heights at two
levels at distance $L$ gives a height function without tilt, with the same weight, that contains two vertical $*$-crossings (diagonal steps allowed) whose heights differ by $L$ (Lemma~\ref{lem:fold}). The map is at most $e^{o(NM)}$-to-one, so the
two crossings have probability at least $e^{-NM\Delta_t(\alpha)+o(NM)}$ in the untilted model.
Reflections then exchange the one large climb for $n$ climbs of size $k$, where $n=\lfloor L/k\rfloor$. The outcome is an event with $2n$ vertical $*$-crossings (diagonal steps allowed), alternately of height at most $0$ and at least $k$, whose probability has the same exponential
lower bound (Proposition~\ref{prop:chain}).
The cost of this step is the tilt deficit itself and combinatorial factors that disappear in the limit.

\emph{Step 2: from many crossings to one.} Cut the cylinder into $m$ slices of height $r=M/m$. Each of the $n$ high crossings passes through the middle slice of every group of three slices. If the pieces of different crossings and
of different groups were independent, the probability of the whole event would be at most a power, with an exponent of order $nm$, of the probability of a single high crossing at scale $r$; comparing with Step~1 and taking the root would bound the latter from below.
Independence is produced by \emph{fences}: paths just above and just below each middle slice that cut a crossing region from side to side and on which $h$ is at most $(1-c_0)k$, where $c_0>0$ is an absolute constant. Between two fences a high crossing has to climb again. Given the region of low heights and the high crossings, all fences that are needed are present with probability at least $c_0^{nm}$
(Lemma~\ref{lem:fences}); given that region and the fences, the high crossings have probability at most $(2p)^{n(m-3)/6}$, where $p$ is the probability, in a strip with zero data, of a vertical crossing at scale $r$ that starts in a fixed interval of at most $\delta r$ vertices, $\delta>0$ being a fixed small rational number, and has heights at least $c_0k-2$ (Lemma~\ref{lem:ridges}).
The parameters are chosen so that the area available to one piece is $NM/(nm)=\eta r^2$ with an absolute constant $\eta$. The result is
\[
2p\ \ge\ c_0^6\exp\Bigl[-6\eta\,r^2\,\Delta_t\Bigl(\frac k{\eta r}\Bigr)\Bigr]
\]
for $k\ge k_0$ and $r>2k/\eta$.
The difficulty of this step is geometric. The regions that contain the crossings are random, they may enter a slice many times, and one has to choose in each of them a piece that every high crossing must pass, as a function of the low heights alone. That such a choice exists,
and that at least half of the groups of three pieces are narrow, is the content of Section~\ref{sec:geo}, which contains no probability, and of Lemma~\ref{ci:lem:good}.

\emph{Step 3: from a crossing to a circuit.} A high vertical crossing of a strip has to be turned into a high circuit in an annulus, without losing more than a constant factor of the height and a power of the probability. This is the
Russo--Seymour--Welsh theory of Section~\ref{sec:rsw} (Theorem~\ref{thm:rsw}, Corollary~\ref{cor:rswform}). Its heart is Proposition~\ref{prop:slits}: a high path between two short windows on opposite sides of a strip is never certain, even if the
data in the windows are high. The same proposition supplies the constant $c_0$ of the fences. Steps 1--3 prove part~(i) of Theorem~\ref{thm:B}.

\emph{Step 4: the quadratic bound makes the estimate uniform in the scale.} In part~(i) the tilt is of order $1/r$. If $\Delta_t(\alpha)\le C_Q\alpha^2$ for small $\alpha$, the exponent $r^2\Delta_t(k/(\eta r))$ is bounded above, and circuits of any given height
exist at every large scale with probability bounded below, first for zero data in a box and then, by pushing the boundary, for bounded data in every domain that contains the box (Proposition~\ref{fin:prop:circuits}).
The variance follows by a recursion over scales. Let $v_n$ be the smallest second moment of the height at the centre of the box $\Lambda_n$ over admissible data with values in $\{-1,0,1\}$. If a circuit on which $|h|\ge2$ surrounds a box, then the box lies in a domain with constant data $2$ or $-2$, in which the surface starts afresh,
and this gives $v_{Rn}\ge v_n+1$ for a fixed factor $R$ and all large $n$ (Lemma~\ref{lem:vnrecursion}), hence logarithmic growth.
The restriction $t\le2^{-1/2}$ comes from the tools: we use knowledge about $|h|$ outside a box through the positive association of $|h|$ (Proposition~\ref{prop:absfkg}).

\emph{Step 5: the quadratic bound at $t=1/\phi$.} The transfer matrix of the model is expressed through a product of two six-vertex transfer matrices (Proposition~\ref{prop:fusion}). The Bethe ansatz supplies an eigenvalue of
these, and one must show that it is the largest one, in every sector and at every width (Proposition~\ref{prop:perronBA}). Up to a bounded error, the logarithm of the eigenvalue is an explicit multiple of the circumference $W$ plus a sum over the Bethe roots (Proposition~\ref{prop:dominance}), and the sum
is an integral up to an error $O(1/W)$ per site (Proposition~\ref{prop:condensation}). The quadratic bound is then an inequality between two solutions of linear integral equations (Proposition~\ref{ba:prop:quad}), with the explicit constant $C_A<41.62$.
The same integral equations also give the exact coefficient at small slopes, $p(0)-p(\nu)=\frac\pi5\nu^2+O(\nu^4)$ (Proposition~\ref{ba:prop:pi5}): near the end of the root distribution they become an equation on a half-line, and an identity between two moments of its solution yields the coefficient without solving it. This refinement is not needed for Theorem~\ref{thm:G}.
Unlike Steps 1--4, this step is special to one value of $t$.

\subsection{How the main results depend on each other}

Theorem~\ref{thm:A} does not use Theorem~\ref{thm:B}, and Theorem~\ref{thm:B} does not use Theorem~\ref{thm:A}. They meet in Hypothesis~\ref{hyp:Q}: Theorem~\ref{thm:B}~(ii) and~(iii) assume it, and Theorem~\ref{thm:A} implies it at $t=1/\phi$. Of $t=1/\phi$ the proof of Theorem~\ref{thm:G}
uses two facts, Theorem~\ref{thm:A} and the inequality $1/\phi\le2^{-1/2}$.
Within Theorem~\ref{thm:B}, part~(ii) uses part~(i), and part~(iii) uses part~(ii). Table~\ref{tab:map} lists the statements, and Figure~\ref{fig:proof} shows the dependencies.
Corollary~\ref{gm:cor:nogibbs}, on Gibbs measures, is a side branch: it uses the growth of the second moment $v_m$ of Step~4, and no other result depends on it. The idea is that an ergodic invariant Gibbs measure would have a finite second moment, and that one of the sets $\{h<0\}$ and $\{h\ge0\}$ would not percolate; exploring from far away along this set one finds, around any given box, a domain whose
boundary heights all have the same sign, and in it the second moment is at least $v_m$ (Section~\ref{gm:sec}).

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\toprule
Statement & Where & What it uses\\
\midrule
Tools: association of $h$ and $|h|$, pushing, strips, duality & Section~\ref{tl:sec:tools}; App.~\ref{tl:app:tools}, \ref{tl:app:jordan} & the Lipschitz condition and the product form of the weight, with $t\le2^{-1/2}$ for $|h|$ and for pushing; planar topology for duality\\[2pt]
Crossings give circuits, Thm.~\ref{thm:rsw}, Cor.~\ref{cor:rswform} & Section~\ref{sec:rsw}; App.~\ref{app:rsw} & the tools; $t\le2^{-1/2}$\\[2pt]
Pieces of the crossed regions, Thms.~\ref{thm:proper}, \ref{thm:hullsdisjoint}, Lemma~\ref{lem:hulldichotomy} & Section~\ref{sec:geo}; App.~\ref{app:geo} & planar topology and the Lipschitz condition; no probability\\[2pt]
Thm.~\ref{thm:B}~(i) & Section~\ref{sec:circuits}; App.~\ref{app:circuits} & the tools, the slit estimate (Prop.~\ref{prop:slits}) and Cor.~\ref{cor:rswform}, the pieces of Section~\ref{sec:geo}\\[2pt]
Thm.~\ref{thm:B}~(ii) & Section~\ref{sec:proofBii} & Thm.~\ref{thm:B}~(i), Hypothesis~\ref{hyp:Q}, the tools\\[2pt]
Thm.~\ref{thm:B}~(iii) & Section~\ref{sec:proofBiii} & Thm.~\ref{thm:B}~(ii), Hypothesis~\ref{hyp:Q}, the tools\\[2pt]
Thm.~\ref{thm:A} & Section~\ref{ba:sec:main}; App.~\ref{ba:app} & fusion and the Bethe ansatz; nothing from the other sections except the definition of the transfer matrix\\[2pt]
Thm.~\ref{thm:G} & Section~\ref{sec:proofG} & Thm.~\ref{thm:B}, Thm.~\ref{thm:A}, Lemma~\ref{lem:interface}, $1/\phi\le2^{-1/2}$\\[2pt]
Cor.~\ref{gm:cor:nogibbs} & Section~\ref{gm:sec} & the growth of $v_m$ (Lemma~\ref{fin:lem:growth}), Hypothesis~\ref{hyp:Q} (at $1/\phi$: Thm.~\ref{thm:A}), the tools; printed theorems, see Table~\ref{gm:tab:stages}\\
\bottomrule
\end{tabular}
\caption{The main statements, where they are proved, and what they use.}\label{tab:map}
\end{table}

\begin{figure}[ht]\centering\small
\newcommand{\pbx}[2]{\fbox{\parbox[c]{#1}{\centering\strut #2\strut}}}
\begin{tabular}{@{}c@{\ }c@{\ }c@{\qquad}c@{}}
\multicolumn{3}{c}{\emph{for every $t\in(0,2^{-1/2}]$}} & \emph{for $t=1/\phi$}\\[4pt]
\multicolumn{3}{c}{\pbx{0.56\textwidth}{Tools (Section~\ref{tl:sec:tools}), used in all boxes of this column}} & \pbx{0.32\textwidth}{Fusion, Prop.~\ref{prop:fusion}}\\
$\downarrow$ & & $\downarrow$ & $\downarrow$\\
\pbx{0.25\textwidth}{Crossings give circuits (Section~\ref{sec:rsw})} & & \pbx{0.25\textwidth}{Geometry of the regions (Section~\ref{sec:geo})} & \pbx{0.32\textwidth}{The Bethe eigenvalue is the largest one, Prop.~\ref{prop:perronBA}}\\
$\downarrow$ & & $\downarrow$ & $\downarrow$\\
\multicolumn{3}{c}{\pbx{0.56\textwidth}{Theorem~\ref{thm:B}~(i): circuits from the tilt deficit (Section~\ref{sec:circuits})}} & \pbx{0.32\textwidth}{Dominance and condensation, Props.~\ref{prop:dominance}, \ref{prop:condensation}}\\
\multicolumn{3}{c}{$\downarrow$} & $\downarrow$\\
\multicolumn{3}{c}{\pbx{0.56\textwidth}{Theorem~\ref{thm:B}~(ii): circuits at every large scale, under Hypothesis~\ref{hyp:Q} (Section~\ref{sec:proofBii})}} & \pbx{0.32\textwidth}{Theorem~\ref{thm:A}: free energy, quadratic bound (Section~\ref{sec:proofA})}\\
\multicolumn{3}{c}{$\downarrow$} & $\downarrow$\\
\multicolumn{3}{c}{\pbx{0.56\textwidth}{Theorem~\ref{thm:B}~(iii): variance, under Hypothesis~\ref{hyp:Q} (Section~\ref{sec:proofBiii})}} & \pbx{0.32\textwidth}{Hypothesis~\ref{hyp:Q} at $t=1/\phi$, with Lemma~\ref{lem:interface}}\\
\multicolumn{3}{c}{$\downarrow$} & $\downarrow$\\
\multicolumn{4}{c}{\pbx{0.93\textwidth}{Theorem~\ref{thm:G}: circuits and variance at $t=1/\phi$ (Section~\ref{sec:proofG})}}
\end{tabular}
\caption{The dependencies between the main statements. The left column holds for every $t\in(0,2^{-1/2}]$, the right column for $t=1/\phi$; they meet in Hypothesis~\ref{hyp:Q}. Theorem~\ref{thm:G} uses parts~(ii) and~(iii) of Theorem~\ref{thm:B}.}\label{fig:proof}
\end{figure}

\subsection{Map of the sections}

Section~\ref{tl:sec:tools} defines the model on finite graphs, cylinders and strips and collects the tools; Appendices~\ref{tl:app:tools} and~\ref{tl:app:jordan} contain the longer proofs and the facts about curves in the plane.
Section~\ref{sec:rsw} with Appendix~\ref{app:rsw} contains the crossing theory, Section~\ref{sec:geo} with Appendix~\ref{app:geo} the geometry, and Section~\ref{sec:circuits} with Appendix~\ref{app:circuits} the passage from the free
energy to circuits. Section~\ref{fin:sec} proves parts~(ii) and~(iii) of Theorem~\ref{thm:B} and, using Section~\ref{ba:sec:main}, the main theorem. Section~\ref{gm:sec} deduces the corollary on Gibbs measures; it can be skipped. Section~\ref{ba:sec:main} with Appendix~\ref{ba:app} contains the golden point; it can be read independently of the
probabilistic sections. Section~\ref{sec:literature} places the results in the literature, and Section~\ref{sec:conclusion} lists what remains open. Appendix~\ref{app:produced} describes how the work was produced and checked, and Appendix~\ref{app:notation} lists the notation.

A reader familiar with~\cite{DKMO} may start with Section~\ref{ci:ssec:fold}, where the circuit argument departs from theirs, with Section~\ref{tl:ssec:abs}, where the range of $t$ is determined, and with Section~\ref{ba:ssec:fusion}. Such a reader should note these conventions: the
heights are on vertices of $\Z^2$, not on faces, and $\partial D$ denotes vertices of $D$ in the main statements but vertices outside a region in Sections~\ref{sec:geo} and~\ref{sec:circuits}, and $\partial\Lambda_n$ lies outside the box $\Lambda_n$.
\space%
\section{The model and its basic properties}\label{tl:sec:tools}

This section sets up the model on finite graphs, cylinders and strips, defines the tilt deficit that enters Hypothesis~\ref{hyp:Q},
and collects the tools on which all later sections draw: the Markov property, positive association for $h$ and for $|h|$, the pushing
of boundary conditions, and planar duality. The tools are those of Sections~2, 3.1 and~3.2 of Duminil-Copin, Karrila, Manolescu and
Oulamara~\cite{DKMO} for six-vertex height functions, restated and proved for Lipschitz heights. The one idea behind
them is that the weight is a product over edges of a function that is log-concave in the height difference; this gives positive association for $h$ at
once. The difficulty is the absolute value $|h|$. Its law carries, besides the edge weights, a factor $2$ for every cluster
of $\{|h|\ge1\}$ whose sign is free, and this factor works against positive association. The edge weights win exactly when
$2t^2\le1$, and this is where the restriction $t\le2^{-1/2}$ of Theorem~\ref{thm:B} comes from
(Section~\ref{tl:ssec:abs}).

Two features distinguish the model from the six-vertex case. Heights of six-vertex configurations change by exactly $1$ between
neighbours, so the parity of the height is fixed by the sublattice; here there is no parity constraint. This makes the pushing of boundary conditions
slightly simpler (no height is lost, Section~\ref{tl:ssec:push}), and it makes duality slightly more delicate, because the two sides
of the dual alternative are carried by different kinds of paths (Section~\ref{tl:ssec:dual}). Secondly, for six-vertex heights the positive
association of $h$ and that of $|h|$ hold in the same range $c\ge1$ \cite[Propositions 2.2 and 2.4]{DKMO}; here the first
holds for all $t\le1$ and the second only for $t\le2^{-1/2}$. %
Table~\ref{tl:tab:tools} lists the tools. Proofs that are short or carry an idea are given here; the others are in
Appendix~\ref{tl:app:tools}, and the statements about curves in the plane are in Appendix~\ref{tl:app:jordan}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Tool & Statement & Range of $t$ & What it is for\\
\midrule
Markov property & Prop.~\ref{prop:markov} & $(0,1]$ & conditioning on explored regions\\
Association of $h$ & Prop.~\ref{prop:fkg} & $(0,1]$ & comparing data; combining crossings\\
Association of $|h|$ & Prop.~\ref{prop:absfkg} & $(0,2^{-1/2}]$ & the source of boundary pushing\\
Signs given $|h|$ & Lemma~\ref{lem:signs} & $(0,1]$ & returning from $|h|$ to $h$\\
Boundary pushing & Prop.~\ref{prop:push}, Cor.~\ref{cor:push} & $(0,2^{-1/2}]$ & comparing different domains\\
Strip measures & Prop.~\ref{prop:strip}, \ref{prop:striptools} & $(0,1]^{*}$ & translation invariance\\
Duality & Lemma~\ref{lem:duality} & no measure & no crossing one way gives one the other way\\
\bottomrule
\end{tabular}
\caption{The tools of this section. ($^{*}$~Parts (c) and (e) of Proposition~\ref{prop:striptools}: $(0,2^{-1/2}]$.)}\label{tl:tab:tools}
\end{table}

\subsection{Height functions on finite graphs}\label{tl:ssec:model}

Throughout, $0<t\le1$; the stronger restriction $t\le2^{-1/2}$ is written wherever it is needed. Graphs are undirected and without
loops. We write nn for nearest-neighbour.

\begin{definition}[The model, domains, paths and circuits]\label{def:model}
Let $G=(V,E)$ be a finite graph and $B\subset V$ a set that meets every connected component of $G$. A \emph{height function} on $G$ is
a function $h:V\to\Z$ with $|h(u)-h(v)|\le1$ for every edge $uv$. \emph{Data} $\xi:B\to\Z$ are \emph{admissible} if some height
function equals $\xi$ on $B$, and then
\[
\PP^\xi_G[h]:=\frac{t^{N(h)}\,\mathbf 1\{h|_B=\xi\}}{Z(G,\xi)},\qquad N(h):=\#\{uv\in E:h(u)\ne h(v)\},
\]
where $Z(G,\xi)$ is the sum of $t^{N(h)}$ over the height functions with $h|_B=\xi$; an edge $uv$ is \emph{flat} (for $h$) if $h(u)=h(v)$. The sum is finite, because
$|h(x)-\xi(y)|\le d_G(x,y)$ for $y\in B$ in the component of $x$, $d_G$ being the graph distance. $\E^\xi_G$ is the expectation, and $\PP^0$ stands for zero data.

A \emph{domain} $D$ is a finite set of vertices of $\Z^2$ with all nn-edges between them; $\PP^\xi_D$ is the measure of this graph. Inside
an ambient graph ($\Z^2$, a strip, a cylinder, a larger domain) the \emph{vertex boundary} $\partial D$ is the set of vertices of $D$ with an ambient
neighbour outside $D$. When data are said to be given on the \emph{outer} vertex boundary of a finite set $\Lambda$, the domain is
$\Lambda$ together with its outside neighbours, and $B$ is the set of these neighbours. For example $\PP^0_{\Lambda_n}$, with
$\Lambda_n$ the set of vertices in the open square $(-n,n)^2$, has zero data just outside the box.

Two vertices are \emph{$*$-adjacent} if they are nearest neighbours or opposite corners of a unit plaquette. An \emph{nn-path}
($*$-path) in a vertex set $W$ is a finite sequence of vertices of $W$ whose consecutive members are nearest neighbours ($*$-adjacent). An \emph{nn-circuit} is a
closed nn-path $w_0,\dots,w_L=w_0$ with $L\ge4$ and $w_0,\dots,w_{L-1}$ distinct. It is a simple closed polygon $C$, and it is \emph{around} a
vertex set $S$ if $S$ is disjoint from $C$ and lies in the bounded component of $\R^2\setminus C$ (Theorem~\ref{thm:jordan}).
\steps{GB.S123.1, GB.S123.2, GB.S123.6, GJ.7}
\end{definition}

The weight does not change under $h\mapsto h+\mathrm{const}$ and under $h\mapsto-h$. Both symmetries are used all the time, to normalise a
bound on the data to $0$ and to turn a statement about large heights into one about small heights.

\subsection{The cylinder and the tilt deficit}\label{tl:ssec:cyl}

On a cylinder a height function may gain a fixed amount when one goes once around. The cost of such a tilt per unit
area is the quantity from which Theorem~\ref{thm:B} starts.

\begin{definition}[Cylinder and winding]\label{def:cyl}
$O_{N,M}:=(\Z/N\Z)\times\{0,\dots,M-1\}$, $N,M\ge1$, with nn-edges around each row and between consecutive rows; the top and bottom rows carry no
data. A \emph{height function of winding $w$}, $w$ an integer with $|w|\le N$, is a $1$-Lipschitz function $h$ on the periodic lift $\Z\times\{0,\dots,M-1\}$ of the cylinder
with $h(x+N,y)=h(x,y)+w$. Height functions on the cylinder are taken modulo additive constants, and
\[
Z^{[w]}_{N,M}:=\sum_h t^{N(h)},
\]
the sum over the height functions of winding $w$ modulo constants, $N(h)$ counting the non-flat edges of $O_{N,M}$ (with multiplicity when $N\le2$; for $N=1$ we take $w=0$, and the horizontal edges, which are then loops and flat, are deleted). The
\emph{balanced measure} $\PP^{(0)}_{O_{N,M}}$ gives a winding-$0$ height function modulo constants the probability
$t^{N(h)}/Z^{[0]}_{N,M}$. It is the measure $\PP^0$ of the graph $O_{N,M}$ with $B$ a single root vertex, read modulo constants.
\steps{GB.S123.3}
\end{definition}

\begin{lemma}[Transfer matrix in a fixed sector]\label{lem:perron}
Let $N\ge1$ be an integer and $w$ an integer with $|w|<N$. Let $T_w$ be the matrix indexed by the $1$-Lipschitz row profiles $r:\Z\to\Z$ with $r(x+N)=r(x)+w$, modulo
constants, with entries
\[
T_w([r],[r'])=\sum_{c}t^{\#\{\text{non-flat vertical edges between }r\text{ and }r'+c\}}\;
t^{\#\{\text{non-flat horizontal edges of }r'\}},
\]
the sum over those $c\in\Z$ with $|r-r'-c|\le1$ everywhere, the edges being counted over one period ($x$ modulo $N$). Then $T_w$ is primitive. If $\Lambda_N(w)$ denotes its Perron eigenvalue,
then $\lim_{M\to\infty}\frac1M\log Z^{[w]}_{N,M}=\log\Lambda_N(w)$.
\steps{GB.S123.4}
\end{lemma}
The powers of $T_w$ count height functions row by row, and any profile can be moved to any other by steps of at most $1$; the proof is in Appendix~\ref{tl:app:perron}.

\begin{definition}[Tilt deficit]\label{def:tilt}
For $0<\alpha<1/2$,
\begin{equation}\label{tl:eq:tilt}
\Delta_t(\alpha):=\limsup_{N\to\infty}\frac1N\bigl[\log\Lambda_N(0)-\log\Lambda_N(2\lceil\alpha N\rceil)\bigr].
\end{equation}
It is defined, because $2\lceil\alpha N\rceil<2\alpha N+2\le N$ for $N\ge2/(1-2\alpha)$.
\steps{GB.S123.5}
\end{definition}
Here $\Lambda_N(w)$, always written with its argument, is an eigenvalue and not a box. Hypothesis~\ref{hyp:Q} says that $\Delta_t(\alpha)\le C\alpha^2$ for all small $\alpha$. In the six-vertex case
the corresponding quantity is $f_c(0)-f_c(\alpha)$, with $f_c$ the free energy at unbalance $\alpha$ in the notation of~\cite{DKMO}, and the quadratic bound is
\cite[Theorem 1.6]{DKMO}, taken there from the Bethe ansatz analysis of \cite{DKKMT}. The winding $2\lceil\alpha N\rceil$ is the height change around a row that corresponds
to theirs. We define $\Delta_t$ by a $\limsup$ because the existence of the limit is not needed.
\steps{GB.S123.3, GB.S123.5}

\subsection{The Markov property and positive association for \texorpdfstring{$h$}{h}}\label{tl:ssec:fkg}

The next two propositions are the analogues of \cite[Propositions 2.1 and 2.2]{DKMO}. The first is immediate from
the product form of the weight. We state it for general subgraphs, because later the explored regions will not always be
domains with all induced edges.

\begin{proposition}[Spatial Markov property]\label{prop:markov}
Let $G=(V,E)$ be a finite graph with data $\xi$ on $B$, let $U\subset V\setminus B$, and let $H=(D,E_H)$ be a subgraph of $G$ with
$U\subset D$ such that every edge of $G$ with an end in $U$ belongs to $E_H$. Put $S:=D\setminus U$, and let $g$ be a height function on $G$ with $g|_B=\xi$.
\begin{enumerate}
\item[(a)] Under $\PP^\xi_G[\,\cdot\mid h=g\text{ on }V\setminus U]$ the law of $h|_D$ is $\PP^{g|_S}_H$.
\item[(b)] If $S\cup B\subset W\subset V\setminus U$, the same holds under $\PP^\xi_G[\,\cdot\mid h=g\text{ on }W]$.
\end{enumerate}
In particular, for domains $D\subset D'$ and data on $B\subset D'$ with $(D\setminus\partial D)\cap B=\emptyset$, $\partial D$ taken relative to $D'$, the law of $h|_D$
given $h=g$ on $(D'\setminus D)\cup\partial D$ is $\PP_D^{g|_{\partial D}}$. The same holds with $G=O_{N,M}$ (balanced measure, heights modulo constants) and $H$ a subgraph of $O_{N,M}$ as above, as soon as $V\setminus U\ne\emptyset$; here the additive constant of $h$ is fixed by $h=g$ at one vertex of $V\setminus U$, for (b) at one vertex of $W$, and the law of $h|_D$ is that of this representative.
\steps{GB.S123.8}
\end{proposition}
\begin{proof}
The weight of $h$ is the product over the edges $uv$ of $\mathrm w(h(u)-h(v))$, where
\begin{equation}\label{tl:eq:w}
\mathrm w(0)=1,\qquad \mathrm w(\pm1)=t,\qquad \mathrm w(d)=0\ \text{ for }|d|\ge2 .
\end{equation}
Given $h=g$ on $V\setminus U$, the edges with both ends in $V\setminus U$ contribute constant positive factors, and all other edges
belong to $E_H$. The edges of $E_H$ that join two vertices of $S$ contribute constant positive factors to $\PP^{g|_S}_H$. So the two laws have the
same support and proportional weights. The measure $\PP^{g|_S}_H$ is defined: a component of $H$ without a vertex of $S$ would consist of vertices of
$U$ all of whose $G$-edges stay inside it, and would be a component of $G$ that misses $B$. For (b), average (a) over the values of
$h$ on $(V\setminus U)\setminus W$; the law in (a) depends on $g|_S$ only. For domains take $U:=D\setminus\partial D$. On the cylinder, which is connected, fix the constant at a root vertex in $V\setminus U$, for (b) in $W$.
\steps{GB.S123.8}
\end{proof}

A function $F$ of height functions is \emph{increasing} if $h\le h'$ pointwise implies $F(h)\le F(h')$, and an event is increasing if its indicator is.

\begin{proposition}[Positive association and comparison of data for $h$]\label{prop:fkg}
Let $0<t\le1$, let $G$ be a finite graph and let $\xi\le\xi'$ be two admissible data, of any signs, on the same set $B$. For increasing $F,F'$,
\begin{gather}
\E^\xi_G[FF']\ \ge\ \E^\xi_G[F]\;\E^\xi_G[F'],\label{tl:eq:fkg}\\
\E^{\xi'}_G[F]\ \ge\ \E^\xi_G[F].\label{tl:eq:cbc}
\end{gather}
The same holds for height functions of a fixed winding on a finite subgraph of a cylinder, with data on a set that meets every connected component of the subgraph.
\steps{GB.S123.11}
\end{proposition}
We refer to \eqref{tl:eq:fkg} as the FKG inequality for $h$ and to \eqref{tl:eq:cbc} as comparison of boundary conditions. The
proof goes through the lattice condition of Fortuin, Kasteleyn and Ginibre~\cite{FKG71} and the two-measure version of
Holley~\cite{Hol74}, in the following form. We write $\vee$ and $\wedge$ for the pointwise maximum and minimum.

\begin{lemma}[Lattice conditions]\label{tl:lem:holley}
Let $\mu,\mu_1,\mu_2$ be probability measures with finite supports on $\Z^V$, $V$ finite.
\begin{enumerate}
\item[(a)] If $\mu_2(a\vee b)\,\mu_1(a\wedge b)\ge\mu_1(a)\,\mu_2(b)$ for all $a,b$, then $\E_{\mu_1}[F]\le\E_{\mu_2}[F]$ for every $F$ that
is increasing on $\operatorname{supp}\mu_1\cup\operatorname{supp}\mu_2$.
\item[(b)] If $\mu(a\vee b)\,\mu(a\wedge b)\ge\mu(a)\,\mu(b)$ for all $a,b$, then $\E_\mu[FF']\ge\E_\mu[F]\,\E_\mu[F']$ for all $F,F'$ that are increasing on $\operatorname{supp}\mu$.
\end{enumerate}
\steps{GB.S123.10}
\end{lemma}
A form of these criteria that is used for height functions asks for the condition at one vertex at a time, together with an irreducibility property of the supports \cite[Lemmas A.1 and A.2]{DKMO}. The global form above asks
for nothing else, which is convenient under the hard constraint; we include its proof, by the four functions inequality of
Ahlswede and Daykin~\cite[Theorem~1 and its Corollary]{AD78} (see also \cite[Theorem~2.1]{KR80}), in Appendix~\ref{tl:app:holley}.

\begin{proof}[Proof of Proposition~\ref{prop:fkg}]
The model enters through one inequality for $\mathrm w$. Let $d,d',d_1,d_2$ be integers with $d_1+d_2=d+d'$ and
$\min(d,d')\le d_1\le\max(d,d')$. Then
\begin{equation}\label{tl:eq:edge}
\mathrm w(d_1)\,\mathrm w(d_2)\ \ge\ \mathrm w(d)\,\mathrm w(d').
\end{equation}
Indeed, if the right side is not $0$, then $d,d'\in\{-1,0,1\}$, and either $\{d_1,d_2\}=\{d,d'\}$ or $\{d,d'\}=\{-1,1\}$, $d_1=d_2=0$; in the second case the
inequality reads $1\ge t^2$.

Let $h,h'$ be integer functions, $uv$ an edge, $d=h(u)-h(v)$ and $d'=h'(u)-h'(v)$. If $h,h'$ are ordered in the same way at $u$
and at $v$, the differences of $h\vee h'$ and $h\wedge h'$ along the edge are $d,d'$. Otherwise, after exchanging $h$ and $h'$, $h(u)\ge h'(u)$ and
$h(v)\le h'(v)$; the differences are $d_1=h(u)-h'(v)$ and $d_2=h'(u)-h(v)$, with $d_1+d_2=d+d'$ and $d'\le d_1\le d$, and
\eqref{tl:eq:edge} applies. Multiplying over the edges, the weight $W$ satisfies $W(h\vee h')W(h\wedge h')\ge W(h)W(h')$. If $h|_B=\xi'$ and
$h'|_B=\xi$, then $h\vee h'$ has data $\xi'$ and $h\wedge h'$ has data $\xi$. So Lemma~\ref{tl:lem:holley}(a) applies to $\mu_1=\PP^\xi_G$,
$\mu_2=\PP^{\xi'}_G$, and part (b) to $\mu=\PP^\xi_G$. With winding, an edge across a seam has the factor $\mathrm w(h(u)-h(v)+c_e)$ with a fixed
integer $c_e$; this shifts $d$ and $d'$ equally, and the argument is the same.
\steps{GB.S123.11}
\end{proof}

\begin{corollary}[Bounds on the mean]\label{tl:cor:mean}
Let $0<t\le1$ and let $\xi$ be admissible data. If $\xi\ge m$, then $\E^\xi_G[h(x)]\ge m$ for every vertex $x$; if $\xi\le m$, then $\E^\xi_G[h(x)]\le m$.
\steps{GB.S123.12}
\end{corollary}
\begin{proof}
This is \cite[Corollary 2.3]{DKMO}, with the same proof. As $\xi$ is integer-valued, $m$ may be replaced by the least integer $\ge m$; by a shift let $m=0$. As $-\xi\le\xi$ and $h\mapsto-h$ turns $\PP^\xi_G$ into $\PP^{-\xi}_G$, comparison of data gives
$2\E^\xi_G[h(x)]\ge\E^\xi_G[h(x)]+\E^{-\xi}_G[h(x)]=0$. The second claim is the first for $-h$.
\steps{GB.S123.12}
\end{proof}

\subsection{Positive association for \texorpdfstring{$|h|$}{|h|}: where \texorpdfstring{$t\le2^{-1/2}$}{t <= 1/sqrt 2} enters}\label{tl:ssec:abs}

Pushing boundary conditions requires positive association for the \emph{absolute value} of the height. This is the only tool of this section
that needs a restriction on $t$ (the pushing results inherit it), so we show the mechanism before the statement.

Let $g\ge0$ be a possible value of $|h|$. If two neighbours both have $|h|\ge1$, their heights have the same sign, since otherwise they would differ by at
least $2$. So the sign of $h$ is constant on each \emph{cluster} of $g$, that is, on each connected component of the graph induced on $\{g\ge1\}$, and
conversely the signs of different clusters can be chosen freely, because no edge joins two clusters. Changing signs does not change the set of non-flat edges.
For non-negative data on $B$, a cluster that meets $B$ is positive. Hence, up to normalisation, the weight of $|h|=g$ is
\begin{equation}\label{tl:eq:M}
M(g)=\mathbf 1\{|g(u)-g(v)|\le1\ \text{for all }uv\in E\}\ \prod_{uv\in E:\,g(u)\ne g(v)}t\ \ \cdot\ 2^{c(g)},
\end{equation}
where $c(g)$ is the number of clusters of $g$ that contain no vertex of $B$. (Lemma~\ref{tl:lem:cluster} gives this with
weights $t_e$ that depend on the edge.)
\steps{GB.S123.13}

For positive association it is enough that $M(x\vee y)M(x\wedge y)\ge M(x)M(y)$. The entropy factor $2^{c}$ alone violates this: two neighbouring vertices that form
two clusters, one in $x$ and the other in $y$, form one cluster in $x\vee y$ and none in $x\wedge y$, and a factor $2$ is lost. What
is gained in exchange is that the edge between them, non-flat in $x$ and in $y$, is flat in both $x\vee y$ and $x\wedge y$: a factor $t^{-2}$. The gain covers the loss iff
$2t^2\le1$.

\begin{remark}[The smallest cases, and why the restriction is needed]\label{tl:rem:sharp}
On the path $d_1-u-v-d_2$ with zero data at $d_1,d_2$, write $M(i,j)$ for the weight of $|h(u)|=i$, $|h(v)|=j$. Then $M(0,0)=1$,
$M(1,0)=M(0,1)=2t^2$ and $M(1,1)=2t^2$ (one cluster, two non-flat edges), so
\[
\frac{M(1,1)\,M(0,0)}{M(1,0)\,M(0,1)}=\frac1{2t^2}.
\]
The quotient is at least $1$ iff $t\le2^{-1/2}$. Comparison of data fails beyond the same point: if a vertex $v$ has four neighbours with
data $0,0,0,m$, then
\[
\E[h(v)^2]=\frac{2t^4}{1+2t^4}\quad(m=0),\qquad \E[h(v)^2]=\frac{t^2}{1+t^2}\quad(m=1),
\]
and the second minus the first is $t^2(1-2t^2)/\bigl((1+t^2)(1+2t^4)\bigr)$. For $t>2^{-1/2}$, raising one datum from $0$
to $1$ \emph{lowers} the second moment of $h(v)$. So Proposition~\ref{prop:absfkg} below is false for every $t\in(2^{-1/2},1]$, and the restriction on $t$
belongs to the tool and not to its proof. Whether Theorem~\ref{thm:B} needs it we do not know.
\steps{GB.S123.19}
\end{remark}

\begin{lemma}[The lattice inequality behind the positive association of $|h|$]\label{tl:lem:superm}
Let $G=(V,E)$ be a finite graph with weights $t_e\in(0,1]$ and let $B_+\subset V$. Let $M(g)$ be defined, for $g:V\to\Z_{\ge0}$, by \eqref{tl:eq:M} with $t$
replaced by $t_{uv}$ and with $c(g)$ the number of clusters of $g$ that contain no vertex of $B_+$. If $t_e^2\le1/2$ for every edge, then for all $x,y:V\to\Z_{\ge0}$
\[
M(x\vee y)\,M(x\wedge y)\ \ge\ M(x)\,M(y).
\]
All coordinates may vary, including those on $B_+$.
\steps{GB.S123.15}
\end{lemma}
The proof is in Appendix~\ref{tl:app:abs}; here is its central identity. Put $a_e:=\log(1/t_e)$ and slice $g$ into its level sets
$S_j=\{g\ge j\}$, $j\ge1$. For a vertex set $S$ let $\operatorname{cut}(S)$ be the sum of $a_e$ over the edges with exactly one end in $S$, $E(S)$ the set of edges with both ends in $S$, and $c(S)$ the number of
components of the graph induced on $S$ that miss $B_+$. For a $1$-Lipschitz $g$,
\[
\log M(g)=-\sum_{j\ge1}\operatorname{cut}(S_j)+\log2\cdot c(S_1),
\]
and passing to $x\vee y$ and $x\wedge y$ takes unions and intersections of level sets. So the claim is that the two functions $-\operatorname{cut}$ and
$-\operatorname{cut}+\log2\cdot c$ are supermodular. The first always is. The number of clusters is not, but by Euler's formula it is, up to additive terms, the number of independent cycles
minus the number of edges, and one finds
\begin{equation}\label{tl:eq:psi}
-\operatorname{cut}(S)+\log2\cdot c(S)\;=\;\sum_{v\in S}c_v\;+\sum_{e\in E(S)}\bigl(2a_e-\log2\bigr)\;+\;\log2\cdot\nu(S),
\end{equation}
where the $c_v$ are constants and $\nu(S)$ is the number of independent cycles of the graph induced on $S\cup\{r\}$, $r$ being an extra vertex joined to every vertex of $B_+$. The cycle
number $\nu$ is supermodular. The middle sum is supermodular when its coefficients are non-negative, that is, when
\[
2a_e\ge\log2\iff t_e^2\le\tfrac12 .
\]
\steps{GB.S123.14, GB.S123.15}

\begin{proposition}[Positive association and comparison of data for $|h|$]\label{prop:absfkg}
Let $0<t\le2^{-1/2}$, let $G$ be a finite graph, $\xi'\ge\xi\ge0$ admissible data on $B$, and $C\subset V$ a possibly empty set. Let $\zeta'\ge\zeta\ge0$ on $C$ be such that $\{|h|=\zeta'\text{ on }C\}$ and
$\{|h|=\zeta\text{ on }C\}$ have positive probability under $\PP^{\xi'}_G$ and $\PP^\xi_G$ respectively. For increasing functions $F,F'$ on $\Z_{\ge0}^V$,
\begin{align}
\E^{\xi'}_G\bigl[F(|h|)\,\big|\,|h|=\zeta'\text{ on }C\bigr]&\ \ge\ \E^{\xi}_G\bigl[F(|h|)\,\big|\,|h|=\zeta\text{ on }C\bigr],\label{tl:eq:cbcabs}\\
\E^{\xi}_G\bigl[F(|h|)F'(|h|)\,\big|\,|h|=\zeta\text{ on }C\bigr]&\ \ge\
\E^{\xi}_G\bigl[F(|h|)\,\big|\,|h|=\zeta\text{ on }C\bigr]\;\E^{\xi}_G\bigl[F'(|h|)\,\big|\,|h|=\zeta\text{ on }C\bigr].\label{tl:eq:fkgabs}
\end{align}
The same holds with weights $t_e\in(0,2^{-1/2}]$ that depend on the edge, that is, for the measure in which $t^{N(h)}$ is replaced by $\prod_{uv\in E:\,h(u)\ne h(v)}t_{uv}$. Data of mixed sign are not covered.
\steps{GB.S123.16}
\end{proposition}
\begin{proof}
By \eqref{tl:eq:M} with $B_+=B$, the two conditional laws of $|h|$ are proportional to the \emph{same} function $M$, restricted to
$\{g=\xi'\text{ on }B,\ g=\zeta'\text{ on }C\}$ and to $\{g=\xi\text{ on }B,\ g=\zeta\text{ on }C\}$. If $a$ is in the second set and $b$ in the first, then
$a\vee b$ is in the first and $a\wedge b$ in the second. So Lemma~\ref{tl:lem:superm} is the hypothesis of
Lemma~\ref{tl:lem:holley}(a), which gives \eqref{tl:eq:cbcabs}; with equal data it is that of part (b), which gives \eqref{tl:eq:fkgabs}.
\steps{GB.S123.13, GB.S123.15, GB.S123.16}
\end{proof}
For uniform homomorphisms to $\Z$ with height $0$ at one vertex of a finite bipartite graph, positive association of the height and of its absolute value was proved by Benjamini, H\"aggstr\"om and Mossel~\cite[Propositions~2.2 and~2.3]{BHM00}; the law of the absolute value has there the same factor $2$ for each cluster of non-zero height \cite[(8)]{BHM00}.
Proposition~\ref{prop:absfkg} is the analogue of \cite[Proposition 2.4 and Remark 2.5]{DKMO}. The proof there checks Holley's criterion one height at a time and uses, in its core case, an Ising model on the clusters to control the signs. For Lipschitz heights the signs of the clusters do not interact, and the lattice inequality can be checked globally. For height functions with
super-Gaussian potentials the lattice condition for $|h|$ is due to Lammers and Ott~\cite[Theorem 2.8]{LO24}; the
potential $-\log\mathrm w$ takes the value $+\infty$ and is not of that class. Karrila~\cite{Kar23}, who studies random Lipschitz
functions $f$ with a weight parameter $c$, writes that ``random Lipschitz functions $f$ do not satisfy absolute-value FKG; however, $2f+1$ do'', and works with $|2f+1|$.

The last tool of this subsection returns from $|h|$ to $h$. It replaces the use of the Ising representation in \cite[Appendix A.1.2 and footnote 13]{DKMO}. Drawing values independently on clusters, given the bonds, is a property of the joint model of spins and bonds with which Edwards and Sokal explain the Swendsen--Wang algorithm for Potts models~\cite[p.~2009]{ES88}; it is they to whom Karrila~\cite[p.~5]{Kar23} traces the coupling of percolation models to other random fields.

\begin{lemma}[Signs given the absolute value]\label{lem:signs}
Let $0<t\le1$ and let $\xi\ge0$ be data on $B$. Under $\PP^\xi_G$, given $|h|=g$, the sign of $h$ is constant on each cluster of $\{g\ge1\}$; clusters that contain a
vertex of $B$ with $\xi>0$ are positive; the signs of the other clusters are independent and fair. If $\Gamma_1,\Gamma_2$ are vertex sets on which $g\ge1$, each contained in
one cluster, then
\[
\PP^\xi_G\bigl[h>0\text{ on }\Gamma_1\cup\Gamma_2\,\big|\,|h|=g\bigr]\ \ge\ \tfrac14 .
\]
\steps{GB.S123.17}
\end{lemma}
\begin{proof}
The height functions with $|h|=g$ and $h|_B=\xi$ correspond one to one to the choices of one sign for each cluster that misses $B$, and all have the same weight; a vertex of $B$ in $\{g\ge1\}$ has
$\xi=g>0$. If $\Gamma_1,\Gamma_2$ lie in one cluster the probability is $1/2$ or $1$, otherwise it is a product of two factors from $\{1/2,1\}$.
\steps{GB.S123.13, GB.S123.17}
\end{proof}

\subsection{Pushing boundary conditions}\label{tl:ssec:push}

Comparison of data compares two measures on the same domain. Often one has to compare different domains: a crossing is found in a small domain
$D$ with low data on $\partial D$, and one wants it in a larger $D'$, where the heights on $\partial D$ are random and may be lower still. The way out, used for square ice in~\cite{DHLRR} and formulated as a general statement for
six-vertex heights in \cite[Section 2.3]{DKMO}, is to look at $|h|$. Heights far below the data are large in absolute value, and in absolute value the lowest configuration compatible
with the data is the most unfavourable one.

If data $\xi$ on $B$ satisfy $|\xi(y)-\xi(z)|\le d_G(y,z)$ for all $y,z\in B$, then for every integer $m\le\inf\xi$
\begin{equation}\label{tl:eq:minext}
\zeta(x):=\max\Bigl(m,\ \max_{y\in B}\bigl(\xi(y)-d_G(x,y)\bigr)\Bigr)
\end{equation}
is the least height function that is $\ge m$ and equals $\xi$ on $B$. Consequently data $\xi$ on $B$, not assumed to satisfy the condition, are admissible iff they satisfy it (Lemma~\ref{tl:lem:minext}).
\steps{GB.S123.20}

\begin{proposition}[Boundary pushing]\label{prop:push}
Let $0<t\le2^{-1/2}$, let $G$ be a finite graph, $k>m$ integers, $\xi\ge m$ admissible data on $B$, and $\zeta$ the least extension \eqref{tl:eq:minext}. Let
$B\subset B'\subset V$ and let $\mathcal C$ be a family of connected subsets of $V$. For the event $A:=\{\text{there is }C\in\mathcal C\text{ with }h\ge k\text{ on }C\}$,
\[
\PP^{\zeta|_{B'}}_G[A]\ \le\ 2\,\PP^\xi_G[A],
\]
and $\PP^{\zeta|_{B'}}_G[A]\le\PP^\xi_G[A]$ if every $C\in\mathcal C$ meets $B$.
\steps{GB.S123.21}
\end{proposition}
\begin{proof}
We follow the proof of \cite[Proposition 2.6]{DKMO}. By a shift let $m=0$, so $\xi\ge0$ and $k\ge1$. Write $|h|\in A$ if some $C\in\mathcal C$ has $|h|\ge k$ on $C$.

\emph{From $|h|$ to $h$.} If $|h|\in A$ with witness $C$, then $h$ has a constant sign on the connected set $C$, so $h\in A$ or $-h\in A$. By symmetry and comparison of data
($-\xi\le\xi$), $\PP^\xi_G[-h\in A]=\PP^{-\xi}_G[h\in A]\le\PP^\xi_G[h\in A]$. Hence $2\PP^\xi_G[h\in A]\ge\PP^\xi_G[|h|\in A]$.

\emph{Forcing the minimal absolute value.} Every $h$ with data $\xi$ satisfies $h(x)\ge\xi(y)-d_G(x,y)$, so $|h|\ge\zeta$ everywhere. The event $\mathcal Z:=\{|h|=\zeta\text{ on }B'\}$
is therefore, almost surely, the \emph{decreasing} event $\{|h|\le\zeta\text{ on }B'\}$. It has positive probability, since $\zeta$ is a height function with data $\xi$. By positive association of $|h|$,
\eqref{tl:eq:fkgabs} with $C=\emptyset$, $\PP^\xi_G[|h|\in A]\ge\PP^\xi_G[|h|\in A\mid\mathcal Z]$.

\emph{Back to the data $\zeta$.} On $\mathcal Z$ we have $h=\zeta$ on $B'$: where $\zeta(x)\ge1$, $\zeta(x)=\xi(y)-d_G(x,y)$ for some $y\in B$, so $h(x)\ge\zeta(x)\ge1$ and $h(x)=|h(x)|=\zeta(x)$; where
$\zeta(x)=0$, $h(x)=0$. So conditioning on $\mathcal Z$ is conditioning on $h=\zeta$ on $B'$, and by the Markov property
$\PP^\xi_G[|h|\in A\mid\mathcal Z]=\PP^{\zeta|_{B'}}_G[|h|\in A]\ge\PP^{\zeta|_{B'}}_G[h\in A]$. The three steps give the factor $2$.

If every $C\in\mathcal C$ meets $B$, a witness $C$ of $|h|\in A$ contains a vertex of $B$, where $h=\xi=|h|\ge k>0$; so $h>0$ on $C$, the events
$h\in A$ and $|h|\in A$ coincide, and the first step costs nothing.
\steps{GB.S123.21}
\end{proof}

In this proof $\zeta\ge0$ is itself the minimal absolute value. For six-vertex heights parity forces the least extension down to $m-1$ at some vertices, and the corollary that corresponds to the next one loses
$2$ in the height $k$ \cite[Corollary 2.7]{DKMO}. Here nothing is lost.

\begin{corollary}[Pushing the boundary of a domain]\label{cor:push}
Let $0<t\le2^{-1/2}$. Let $G'=(D',E')$ be a finite graph, not necessarily connected, with admissible data $\xi'\ge m$ on $B'$, and let $k>m$ be integers. Let $G=(D,E_D)$ be a subgraph of
$G'$ and $\partial D\subset D$ a set such that every edge of $G'$ with an end in $D\setminus\partial D$ belongs to $E_D$, and $(D\setminus\partial D)\cap B'=\emptyset$. Let $\xi$ be the least admissible data on
$\partial D$ (for $G$) that are $\ge m$ and equal to $\xi'$ on $\partial D\cap B'$:
\[
\xi(x)=\max\Bigl(m,\ \max_{y\in\partial D\cap B'}\bigl(\xi'(y)-d_G(x,y)\bigr)\Bigr).
\]
(Here and in \eqref{tl:eq:minext} a maximum over the empty set is $-\infty$.) Then for every family $\mathcal C$ of connected subsets of $G$
\[
\PP^{\xi}_{G}\bigl[\exists\,C\in\mathcal C:\ h\ge k\text{ on }C\bigr]\ \le\ 2\;\PP^{\xi'}_{G'}\bigl[\exists\,C\in\mathcal C:\ h\ge k\text{ on }C\bigr],
\]
and the factor $2$ may be removed if every $C\in\mathcal C$ meets $B'$.
\steps{GB.S123.22}
\end{corollary}
For domains $D\subset D'$ one takes the induced edges and for $\partial D$ the vertex boundary of $D$ relative to $D'$ together with $D\cap B'$. By comparison of data the bound also holds
for all data below $\xi$. %
 The proof (Proposition~\ref{prop:push} on $G'$ with the set $B'\cup\partial D$, then the Markov property and comparison of data) is in Appendix~\ref{tl:app:push}, with the mirror statement
for low heights and a variant for sets $C$ that are not connected (Lemma~\ref{tl:lem:pushvariant}).
\steps{GB.S123.22, GB.S123.11}

\subsection{Measures on infinite strips}\label{tl:ssec:strip}

The Russo--Seymour--Welsh argument (Theorem~\ref{thm:rsw}) needs a geometry that is invariant under horizontal translations. We therefore work on
$\mathrm{Strip}_n:=\Z\times\{0,\dots,n\}$, $n\ge1$, with data $\xi$ on its two boundary rows that are $1$-Lipschitz along each row, bounded, $|\xi|\le K$ with an integer $K\ge0$, and
admissible, which here means
\begin{equation}\label{tl:eq:stripdata}
|\xi(x,0)-\xi(x,n)|\le n\qquad\text{for every }x\in\Z .
\end{equation}
For $p<q$ let $\PP^{\xi;a,b}_{[p,q]}$ be the measure of the rectangle $\{p,\dots,q\}\times\{0,\dots,n\}$ with data $\xi$ on the rows and columns of heights $a,b$, compatible with
$\xi$, at the abscissae $p,q$; it is defined for all such $a,b$ when $q-p\ge n+2K$. \steps{GB.S123.24}

\begin{proposition}[The strip measure]\label{prop:strip}
Let $0<t\le1$ and let $\xi$ be as above. There is a unique probability measure $\PP^\xi_{\mathrm{Strip}}$ on height functions on $\mathrm{Strip}_n$ such that, for every $w$, the law of $h$ on
$\{-w,\dots,w\}\times\{0,\dots,n\}$ under $\PP^{\xi;a,b}_{[p,q]}$ converges to that under $\PP^\xi_{\mathrm{Strip}}$ in total variation as $p\to-\infty$, $q\to\infty$, uniformly in $a,b$. Every height function on this
window that extends to a height function on $\mathrm{Strip}_n$ equal to $\xi$ on the rows has positive probability. If $\xi(\cdot+\ell,\cdot)=\xi$, then $\PP^\xi_{\mathrm{Strip}}$ is invariant under translation by $\ell$.
\steps{GB.S123.26}
\end{proposition}
The first statement also gives the symmetries of the strip measures for data that are not periodic. If $\sigma$ is a horizontal translation, the reflection in a vertical line that preserves $\Z^2$, or the reflection $y\mapsto n-y$, then the image of $\PP^\xi_{\mathrm{Strip}}$ under $h\mapsto h\circ\sigma^{-1}$ is the strip measure with the data $\xi\circ\sigma^{-1}$; and the images under $h\mapsto-h$ and $h\mapsto h+c$, $c\in\Z$, are those with the data $-\xi$ and $\xi+c$. Indeed each of these maps carries the measure of a rectangle to the measure of the image rectangle with the transformed data, the transformed data on the rows satisfy the same assumptions, and the limit does not depend on the way in which $p\to-\infty$ and $q\to\infty$ or on the side columns.

As in \cite[Section 3.1]{DKMO}, the existence of the strip measure rests on the finite energy of the model; the argument for Lipschitz heights is in Appendix~\ref{tl:app:strip}. Any two
columns at distance $n+2K+2$ can be joined by a piece of height function whose weight is bounded below, so the influence of the side columns shrinks by a fixed factor over a fixed distance.

All tools survive the limit, for events that are limits of local ones. A function on height functions of the strip is \emph{local} if it depends on finitely many vertices.
An event is an \emph{increasing local union} if it is the union of an increasing sequence of local increasing events, for example ``there is a finite path with a given property on which $h\ge k$''.

\begin{proposition}[The tools on the strip]\label{prop:striptools}
Let $\xi$ be data on the rows of $\mathrm{Strip}_n$ as above.
\begin{enumerate}
\item[(a)] If $U$ is a finite set of vertices off the two rows, $D$ is $U$ with its neighbours, and $S:=D\setminus U$, then under $\PP^\xi_{\mathrm{Strip}}$, given $h$ off $U$, the law of $h|_D$ is $\PP^{h|_S}_D$.
\item[(b)] For $0<t\le1$, Proposition~\ref{prop:fkg} and Corollary~\ref{tl:cor:mean} hold for $\PP^\xi_{\mathrm{Strip}}$, for bounded local increasing functions and for indicators of increasing local unions. Two complements of increasing
local unions are positively correlated, an increasing local union and a complement are negatively correlated, and comparison of data is reversed for complements. Any two unions of increasing sequences of local
\emph{decreasing} events are positively correlated, and comparison of data is reversed for them.
\item[(c)] For $t\le2^{-1/2}$ and $\xi\ge0$, Proposition~\ref{prop:absfkg} holds for $\PP^\xi_{\mathrm{Strip}}$ with $C$ finite, for bounded local increasing functions of $|h|$ and for indicators of increasing local unions in $|h|$, and for
complements of the latter with the directions of (b).
\item[(d)] If $\xi\ge0$ and $\Gamma_1,\Gamma_2$ are finite nn-connected sets, then $\PP^\xi_{\mathrm{Strip}}[h>0\text{ on }\Gamma_1\cup\Gamma_2\mid|h|]\ge\frac14$ almost surely on the event $\{|h|\ge1\text{ on }\Gamma_1\cup\Gamma_2\}$.
\item[(e)] For $t\le2^{-1/2}$, Proposition~\ref{prop:push} holds for $G=\mathrm{Strip}_n$, $B$ the two rows and $B'$ the union of $B$ and a finite set, and Corollary~\ref{cor:push} holds for $G'=\mathrm{Strip}_n$,
$B'$ the two rows and $D$ finite, in both cases for families $\mathcal C$ of finite connected sets; so does the variant Lemma~\ref{tl:lem:pushvariant}.
\item[(f)] (Extra data on a finite set.) Let $T$ be a finite set of vertices of $\mathrm{Strip}_n$ and $\nu:T\to\Z$ such that some height function on $\mathrm{Strip}_n$ equals $\xi$ on the rows and $\nu$ on $T$. Then $\PP^\xi_{\mathrm{Strip}}[h=\nu\text{ on }T]>0$. The measure
$\PP^{\xi,\nu}_{\mathrm{Strip}}:=\PP^\xi_{\mathrm{Strip}}[\,\cdot\mid h=\nu\text{ on }T]$ is the limit, in the sense of Proposition~\ref{prop:strip}, of the measures of the rectangles $\{p,\dots,q\}\times\{0,\dots,n\}$ with data $\xi$ on the rows, $a,b$ on the end columns and $\nu$ on $T$. For $0<t\le1$ all of (b) holds for it; here
comparison of data is between $(\xi,\nu)$ and $(\xi',\nu')$ on the same set $T$, with $\xi\le\xi'$ and $\nu\le\nu'$, and the bounds on the mean are assumed for $\xi$ and $\nu$.
\end{enumerate}
\steps{GB.S123.27}
\end{proposition}
Part (c) is stated for finite $C$ only. Conditioning on $|h|$ on an infinite part of the strip is not covered by the passage to the limit, and we do not use it.
The proof is in Appendix~\ref{tl:app:strip}.

\subsection{Face domains and duality}\label{tl:ssec:dual}

Percolation arguments need a dual alternative: if $\{h\ge k\}$ does not cross a quadrilateral from left to right, something crosses it from top to bottom. For heights on the vertices of $\Z^2$ the dual object
is a $*$-path of $\{h<k\}$. The alternative is exact only if the quadrilateral is set up correctly. Regions explored between random paths may have pinched boundaries, and then an
edge of $\Z^2$ can join two vertices of the region while running outside it; if such an edge were admitted, a crossing of $\{h\ge k\}$ could jump over a dual crossing.
Hence the following definition, in which the edges are those of the filled region and not all induced ones (Figure~\ref{fig:tl-facedomain}).

\begin{figure}[ht]\centering
\includegraphics{fig_tl_facedomain.pdf}
\caption{A face domain with a notch and a chord (left), and the duality of crossings in the same domain, seen as a quad (right).}\label{fig:tl-facedomain}
\end{figure}

\begin{definition}[Face domains, quads and their measures]\label{def:facedomain}
Let $\omega$ be a closed nn-walk in $\Z^2$ (or in a strip, or in the periodic lift of a cylinder, viewed in $\Z^2$). $\operatorname{Fill}(\omega)$ is the complement of the unbounded component of $\R^2\setminus\omega$. The
\emph{face domain} $G(\omega)$ is the plane graph whose vertices are the vertices of $\Z^2$ in $\operatorname{Fill}(\omega)$ and whose edges, forming the set $E_F$, are the unit edges \emph{contained in} $\operatorname{Fill}(\omega)$. A
closed unit square contained in $\operatorname{Fill}(\omega)$ is a \emph{face plaquette}. The \emph{outer boundary walk} $\omega_{\mathrm{out}}=(w_0,\dots,w_L=w_0)$ is the closed walk that traverses the boundary of the unbounded face once
(Lemma~\ref{tl:lem:outer}); it may visit a vertex several times.

A \emph{quad} $(G;A_1,A_2,A_3,A_4)$ is a face domain $G$ with a division of $\omega_{\mathrm{out}}$ into four consecutive arcs: for indices $i_0\le i_1\le i_2\le i_3\le i_4=i_0+L$ (indices of occurrences are taken modulo $L$; if $L=0$, all indices are equal and every arc is the one occurrence $w_0$), $A_q$ consists of the
occurrences $w_j$, $i_{q-1}\le j\le i_q$, and also denotes the set of these vertices. Consecutive arcs share an end. An \emph{nn-path in $G$} uses edges of $E_F$; a \emph{$*$-path in $G$} uses edges of $E_F$ and
diagonals of face plaquettes of $G$. A \emph{crossing} from $A_1$ to $A_3$ in $G$ is an nn-path in $G$ from a vertex of $A_1$ to a vertex of $A_3$, a $*$-\emph{crossing} from $A_2$ to $A_4$ is a $*$-path in $G$ from $A_2$ to $A_4$;
single vertices are allowed.

$\PP^\xi_G$ is the measure of Definition~\ref{def:model} on the finite graph with edge set $E_F$, with admissible data $\xi$ on a non-empty set $B$ of vertices.
\steps{GB.S123.30, GB.S123.31, GB.S123.32, GB.S123.33}
\end{definition}

The statements of Sections~\ref{tl:ssec:fkg} to~\ref{tl:ssec:push} hold for any finite graph, so they hold on face domains. The Markov property relates $\PP^\xi_G$ to the measure of an ambient box or strip
rectangle, or to the balanced measure of an ambient cylinder. Edges of the ambient graph that join vertices of $G$ but do not lie in $E_F$, the \emph{chords}, have both ends on $\omega_{\mathrm{out}}$; so when the heights on $\omega_{\mathrm{out}}$ are fixed the chords contribute constants, and the
law inside is that of the face domain (Lemma~\ref{tl:lem:facemeasure}, which also says what is needed when some vertices of $\omega_{\mathrm{out}}$ are free). \steps{GB.S123.33}

\begin{lemma}[Duality on face domains]\label{lem:duality}
Let $(G;A_1,A_2,A_3,A_4)$ be a quad, $k$ an integer and $h$ \emph{any} integer function on the vertices of $G$. Then exactly one of the following occurs:
\begin{enumerate}
\item[(H)] a crossing of $\{h\ge k\}$ from $A_1$ to $A_3$ in $G$ (nn-path);
\item[(L)] a $*$-crossing of $\{h<k\}$ from $A_2$ to $A_4$ in $G$.
\end{enumerate}
\steps{GB.S123.41}
\end{lemma}
For matching pairs of graphs in the plane, of which $\Z^2$ and $\Z^2$ with all diagonals are an example, this duality is classical; for a region bounded by a Jordan curve it is Proposition~2.2 of Kesten's book~\cite[p.~30]{Kes82}, with a slightly different convention on the arcs. We include a proof for the regions that we need, whose boundary may be pinched.
Lemma~\ref{lem:duality} is the analogue of \cite[Remark 3.2]{DKMO}, stated there for quads bounded by simple loops. The proof for the quads used here is in Appendix~\ref{tl:app:dual}. That at least one occurs is a parity
count: let $A$ be the set of vertices that $\{h\ge k\}$ connects to $A_1$, and follow the edges with exactly one end in $A$ from plaquette to plaquette. Every plaquette
has an even number of them. Along the arc $A_1$, where vertices with $h<k$ may be missing from $A$ (all of them, if $A$ is empty), auxiliary links labelled by these vertices are added. Then a trail that starts below the arc $A_2$ can only end above $A_4$, and the ends outside $A$ of its edges, together with the labels of its auxiliary links, form a $*$-path of $\{h<k\}$. That not both occur is a Jordan curve argument.

Neither the Lipschitz condition nor the measure enters. The two alternatives are not symmetric, since (H) is carried by nn-paths and (L) by $*$-paths; how this is paid for is the subject
of Lemma~\ref{lem:lossduality}. The same parity count gives the crossings of strips and the connectivity of boundaries that are used in the later sections (Lemma~\ref{lem:parity}).
\space%
\section{Crossing estimates: Russo--Seymour--Welsh theory for Lipschitz heights}\label{sec:rsw}

This section turns one kind of crossing into another. The input is the probability that, in a long horizontal strip with zero
boundary data, a path of large heights crosses the middle third of the strip \emph{vertically}, starting from a short window. The output is a lower bound
for the probability that an annulus contains a \emph{circuit} of heights comparable to those of the input (Theorem~\ref{thm:rsw}). The free-energy argument of the later
sections produces vertical crossings; the present section is what makes circuits out of them.

The one idea is that a very high path cannot be forced to run between two short windows (``slits'') on opposite sides of a strip,
even when the boundary data in the slits are as high as they can be (Proposition~\ref{prop:slits}). Read for the
heights turned upside down, this says that two neighbouring high vertical crossings are joined to each other, with positive probability, by a path that is still fairly high. Joining many
of them gives long horizontal crossings (Proposition~\ref{prop:stripcross}), and four of these make a circuit. The difficulty is in
the slits: the boundary data there favour the crossing, and the estimate must hold with a constant that depends neither on the height nor on the width of the strip.

Estimates of this kind go back to Russo~\cite{Rus78} and to Seymour and Welsh~\cite{SW78} for Bernoulli percolation. They were carried over to height functions in~\cite{DHLRR} for square ice and in~\cite{GM21} for uniform Lipschitz functions on the triangular lattice. For positively associated percolation measures with enough symmetry there are general results: by Tassion~\cite{Tas16}, whose argument, written for Voronoi percolation, gives a weak form under these two assumptions and the standard form under an additional quasi-independence \cite[Remarks~2 and~3]{Tas16} (his technique is used and credited in~\cite[Section~3.2]{GM21}), and by K\"ohler-Schindler and
Tassion~\cite{KST23}, who need no further assumption; we do not use them. %
The architecture is that of Section~3 of \cite{DKMO}, where the corresponding results are proved for the height function of the six-vertex model; each
statement below that follows one of them names it. What differs is explained in Section~\ref{rsw:ssec:slack}: heights of the six-vertex model have a
prescribed parity at each face, those of the present model do not. Table~\ref{rsw:tab:stages} lists the stages.
Proofs that are long, or that verify planar topology, are in Appendix~\ref{app:rsw}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.31\textwidth}p{0.62\textwidth}@{}}
\toprule
Stage & Purpose\\
\midrule
Tools (Lemmas \ref{lem:unitslack}--\ref{lem:pushforms}) & shift and compare data; pass from ``no high path'' to ``a low path across''; bound a crossing of a symmetric domain from below by $1/2$; enlarge or shrink a domain\\
Slit inequality (Lemma \ref{rsw:lem:slitineq}) & a high crossing between slits is hindered by low crossings between neighbouring slits\\
No crossing between slits (Proposition \ref{prop:slits}) & by symmetry low and high crossings are comparable, so the slit inequality bounds the high crossing away from $1$\\
Bridging (Lemma \ref{rsw:lem:bridge}) & two high vertical crossings are joined by a moderately high path\\
Long crossings (Proposition \ref{prop:stripcross}) & many bridges in a row give a long horizontal crossing\\
Circuits (Theorem \ref{thm:rsw}, Corollary \ref{cor:rswform}) & low side crossings screen the boundary; four rectangles make an annulus\\
\bottomrule
\end{tabular}
\caption{The stages of Section~\ref{sec:rsw}.}\label{rsw:tab:stages}
\end{table}

\subsection{Setting and constants}\label{rsw:ssec:setting}

Throughout this section $t\in(0,2^{-1/2}]$. A path is a finite nearest-neighbour path unless it is called a $*$-path, in which case
diagonal steps are also allowed. For integers $a<b$ let $S(a,b):=\Z\times\{a,\dots,b\}$, a \emph{slab} with its induced edges, so that $S(0,n)$ is the strip $\mathrm{Strip}_n$ of Section~\ref{tl:ssec:strip};
\emph{row} $y$ is $\Z\times\{y\}$. A path from row $a$ to row $b$ has its first vertex, the \emph{foot}, on row $a$ and its last vertex, the
\emph{top}, on row $b$; its other vertices may lie on either row as well. For vertex sets $A,B$ and a condition on heights we write, for instance, $\{A\overset{h\ge k}{\longleftrightarrow}B\text{ in }G\}$ for
the event that $G$ contains a path from $A$ to $B$ on which $h\ge k$, and $\overset{h<k}{\longleftrightarrow}_{*}$ if a $*$-path is meant.

A simple path $\gamma$ from row $a$ to row $b$, extended by two vertical rays, separates the plane. Let $\widehat\gamma$ be $\gamma$ together with the
vertical ray going down from its foot and the vertical ray going up from its top. By Theorem~\ref{thm:jordan}, $\R^2\setminus\widehat\gamma$ has exactly two components, $\mathrm{Left}(\gamma)$ and
$\mathrm{Right}(\gamma)$, which contain the points of the slab with sufficiently small, respectively sufficiently large, abscissa.

\begin{definition}[Constants of the crossing estimates]\label{def:rswconst}
Let $x^*\in(0,1)$ be the root of $x=1-x^4/486$, and $c':=\min(\tfrac14,1-x^*)$. For an integer $k\ge1$ let
\[
u:=\lceil 3k/4\rceil ,\qquad \ell:=\lfloor k/4\rfloor+1 .
\]
The function $x+x^4/486$ increases on $[0,1]$ from $0$ to a value above $1$, so $x^*$ exists and is unique. Numerically
$x^*=0.99795913\ldots$ and $c'=1-x^*=0.0020408\ldots$; this and the elementary comparisons of integer parts used later in the paper are collected in Lemma~\ref{rsw:lem:const}.
\steps{GB.S4.1, GB.S4.45}
\end{definition}

The number $u$ is the threshold for ``high'' and $\ell$ the threshold for ``low'', relative to data of size $k$. They are chosen so
that the reflection $h\mapsto k+1-h$ of the heights exchanges $\{h\ge u\}$ with $\{h\le\ell\}$:
\begin{equation}\label{rsw:eq:thr}
u+\ell=k+1\ (k\ge1),\qquad u>\ell\ (k\ge2),\qquad 2u\ge k+\ell+2\ \text{ for every }k\ge9 .
\end{equation}
The last inequality, which makes the symmetry arguments below balance, fails for $k=8$; from Section~\ref{rsw:ssec:slits} on we assume $k\ge9$ (Lemma~\ref{rsw:lem:adm}).

\subsection{Four tools, and what changes without parity}\label{rsw:ssec:slack}

In \cite{DKMO} neighbouring heights differ by exactly one. Data cannot be constant there: ``height $m$ along a path'' has to be
$\{m,m+1\}$ alternating, reflections of the plane must respect the even and odd faces, and the comparison of a domain with a larger one in
\cite[Corollary~2.7]{DKMO} loses two units of height. Here neighbouring heights may be equal. Constant data are admissible, every lattice symmetry
preserves the model, and enlarging a domain costs no height (Corollary~\ref{cor:push}). The first tool records the freedom this gives.

\begin{lemma}[Unit slack]\label{lem:unitslack}
Let $m$ be an integer and let $\chi$ be data that take values in $\{m,m+1\}$, in any pattern, on a set $A$ and coincide with given data elsewhere. For every
increasing event $X$ (on a slab, where the data are given on the two rows and possibly on a finite set of further vertices: every increasing union of local increasing events), if all data named are admissible (on a slab, as always, with row data as in Proposition~\ref{prop:strip}, in particular bounded),
\[
\PP^{m\text{ on }A}[X]\le\PP^{\chi}[X]\le\PP^{m+1\text{ on }A}[X].
\]
If all data are raised by $1$, the probability that some set of a given family carries heights $\ge j$ becomes the probability, for the
original data, that some set of the family carries heights $\ge j-1$.
\steps{GB.S4.6}
\end{lemma}
\begin{proof}
The inequalities are the comparison of boundary conditions (Proposition~\ref{prop:fkg}; on a slab Proposition~\ref{prop:striptools}(b), and (f) if there are data on a further finite set) for the ordered data $m\le\chi\le m+1$ on $A$. For the second claim,
$h\mapsto h+1$ is a weight-preserving bijection between the configurations for the two sets of data, because the weight depends only on differences. On a slab, the shift carries the box measure $\PP^{\xi;a,b}_{[p,q]}$ to $\PP^{\xi+1;a+1,b+1}_{[p,q]}$; by Proposition~\ref{prop:strip} the limit does not depend on the data $a,b$ on the end columns and characterises the slab measure, so the image of $\PP^\xi$ under $h\mapsto h+1$ is $\PP^{\xi+1}$. Data on a further finite set are a conditioning on an event of positive probability (Proposition~\ref{prop:striptools}(f)), which the shift carries to the event for the raised data.
\steps{GB.S4.6, GB.S123.26}
\end{proof}

One loss of a unit remains. The obstruction to a high path is a low $*$-path, and a $*$-path has to be made into an ordinary path before
it can be compared, by a symmetry, with the high path. The loss is seen on a single plaquette (Figure~\ref{fig:rswplaquette}): let two opposite corners have height $k-1$ and the other two
height $k$. The two low corners are joined by a $*$-path of heights $<k$, so there is no path of heights $\ge k$ between the other two; but every ordinary path joining the
low corners visits height $k$. So ``no path of heights $\ge k$'' gives an ordinary path across only at level $\le k$, not at level $\le k-1$. The same unit is lost for the
six-vertex heights \cite[(3.3)]{DKMO}.
\begin{figure}[ht]\centering
\includegraphics{fig_rswplaquette.pdf}
\caption{Duality loses one unit of height: the two corners of height $k-1$ are joined by a $*$-path with $h<k$ (dashed), while every nn-path between them in the plaquette passes a corner of height $k$ (solid: one of the two).}\label{fig:rswplaquette}
\end{figure}

Recall from Definition~\ref{def:facedomain} that a quad $(G;A_1,A_2,A_3,A_4)$ is a face domain whose outer boundary walk is divided into four consecutive arcs.

\begin{lemma}[Duality with loss of one unit]\label{lem:lossduality}
Let $(G;A_1,A_2,A_3,A_4)$ be a quad with arcs in counter-clockwise order, $k$ an integer and $h$ a height function on $G$ (integer-valued and $1$-Lipschitz); all paths are in $G$. Then
\begin{gather}
\{A_1\overset{h\ge k}{\longleftrightarrow}A_3\}^{c}=\{A_2\overset{h<k}{\longleftrightarrow}_{*}A_4\},\label{rsw:eq:dual}\\
\{A_2\overset{h\le k-2}{\longleftrightarrow}A_4\}\subset\{A_2\overset{h<k}{\longleftrightarrow}_{*}A_4\}\subset\{A_2\overset{h\le k}{\longleftrightarrow}A_4\}.\label{rsw:eq:loss}
\end{gather}
This is the analogue of \cite[Remark~3.2]{DKMO}.
\steps{GB.S4.8}
\end{lemma}
\begin{proof}
The identity \eqref{rsw:eq:dual} is Lemma~\ref{lem:duality}. The first inclusion in \eqref{rsw:eq:loss} holds because a path is a $*$-path. For the second, take a $*$-path of heights $\le k-1$. Each
diagonal step crosses a plaquette whose four sides are edges of $G$; its two ends have a common neighbour $w$ in $G$, and $h(w)\le(k-1)+1=k$. Inserting
these vertices gives an ordinary path with the same ends and heights $\le k$.
\steps{GB.S4.8}
\end{proof}

The next lemma supplies the basic lower bound for a probability. If a domain has a symmetry that exchanges the two pairs of opposite arcs, and the data are
``at least as high as they are low'' under it, then a crossing at height $\ge0$ is at least as likely as not.

\begin{lemma}[Crossings of symmetric quads]\label{lem:symquad}
Let $(G;A_1,A_2,A_3,A_4)$ be a quad and $\sigma$ a translation, reflection or rotation of $\Z^2$ with $\sigma(G)=G$ that maps the pair of arcs $\{A_1,A_3\}$ to the pair $\{A_2,A_4\}$. Let $\xi$ be admissible data on
all vertices of the outer boundary walk of $G$ with $\sigma\xi\ge-\xi$, where $\sigma\xi:=\xi\circ\sigma^{-1}$. Then
\[
\PP^{\xi}_G\big[A_1\overset{h\ge0}{\longleftrightarrow}A_3\text{ in }G\big]\ge\tfrac12 .
\]
This is the analogue of \cite[Lemma~3.3]{DKMO}, with the same proof; $\sigma$ need not preserve the even sublattice here.
\steps{GB.S4.9}
\end{lemma}
\begin{proof}
If the arcs are in clockwise order, reverse the outer boundary walk and exchange the names of $A_2$ and $A_4$; this changes neither the hypotheses nor the events below, so we may assume that they are in counter-clockwise order. By Lemma~\ref{lem:lossduality} with $k=0$, $1-\PP^\xi_G[A_1\overset{h\ge0}{\longleftrightarrow}A_3]\le\PP^\xi_G[A_2\overset{h\le0}{\longleftrightarrow}A_4]$. The hypothesis on $\sigma$ gives $\sigma^{-1}\{A_2,A_4\}=\{A_1,A_3\}$, for the arcs as sets of vertices. (The identity $\sigma\{A_2,A_4\}=\{A_1,A_3\}$ can fail for sets of vertices when the outer boundary walk repeats a vertex; it is not used.)
The symmetry $\sigma$ maps edges of $G$ to edges of $G$, and the weight is the same for $h$ and $h\circ\sigma$; there is no bipartition to preserve. So $h\circ\sigma$ under $\PP^\xi_G$ has the law $\PP^{\xi\circ\sigma}_G$, and, as $\sigma^{-1}$ maps the paths between $A_2$ and $A_4$ to the paths between $A_1$ and $A_3$,
\[
\PP^\xi_G[A_2\overset{h\le0}{\longleftrightarrow}A_4]=\PP^{\xi\circ\sigma}_G[A_1\overset{h\le0}{\longleftrightarrow}A_3].
\]
This last event is decreasing, and the hypothesis $\sigma\xi\ge-\xi$ at the vertex $\sigma(y)$ reads $\xi(y)\ge-\xi(\sigma(y))$, that is, $\xi\circ\sigma\ge-\xi$. So by comparison of boundary conditions its probability is at most
$\PP^{-\xi}_G[A_1\overset{h\le0}{\longleftrightarrow}A_3]$, which equals $\PP^{\xi}_G[A_1\overset{h\ge0}{\longleftrightarrow}A_3]$ by the invariance of the model under $h\mapsto-h$. Hence $1-p\le p$ for $p:=\PP^{\xi}_G[A_1\overset{h\ge0}{\longleftrightarrow}A_3]$.
\steps{GB.S4.9}
\end{proof}

The last tool moves the boundary. Corollary~\ref{cor:push} is stated for the least data compatible with the larger domain; the form below is the one we apply, for high paths and for low ones.
The set $E$ carries the data of the small domain, and need not be its geometric boundary.

\begin{lemma}[Pushing, for high and for low paths]\label{lem:pushforms}
Let $D'$ be a finite box, a slab or a face domain, with admissible data $\xi'$ on a non-empty set $B'$; if $D'$ is a slab, $B'$ is the union of its two boundary rows and $\xi'$ is as in
Proposition~\ref{prop:strip} (in particular bounded). Let $D$ be a finite subgraph of $D'$ and $E$ a set of vertices of $D$ that meets every component of $D$, such that every edge of $D'$ with an end in $V(D)\setminus E$ is an
edge of $D$ and $V(D)\setminus E$ is disjoint from $B'$. Let $\chi$ be admissible data on $E$ for $D$, $\mathcal C$ a family of connected subsets of $D$, and $m$, $M$, $j$ integers.
\begin{itemize}
\item[(up)] If $\xi'\ge m$ on $B'$, $j>m$, $\chi\le\xi'$ on $E\cap B'$ and $\chi\le m$ on $E\setminus B'$, then
\[
\PP^\chi_D[\exists C\in\mathcal C:\ h\ge j\text{ on }C]\le2\,\PP^{\xi'}_{D'}[\exists C\in\mathcal C:\ h\ge j\text{ on }C].
\]
\item[(down)] If $\xi'\le M$ on $B'$, $j<M$, and $\chi\ge\xi_{\max}$ on $E$, where $\xi_{\max}(x):=\min\big(M,\min_{y\in E\cap B'}(\xi'(y)+d_D(x,y))\big)$ (a minimum over the empty set is $+\infty$), then the same inequality holds with $h\le j$ in place of $h\ge j$.
\end{itemize}
In both cases the factor $2$ can be omitted if every $C\in\mathcal C$ meets $B'$. The statements also hold for a slab with additional data on a finite vertex set $f$. Then $B'$ is the union of the two rows and $f$, the data $\xi'$ are admissible on $B'$, and $\PP^{\xi'}_{D'}$ is the slab measure with the row data $\xi'$, conditioned on $h=\xi'$ on $f$ (Proposition~\ref{prop:striptools}(f)).
\steps{GB.S4.5}
\end{lemma}

The proof (Appendix~\ref{rsw:app:push}) combines Corollary~\ref{cor:push} with the comparison of boundary conditions; (down) is proved by the same argument for $-h$. In contrast to \cite[Corollary~2.7]{DKMO} the level $j$ is the same on both sides. (Their Proposition~2.6 keeps the level for one particular choice of the data.)

\subsection{No crossing between slits}\label{rsw:ssec:slits}

Let $n\ge2$, let $s\ge0$ and $i$ be integers, and give the slab $S(0,n)$ the following \emph{slit data} $\xi$ of height $k$ on its two boundary rows: with the slits
$[0,s]\times\{0\}$ and $[i,i+s]\times\{n\}$,
\begin{equation}\label{rsw:eq:slitdata}
\xi(x)=\min\big(k,\,1+\mathrm{dist}(x,\text{complement of the slit in the row of }x)\big).
\end{equation}
So $\xi=1$ outside the slits, and inside a slit $\xi$ climbs with slope one from both ends until it reaches $k$: it is the largest $1$-Lipschitz function on the row that
is at most $k$ and equals $1$ off the slit. By monotonicity these are the data most favourable to a high path between the slits.

\begin{proposition}[No crossing between slits]\label{prop:slits}
Let $k\ge9$, $n\ge2$, $i\in\Z$, and let $s\ge0$ be an integer with $51s\le n$. For the slit data $\xi$ of \eqref{rsw:eq:slitdata},
\[
\PP^{\xi}_{S(0,n)}\big[[0,s]\times\{0\}\overset{h\ge u}{\longleftrightarrow}[i,i+s]\times\{n\}\big]\le x^* .
\]
For $i=0$ this holds under the weaker condition $17s\le n$. Consequently, if moreover $k\ge\max(9,1/c')$, then
\[
\PP^{\xi}_{S(0,n)}\big[[0,s]\times\{0\}\overset{h\ge j}{\longleftrightarrow}[i,i+s]\times\{n\}\big]\le1-c'\qquad\text{for every integer }j\ge\lceil(1-c')k\rceil .
\]
This is the analogue of \cite[Proposition~3.4]{DKMO}.
\steps{GB.S4.20, GB.S4.21, GB.S4.22, GB.S4.23}
\end{proposition}

The proof follows \cite{DKMO}. It treats aligned slits first. Place several slits side by side, $I_j:=[js,(j+1)s]\times\{0\}$ and
$\tilde I_j:=[js,(j+1)s]\times\{n\}$, and let $L_j$ be the vertical line $\{js\}\times\R$ (Figure~\ref{fig:rswslits}). A path from $I_j$ to $\tilde I_j$ may wander far to one side. To control this, let
$\mathcal E_{\ge u}(j,\alpha)$, for $\alpha\in\{0,+,-\}$, be the event that there is a path from $I_j$ to $\tilde I_j$ in $S(0,n)$ with heights $\ge u$ that, respectively, meets
neither $L_{j-5}$ nor $L_{j+6}$; meets $L_{j+6}$; meets $L_{j-5}$. The three events cover $\{I_j\overset{h\ge u}{\longleftrightarrow}\tilde I_j\}$. Define $\mathcal E_{\le\ell}(j,\alpha)$ in the same way.
\begin{figure}[ht]\centering
\includegraphics{fig_rswslits.pdf}
\caption{The slab with its slits, the low paths $\gamma_L$, $\gamma_R$ and the domain $D$ between them, for $\alpha=0$ (left, with the square $D'$) and $\alpha=+$ (right, with $\gamma_1$, its mirror image $\sigma(\gamma_1)$ in $L_3$, and the halves $B$, $B'$ of the bottom segment below them). Dash-dotted: high paths from $I_{\pm2}$; dotted: a hypothetical high path from $I_0$ in $D$.}\label{fig:rswslits}
\end{figure}

Besides $\xi$ (with $i=0$) we use the data $\zeta$ that have \emph{three} slits on each row: $\zeta=\min(k,1+\mathrm{dist}(\cdot,\text{complement}))$ with respect to $I_{-2}\cup I_0\cup I_2$ on row $0$ and $\tilde I_{-2}\cup\tilde I_0\cup\tilde I_2$ on row $n$
(for $s\ge2$, so that the three slits are separated). We write $\PP^\xi$, $\PP^\zeta$ for the slab measures. The data $\xi$, and for $s\ge2$ the data $\zeta$, are admissible for every $n\ge2$ with $17s\le n$, and if $\max\xi<u$ the crossing has probability zero (Lemma~\ref{rsw:lem:adm}).

\begin{lemma}[The slit inequality]\label{rsw:lem:slitineq}
Let $k\ge9$, $n\ge2$, $s\ge2$, $17s\le n$ and $\alpha\in\{0,+,-\}$, and suppose $\max\xi\ge u$. Then
\begin{equation}\label{rsw:eq:slitineq}
\PP^\xi[I_0\overset{h\ge u}{\longleftrightarrow}\tilde I_0]\le1-\tfrac16\,\PP^\zeta\Big[\bigcap_{j\in\{-3,-1,1,3\}}\mathcal E_{\le\ell}(j,\alpha)\Big].
\end{equation}
If $\max\xi<u$, the left side is $0$. For $s\le1$ the data $\zeta$ are not defined, and the left side is $0$.
This is the analogue of \cite[Lemma~3.5]{DKMO}, where $k\ge44$ is assumed.
\steps{GB.S4.10, GB.S4.11, GB.S4.18}
\end{lemma}

Before its proof, here is how the lemma gives the proposition. The point is that by symmetry each low event on the right of \eqref{rsw:eq:slitineq} is at least as likely as the high event $\mathcal E_{\ge u}(0,\alpha)$, and for one of the three values of $\alpha$ this event has at least one third of the probability on the left. A large probability on the left thus
forces a large correction on the right.

\begin{proof}[Proof of Proposition~\ref{prop:slits}]
\emph{Aligned slits.} Let $i=0$, $17s\le n$, and let $P$ be the probability to be bounded. If $\max\xi<u$ then $P=0$. Otherwise some $\alpha_0$ has $\PP^\xi[\mathcal E_{\ge u}(0,\alpha_0)]\ge P/3$. Let $j$ be odd,
$j\in\{\pm1,\pm3\}$, and let $\tau_j\xi$ be $\xi$ shifted horizontally by $js$. We claim
\begin{equation}\label{rsw:eq:swap}
\tau_j\xi\le k+1-\zeta\quad\text{on both rows}.
\end{equation}
Off $I_j$ and $\tilde I_j$ the left side is $1$ and $\zeta\le k$. On $I_j$ one has $\zeta=1$, except at an end point shared with one of the three slits, where $\zeta=2=\tau_j\xi$ and $k-1\ge2$; the top row is the same. By the symmetry
$h\mapsto k+1-h$, by $k+1-\ell=u$, by \eqref{rsw:eq:swap} with comparison of boundary conditions, and by translation,
\[
\PP^\zeta[\mathcal E_{\le\ell}(j,\alpha_0)]=\PP^{k+1-\zeta}[\mathcal E_{\ge u}(j,\alpha_0)]\ge\PP^{\tau_j\xi}[\mathcal E_{\ge u}(j,\alpha_0)]=\PP^{\xi}[\mathcal E_{\ge u}(0,\alpha_0)]\ge P/3 .
\]
The four low events are decreasing, hence positively correlated, and their intersection has $\PP^\zeta$-probability at least $(P/3)^4$. Lemma~\ref{rsw:lem:slitineq} gives $P\le1-\frac16(P/3)^4=1-P^4/486$, that is, $P\le x^*$.

\emph{Slits far apart.} Let $51s\le n$ and $|i|>2s$; reflecting, we may take $i>2s$. Let $\sigma$ be the reflection $x\mapsto2s-x$. It maps the bottom slit $[0,s]$ to its neighbour $[s,2s]$ and the top slit $[i,i+s]$ to $[s-i,2s-i]$, which lies to
the left of it. At each row vertex one of $\xi$, $\sigma\xi$ equals $1$, except at $(s,0)$ where both are $2$; so $\sigma\xi\le k+1-\xi$. As before,
\[
\PP^{\xi}\big[[s,2s]\times\{0\}\overset{h\le\ell}{\longleftrightarrow}[s-i,2s-i]\times\{n\}\big]\ge\PP^\xi\big[[0,s]\times\{0\}\overset{h\ge u}{\longleftrightarrow}[i,i+s]\times\{n\}\big].
\]
The two events exclude each other. Suppose that both occur, and erase the loops of the two paths; this changes neither their ends nor the bounds on the heights. The low path starts to the right of the high path (or at the same point) and ends to its left, so the paths would share a vertex (Lemma~\ref{rsw:lem:twocross}), while $\ell<u$. So the right side is at most $\frac12<x^*$.

\emph{Slits not far apart.} Let $51s\le n$ and $0<|i|\le2s$. After a horizontal shift both slits lie in $[0,3s]$. The slit data are then at most those of two aligned slits $[0,3s]$ of width $3s$, and $17\cdot3s\le n$. By comparison and inclusion the probability is at most $x^*$ by the first case.

\emph{The second statement.} At $x=3/4$ the function $x+x^4/486$ is below $1$, so $x^*>3/4$ and $c'=1-x^*<\frac14$. Hence $\lceil(1-c')k\rceil\ge\lceil3k/4\rceil=u$, and raising the threshold from $u$ to $j$ makes the event smaller.
\steps{GB.S4.19, GB.S4.20, GB.S4.21, GB.S4.22, GB.S4.23}
\end{proof}

We turn to the slit inequality. Its proof has four stages. First, by comparing $\xi$ with $\zeta$, it is enough to show that under $\PP^\zeta$, given low crossings of the four odd slits and high crossings
of $I_{\pm2}$, a high crossing of $I_0$ has conditional probability at most $\frac12$. Second, the leftmost low crossing $\gamma_L$ from $I_{-1}$ and the rightmost low crossing $\gamma_R$ from $I_1$ are
explored from outside; the domain $D$ between them is then unexplored. Third, the conditional probability is reduced to an estimate in $D$ with fixed data. Fourth, that estimate is proved by moving the boundary of $D$ to a symmetric position.

For $j\in\{0,\pm2\}$ let $\mathcal H_j:=\{I_j\overset{h\ge u}{\longleftrightarrow}\tilde I_j\}$ and let
\[
\mathcal S:=\bigcap_{j\in\{\pm1,\pm3\}}\mathcal E_{\le\ell}(j,\alpha)\cap\mathcal H_{-2}\cap\mathcal H_2 .
\]
For disjoint simple paths $\gamma$ from $I_{-1}$ to $\tilde I_{-1}$ and $\gamma'$ from $I_1$ to $\tilde I_1$ let $D$ be the set of vertices of $S(0,n)$ on $\gamma\cup\gamma'$ or in $\mathrm{Right}(\gamma)\cap\mathrm{Left}(\gamma')$, with its induced edges, let $E$ consist
of $\gamma\cup\gamma'$ and the vertices of $D$ on the two rows, and $D^\circ:=D\setminus E$.

\begin{lemma}[Reduction to a domain between low paths]\label{rsw:lem:reduction}
Let $k\ge9$, $17s\le n$, $\max\xi\ge u$ and $\alpha\in\{0,+,-\}$. Suppose that
\begin{equation}\label{rsw:eq:half}
\PP^\chi_D\big[I_0\overset{h\ge u}{\longleftrightarrow}\tilde I_0\text{ in }D\big]\le\tfrac12
\end{equation}
for all $\gamma,\gamma'$ as above and all data $\chi=h|_E$ that arise from a configuration $h$ with row data $\zeta$ (possible under $\PP^\zeta$) for which $\gamma_L=\gamma$, $\gamma_R=\gamma'$ and the four events $\mathcal E_{\le\ell}(\pm3,\alpha)$, $\mathcal H_{\pm2}$ occur. Then \eqref{rsw:eq:slitineq} holds for this $\alpha$.
\steps{GB.S4.12, GB.S4.13, GB.S4.14}
\end{lemma}

The proof is in Appendix~\ref{rsw:app:reduction}. One point deserves mention. Whether $\mathcal S$ occurs is in general \emph{not} determined by the heights outside $D^\circ$, because the low paths from $I_{\pm1}$ that realise $\mathcal E_{\le\ell}(\pm1,\alpha)$ may enter
$D$. We use that, for fixed heights outside $D^\circ$, the remaining part of $\mathcal S$ is a \emph{decreasing} function of the heights in $D^\circ$, so that positive association in $D$ makes the conditioning harmless.
In formulas, fix disjoint paths $\gamma,\gamma'$ and let $\mathcal A$ be the event that $\gamma_L=\gamma$, $\gamma_R=\gamma'$ and that $\mathcal E_{\le\ell}(\pm3,\alpha)$ and $\mathcal H_{\pm2}$ occur. Whether $\mathcal A$ occurs is determined by the heights outside $D^\circ$ (Lemma~\ref{rsw:lem:explore}~(b),~(c)). As functions of the heights in $D^\circ$, let $F$ be the indicator of
$\mathcal E_{\le\ell}(-1,\alpha)\cap\mathcal E_{\le\ell}(1,\alpha)$, which is decreasing, and $H$ that of the event in~\eqref{rsw:eq:half}, which is increasing (Lemma~\ref{rsw:lem:explore}~(d)). On $\mathcal A$ the indicator of $\mathcal S$ is $F$ and that of $\mathcal S\cap\mathcal H_0$ is $HF$. Given the heights outside $D^\circ$, with $\chi$ their values on $E$, positive association and~\eqref{rsw:eq:half} give
\[
\PP^\chi_D[HF]\ \le\ \PP^\chi_D[H]\,\PP^\chi_D[F]\ \le\ \tfrac12\,\PP^\chi_D[F]\qquad\text{on }\mathcal A .
\]
Averaging over the heights outside $D^\circ$ and summing over $(\gamma,\gamma')$ yields $\PP^\zeta[\mathcal H_0\cap\mathcal S]\le\frac12\PP^\zeta[\mathcal S]$.

\begin{proof}[Proof of \eqref{rsw:eq:half} for $\alpha=0$]
Here the idea is that $D$ is narrow, so it fits into a square, where a high vertical crossing competes with a low horizontal one. All low paths from $I_{-3}$ to $\tilde I_{-3}$ and from $I_3$ to $\tilde I_3$ that realise $\mathcal E_{\le\ell}(\pm3,0)$ lie outside $D$ (Lemma~\ref{rsw:lem:explore}~(c)) (the witnesses may be taken simple: loop-erasure keeps the avoidance of the lines that they avoid), the former to its left
and to the right of $L_{-8}$, the latter to its right and to the left of $L_9$. Hence $D\subset\{-8s<x<9s\}$, and since $17s\le n$ there is a square $D'=[x_1,x_1+n]\times[0,n]$ with $x_1\le-8s$ and $x_1+n\ge9s$. The square $D'$ is a face domain and a quad with its four sides as arcs; all its plaquettes are present, so there are no chords. Let $\chi'$ be the data on the outer layer of $D'$ (its vertices on the four sides) that equal $\chi\vee\ell$ at
the vertices of $D$ on the two rows and equal $\ell$ at all other vertices. They are admissible: along the rows, $D$ ends at vertices of $\gamma\cup\gamma'$, where $\chi\vee\ell=\ell$, and the values on opposite rows differ by at most $k-\ell\le n$ (Lemma~\ref{rsw:lem:adm}).

Raising $\chi$ to $\chi\vee\ell$ and then pushing the boundary from $D$ to $D'$ (Lemma~\ref{lem:pushforms} (up) with $m=\ell$, $j=u$; every path considered starts on the bottom row, so there is no factor $2$),
\[
\PP^\chi_D[I_0\overset{h\ge u}{\longleftrightarrow}\tilde I_0\text{ in }D]\le\PP^{\chi'}_{D'}[\text{bottom side}\overset{h\ge u}{\longleftrightarrow}\text{top side}]\le1-\PP^{\chi'}_{D'}[\text{left side}\overset{h\le u-1}{\longleftrightarrow}\text{right side}],
\]
the last step by \eqref{rsw:eq:dual}. The data $\psi:=u-1-\chi'$ of the function $u-1-h$ equal $u-1-\ell$ on the vertical sides and are at least $u-1-k$ everywhere. Let $\sigma$ be the rotation of the square by $\pi/2$. For each boundary vertex, $x$ or
$\sigma^{-1}x$ is on a vertical side, so
\begin{equation}\label{rsw:eq:balance}
\psi(x)+\psi(\sigma^{-1}x)\ge2(u-1)-\ell-k\ge0
\end{equation}
by \eqref{rsw:eq:thr}. Lemma~\ref{lem:symquad} for $u-1-h$ shows that the low horizontal crossing has probability at least $\frac12$, which is \eqref{rsw:eq:half}.
\steps{GB.S4.15}
\end{proof}

For $\alpha=+$ the domain $D$ need not be narrow, and another symmetric domain has to be found. The low path from $I_{-3}$ now reaches the line $L_3$, and $\gamma_L$, which lies to its right, must do so too. Let $\gamma_1$ be the piece of $\gamma_L$ from its last visit to row $0$ before
it first reaches $L_3$, up to that first visit of $L_3$. It passes over the part of $I_0$ where a high path can start. Reflect it in $L_3$: the curves $\gamma_1$, $\sigma(\gamma_1)$ and the segment of row $0$ below them bound a domain $G_1$ which is symmetric under $\sigma$. A high path in $D$ from $I_0$ to the top starts under $\gamma_1$ and cannot meet it;
so it is blocked by a low path in $G_1$ from $\gamma_1$ to the right half $B'$ of the bottom segment, which completes $\gamma_1$ to an arch. By symmetry such a low path has probability at least $\frac12$. The lemma to be used is again Lemma~\ref{lem:symquad}, with the same balance \eqref{rsw:eq:balance}.
The complete argument is in Appendix~\ref{rsw:app:plus}. It differs from \cite{DKMO} in the domain in which the two events are compared: they use the union of $D$ and $G_1$; we use a large rectangle with data on its two rows and on $\gamma_1$ only, which is the form in which Lemma~\ref{lem:pushforms} is stated. The case $\alpha=-$ is the mirror image.

\begin{proof}[Proof of Lemma~\ref{rsw:lem:slitineq}]
If $\max\xi<u$, no vertex of $I_0$ has height $\ge u$; this is the case when $s\le1$, by Lemma~\ref{rsw:lem:adm}~(b). Otherwise \eqref{rsw:eq:half} holds for the given $\alpha$: for $\alpha=0$ by the proof above, for $\alpha=\pm$ by Lemma~\ref{rsw:lem:plus}. Apply Lemma~\ref{rsw:lem:reduction}.
\steps{GB.S4.18}
\end{proof}

\subsection{Long crossings in a strip}\label{rsw:ssec:strip}

From now on the slab is $S(-n,2n)$ with \emph{zero} data on its two rows, $\PP^0$ is its measure, and the paths considered run in the middle third $S(0,n)$. The slits $I_j$, $\tilde I_j$ are on rows $0$ and $n$ as before. We fix $c_0\in(0,c']$ and put
\[
\kappa:=\lceil c_0k\rceil ,\qquad \mathcal B_{\ge p}(j):=\{I_{j-1}\overset{h\ge p}{\longleftrightarrow}I_{j+1}\text{ in }S(0,n)\}.
\]
A path realising $\mathcal B_{\ge p}(j)$ is a \emph{bridge}: it joins two bottom slits over the one between them.

\begin{lemma}[Bridging]\label{rsw:lem:bridge}
For $k\ge9$, $n\ge2$ and every integer $s\ge0$ with $51s\le n$,
\[
\PP^0[\mathcal B_{\ge\kappa}(0)]\ge\frac{c'}8\,\PP^0\big[I_0\overset{h\ge k}{\longleftrightarrow}\tilde I_0\text{ in }S(0,n)\big]^2 .
\]
This is the analogue of \cite[Lemma~3.7]{DKMO}.
\steps{GB.S4.37}
\end{lemma}

The idea is that of \cite{DKMO}: take a high crossing from $I_{-1}$ and one from $I_1$ and show, by Proposition~\ref{prop:slits} for the heights turned upside down, that they are joined at height $\kappa$. The difficulty is that after exploring the two crossings the outside of the domain between them carries unknown
heights, possibly very negative. This is why the argument is run for $|h|$, whose positive association (Proposition~\ref{prop:absfkg}) is available for $t\le2^{-1/2}$. The unknown values of $|h|$ can then be replaced by the smallest possible ones.

\begin{proof}
If $n<k$, then $|h|\le n<k$ on row $0$ and the right side is $0$. If $s=0$, all three slits are the single vertex $(0,0)$ and the bridge event contains the crossing event, whose probability is at least its square. So let $n\ge k$ and $s\ge1$. Two steps lead to $|h|$ and back. A connected set on which $|h|\ge\kappa\ge1$ has
constant sign, so
\begin{equation}\label{rsw:eq:toabs}
\PP^0[\mathcal B_{\ge\kappa}(0)]\ge\tfrac12\,\PP^0\big[I_{-1}\overset{|h|\ge\kappa}{\longleftrightarrow}I_1\text{ in }S(0,n)\big];
\end{equation}
and by positive association for $|h|$ and translation invariance, the event $\mathcal T$ that $I_{-1}$ is joined to $\tilde I_{-1}$ and $I_1$ to $\tilde I_1$ by paths in $S(0,n)$ with $|h|\ge k$ has probability at least $\PP^0[I_0\overset{h\ge k}{\longleftrightarrow}\tilde I_0]^2$. It remains to prove
\begin{equation}\label{rsw:eq:cond}
\PP^0\big[I_{-1}\overset{|h|\ge\kappa}{\longleftrightarrow}I_1\text{ in }S(0,n)\big]\ge\frac{c'}4\,\PP^0[\mathcal T].
\end{equation}

We describe the proof of \eqref{rsw:eq:cond}. The description is written for the strip. The proof itself, in Appendix~\ref{rsw:app:bridge}, explores in a finite window: the measure is that of a box $[-m,m]\times[-n,2n]$ with zero data, the paths are restricted to $[-w,w]\times[0,n]$, only finitely many values of $|h|$ are conditioned on, and at the end first $m\to\infty$ and then $w\to\infty$. On $\mathcal T$ explore the leftmost path $\gamma$ with $|h|\ge k$ from $I_{-1}$ and the rightmost path $\gamma'$ from $I_1$. If they meet, there is nothing to do. Otherwise let $D$, $E$, $D^\circ$ be defined from $\gamma,\gamma'$ as in
Section~\ref{rsw:ssec:slits}. The exploration reveals $|h|$ only outside $D^\circ$. There $|h|\ge\zeta$, where now
\[
\zeta(x):=\max\big(k-d(x,\gamma\cup\gamma'),\,0\big)
\]
is the least non-negative $1$-Lipschitz function equal to $k$ on the two paths; it is compatible with the zero data because $n\ge k$. By comparison for $|h|$ we may assume $|h|=\zeta$ outside $D^\circ$. Given $|h|$, the signs of its clusters are fair and independent, so with probability at least $\frac14$ both paths are positive
(Lemma~\ref{lem:signs}), and then $h=\zeta$ outside $D^\circ$. This reduces \eqref{rsw:eq:cond} to
\begin{equation}\label{rsw:eq:bridgeD}
\PP^\zeta_D[\mathcal B_D]\ge c' ,
\end{equation}
where $\mathcal B_D$ is the event that a finite rectangle $Q=[-w,w]\times[0,n]$, $w>2s$, contains a path from $I_{-1}$ to $I_1$ with $h\ge\kappa$, with $h:=\zeta$ on $Q\setminus D$. If $\mathcal B_D$ fails, there is a path of heights $\le\kappa$ in $D\setminus(\gamma\cup\gamma')$ from row $0$ to row $n$; one unit is lost in this use of duality. For $h':=k-h$ it is a path of heights $\ge k-\kappa\ge u$. The data $k-\zeta$ of $h'$ vanish on $\gamma\cup\gamma'$ and grow with slope at most one away from
them, so on the rows they lie below the slit data for the slits $[-s,2s]\times\{0\}$, $[-s,2s]\times\{n\}$ of width $3s$. Pushing the boundary from $D$ to the whole slab $S(0,n)$ bounds the probability of the path by that of a high crossing between these two slits, which is at most $x^*=1-c'$ by Proposition~\ref{prop:slits} with $17\cdot3s\le n$.
\steps{GB.S4.33, GB.S4.34, GB.S4.35, GB.S4.36, GB.S4.37}
\end{proof}

\begin{figure}[ht]\centering
\includegraphics{fig_rswbridge.pdf}
\caption{Two high vertical crossings and the domain between them; a separating low path becomes, for $k-h$, a crossing between slits. Schematic, not to scale.}\label{fig:rswbridge}
\end{figure}
Figure~\ref{fig:rswbridge} shows the situation. The conversion of ``not joined'' into a separating path in $D$ needs care, because $\gamma$ and $\gamma'$ may return to the two rows, so that $D$ may contain vertices of the rows outside $[-s,2s]$; see Lemma~\ref{rsw:lem:bridgedual}.

\begin{proposition}[Long crossings in a strip]\label{prop:stripcross}
Let $k\ge9$, $n\ge2$, $s\ge1$ with $51s\le n$, and let $p:=\PP^0[I_0\overset{h\ge k}{\longleftrightarrow}\text{row }n\text{ in }S(0,n)]$. For every integer $N\ge1$,
\begin{equation}\label{rsw:eq:long}
\PP^0\big[S(0,n)\text{ contains a path with }h\ge\kappa\text{ from }\{x\le0\}\text{ to }\{x\ge Ns\}\big]\ge\PP^0[\mathcal B_{\ge\kappa}(0)]^N\ge\Big(\frac{c'}{648}\,p^4\Big)^{N}.
\end{equation}
Hence for real $\rho\ge1$, with $c=(c'/648)^{1/4}$ and $C=8$,
\[
\PP^0\big[\{0\}\times[-n,2n]\overset{h\ge\kappa}{\longleftrightarrow}\{\lceil\rho s\rceil\}\times[-n,2n]\text{ in }S(0,n)\big]\ge(c\,p)^{C\rho}.
\]
This is the analogue of \cite[Proposition~3.6]{DKMO}, with the same proof.
\steps{GB.S4.38}
\end{proposition}
\begin{proof}
\emph{Chaining bridges.} Suppose $\mathcal B_{\ge\kappa}(0),\dots,\mathcal B_{\ge\kappa}(N-1)$ occur, and let $r_j$ be a path realising the $j$-th, from $a_j\in I_{j-1}$ to $b_j\in I_{j+1}$. Then $a_j\le a_{j+1}\le b_j\le b_{j+1}$. If one of $a_{j+1}$, $b_{j+1}$ is on $r_j$, the two paths share it. Otherwise $a_j<a_{j+1}<b_j<b_{j+1}$, so the path $r_{j+1}$ starts under the arch $r_j$ and
ends outside it, so the two share a vertex (Lemma~\ref{rsw:lem:arch}). Hence the union is connected and joins $\{x\le0\}$ to $\{x\ge Ns\}$. Positive association and translation invariance give the first inequality in \eqref{rsw:eq:long}.

\emph{Directing the top.} We claim
\begin{equation}\label{rsw:eq:top}
\PP^0[I_0\overset{h\ge k}{\longleftrightarrow}\tilde I_0\text{ in }S(0,n)]\ge(p/3)^2 .
\end{equation}
One of the three events that $I_0$ is joined to $\tilde I_0$, to $[s,\infty)\times\{n\}$ or to $(-\infty,0]\times\{n\}$ has probability at least $p/3$. In the first case we are done. In the second, the reflection $y\mapsto n-y$ preserves $\PP^0$, so $\tilde I_0$ is joined to $[s,\infty)\times\{0\}$ with
probability at least $p/3$ as well, and by positive association both occur with probability at least $(p/3)^2$. The two paths, made simple by erasing loops, then have a common vertex, since their feet and tops are in opposite order (Lemma~\ref{rsw:lem:twocross}), and together they join $I_0$ to $\tilde I_0$. The third case is symmetric.

With Lemma~\ref{rsw:lem:bridge}, $\PP^0[\mathcal B_{\ge\kappa}(0)]\ge\frac{c'}8(p/3)^4=\frac{c'}{648}p^4$. For real $\rho$ take $N=\lceil\rho\rceil\le2\rho$; a path from $\{x\le0\}$ to $\{x\ge Ns\}$ contains one from $x=0$ to $x=\lceil\rho s\rceil$.
\steps{GB.S4.38}
\end{proof}

\subsection{From strip to annulus}\label{rsw:ssec:annulus}

For $n\ge1$ let $\Lambda_n:=(-n,n)^2\cap\Z^2$, with zero data on its outer vertex boundary under $\PP^0_{\Lambda_n}$, and for $n<n'$ let $O_{h\ge j}(n,n')$ be the event that $\Lambda_{n'}\setminus\Lambda_n$ contains a circuit around $\Lambda_n$ on which $h\ge j$ (Definition~\ref{def:boxes}).

\begin{theorem}[Strip crossings give circuits]\label{thm:rsw}
There are absolute constants $c_1\in(0,1)$ and $C_1\ge1$ such that the following holds for all $t\in(0,2^{-1/2}]$, $0<\delta\le1/51$, $c_0\in(0,c']$, $n\ge2$ and all integers $k\ge51$ with $\kappa=\lceil c_0k\rceil\ge3$. Put $\lambda:=\lceil(\kappa+1)/2\rceil$. Then $\kappa-\lambda=\lfloor(\kappa-1)/2\rfloor\ge\max(1,\kappa/2-1,\kappa/6)$ and
\[
\PP^0_{\Lambda_{12n}}\big[O_{h\ge\kappa-\lambda}(6n,12n)\big]\ge c_1\Big(\PP^0_{S(-n,2n)}\big[[0,\lfloor\delta n\rfloor]\times\{0\}\overset{h\ge k}{\longleftrightarrow}\Z\times\{n\}\text{ in }S(0,n)\big]\Big)^{C_1}.
\]
In particular the event $O_{h\ge(c_0/6)k}(6n,12n)$ has at least this probability. This is the analogue of \cite[Theorem~3.1]{DKMO}.
\steps{GB.S4.43}
\end{theorem}

The later sections use the theorem in the following form.

\begin{corollary}[Circuits from strip crossings, with one set of constants]\label{cor:rswform}
There are absolute constants $c_R\in(0,1]$, $C_R\ge1$ and $K_R$ such that for every $\delta\in(0,1/51]$, every $t\in(0,2^{-1/2}]$, all integers $K\ge K_R$ and all $n\ge2$ (in particular all $n\ge K$),
\[
\PP^0_{\Lambda_{12n}}\big[O_{h\ge c_RK}(6n,12n)\big]\ge c_R\Big(\PP^0_{S(-n,2n)}\big[[0,\lfloor\delta n\rfloor]\times\{0\}\overset{h\ge K}{\longleftrightarrow}\Z\times\{n\}\text{ in }S(0,n)\big]\Big)^{C_R}.
\]
\steps{GB.S4.44}
\end{corollary}
\begin{proof}
Take $c_0:=c'/2$, $K_R:=\max(51,\lfloor4/c'\rfloor+1)$, $C_R:=C_1$ and $c_R:=\min(c_1,c_0/6)$. For $K\ge K_R$ we have $c_0K>2$, hence $\lceil c_0K\rceil\ge3$, and Theorem~\ref{thm:rsw} with $k=K$ applies; a circuit of heights $\ge(c_0/6)K$ is one of heights $\ge c_RK$.
\steps{GB.S4.44}
\end{proof}

The proof of Theorem~\ref{thm:rsw} follows that of \cite[Section~3.5]{DKMO}. For the two side squares (Lemma~\ref{rsw:lem:lowsides}) we proceed in two steps: the two low-crossing events are first separated by positive association and then bounded one at a time. Proposition~\ref{prop:stripcross} gives a high crossing of a long rectangle $R$ inside a strip. The strip has to be replaced by a finite box, but the high crossing does not itself touch any boundary, and its surroundings are unknown. The remedy is to produce, at the cost of a constant factor, a
\emph{low} vertical crossing on each side of $R$ (Figure~\ref{fig:rswannulus}). The low crossings screen $R$ from the rest of the strip: between them the measure is dominated by one with constant data $\lambda$, about half of $\kappa$, and subtracting $\lambda$ leaves zero data and a crossing of height about $\kappa/2$.
\begin{figure}[ht]\centering
\includegraphics{fig_rswannulus.pdf}
\caption{Low side crossings screen the rectangle $R$ in the strip (top); four crossed rectangles give a circuit around $\Lambda_{6n}$ (bottom).}\label{fig:rswannulus}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:rsw}]
Let $R:=[0,18n]\times[-n,2n]$, $S_L:=[-3n,0]\times[-n,2n]$, $S_R:=[18n,21n]\times[-n,2n]$. Let $\mathcal H(R)$ be the event that $R$ is crossed from its left to its right side at height $\ge\kappa$, and $\mathcal V_L$, $\mathcal V_R$ the events that $S_L$, $S_R$ are crossed from bottom to top by paths of heights $\le\lambda$.

\emph{Step 1: a long high crossing.} The right side of the claim does not decrease with $\delta$, so let $\delta=1/51$ and $s=\lfloor n/51\rfloor$, and let $p$ be the probability on the right. If $n<k$ then $|h|\le n<k$ on row $0$ and $p=0$. So we may assume $n\ge k\ge51$; then $s\ge1$, hence $s\ge n/102$ and $18n\le1836\,s$. By
\eqref{rsw:eq:long} with $N=1836$, $\PP^0[\mathcal H(R)]\ge(\frac{c'}{648}p^4)^{1836}$.

\emph{Step 2: low crossings on both sides.} We claim $\PP^0[\mathcal H(R)\cap\mathcal V_L\cap\mathcal V_R]\ge\frac14\PP^0[\mathcal H(R)]$. Whether $\mathcal H(R)$ occurs can be decided by exploring $R$ from below, revealing only heights $\le\kappa+1$. Given the revealed heights, $\mathcal V_L$ and $\mathcal V_R$ are decreasing, hence positively correlated. By
pushing (down), $\mathcal V_L$ has at least the probability it has in the square $S_L$ with data $\min(\kappa+1,\text{distance to the rows})$. Every path considered meets the bottom row, so there is no factor $2$. These data are $0$ on the horizontal sides and at most $\kappa+1$ on the vertical ones, and $2\lambda\ge\kappa+1$. By the rotation argument used for $\alpha=0$, the probability is at least $\frac12$. The same holds for $\mathcal V_R$.

\emph{Step 3: from the strip to the box.} Consequently $\PP^0[\mathcal H(R)\mid\mathcal V_L\cap\mathcal V_R]\ge\frac14\PP^0[\mathcal H(R)]$. On $\mathcal V_L\cap\mathcal V_R$ explore the leftmost low crossing of $S_L$ and the rightmost one of $S_R$. The conditional law between them has data $\le\lambda$, so for at least one realisation $D_0$ of the domain between them, by comparison and by
Lemma~\ref{lem:unitslack}, $\PP^{0}_{D_0}[R\text{ crossed at height}\ge\kappa-\lambda]\ge\frac14\PP^0[\mathcal H(R)]$. Translate by $(-9n,7n)$: $R$ becomes $R_N:=[-9n,9n]\times[6n,9n]$, and $D_0$ becomes a domain inside $[-12n,12n]\times[6n,9n]$. Pushing (up) with $m=0$ gives
\[
\PP^0_{\Lambda_{12n}}[R_N\text{ crossed from left to right at height}\ge\kappa-\lambda]\ge\tfrac18\,\PP^0[\mathcal H(R)];
\]
here $\kappa-\lambda\ge1$ is needed, and this is where $\kappa\ge3$ enters.

\emph{Step 4: four rectangles.} If $R_N$ and its three rotations by multiples of $\pi/2$ about the origin are all crossed in the long direction, consecutive crossings share a vertex in the common corner square, and following them once around the origin gives a closed walk of winding number $\pm1$. By Lemma~\ref{lem:winding} it contains a circuit around
$\Lambda_{6n}$ (details in Lemma~\ref{rsw:lem:four}). By positive association and rotation invariance,
\[
\PP^0_{\Lambda_{12n}}[O_{h\ge\kappa-\lambda}(6n,12n)]\ge\Big(\tfrac18\PP^0[\mathcal H(R)]\Big)^4\ge8^{-4}\Big(\frac{c'}{648}p^4\Big)^{7344}.
\]
So $c_1=8^{-4}(c'/648)^{7344}$ and $C_1=4\cdot7344=29376$ are possible. Finally $\lfloor(\kappa-1)/2\rfloor\ge\kappa/2-1\ge\kappa/6$ for $\kappa\ge3$, and $\kappa/6\ge(c_0/6)k$. The details of Steps 2 and 3 are in Appendix~\ref{rsw:app:annulus}.
\steps{GB.S4.39, GB.S4.40, GB.S4.41, GB.S4.42, GB.S4.43}
\end{proof}
\space%
\section{The geometry of the crossed regions}\label{sec:geo}

This section contains no probability. On the event $A(S,n,k)$ of Definition~\ref{def:ridgeevents} the cylinder carries $n$ vertical
ridges of height at least $k$, separated by $n$ valleys. The circuit argument of Section~\ref{sec:proofBi} explores the valleys,
freezes the explored set $X$, and has to bound the probability that each of the $n$ regions left between the valleys is crossed at
height $k$. It does so by cutting the cylinder into horizontal slices and by finding, in every region and in many slices, a piece
through which each ridge must pass. We show here that such pieces exist and can be chosen as functions of $X$ alone; that the
smallest natural enclosures of the pieces of different regions, their \emph{hulls}, are disjoint, so that most of them must be
narrow; and that in every hull exactly one of two things happens: either a low path joins its left side to its right side,
or a high path runs from its bottom to its top.

There is one idea behind all of this. A region has no holes, and therefore the pieces into which a horizontal band cuts it are
arranged like a \emph{forest}. The statement ``every crossing must pass through this piece'' becomes ``this piece lies on the path
of the tree that leads from the bottom of the cylinder to its top'', and existence, order and uniqueness of the pieces can be read
off that path. The difficulty is that a region may enter a slice more than once, turn back in it, and
enclose pieces of its neighbours; a picture in which it is a vertical tube is misleading.

The construction is that of Duminil-Copin, Karrila, Manolescu and Oulamara \cite[Section~4.2, Figures~13 and~14]{DKMO}, who work with
six-vertex heights on faces and describe the pieces through the two side paths of each region. They call a valid piece (one that meets the
top and the bottom of the slice) \emph{traversing} if its left and right boundaries lie on different side paths, and record that traversing pieces
exist, are ordered from bottom to top, and are met by every path in the region from the bottom to the top of the cylinder. We work with sets of vertices, replace ``traversing'' by a
condition on how the piece is attached to the rest of the region (``proper'', Definition~\ref{def:proper}), and give the
corresponding statements, with proofs, in this setting. The proofs are in Appendix~\ref{app:geo}; here we give the definitions, the statements and the
ideas. Table~\ref{geo:tab:use} says where each statement is used. \steps{GB.S6.43}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.31\textwidth}p{0.62\textwidth}@{}}
\toprule
Statement & What it does in the circuit argument of Section~\ref{sec:proofBi}\\
\midrule
Crossings, no contact (Lemmas~\ref{lem:crossings}, \ref{geo:lem:nocontact}) & the $n$ regions are distinct, crossed, and do not touch: given
$X$, what happens in one does not influence the others\\
Proper domains (Theorem~\ref{thm:proper}) & every ridge of height $k$ leaves a high crossing in the chosen piece of each middle slice\\
The pieces $U^{x,y}$, $Q^{x,y'}$ (Proposition~\ref{prop:Qdomains}) & the choice of the pieces: one for the ridge event, one group above it and one below
it for the fences\\
Disjoint hulls (Theorem~\ref{thm:hullsdisjoint}) & counting: $n$ disjoint hulls share a row of $N$ vertices, so for at least half of the pairs $(x,y)$ the hulls are narrow\\
Layers and hull rows (Lemmas~\ref{geo:lem:layer}, \ref{lem:hullrows}) & the boundary data around a hull are known, and its bottom and top are intervals; this
allows the comparison with a strip with two slits (Lemma~\ref{lem:fences}), and in Lemma~\ref{lem:ridges} the bottom of a piece fits into one short interval\\
Hull dichotomy (Lemma~\ref{lem:hulldichotomy}) & the ridge event can be read off an exploration from the left; a fence exists unless the hull
is crossed vertically by a high path\\
\bottomrule
\end{tabular}
\caption{The statements of this section and their use.}\label{geo:tab:use}
\end{table}

\subsection{Regions and slices}\label{geo:ssec:regions}

Recall that the cylinder $O_{N,M}$ has the rows $0,\dots,M-1$, and that its \emph{lift} is the strip $\Z\times\{0,\dots,M-1\}$ with the
covering map $(x,y)\mapsto(x\bmod N,y)$. We assume $N\ge3$. An nn-path uses nearest-neighbour steps, a $*$-path may also use diagonal
steps; paths are finite and may consist of one vertex. For a vertex set $Q$ we write $\partial Q$ for the set of vertices \emph{not in} $Q$
that are nn-adjacent to $Q$. The vertices $s_0,\dots,s_{2n-1}$ lie on row $0$ in this cyclic order, and $A(S,n,k)$ is the event that,
in the representative with $h(s_0)=0$, from every $s_i$ starts a $*$-path to row $M-1$ on which $h\le0$ if $i$ is even and $h\ge k$ if $i$ is odd.

\begin{definition}[Explored set, regions, slices]\label{def:regions}
For an integer-valued $1$-Lipschitz function $h$ on $O_{N,M}$ with $h(s_0)=0$ let $C(h)$ be the union of the nn-clusters of $\{h\le1\}$ that contain one of
$s_0,s_2,\dots,s_{2n-2}$, and let $X(h):=C(h)\cup\partial C(h)$. Fix $k\ge4$ and a set $X$ such that
\begin{equation}\label{geo:eq:H}
\PP\bigl[A(S,n,k)\,\big|\,X(h)=X\bigr]>0 .
\end{equation}
Here $\PP:=\PP^{(0)}_{O_{N,M}}$ is the balanced measure (Definition~\ref{def:cyl}). The vertices outside $X$ are called \emph{free}. The \emph{region} $\widetilde V_x$, $0\le x\le n-1$, is the $*$-component of
the set of free vertices that contains $s_{2x+1}$ (which is free by Lemma~\ref{lem:crossings}~(b)). A \emph{crossing} of $\widetilde V_x$ is an nn-path in $\widetilde V_x$ from row $0$ to
row $M-1$, and $\widetilde V_x$ is \emph{crossed} if it has one. A \emph{lifted copy} of $\widetilde V_x$ is a $*$-component of its preimage in the lift.

A \emph{band} is a set of consecutive rows $\mathrm{lo},\dots,\mathrm{hi}$ with $1\le\mathrm{lo}\le\mathrm{hi}\le M-2$. Let $M=mr$ with integers $r\ge3$ and $m\ge3$, $m$ divisible by $3$. The slices
are $\mathrm{Slice}_j:=$ the rows $jr,\dots,(j+1)r-1$, $0\le j\le m-1$. For the $m/3-1$ \emph{ridge indices} $y=2,5,\dots,m-4$ let
$\mathrm{Triple}_y:=\mathrm{Slice}_{y-1}\cup\mathrm{Slice}_y\cup\mathrm{Slice}_{y+1}$, with first row $B_y:=(y-1)r$ and last row $T_y:=(y+2)r-1$.
\steps{GB.S6.1, GB.S6.2}
\end{definition}

That $s_{2x+1}$ is free is part of Lemma~\ref{lem:crossings}. Since $B_y\ge r\ge3$ (because $y\ge2$) and $T_y\le M-2r-1$, a triple, its three slices, and each of these slices enlarged by one
row on both sides are bands. Figure~\ref{fig:regions} shows the objects.
\begin{figure}[ht]\centering
\includegraphics{fig_regions.pdf}
\caption{The lift of the cylinder with two valleys, two regions, their crossings, and the slices of one triple.}\label{fig:regions}
\end{figure}
Everything defined below, the regions, the pieces and the hulls, is a function of the set $X$ and the points $s_i$ only. The set $C(h)$
is \emph{not} a function of $X(h)$: two functions may have the same $X$ and different $C$. In the proofs we therefore fix once and for all one function
$h^*\in A(S,n,k)$ with $X(h^*)=X$, which exists by \eqref{geo:eq:H}, and put $C:=C(h^*)$. A statement about ``$h$'' holds for every $h$ with $X(h)=X$.
\steps{GB.S6.1, GB.S6.2}

\begin{lemma}[Crossings and separation]\label{lem:crossings}
Assume \eqref{geo:eq:H}.
\begin{enumerate}
\item[(a)] Every $s_{2i}$ lies in $C$, and its nn-cluster in $\{h^*\le1\}$ contains a simple nn-path from $s_{2i}$ to row $M-1$ that meets row $M-1$ only in its last vertex. Every $h$ with $X(h)=X$ satisfies $h\le2$ on $X$, and $h=2$ on every
vertex of $X$ that is nn-adjacent to a free vertex.
\item[(b)] Every $s_{2x+1}$ is free, and every region $\widetilde V_x$ has a crossing that starts at $s_{2x+1}$.
\item[(c)] In the lift, every nn-path between two distinct lifted copies of regions (of the same region or of different ones) meets the preimage of $C$. The
regions $\widetilde V_0,\dots,\widetilde V_{n-1}$ are distinct and none of them wraps around the cylinder. Every lifted copy is finite, contains exactly one lift of a
vertex $s_i$ with $i$ odd, and is mapped by the covering map bijectively onto its region; the map preserves rows and is an isomorphism for the nn-adjacency and for the $*$-adjacency.
\end{enumerate}
\steps{GB.S6.4, GB.S6.5, GB.S6.7, GB.S6.8}
\end{lemma}

The reason for (b) is that the high path from $s_{2x+1}$ has $h^*\ge k\ge4$, while $h^*\le2$ on $X$. Adding the corners of its diagonal steps, where
$h^*\ge k-1\ge3$, turns it into an nn-path which still avoids $X$. For (c), the low paths from the $s_{2i}$ cut the lift into
cells, and a $*$-path of free vertices cannot leave its cell. By (c) we may work with one lifted copy
$V$ of a region instead of the region, and we do so from now on. Regions do not even come close to each other:

\begin{lemma}[No contact]\label{geo:lem:nocontact}
Let $V\ne V'$ be lifted copies of regions. No vertex of $V\cup\partial V$ is nn-adjacent to a vertex of $V'\cup\partial V'$, and no vertex is nn-adjacent both to $V$ and to $V'$.
\steps{GB.S6.10}
\end{lemma}

\subsection{Proper domains}\label{geo:ssec:proper}

\begin{definition}[Domains of a band]\label{geo:def:domain}
Let $V$ be a lifted copy of a region (or the region itself) and $\mathcal B$ a band with rows $\mathrm{lo},\dots,\mathrm{hi}$. A \emph{domain} of $V\cap\mathcal B$ is an nn-component of the vertex set
$V\cap\mathcal B$. It is \emph{valid} if it meets both row $\mathrm{lo}$ and row $\mathrm{hi}$. We use ``valid'' in the same sense for every nn-component of $X^c\cap\mathcal B$, and for every nn-component of $X^c$ in a slice (which need not be a band): such a component is valid if it meets the first and the last row of the slice. \steps{GB.S6.9}
\end{definition}

A free nn-neighbour, inside $\mathcal B$, of a vertex of a domain belongs to the domain. So a domain is also a full nn-component of $X^c\cap\mathcal B$, and it is surrounded in $\mathcal B$ by vertices of $X$.
How do the domains of $V\cap\mathcal B$ and the components of the rest of $V$ fit together? The answer is the structural fact on which this section rests.

\begin{proposition}[The shape of a region]\label{geo:prop:shape}
Let $V$ be a lifted copy of a region.
\begin{enumerate}
\item[(i)] (No holes.) If $Z$ is a simple closed nn-polygon with vertices in $V$, every lattice vertex inside $Z$ is in $V$.
\item[(ii)] (The band forest.) For a band $\mathcal B$, take as nodes the nn-components of $V\cap\mathcal B$ (\emph{band nodes}) and of $V\setminus\mathcal B$ (\emph{off-band nodes}), and join two
nodes if some nn-edge joins them. Every off-band node lies entirely below or entirely above $\mathcal B$; every edge of this graph joins a band node and an off-band node; and the graph is a forest.
For each pair of adjacent nodes the nn-edges between them are vertical, cross the same horizontal line, and have consecutive abscissae.
\item[(iii)] $V$ meets row $0$ in one non-empty interval of consecutive vertices, and likewise row $M-1$.
\end{enumerate}
\steps{GB.S6.11, GB.S6.13, GB.S6.14}
\end{proposition}

The idea of (i) is that $X$ is attached to row $0$: a vertex of $X$ inside $Z$ would be joined inside $X$ to row $0$, hence would have to cross $Z$. For (ii), a cycle of nodes would give a simple closed
polygon in $V$. On each of the two boundary lines of the band the crossings of this polygon can be paired so that the segment between two partners is inside it; by (i)
all vertices next to this segment are in $V$, so partners join the \emph{same} two nodes, which is impossible in a cycle of distinct nodes.

By (iii) the vertices of $V$ on row $0$ lie in one node, the \emph{ground node}, and those on row $M-1$ in one node, the \emph{sky node}. A crossing of $V$ is a walk in the forest from
the ground node to the sky node. So both lie in one tree, and every crossing visits every node of the tree path that joins them. We call this path the \emph{trunk}. Band nodes and off-band nodes alternate along it. \steps{GB.S6.17}

\begin{definition}[Proper domains and their order]\label{def:proper}
Let $D$ be a domain of $V\cap\mathcal B$. Let $\mathrm{Ground}(D)$ and $\mathrm{Sky}(D)$ be the nn-components of $V\setminus D$ that contain the vertices of $V$ on row $0$ and on row $M-1$, respectively. $D$ is
\emph{separating} if $V\setminus D$ contains no crossing. $D$ is \emph{proper} if it is valid and separating, $\mathrm{Ground}(D)$ is nn-adjacent to $D$ only across edges between the rows
$\mathrm{lo}-1$ and $\mathrm{lo}$, and $\mathrm{Sky}(D)$ is nn-adjacent to $D$ only across edges between the rows $\mathrm{hi}$ and $\mathrm{hi}+1$. For $D\neq D'$ we say that $D$ is \emph{below} $D'$ if $D'$ does not meet $\mathrm{Ground}(D)$.
\steps{GB.S6.16}
\end{definition}

The two components are well defined by Proposition~\ref{geo:prop:shape}(iii), since $D$ misses the rows $0$ and $M-1$.

\begin{theorem}[Proper domains]\label{thm:proper}
Let $V$ be a lifted copy of a region and $\mathcal B$ a band with rows $\mathrm{lo},\dots,\mathrm{hi}$.
\begin{enumerate}
\item[(i)] A domain is separating if and only if it is a node of the trunk. It is proper if and only if it is a node of the trunk whose predecessor (towards the ground node) lies below $\mathcal B$ and whose successor lies above $\mathcal B$. The
band $\mathcal B$ has at least one proper domain.
\item[(ii)] For distinct separating domains, $D$ is below $D'$ if and only if $D$ precedes $D'$ on the trunk. So ``below'' is a strict total order on the separating domains, and there is a unique bottom-most proper domain.
\item[(iii)] Let $D$ be proper. Every nn-walk in $V$ from row $0$ to row $M-1$ contains a contiguous sub-walk inside $D$ from a vertex of row $\mathrm{lo}$ to a vertex of row $\mathrm{hi}$.
\item[(iv)] Let $D$ be proper, $X(h)=X$ and $\kappa\ge4$. Every $*$-path in $V$ from row $0$ to row $M-1$ on which $h\ge\kappa$ contains a $*$-path inside $D$ from a vertex of row $\mathrm{lo}$ to a vertex of row $\mathrm{hi}$ (on which $h\ge\kappa$).
\end{enumerate}
\steps{GB.S6.17, GB.S6.18, GB.S6.19, GB.S6.20, GB.S6.22}
\end{theorem}

Existence is seen as follows. The trunk starts below the band and ends above it. Let $\mathcal N$ be the last node of the trunk that lies below. Its successor $D$ is a domain, and the successor of $D$ is not below, hence above. So $D$ is proper.
For (iii), follow the walk until it first enters $\mathrm{Sky}(D)$, which it can do only from row $\mathrm{hi}$ of $D$, go back to the last earlier visit to row $\mathrm{lo}$ of $D$, and stop at the first visit to row $\mathrm{hi}$ of $D$ after it. If the walk left $D$ between these two visits, it would do so from row $\mathrm{lo}$ and
would have to come back through the same node, on row $\mathrm{lo}$, before it enters $\mathrm{Sky}(D)$; this contradicts the choice of the starting time. (After the first visit to row $\mathrm{hi}$ the walk may leave $D$ into a pocket above the band and return.) Part (iv) is the form that the circuit argument needs. It follows from (iii) by adding the corners of the diagonal steps,
which are free because $h\ge\kappa-1\ge3$ there, and removing them again at the end.

\begin{remark}[Why ``separating'' is not enough]\label{geo:rem:cap}
Suppose that a region enters a band from below, rises to its last row, turns back, leaves the band through its first row, enters it again and then crosses it. The trunk is then
\[
\text{ground}\;-\;D_1\;-\;\mathcal N\;-\;D_2\;-\;\text{sky},\qquad \mathcal N\text{ below the band}
\]
(Figure~\ref{fig:bandtree}). Both $D_1$ and $D_2$ are valid and separating, and $D_1$ is the lower one. But a crossing can go through $D_1$ without running from its first row to its last row:
$D_1$ is not proper, since its successor lies below. Such configurations do occur for sets $X$ satisfying \eqref{geo:eq:H} (verified by exact computation in examples with $k=4$ and $k=7$; see the supplement\annot{, step \st{GB.S6.40}}).
So in the constructions that follow ``bottom-most proper'' cannot be replaced by ``bottom-most separating''. \steps{GB.S6.40}
\end{remark}
\begin{figure}[ht]\centering
\includegraphics{fig_bandtree.pdf}
\caption{A region that turns back in a band (left) and the corresponding tree with its trunk (right).}\label{fig:bandtree}
\end{figure}

\subsection{The pieces chosen in a triple of slices}\label{geo:ssec:Q}

For the circuit argument we need in each region and each triple one piece of the middle slice in which the ridge is observed, and pieces of the outer slices in which fences are built that isolate it.
The pieces must be tied to each other: they are all taken inside one proper domain of the triple.

\begin{proposition}[The pieces $U^{x,y}$ and $Q^{x,y'}$]\label{prop:Qdomains}
Let $0\le x\le n-1$ and let $y$ be a ridge index.
\begin{enumerate}
\item[(i)] Let $U^{x,y}$ be the bottom-most proper domain of $\widetilde V_x\cap\mathrm{Triple}_y$. Then $\widetilde V_x\cap\mathrm{Slice}_y$ has a proper domain contained in $U^{x,y}$. We denote the bottom-most of these by $Q^{x,y}$.
\item[(ii)] For $y'\in\{y-1,y+1\}$ let $Q^{x,y'}$ be the union of the valid nn-components of $U^{x,y}\cap\mathrm{Slice}_{y'}$. Then $Q^{x,y'}$ is a non-empty finite union of valid domains of $\widetilde V_x\cap\mathrm{Slice}_{y'}$. Every
component of $Q^{x,y+1}$ meets the last row $T_y$ of the triple, and every component of $Q^{x,y-1}$ meets its first row $B_y$.
\end{enumerate}
By Lemma~\ref{lem:crossings}(c) all these sets are defined also in every lifted copy. \steps{GB.S6.27, GB.S6.28, GB.S6.29}
\end{proposition}

The point of (i) is that the slice and the triple have different forests. We apply the forest argument a second time, now to the set $U^{x,y}$, which has no holes either, and to the slice inside it. Every crossing enters
$U^{x,y}$ for the last time from the ground through one node of this second tree and then leaves it to the sky from one other node; excursions into dead ends return to the node they left. Hence every crossing walks along the path
between these two nodes, and the choice ``successor of the last node below'' gives a domain that is proper also in $\widetilde V_x$. This corresponds to the statement in \cite[Section~4.2]{DKMO} that the chosen traversing domain of the three slices contains a traversing domain of the middle one.

\subsection{Hulls and their disjointness}\label{geo:ssec:hulls}

A piece $Q$ may be ragged, with vertices of $X$ and even of other regions between its parts. To apply estimates for simple shapes we fill it from the two sides.

\begin{definition}[Hull, layers, low barrier, high passage]\label{def:hull}
Let $\mathcal S$ be a slice of the lift, with rows $\mathrm{lo},\dots,\mathrm{hi}$, and $Q\subset\mathcal S$ a finite non-empty set of free vertices; here $\partial Q$ is taken inside $\mathcal S$. Here and below, for sets in the lift, $X$ and $X^c$ stand for the preimage $\widehat X$ of $X$ and its complement. Let $\mathrm{Out}_L(Q)$ be the set of vertices of $\mathcal S$ that are joined by an nn-path in
$\mathcal S\setminus(Q\cup\partial Q)$ to the columns to the left of all of $Q\cup\partial Q$, let $\mathrm{Out}_R(Q)$ be the same with ``right'', and $\mathrm{Out}(Q):=\mathrm{Out}_L(Q)\cup\mathrm{Out}_R(Q)$. The \emph{hull} of $Q$ is
\[
\overline Q:=\mathcal S\setminus\mathrm{Out}(Q).
\]
$\mathrm{Bottom}(Q)$ and $\mathrm{Top}(Q)$ are the sets of vertices of $\overline Q$ on the rows $\mathrm{lo}$ and $\mathrm{hi}$. The \emph{left layer} $\Lambda_L(Q)$ consists of the vertices of $\overline Q$ that are nn-adjacent to $\mathrm{Out}_L(Q)$, the
\emph{right layer} $\Lambda_R(Q)$ of those nn-adjacent to $\mathrm{Out}_R(Q)$.

If every vertex of $\overline Q$ is labelled ``low'' or ``high'', a \emph{low barrier} is an nn-path of low vertices in $\overline Q$ from $\Lambda_L(Q)$ to $\Lambda_R(Q)$, and a \emph{high passage} is a $*$-path of high vertices in $\overline Q$ from
$\mathrm{Bottom}(Q)$ to $\mathrm{Top}(Q)$. \steps{GB.S6.24}
\end{definition}

The hull is finite and contains $Q\cup\partial Q$ (Figure~\ref{fig:hull}). In \cite{DKMO} its place is taken by the domain of the slice between the left and the right boundary curve of the piece.
\begin{figure}[ht]\centering
\includegraphics{fig_hull.pdf}
\caption{The hull of a piece $Q$ in a slice, with its layers, and the two alternatives: a low barrier or a high passage.}\label{fig:hull}
\end{figure}

\begin{lemma}[The layer of a hull]\label{geo:lem:layer}
Let $Q$ be as in Definition~\ref{def:hull}. Every vertex of $\overline Q$ that is nn-adjacent to $\mathrm{Out}(Q)$ lies in $\partial Q$. If $Q$ is a domain, or a union of domains of one lifted copy, of the slice, then $\partial Q\subset X$. In
particular $\Lambda_L(Q)\cup\Lambda_R(Q)\subset X$ in this case. \steps{GB.S6.25}
\end{lemma}

So the hulls of our pieces are bordered, inside the slice, by vertices of $X$, on which $h\le2$. The main fact about hulls is the following.

\begin{theorem}[Hulls of different regions are disjoint]\label{thm:hullsdisjoint}
Let $y$ be a ridge index, $y'\in\{y-1,y,y+1\}$, and let $Q$, $Q'$ be the pieces $Q^{x,y'}$, $Q^{x',y'}$ of two distinct lifted copies (of two regions $x\neq x'$, or of the same region). Then $\overline Q\cap\overline{Q'}=\emptyset$. In particular the sets
$\mathrm{Bottom}(Q)$ and $\mathrm{Bottom}(Q')$ are disjoint, and every hull is mapped injectively to the cylinder. \steps{GB.S6.31}
\end{theorem}

This is the vertex version of the disjointness shown in the proof of \cite[Lemma~4.3]{DKMO}. Since pieces of different regions do not touch, two hulls can intersect only if one piece has a vertex in the hull of the other, and this is what has to be excluded.
For the middle slice this is easy: a valid domain $K\neq Q$ contains a vertical crossing of the slice, $Q$ is connected and lies on one side of it, so $K$ can be reached from the other side without meeting $Q\cup\partial Q$, and $K$ is not in the hull. For
$y'=y\pm1$ the piece may have several components, and a valid domain of another region \emph{can} stand between two of them, inside the hull; this occurs in examples (see the supplement\annot{, step \st{GB.S6.40}}). What
saves the statement is that all components of $Q^{x,y+1}$ are connected to each other inside $U^{x,y}$, in rows not above $T_y$. (For the outer slices $y'=y\pm1$ the proof of~\cite[Lemma~4.3]{DKMO} also uses a path inside its larger domain $\bar U_{x,y}$, namely the bottom or the top of $\bar Q_{x,y'}$.) A component of $Q^{x',y+1}$ standing between two of them would be shut in from below by such a connection, while it belongs to $U^{x',y}$, which reaches down to row
$B_y$. This is why the pieces in the outer slices are taken inside $U^{x,y}$ and not simply inside the region. \steps{GB.S6.26, GB.S6.30, GB.S6.40}

\paragraph{An example.} Let $N=16$, $r=3$, $M=18$, $n=2$ and $y=2$. In the following picture of the lift the first column has abscissa $-2$, the vertices of $X$ are dots, those of $\widetilde V_0$ and $\widetilde V_1$ are marked $0$ and $1$, and $s_0,s_1,s_2,s_3$ have the abscissae $-2,0,6,12$.
\begin{center}\begin{minipage}{0.9\textwidth}\footnotesize
\begin{verbatim}
 17 . . 0 . . . . . . . . . . . 1 . .
 16 . . 0 . . . . . . . . . . . 1 . .
 15 . . 0 . . . 1 1 1 1 1 1 1 1 1 . .
 14 . . 0 . . . 1 . . . . . . . 1 . .
 13 . . 0 . . . 1 . . . . . . . 1 . .
 12 . . 0 . . . 1 . . . 0 . . . 1 . .
 11 . . 0 . . . 1 . . . 0 . . . 1 . .   last row T_y of the triple
 10 . . 0 . . . 1 . . . 0 . . . 1 . .
  9 . . 0 . . . 1 . . . 0 . . . 1 . .   first row of Slice_{y+1}
  8 . . 0 . . . . . . . 0 . . . 1 . .   last row of Slice_y
  7 . . 0 . . . . . . . 0 . . . 1 . .
  6 . . 0 . . . . . . . 0 . . . 1 . .   first row of Slice_y
  5 . . 0 0 0 0 0 0 0 0 0 . . . 1 . .   last row of Slice_{y-1}
  4 . . 0 . . . . . . . . . . . 1 . .
  3 . . 0 . . . . . . . . . . . 1 . .   first row B_y of the triple
  2 . . 0 . . . . . . . . . . . 1 . .
  1 . . 0 . . . . . . . . . . . 1 . .
  0 . . 0 . . . . . . . . . . . 1 . .
\end{verbatim}
\end{minipage}\end{center}
In the triple, $\widetilde V_0$ has one domain, so $U^{0,2}$ consists of the columns $0$ and $8$ in the rows $3$ to $11$ and of the row $5$ between them. In $\mathrm{Slice}_3$ it has two valid components, the columns $0$ and $8$, and $Q^{0,3}$ is their union. Its hull is the part of the slice in the columns $-1,\dots,9$. The region $\widetilde V_1$ has two domains in the triple: the column $12$, which is proper and is $U^{1,2}$, and the part of the column $4$ in the rows $9$ to $11$, which does not meet $B_2$. The latter is a valid domain of $\widetilde V_1$ in $\mathrm{Slice}_3$ and lies in the hull of $Q^{0,3}$. So a hull may contain a valid domain of another region. It does not contain the piece $Q^{1,3}$, which is the column $12$, with a hull in the columns $11,12,13$. Had we taken for $Q^{1,3}$ all valid domains of $\widetilde V_1$ in $\mathrm{Slice}_3$, its hull would have been the columns $3,\dots,13$, which meets the hull of $Q^{0,3}$.

The picture shows the geometry only; its corridors are too narrow for \eqref{geo:eq:H}. Replace every vertex $(x,y)$ by the block $(3x,3y)+\{0,1,2\}^2$, with the first coordinate modulo $48$, so that $N=48$, $M=54$ and $r=9$, and let $h(v)$ be $\min(4,2+d_1)$ if $v$ is free, with $d_1$ its distance to the set of dots, and $\max(0,3-d_2)$ if $v$ is a dot, with $d_2$ its distance to the free set. Let $s_i$ now be the vertex in the middle of the bottom edge of its block, so that $s_0,\dots,s_3$ lie on row $0$ and have the abscissae $-5,1,19,37$. Then $h$ is a height function in $A(S,2,4)$. The set $X(h)$ differs from the set of dots in six vertices at corners, and with $X:=X(h)$, which satisfies \eqref{geo:eq:H}, all statements about domains and hulls made above remain true, with the columns changed accordingly. This was checked by computer from the definitions.

\begin{lemma}[Hull rows are intervals]\label{lem:hullrows}
Let $Q$ be a non-empty finite union of valid domains of one region in a slice of the lift. Then $\mathrm{Bottom}(Q)$ and $\mathrm{Top}(Q)$ are sets of consecutive vertices of the first and of the last row of the slice. \steps{GB.S6.33}
\end{lemma}

\subsection{The hull dichotomy}\label{geo:ssec:dich}

In a rectangle, either a low nn-path joins the left side to the right side or a high $*$-path joins the bottom to the top, and not both. The last statement of this section says that hulls behave like rectangles, for every labelling.

\begin{lemma}[Hull dichotomy]\label{lem:hulldichotomy}
Let $\mathcal S$ be a slice of the lift and $Q$ a non-empty finite union of valid domains of one region in $\mathcal S$, and let every vertex of $\overline Q$ be labelled ``low'' or ``high'', in an arbitrary way. Then exactly one of the following holds: there is a low barrier in $\overline Q$, or there is a high passage in $\overline Q$.

Moreover:
\begin{enumerate}
\item[(i)] If the vertices of $\partial Q$ are low, a high passage has no vertex in $\partial Q$.
\item[(ii)] Suppose $X(h)=X$, $\kappa\ge4$ is an integer, and ``high'' means $h\ge\kappa$, ``low'' means $h\le\kappa-1$. Then the two common neighbours of every diagonal step of a high passage are free, lie in $\overline Q$, and have $h\ge\kappa-1$. So a high passage together with these corners contains an nn-path in $\overline Q\setminus X$ from
$\mathrm{Bottom}(Q)$ to $\mathrm{Top}(Q)$ on which $h\ge\kappa-1$.
\item[(iii)] In the situation of (ii), a high passage and its corners lie in one valid nn-component $K$ of $X^c\cap\mathcal S$, and $K\subset\overline Q$. If $Q$ is a single domain, then $K=Q$.
\end{enumerate}
\steps{GB.S6.37, GB.S6.38}
\end{lemma}

That both cannot hold is planarity: a low barrier, continued through $\mathrm{Out}_L(Q)$ and $\mathrm{Out}_R(Q)$, is an nn-path from the far left to the far right of the slice, and has to cross the high passage. For the converse, let the low vertices be flooded from the left; if no
low barrier exists, the flooded set does not reach the right side, and the vertices along its boundary form, by the parity argument of Lemma~\ref{lem:parity}, a $*$-path from the bottom to the top. One checks that all of them lie in the hull and are high.

The two parts of the circuit argument use the lemma differently. For the single domain $Q^{x,y}$, by (iii), a high passage in the hull is a high path in $Q^{x,y}$ itself, so the ridge event is \emph{equivalent} to the absence of a low barrier. For the unions $Q^{x,y\pm1}$ the hull may contain a valid domain of
another region, and we use only one implication: a low barrier excludes a high $*$-path from the first to the last row in any component of $Q^{x,y\pm1}$.
\steps{GB.S6.38, GB.S123.38, GB.S57.26, GB.S57.28}
\space%
\section{From the tilted free energy to circuits}\label{sec:circuits}

This section proves item (i) of Theorem~\ref{thm:B}: a small tilt deficit $\Delta_t$ (Definition~\ref{def:tilt}) forces circuits of
large height in annuli. The one idea is to read the cost of a tilt as a probability. If tilting the cylinder is cheap, then the
\emph{untilted} cylinder contains, with a probability that is not too small, a large number of vertical crossings that
alternate between height at most $0$ and height at least $k$. Such a configuration is a dense array of separate local events, each of
them a crossing of a piece of a slice of height $r$; so a single one of these events has a probability bounded below by a number
that depends only on $r^2\Delta_t$, and the Russo--Seymour--Welsh theory of Theorem~\ref{thm:rsw} turns it into a circuit.
The difficulty is that the local events are not independent, and that the pieces are random regions with a rough boundary; most of the
work is to separate them.

The strategy, the order of the steps and most of the estimates are those of Section~4 of~\cite{DKMO}, which treats the six-vertex
height function. Three things are different here. The first step of~\cite{DKMO} reverses loops of the six-vertex configuration and
rests on the ice rule, which the present model does not have; it is replaced by a folding of the heights
(Section~\ref{ci:ssec:fold}). The heights have no parity, so that a neighbour of a vertex of height $k$ may again have height
$k$; this makes one inequality of~\cite{DKMO} an equality (Lemma~\ref{ci:lem:switch}), and it changes the bookkeeping of the
units of height that are lost on the way (Lemma~\ref{ci:lem:threshold}). Finally, for the geometry of the pieces, described in~\cite[Section~4.2]{DKMO} for six-vertex heights on faces, we use the
statements of Section~\ref{sec:geo}, which are formulated for sets of vertices.

\subsection{The argument in outline}\label{ci:ssec:outline}

Fix a height $k$ and a scale $r$. We work on the cylinder $O_{N,M}$ of circumference $N$ and height $M$
(Definition~\ref{def:cyl}), of which $M$ and then $N$ will tend to infinity, and we write $\PP$ for its balanced measure
$\PP^{(0)}_{O_{N,M}}$, the measure on height functions of winding $0$, modulo constants. As in Section~\ref{sec:geo}, the boundary of a set $W$ of vertices, written $\partial W$ in Appendix~\ref{app:circuits}, is in this section the set of vertices \emph{outside} $W$ that are adjacent to $W$. The boundary rows of a strip, on the other hand, belong to the strip.

\emph{Forcing.} A height function of winding $2L$ with $L=\lceil\alpha N\rceil$ must climb by $2L$ around every row. Folding it, that is, reflecting
the heights at two levels at distance $L$, produces a height function of winding $0$ in which two vertical crossings with heights
that differ by $L$ are present. The fold preserves the weight, and it is at most $e^{o(NM)}$-to-one. So the presence of the two crossings
costs at most the tilt: its probability is at least $e^{-NM\Delta_t(\alpha)+o(NM)}$, where here and below $o(NM)$ refers to the limit $M\to\infty$ followed by $N\to\infty$. Between height $0$ and height $nk\le L$, with $nk$ close to $L$, one then
exchanges, by $n-1$ reflections, one large climb for $n$ moderate ones. The outcome is that $2n$ vertical crossings, alternately
of height at most $0$ and at least $k$, occur together with probability at least $e^{-NM\Delta_t(\alpha)+o(NM)}$ (Proposition~\ref{prop:chain}).

\emph{Localising.} The $n$ crossings of height at least $k$, which we call \emph{ridges}, run in $n$ disjoint regions of the cylinder, separated by
low heights. We cut the cylinder into horizontal slices of height $r$ and group the slices by three. In the middle
slice of each group, every ridge must cross a piece from bottom to top. In the slices just below and just above we look for \emph{fences}: paths
of height slightly less than $k$ that cut the ridge region from side to side. If the fences are present, then, given the heights that were revealed in finding them, the
ridge events in different pieces of the middle slices are independent. Fences are not free, since a ridge wants to pass where the fence should be. The
point is that, given what is known of the ridges in the middle slices, each fence still has probability at least an absolute constant
$c_0$. This is a statement that a high crossing between two short slits is never certain, which is Proposition~\ref{prop:slits}.

\emph{Counting.} There are at least $n(m-3)/6$ usable pieces, where $m=M/r$ is the number of slices; since $m\to\infty$ first, we write $nm/6$ in this outline. Given the ridges, all fences are present with probability at least $c_0^{nm}$; given
the fences, each usable piece is crossed with probability at most $2p$, where $p$ is the probability of a crossing at scale $r$ in a strip with zero data. So
\[
(2p)^{nm/6}\ \gtrsim\ c_0^{\,nm}\,e^{-NM\Delta_t(\alpha)},\qquad\text{that is,}\qquad 2p\ \gtrsim\ c_0^{6}\,
\exp\Bigl(-\frac{6NM}{nm}\,\Delta_t(\alpha)\Bigr).
\]
Here $\gtrsim$ means that factors $e^{o(nm)}$ in the first inequality, hence factors $e^{o(1)}$ in the second, are ignored, in the limit $M\to\infty$ followed by $N\to\infty$ at fixed $k$ and $r$; the precise statements are~\eqref{ci:eq:compare} and~\eqref{ci:eq:limit}. The parameters will be such that $NM/(nm)=\eta r^2$ with an absolute constant $\eta$: this is the area of the cylinder available to one
piece, and it is the origin of the factor $r^2$ in Theorem~\ref{thm:B}~(i). Table~\ref{ci:tab:stages} lists the stages.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.19\textwidth}p{0.50\textwidth}p{0.23\textwidth}@{}}
\toprule
stage & what it does & what it costs\\
\midrule
\raggedright the fold, Lemma~\ref{lem:fold} & a tilted configuration becomes a balanced one with two crossings whose heights differ by $L$ & a multiplicity $e^{o(NM)}$\\[2pt]
\raggedright the chain, Proposition~\ref{prop:chain} & two crossings are exchanged for $2n$ crossings, alternately $\le0$ and $\ge k$ & a factor $N2^N$\\[2pt]
\raggedright the low region, Lemma~\ref{lem:factor} & conditioning on the region $X$ of low heights leaves independent regions with data $2$ & nothing\\[2pt]
\raggedright tight hulls, Lemma~\ref{ci:lem:good} & at least half of the triples of pieces are narrow at bottom and top & a factor $2$ in the number of pieces\\[2pt]
\raggedright fences, Lemma~\ref{lem:fences} & given the ridges, all fences are present & $c_0^{nm}$\\[2pt]
\raggedright ridges, Lemma~\ref{lem:ridges} & given the fences and the heights revealed in finding them, the ridge events are independent and each has probability at most $2p_{k,r}$ & the factor $2$\\[2pt]
\raggedright conclusion, Section~\ref{sec:proofBi} & the inequalities are compared; Corollary~\ref{cor:rswform} makes a circuit & a power and constant factors\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Theorem~\ref{thm:B}~(i).}\label{ci:tab:stages}
\end{table}

\subsection{The fold}\label{ci:ssec:fold}

We begin with the step that is done differently from~\cite{DKMO}. There, a configuration with $2L$ surplus upward arrows is decomposed into oriented loops and
paths; two of the upward paths, at distance $L$ in their numbering, are selected, and the arrows on one of them and in the region between the
two are reversed. The result is again a six-vertex
configuration because reversing a loop or path respects the ice rule. In our model the level lines of $h$ carry no such
structure. We reverse the heights themselves. Reflecting a height function at a level is a known device: Cohen-Alloro and Peled~\cite[Section~2]{CAP20} treat such reflections in general and credit their use for random surfaces, in cluster algorithms, to Evertz et al.~\cite[Section~2]{EHMPS91}. There one level is used and the reflection is applied to chosen clusters. Here two levels are used at once and every height is moved according to its value alone, so that a tilted configuration becomes an untilted one; we have not found this form in the works that we read.

Let $\mathbb{L}=\Z\times\{0,\dots,M-1\}$ be the lift of the cylinder and $\theta$ the translation of $\mathbb{L}$ by $(N,0)$. A height
function of winding $2L$, $L\ge1$, is a $1$-Lipschitz function $h$ on $\mathbb{L}$ with $h\circ\theta=h+2L$. For
$a\in\{0,\dots,L-1\}$ consider the \emph{folding map}
\begin{equation}\label{ci:eq:fold}
f_a:\Z\to\Z,\qquad f_a(s):=a-\operatorname{dist}\bigl(s,\,a+2L\Z\bigr).
\end{equation}
This is a triangular wave of period $2L$ with values in $[a-L,a]$: it falls with slope $-1$ on $[a+2mL,\,a+(2m+1)L]$ and rises with
slope $+1$ on $[a+(2m+1)L,\,a+(2m+2)L]$, for every $m\in\Z$. For $L=2$ and $a=0$ the values at $s=0,1,\dots,6$ are $0,-1,-2,-1,0,-1,-2$. See Figure~\ref{fig:fold}.

\begin{figure}[ht]\centering
\includegraphics{fig_fold.pdf}
\caption{The fold. A height function of winding $2L$ (left) is reflected at two levels at distance $L$ and becomes periodic (right). Every step up or down remains a step, so the weight is unchanged; the heights $a$ and $a-L$ are attained on vertical $*$-crossings (not shown; the full and open dots mark where the row drawn attains them).}\label{fig:fold}
\end{figure}

Let $N\ge3$ and $M\ge2$ from here to the end of the section and in Appendix~\ref{app:circuits}. Two vertices of the cylinder are $*$-adjacent if they have $*$-adjacent lifts, and the plaquettes of the cylinder are the images of those of the lift; as $N\ge3$, a $*$-path of the cylinder has exactly one lift from each lift of its first vertex. A \emph{vertical $*$-crossing} of the cylinder, or of its lift, is a $*$-path from row $0$ to row $M-1$ without repeated vertices that never uses both diagonals of
one plaquette. Every $*$-path from row $0$ to row $M-1$ contains one with the same starting vertex, in the sense that all vertices of the crossing are vertices of the path: take a shortest $*$-path from this vertex to row $M-1$ through vertices of the given one; it repeats no vertex, and it visits at most two of the four corners of a plaquette, because these are pairwise $*$-adjacent. For an integer $\ell\ge1$ let $\mathcal{B}(\ell)$ be the event that a height function of winding $0$ has two vertical
$*$-crossings on which it is constant, with values that differ by $\ell$. \steps{GB.S57.1, GB.S57.3}

\begin{lemma}[The fold]\label{lem:fold}
Let $N\ge3$, $M\ge2$ and $L\ge1$.
\begin{enumerate}
\item[(a)] If $h$ has winding $2L$ and $0\le a<L$, then $f_a\circ h$ is a height function of winding $0$ with exactly the same non-flat edges as $h$, and it belongs to $\mathcal{B}(L)$.
\item[(b)] The number $a=a(h)$ can be chosen, for every class $h$ modulo constants, such that the map $h\mapsto f_{a(h)}\circ h$ on classes is at most
$2\cdot4^{2M}(2N)^{4NM/L}$-to-one.
\item[(c)] Let $t\in(0,2^{-1/2}]$ and $\alpha\in(0,1/2)$. Then
\[
\liminf_{N\to\infty}\liminf_{M\to\infty}\frac1{NM}\log\PP\bigl[\mathcal{B}(\lceil\alpha N\rceil)\bigr]\ \ge\ -\Delta_t(\alpha).
\]
\end{enumerate}
\steps{GB.S57.4, GB.S57.5, GB.S57.6, GB.S57.7}
\end{lemma}

Part (c) is the analogue for Lipschitz heights of \cite[Lemma~4.2]{DKMO}, and its deduction from a map with few preimages follows theirs; the map itself is different. The reason why the fold loses nothing in weight is that $|f_a(s+1)-f_a(s)|=1$ for all $s$: a step stays a step and a flat edge stays flat. The reason why it has
few preimages is that $h$ can be recovered from $f_a\circ h$ once one knows where the reflections took place, that is, across which edges $h$ passes a level $a$ or
$a+L$ modulo $2L$. For a good choice of $a$ there are few such edges.

\begin{proof}
(a) Since $f_a$ changes by exactly $1$ at every step, $|f_a(h(u))-f_a(h(v))|=|h(u)-h(v)|\in\{0,1\}$ on every edge $uv$. So $f_a\circ h$ is
$1$-Lipschitz with the same non-flat edges, and it is $\theta$-invariant because $f_a$ has period $2L$. For the crossings consider
the set $\{h\ge a+1\}$ in $\mathbb{L}$. In each of the finitely many rows $h\to\pm\infty$ at $\pm\infty$, so this set contains everything far to the right
and nothing far to the left. By Lemma~\ref{lem:parity} the vertices outside it that are adjacent to it contain a $*$-path from row $0$ to
row $M-1$. By the Lipschitz property $h=a$ on these vertices, and $f_a(a)=a$. In the same way there is a $*$-path from row $0$ to row $M-1$ on which $h=a+L$, and $f_a(a+L)=a-L$. Their projections to the cylinder contain vertical $*$-crossings (every $*$-path from row $0$ to row $M-1$ contains one), so $f_a\circ h\in\mathcal{B}(L)$.

(b) Fix the representative of the class with $h(0,0)=0$. For $j\in\Z/2L\Z$ let $l_j$ be the number of edges of the cylinder across which $h$ takes two
values $j',j'+1$ with $j'\equiv j$ modulo $2L$; this does not depend on the lift of the edge, and $\sum_jl_j$ is the number $N(h)$ of
non-flat edges, which is less than $2NM$. Let $a(h)$ be the smallest $a\in\{0,\dots,L-1\}$ that minimises $l_a+l_{a+L}$. As these $L$ sums add up to $N(h)$, the minimum is less than
$2NM/L$. Let $E_1$ and $E_2$ be the sets of edges counted by $l_a$ and $l_{a+L}$: these are the edges across which $h$ passes from a rising to a
falling piece of $f_a$, or from a falling to a rising one. Here a vertex whose height is $\equiv a$ modulo $L$, where two pieces meet, is counted with the piece below it: the vertices with $a+iL<h\le a+(i+1)L$ lie on piece number $i$, and $f_a$ falls on the pieces with even number and rises on those with odd number. Suppose that $f_a\circ h$, $E_1$, $E_2$ and one bit, the type of piece in which $h(0,0)$ lies, are known. Then the type at every other vertex is
known, by counting the edges of $E_1\cup E_2$ along a path. Across an edge whose ends have the same type, the increment of $h$ is plus or
minus that of $f_a\circ h$, according to the type; across an edge of $E_1\cup E_2$ the increment is $\pm1$, and the types of the ends
tell its sign. So $h$ is determined up to a constant. It remains to count the sets of at most $2NM/L$ edges; this is done in Lemma~\ref{ci:lem:count}, and gives the stated bound.

(c) Put $L=\lceil\alpha N\rceil$ and take $N$ so large that $2L<N$. By (a) the fold preserves the weight $t^{N(h)}$ and maps into $\mathcal{B}(L)$, so by (b)
\[
\PP[\mathcal{B}(L)]\ \ge\ \frac{1}{2\cdot4^{2M}(2N)^{4NM/L}}\cdot\frac{Z^{[2L]}_{N,M}}{Z^{[0]}_{N,M}} .
\]
Here $Z^{[w]}_{N,M}$ is the partition function of winding $w$, whose exponential growth rate in $M$ is $\log\Lambda_N(w)$ (Lemma~\ref{lem:perron}). Therefore
\[
\liminf_{M\to\infty}\frac1{NM}\log\PP[\mathcal{B}(L)]\ \ge\ \frac1N\bigl[\log\Lambda_N(2L)-\log\Lambda_N(0)\bigr]-\frac{4\log(2N)}{L}-\frac{4\log2}{N}.
\]
Since $L\ge\alpha N$, the last two terms vanish as $N\to\infty$, and the lower limit of the first is $-\Delta_t(\alpha)$ by Definition~\ref{def:tilt}.
\steps{GB.S57.4, GB.S57.5, GB.S57.6, GB.S57.7}
\end{proof}

\subsection{A chain of alternating crossings}\label{ci:ssec:chain}

The fold gives two crossings whose heights differ by $L$, a number of order $N$. We need many crossings whose heights differ by $k$. To speak of
their order we attach to a vertical crossing $\sigma$ of the lift the bi-infinite curve obtained by adding to its polygonal arc a downward ray at its first and an upward ray at
its last vertex. By Theorem~\ref{thm:jordan} its complement has two components, $\mathrm{Left}(\sigma)$ and $\mathrm{Right}(\sigma)$. We write $\sigma<\sigma'$ if the two curves are disjoint and $\sigma$ lies in $\mathrm{Left}(\sigma')$, and $\sigma\le\sigma'$ if $\sigma<\sigma'$ or $\sigma=\sigma'$. The elementary properties of this order are collected in
Lemma~\ref{ci:lem:curves}; in particular two $*$-crossings with heights at most $a$ and at least $b$, $b-a\ge2$, never cross. \steps{GB.S57.1, GB.S57.2}

\begin{definition}[Alternating crossings]\label{def:ridgeevents}
Let $n,k\ge1$ be integers ($k$ is an integer throughout this section), and put $c_i:=0$ for even $i$ and $c_i:=k$ for odd $i$.

(1) Let $S=\{s_0,\dots,s_{2n-1}\}$ be a set of $2n$ vertices of row $0$ of the cylinder, listed in cyclic order. With $h$ normalised by $h(s_0)=0$, the event
$A(S,n,k)$ is that for each $0\le i<2n$ there is a vertical $*$-crossing starting at $s_i$ on which $h\le0$ if $i$ is even and $h\ge k$ if $i$ is odd.

(2) Let $\rho=(0,0)$ and normalise $h(\rho)=0$. For $0\le j\le n-1$ put $J_j:=[(n-j)k,\infty)$ if $j$ is even and $J_j:=(-\infty,-(n-j-1)k]$ if $j$ is odd. The event
$A_j(n,k)$ is that there are vertical $*$-crossings of the lift
\[
\gamma_{-j}<\dots<\gamma_{-1}<\gamma_0<\gamma_1<\dots<\gamma_j<\gamma'<\theta\gamma_{-j},
\]
with $\gamma_0$ starting at $\rho$, with $h=c_i$ on $\gamma_i$, and with $h\in J_j$ on $\gamma'$.
\steps{GB.S57.8}
\end{definition}

So $A_0(n,k)$ asks for one crossing of height $0$ and one of height at least $nk$, while $A_{n-1}(n,k)$ asks for a full circle of
$2n$ crossings which alternate as in $A(S,n,k)$. The passage from one to the other is made in $n-1$ steps, each of which moves the last
crossing $\gamma'$ closer in height and adds two crossings to the chain.

\begin{proposition}[The chain of crossings]\label{prop:chain}
Let $t\in(0,2^{-1/2}]$, $\alpha\in(0,1/2)$, $k\ge2$ an integer and $n:=\lfloor\lceil\alpha N\rceil/k\rfloor$. Then
\[
\liminf_{N\to\infty}\liminf_{M\to\infty}\frac1{NM}\log\max_S\PP[A(S,n,k)]\ \ge\ -\Delta_t(\alpha),
\]
where the maximum is over the sets $S$ of $2n$ vertices of row $0$ and the choice of $s_0$ in $S$. The same bound holds along every subsequence of $N$, with $M\to\infty$ along any subsequence.
\steps{GB.S57.16}
\end{proposition}

This is the analogue of \cite[Proposition~4.1]{DKMO}, and the plan of proof is theirs. The heart is the following identity, which in~\cite[(4.1)]{DKMO} is an inequality: there, parity forces
the data on the explored crossing to take the two values $k-1,k$, and a comparison of boundary conditions is needed; here the data are constant.

\begin{lemma}[The switch]\label{ci:lem:switch}
For $k\ge2$ and $0\le j\le n-2$ we have $\PP[A_j(n,k)]=\PP[A_{j+1}(n,k)]$.
\steps{GB.S57.14}
\end{lemma}

The idea is a reflection, as in the reflection principle for random walks. Explore the configuration from the root to the right and to the left until crossings
number $j+1$ and $-(j+1)$ of the chain have been found, and stop there. On the unexplored region $Y$ in between, the law of $h$ is that of a Lipschitz function with constant data
$c_{j+1}$, hence invariant under $h\mapsto2c_{j+1}-h$. This reflection exchanges the two possible requirements on $\gamma'$: for even $j$ it maps $h\ge(n-j)k$ to $h\le2k-(n-j)k=-(n-j-2)k$, which is the requirement of
$A_{j+1}$. What must be proved is that such an exploration exists and that both events can be read off from $Y$.

\begin{lemma}[The unexplored region]\label{ci:lem:explored}
Let $k\ge2$ and $0\le j\le n-2$. There are an event $\mathcal{C}_j$ and, on $\mathcal{C}_j$, a finite set $Y=Y(h)$ of vertices of $\mathbb{L}$ which projects injectively to the
cylinder and does not contain a lift of $\rho$, such that the following holds. %
\begin{enumerate}
\item[(a)] On $\mathcal{C}_j$ every vertex of the cylinder that lies outside the projection of $Y$ and is adjacent to it has height $c_{j+1}$.
\item[(b)] If $h\in\mathcal{C}_j$ and $h^*$ is a height function of winding $0$ that equals $h$ off the projection of $Y(h)$, then $h^*\in\mathcal{C}_j$ and $Y(h^*)=Y(h)$.
\item[(c)] $A_j(n,k)$ holds if and only if $\mathcal{C}_j$ holds and $Y$ contains a vertical $*$-crossing with heights in $J_j$; and $A_{j+1}(n,k)$ holds if
and only if $\mathcal{C}_j$ holds and $Y$ contains a vertical $*$-crossing with heights in $J_{j+1}$.
\end{enumerate}
\steps{GB.S57.11, GB.S57.12, GB.S57.13}
\end{lemma}

The set $Y$ is constructed in Appendix~\ref{ci:app:chain}. In place of the ``left-most crossing'' of~\cite{DKMO} we explore clusters: first the cluster $W_0$ of $\{h\le k-1\}$ that contains the root; the vertices just to
the right of it have height exactly $k$ and contain a crossing $g_1$; then the cluster $W_1$ of $\{h\ge1\}$ that contains $g_1$; the
vertices just to the right of it have height exactly $0$; and so on, $j+1$ times to the right and $j+1$ times to the left. What is left between the last two fronts is $Y$ (Figure~\ref{fig:chain}).

\begin{figure}[ht]\centering
\includegraphics{fig_chain.pdf}
\caption{The exploration for $j=1$. All data on the boundary of $Y$ are equal to $c_2=0$, so that the law on $Y$ is invariant under reflection at height $0$, which exchanges the events $A_1$ and $A_2$.}\label{fig:chain}
\end{figure}

\begin{proof}[Proof of Lemma~\ref{ci:lem:switch}]
Partition $\mathcal{C}_j$ according to the set $Y$ and the heights $\xi$ off $Y$. By (b) of Lemma~\ref{ci:lem:explored}, an atom of this partition consists of all height functions of winding $0$
that agree with $\xi$ off $Y$. So by (a) and the Markov property (Proposition~\ref{prop:markov}) the conditional law of $h$ on $Y$ is the Lipschitz law on $Y$ with constant data
$c_{j+1}$, which is invariant under $h\mapsto2c_{j+1}-h$. This map exchanges $J_j$ and $J_{j+1}$: for even $j$ this was seen above, and for odd $j$ one has
$c_{j+1}=0$ and $h\le-(n-j-1)k$ if and only if $-h\ge(n-(j+1))k$. By (c), $A_j$ and $A_{j+1}$ therefore have the same conditional probability on every atom, and both are contained in $\mathcal{C}_j$.

The same argument can be read as an involution on the height functions of winding $0$ on the cylinder. For $h\in\mathcal{C}_j$, in the representative with $h(\rho)=0$, let $\Phi(h)$ equal $2c_{j+1}-h$ on the projection of $Y(h)$ and $h$ elsewhere. By (a) every edge that joins the projection of $Y(h)$ to its complement has the height $c_{j+1}$, a fixed point of the reflection, at its outer end; so $\Phi(h)$ is a height function of winding $0$ with the same non-flat edges as $h$, hence with the same weight, and it still vanishes at $\rho$, because $Y(h)$ contains no lift of $\rho$. By (b), $\Phi(h)\in\mathcal{C}_j$ and $Y(\Phi(h))=Y(h)$; so $\Phi\circ\Phi$ is the identity of $\mathcal{C}_j$. By (c), $\Phi$ exchanges $A_j$ and $A_{j+1}$.
\steps{GB.S57.14}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:chain}]
Put $L=\lceil\alpha N\rceil$, so that $nk\le L$, and let $N$ be so large that $n\ge1$ and $nk\ge2$. Three elementary facts are proved in Lemma~\ref{ci:lem:firstlast}. First,
$\mathcal{B}(L)\subset\mathcal{B}(nk)$, by an intermediate value argument. Second, $\frac1N\PP[\mathcal{B}(nk)]\le\PP[A_0(n,k)]$: one of the $N$ vertices of row $0$ is the start of the lower crossing,
and the measure is invariant under rotation. Third, $A_{n-1}(n,k)$ is contained in the union of the events $A(S,n,k)$ over at most $2^N$ sets $S$ with $s_0=\rho$. Together with $n-1$ applications of the switch,
\[
\tfrac1N\PP[\mathcal{B}(L)]\le\PP[A_0(n,k)]=\PP[A_{n-1}(n,k)]\le2^N\max_S\PP[A(S,n,k)].
\]
The factor $N2^N$ disappears after taking $\frac1{NM}\log$ and $M\to\infty$, and Lemma~\ref{lem:fold}~(c) gives the claim. A lower limit along a subsequence is at least the full one.
\steps{GB.S57.15, GB.S57.16}
\end{proof}

\subsection{Parameters, and the region of low heights}\label{ci:ssec:low}

From now on the parameters are tied together. Recall the constant $c'$ of Definition~\ref{def:rswconst}, $c'=0.00204086\ldots$: by Proposition~\ref{prop:slits}, a crossing between two slits of relative width at most $1/51$ with
heights at least about $(1-c')K$ has probability at most $1-c'$ even if the data on the slits rise as high as $K$. We use half of this gap for the height of the fences.

\begin{definition}[Parameters]\label{def:params}
Put $c_0:=c'/2$. Let $\delta\in(0,1/51]$ be a rational number for which Proposition~\ref{prop:slits}, with slits of width at most $\delta$ times the height of the strip, and Corollary~\ref{cor:rswform} hold, and let $\eta:=\delta/12$. Let $k\ge1961$ and $r>2k/\eta$ be integers, and put
\[
\tau:=\lfloor(1-c_0)k\rfloor,\qquad\alpha:=\frac{k}{\eta r},\qquad N:=n\eta r,\qquad M:=mr,
\]
where $n\ge1$ is an integer such that $N$ is an integer, and $m\ge6$ is a multiple of $3$. The slices of the cylinder are $\mathrm{Slice}_j$, the rows $jr,\dots,(j+1)r-1$, for $0\le j<m$; the \emph{ridge indices} are $y=2,5,\dots,m-4$; and
$\mathrm{Triple}_y$ is the union of $\mathrm{Slice}_{y-1}$, $\mathrm{Slice}_y$ and $\mathrm{Slice}_{y+1}$ (Definition~\ref{def:regions}).
\steps{GB.S57.17}
\end{definition}

These choices have the following consequences, all immediate: $\alpha\in(0,1/2)$; $\alpha N=kn$, so that the $n$ of Proposition~\ref{prop:chain} is the present $n$; $N/(2n)>k$; $r\ge3$; $3\le\tau<k$; there are $m/3-1$ ridge indices; and
\begin{equation}\label{ci:eq:area}
\delta r=\frac{12N}{n},\qquad\frac{NM}{nm}=\eta r^2 .
\end{equation}
The first relation will make most pieces narrow, and the second produces the exponent. The limits $M\to\infty$ and then $N\to\infty$ are taken along these values. \steps{GB.S57.17, GB.S57.45}

Let $S=\{s_0,\dots,s_{2n-1}\}$ maximise $\PP[A(S,n,k)]$. Recall from Definition~\ref{def:regions} that, for a height function $h$ with $h(s_0)=0$, $C(h)$ is the union of the
clusters of $\{h\le1\}$ that contain one of the vertices $s_0,s_2,\dots,s_{2n-2}$, and $X(h)$ is $C(h)$ together with all vertices adjacent to it. On $A(S,n,k)$ the set $X(h)$ contains $n$
crossings of the cylinder, and the ridges, whose height is at least $k$, run in the complement. We condition on the set $X$. For a set $X$ write $\mathcal{G}_X:=\{h:X(h)=X\}$. Since $\PP[A(S,n,k)]$ is an average of
its conditional probabilities given the $\mathcal{G}_X$, there is a set $X$ with $\PP[\mathcal{G}_X]>0$ and
\begin{equation}\label{ci:eq:X}
\PP[A(S,n,k)\mid\mathcal{G}_X]\ \ge\ \PP[A(S,n,k)]\ >\ 0 .
\end{equation}
We fix such an $X$ for the rest of the section. This is the condition \eqref{geo:eq:H} under which the regions were studied in Section~\ref{sec:geo}. The vertices outside $X$ are called \emph{free}. All $s_{2i}$ lie in $X$ and all $s_{2x+1}$ are free. The positivity in~\eqref{ci:eq:X}, for the maximising $S$, is seen from an explicit height function (Lemma~\ref{ci:lem:X}).
\steps{GB.S57.18}

\begin{lemma}[Factorisation outside the low region]\label{lem:factor}
\begin{enumerate}
\item[(a)] For every $h\in\mathcal{G}_X$ we have $h\le2$ on $X$, and $h=2$ on every vertex of $X$ that is adjacent to a free vertex.
\item[(b)] Whether $h\in\mathcal{G}_X$ depends only on the restriction of $h$ to $X$.
\item[(c)] Given $\mathcal{G}_X$, and also given $\mathcal{G}_X$ and the values of $h$ on $X$, the law of $h$ on the free vertices is the Lipschitz law with data $2$ on the vertices of $X$ adjacent to them. It is a product over the connected components of $X^c$.
\item[(d)] Let $E\supset X$ be a set such that the event that $E$ is revealed, with heights $e$, depends only on $h$ on $E$. Then, given $\mathcal{G}_X$ and this event, the law of $h$ off $E$ is the Lipschitz law with data $2$ on $X$ and $e$ on $E\setminus X$, and it is a product over the components of the complement of $E$.
\end{enumerate}
\steps{GB.S57.19}
\end{lemma}

One might expect $X$ to determine the cluster set $C(h)$, so that one could condition on $h\le1$ on $C$ and $h=2$ on its boundary. This is not so: different sets $C(h)$ can lead to the same $X$. %
The lemma holds nevertheless, because only the heights next to free vertices matter.

\begin{proof}
A vertex adjacent to $C(h)$ but not in it has height at least $2$, and at most $1+1$; so it has height exactly $2$. This gives $h\le2$ on $X$. All
neighbours of a vertex of $C(h)$ are in $X$; so a vertex of $X$ with a free neighbour is not in $C(h)$ and has height $2$. This is (a). For (b), let $h\in\mathcal{G}_X$ and $h^*=h$ on $X$. All seeds $s_{2i}$ and all vertices of $C(h)$ and of its boundary lie in $X$, so the exploration of the clusters gives the same result for $h^*$. For (c), by (b) every height
function that equals $h$ on $X$ is in $\mathcal{G}_X$, so given $h$ on $X$ the weight is a constant times the product over the edges with a free end, and their ends in $X$ have height $2$ by (a). The result does not depend on $h$ on $X$. No edge joins two components of $X^c$. The same argument with $E$ in place of $X$ gives (d).
\steps{GB.S57.18, GB.S57.19}
\end{proof}

\subsection{The pieces, and why most of them are narrow}\label{ci:ssec:cells}

The region $\widetilde V_x$, $0\le x<n$, is the $*$-connected component of $X^c$ that contains $s_{2x+1}$. By Lemma~\ref{lem:crossings} these are $n$ different regions, none wraps around the cylinder, and each is crossed from bottom to top. Inside $\widetilde V_x$ and for a ridge index
$y$ we use the following sets, which depend only on $X$ (Definition~\ref{def:proper}, Proposition~\ref{prop:Qdomains}, Figure~\ref{fig:cells}).
\begin{itemize}
\item $U^{x,y}$ is the bottom-most proper domain of $\widetilde V_x\cap\mathrm{Triple}_y$: a connected piece that touches the lowest and the highest row of the triple and which every crossing of the region has to pass.
\item $Q^{x,y}$, the \emph{ridge piece}, is the bottom-most proper domain of $\widetilde V_x\cap\mathrm{Slice}_y$ contained in $U^{x,y}$.
\item $Q^{x,y-1}$ and $Q^{x,y+1}$, the \emph{fence pieces}, are the unions of the valid domains of $U^{x,y}$ in the slices below and above, that is, of the components of $U^{x,y}\cap\mathrm{Slice}_{y\pm1}$ that touch both the lowest and the highest row of their slice.
\end{itemize}
These sets exist and are not empty (Lemma~\ref{ci:lem:cells}). A piece may have a very irregular boundary, and a fence piece may have several components; to have a shape that can be compared with a strip we fill it. The hull $\overline Q$ of a piece $Q$ (Definition~\ref{def:hull}) is, in the lift, the slice minus everything that
can be reached from far left or far right without touching $Q$ or its boundary; its lowest and highest rows, $\mathrm{Bottom}(Q)$ and $\mathrm{Top}(Q)$, are intervals (Lemma~\ref{lem:hullrows}).

\begin{figure}[ht]\centering
\includegraphics{fig_cells.pdf}
\caption{One region over one triple of slices, with its ridge piece and its fence pieces. If both fences are present, the ridge event in the ridge piece is decided in a domain with data at most $\tau$ that is contained in the triple. Schematic, not to scale.}\label{fig:cells}
\end{figure}

\begin{definition}[Tight pieces and good pairs]\label{ci:def:good}
A piece $Q\in\{Q^{x,y-1},Q^{x,y},Q^{x,y+1}\}$ is \emph{tight} if $\mathrm{Bottom}(Q)$ and $\mathrm{Top}(Q)$ have at most $\lfloor\delta r\rfloor$ vertices each. The pair $(x,y)$, $y$ a ridge index, is \emph{good} if its three pieces are tight.
\steps{GB.S57.22}
\end{definition}

\begin{lemma}[Half of the pairs are good]\label{ci:lem:good}
For each ridge index $y$ at least $n/2$ of the pairs $(x,y)$ are good. In total there are at least $n(m-3)/6$ good pairs.
\steps{GB.S57.23}
\end{lemma}

This is the analogue of \cite[Lemma~4.3]{DKMO}, with the same counting; the geometric input, that the hulls of different regions are disjoint, is Theorem~\ref{thm:hullsdisjoint}.

\begin{proof}
Fix $y'\in\{y-1,y,y+1\}$. The hulls of $Q^{0,y'},\dots,Q^{n-1,y'}$ project injectively to disjoint subsets of the cylinder. So their lowest rows are disjoint subsets of a row of $N$ vertices, and at most $n/12$ of them have more than $12N/n=\delta r$ vertices. The same holds for the highest rows. So at most $n/6$ of these pieces are not tight, and for the three values of $y'$ together at most $n/2$ pairs fail to be good. There are $m/3-1$ ridge indices, and $\frac n2(\frac m3-1)=\frac{n(m-3)}6$.
\steps{GB.S57.23}
\end{proof}

We can now define the two families of events. Let $\mathcal{R}^{x,y}$ be the event that the ridge piece $Q^{x,y}$ contains a $*$-path with heights at least $k$ from the lowest to the highest row of $\mathrm{Slice}_y$, and
\[
\mathcal{R}:=\bigcap_{x}\bigcap_{y}\mathcal{R}^{x,y}\qquad\text{(all $x$ and all ridge indices $y$)},
\]
the \emph{ridge event}. For a fence piece $Q$ of a good pair let $\mathcal{F}^{Q}$ be the event that no component of $Q$ contains a $*$-path with heights at least $\tau+1$ from the lowest to the highest row of its slice; the \emph{fence event} $\mathcal{F}$ is the intersection of the
$\mathcal{F}^Q$ over both fence pieces of all good pairs. \steps{GB.S57.24}

\begin{lemma}[A chain contains all ridges]\label{ci:lem:ridgesforced}
$A(S,n,k)\cap\mathcal{G}_X\subset\mathcal{R}$. Hence $\PP[\mathcal{R}\mid\mathcal{G}_X]\ge\PP[A(S,n,k)]>0$.
\steps{GB.S57.25}
\end{lemma}
\begin{proof}
On $\mathcal{G}_X$ we have $h\le2$ on $X$, so the crossing with $h\ge k$ that starts at $s_{2x+1}$ stays in $\widetilde V_x$. The piece $Q^{x,y}$ is a proper domain, and by Theorem~\ref{thm:proper} every $*$-crossing of the region with heights at least $4$ contains a piece, with the same heights, that crosses a given proper domain from its lowest to its highest row. The second claim is~\eqref{ci:eq:X}.
This corresponds to \cite[(4.4)]{DKMO}.
\steps{GB.S57.25}
\end{proof}

\subsection{Fences are never too expensive}\label{ci:ssec:fences}

\begin{lemma}[Fences given ridges]\label{lem:fences}
$\PP[\mathcal{F}\mid\mathcal{R}\cap\mathcal{G}_X]\ \ge\ c_0^{\,nm}$.
\steps{GB.S57.36}
\end{lemma}

This is the analogue of \cite[Lemma~4.4]{DKMO}, and the proof follows the plan of theirs. In the present setting the pieces are those of Section~\ref{sec:geo}, the heights are counted for Lipschitz heights, and the pushing step for low heights (Lemma~\ref{ci:lem:pushlow}) is not deduced from our pushing statements, which are formulated for connected sets, but written out directly, since the traces of the paths need not be connected. The danger is that conditioning on the
ridges pushes the heights up everywhere, so that a fence, which needs low heights, might become very unlikely. This is overcome in two moves. First, the ridges are revealed in the most economical way: one explores in each ridge piece from the left side until it is
clear whether a ridge passes, and this never shows a height above $k$. Second, with all revealed heights at most $k$ and both ends of a fence piece short, the probability of a fence is at least that of the absence of a high crossing between two short slits
in a strip, with data as high as $k$ on the slits and low data elsewhere. By Proposition~\ref{prop:slits} this probability is at least $c'$.

\emph{Revealing the ridges.} In the hull of every ridge piece, explore the clusters of $\{h\le k-1\}$ that touch the left layer (the vertices of the hull next to the outside on the left, which are in $X$ by Lemma~\ref{geo:lem:layer} and so have low height), together with the vertices next to these clusters; the added vertices have height
exactly $k$. By the hull dichotomy (Lemma~\ref{lem:hulldichotomy}), either the low clusters reach the right layer, and there is no ridge in this piece, or there is a ridge. So the explored set, $\mathrm{Exp}$, decides $\mathcal{R}$, shows only heights at most $k$, and stays in the slices of the
ridge indices, away from the fence pieces (Lemma~\ref{ci:lem:exp}).

\emph{One fence at a time.} For a fence piece $Q$ of a good pair let $\mathcal{D}^Q$ be the event that the hull of $Q$ contains a nearest-neighbour path with $h\le\tau$ from its left to its right layer. In the terms of Lemma~\ref{lem:hulldichotomy} this is a low barrier. It excludes a
$*$-crossing with $h\ge\tau+1$ from bottom to top, so $\mathcal{D}^Q\subset\mathcal{F}^Q$ on $\mathcal{G}_X$. The main estimate is the following.

\begin{lemma}[One fence]\label{ci:lem:onefence}
For every fence piece $Q$ of a good pair and every value $e$ of $\mathrm{Exp}$ of positive probability, $\PP[\mathcal{D}^Q\mid\mathcal{G}_X,\mathrm{Exp}=e]\ge c'>c_0$.
\steps{GB.S57.35}
\end{lemma}

This is proved in Appendix~\ref{ci:app:fences} by the chain of inequalities
\begin{equation}\label{ci:eq:fencechain}
\PP[\mathcal{D}^Q\mid\mathcal{G}_X,\mathrm{Exp}=e]\ \ge\ \PP^{\xi}_{Q^\circ}[\mathcal{D}^Q]\ \ge\ 1-\PP^{\xi}_{Q^\circ}[\mathcal{H}^Q]\ \ge\ 1-\PP^{\hat\xi}_{\mathrm{Strip}}[\mathcal{H}^Q]\ \ge\ c' .
\end{equation}
Here $Q^\circ$ is the free part of the hull, and $\PP^\xi_{Q^\circ}$ is the Lipschitz law on $Q^\circ$ with data $\xi$ on its boundary $\partial Q^\circ$ (vertices outside $Q^\circ$). In the first step the revealed heights elsewhere are replaced by data $\xi$ on the boundary of $Q^\circ$: these are $2$ on $X$, and next to the short bottom and top they rise with slope $1$ up to at most $k$. This is a boundary pushing for $k-h$ in the spirit of Proposition~\ref{prop:push}, and it is one of the places where
$t\le2^{-1/2}$ is needed. In the second step the dichotomy is applied again: if $\mathcal{D}^Q$ fails, there is a high crossing from $\mathrm{Bottom}(Q)$ to $\mathrm{Top}(Q)$, and $\mathcal{H}^Q$ is the event that there is a nearest-neighbour path in $Q^\circ$ from $\mathrm{Bottom}(Q)$ to $\mathrm{Top}(Q)$ with $h\ge\tau-1$ on it and at the two vertices directly below its first and directly above its last vertex. In the third step $Q^\circ$ is replaced by the full strip of height $r+1$, with data $\hat\xi$ that are $2$ off two slits of at most $\lfloor\delta r\rfloor$ vertices and rise up to at most $k$ on the slits (Proposition~\ref{prop:push}). The last step is Proposition~\ref{prop:slits}.

\emph{The budget of heights.} In the strip, after lowering all heights by $1$, the slits carry data at most $k-1$, and the high path has heights at least $\tau-2$. Proposition~\ref{prop:slits} applies if
\begin{equation}\label{ci:eq:threshold}
\lfloor(1-c_0)k\rfloor-2\ \ge\ \lceil(1-c')(k-1)\rceil ,
\end{equation}
and this holds for all $k\ge1961$ (Lemma~\ref{ci:lem:threshold}). This is why $c_0$ is chosen smaller than $c'$ and why $k$ has to be large: the difference $(c'-c_0)k$ pays for the units lost on the way.

\begin{proof}[Proof of Lemma~\ref{lem:fences}]
Since $\mathrm{Exp}$ decides $\mathcal{R}$, the probability in question is an average of $\PP[\mathcal{F}\mid\mathcal{G}_X,\mathrm{Exp}=e]$ over values $e$ on which $\mathcal{R}$ holds. For such an $e$, the event $\mathcal{F}$ contains the intersection of the
events $\mathcal{D}^Q$ over the at most $2n(\frac m3-1)\le nm$ fence pieces of good pairs. These events are decreasing, and the conditional law is a Lipschitz law with given data (Lemma~\ref{lem:factor}~(d)), so by positive association (Proposition~\ref{prop:fkg}) the probability of the
intersection is at least the product of the probabilities. By Lemma~\ref{ci:lem:onefence} each factor is at least $c_0$, and $c_0<1$. So $\PP[\mathcal{F}\mid\mathcal{G}_X,\mathrm{Exp}=e]\ge c_0^{nm}$ for each such $e$.
\steps{GB.S57.25, GB.S57.26, GB.S57.27, GB.S57.28, GB.S57.35, GB.S57.36}
\end{proof}

\subsection{Between fences the ridges are independent}\label{ci:ssec:ridges}

Let $p_{k,r}$ be the probability, in the strip $\Z\times[-r,2r]$ with data $0$ on its two boundary rows (Proposition~\ref{prop:strip}), that the interval $[0,\lfloor\delta r\rfloor]\times\{0\}$ is connected to the row $\Z\times\{r\}$ by a nearest-neighbour path with $h\ge c_0k-2$ inside $\Z\times[0,r]$. It does not depend on $N$, $M$ or $X$. \steps{GB.S57.42}

\begin{lemma}[Ridges given fences]\label{lem:ridges}
$\PP[\mathcal{R}\mid\mathcal{F}\cap\mathcal{G}_X]\ \le\ (2p_{k,r})^{n(m-3)/6}$.
\steps{GB.S57.43}
\end{lemma}

This is the analogue of \cite[Lemma~4.5]{DKMO}, and the proof follows theirs. On a ridge the height is at least $k$; between two fences the data around the domain that contains the ridge piece are at most $\tau\le(1-c_0)k$, so inside this domain, whose height is less than $3r$, the heights have to rise by at least about $c_0k$ above the data, along a path that starts in a short interval. This is an event of the kind that
$p_{k,r}$ measures, and the domains between the fences are disjoint.

\begin{proof}
We have $\PP[\mathcal{F}\mid\mathcal{G}_X]\ge\PP[\mathcal{F}\mid\mathcal{R}\cap\mathcal{G}_X]\,\PP[\mathcal{R}\mid\mathcal{G}_X]>0$ by Lemmas~\ref{lem:fences} and~\ref{ci:lem:ridgesforced}. \emph{Revealing the fences.} In each component of an upper fence piece $Q^{x,y+1}$ explore, from the highest row of the triple downwards, the $*$-clusters of $\{h\ge\tau+1\}$ and the vertices around them; in a lower
fence piece do the same from the lowest row upwards. The event $\mathcal{F}$ says that none of these explorations crosses its slice, so it is decided by what is revealed. Let $D^{x,y}$ be the component containing the ridge piece $Q^{x,y}$ of what is left of $U^{x,y}$ after removal of the
explored sets. On $\mathcal{F}$ the vertices around $D^{x,y}$ are of three kinds: vertices of $X$, of height $2$, and the last explored vertices from above and from below, of height at most $\tau$. So, given $\mathcal{G}_X$ and everything revealed, on
$\mathcal{F}$ the heights in the domains $D^{x,y}$ of the good pairs are independent, with Lipschitz laws and data at most $\tau$ (Lemma~\ref{ci:lem:between}).

\emph{One ridge.} Let $\zeta\le\tau$ be the data on the boundary of $D=D^{x,y}$. The event $\mathcal{R}^{x,y}$ depends only on the heights in $Q^{x,y}\subset D$. We raise the data to the constant $\tau$ and subtract $\tau$ from all heights; then we compare zero data around $D$ with zero data on the boundary of the strip formed by the
rows $(y-1)r,\dots,(y+2)r$. By Corollary~\ref{cor:push} this costs a factor $2$ and no height. The ridge becomes a path with heights at least $k-1-\tau\ge c_0k-1$ that starts in $\mathrm{Bottom}(Q^{x,y})$, an interval of at most $\lfloor\delta r\rfloor$ vertices because the pair is good, and ends in the highest row of $\mathrm{Slice}_y$; one more step upwards, at the
cost of one unit of height, takes it to the row at distance $r$ from its start. After a translation this gives
\begin{equation}\label{ci:eq:oneridge}
\PP^{\zeta}_{D^{x,y}}[\mathcal{R}^{x,y}]\ \le\ 2p_{k,r}
\end{equation}
(Lemma~\ref{ci:lem:oneridge}). \emph{Conclusion.} $\mathcal{R}$ is contained in the intersection of the $\mathcal{R}^{x,y}$ over the good pairs. By independence its conditional probability is at most $\min(1,2p_{k,r})$ to the power of the number of good pairs, which is at least $n(m-3)/6$ by Lemma~\ref{ci:lem:good}. If $2p_{k,r}>1$, there is nothing to prove.
\steps{GB.S57.37, GB.S57.38, GB.S57.39, GB.S57.40, GB.S57.41, GB.S57.42, GB.S57.43}
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}~(i)}\label{sec:proofBi}

It remains to combine the two estimates, to pass to the limit, and to turn the crossing into a circuit. This follows the end of the proof of \cite[Theorem~1.7]{DKMO}.

\emph{The two estimates against each other.} By Lemmas~\ref{lem:fences} and~\ref{ci:lem:ridgesforced},
\[
\PP[\mathcal{R}\mid\mathcal{F}\cap\mathcal{G}_X]\ \ge\ \PP[\mathcal{F}\mid\mathcal{R}\cap\mathcal{G}_X]\;\PP[\mathcal{R}\mid\mathcal{G}_X]\ \ge\ c_0^{\,nm}\,\PP[A(S,n,k)] .
\]
We insert Lemma~\ref{lem:ridges} on the left and raise both sides to the power $\frac{6}{n(m-3)}=\frac6{nm}\cdot\frac m{m-3}$:
\begin{equation}\label{ci:eq:compare}
2p_{k,r}\ \ge\ \Bigl(c_0^{6}\,\PP[A(S,n,k)]^{6/(nm)}\Bigr)^{m/(m-3)} .
\end{equation}

\emph{The limit.} The left side does not depend on $N$ and $M$. By~\eqref{ci:eq:area}, $\frac6{nm}=\frac{6\eta r^2}{NM}$, so that
\[
\PP[A(S,n,k)]^{6/(nm)}=\exp\Bigl(6\eta r^2\cdot\frac1{NM}\log\PP[A(S,n,k)]\Bigr),
\]
and $S$ was chosen to maximise the probability. Let first $m\to\infty$ through the multiples of $3$, with $n$ fixed; the exponent $m/(m-3)$ tends to $1$ and the bracket in~\eqref{ci:eq:compare} is in $(0,1]$. Then let $n\to\infty$ through its admissible values. By Proposition~\ref{prop:chain} with $\alpha=k/(\eta r)$,
\begin{equation}\label{ci:eq:limit}
2p_{k,r}\ \ge\ c_0^{6}\,\exp\Bigl(-6\eta\,r^2\,\Delta_t\bigl(\tfrac k{\eta r}\bigr)\Bigr).
\end{equation}
If $\Delta_t(k/(\eta r))=\infty$ this is trivial.

\emph{From a crossing to a circuit.} Corollary~\ref{cor:rswform} provides absolute constants $c_R\in(0,1]$, $C_R\ge1$ and $K_R$ such that, for all integers $K\ge K_R$ and $r\ge K$, a crossing as in the definition of $p_{k,r}$ with heights at least $K$ and probability $p$ implies
\[
\PP^0_{\Lambda_{12r}}\bigl[O_{h\ge c_RK}(6r,12r)\bigr]\ \ge\ c_R\,p^{\,C_R},
\]
where $O_{h\ge a}(6r,12r)$ is the event that the annulus contains a circuit with heights at least $a$ (Definition~\ref{def:boxes}).
We apply it with $K:=\lceil c_0k\rceil-2$, for which $\{h\ge c_0k-2\}=\{h\ge K\}$ since $h$ is integer-valued. If $k\ge k_1:=\max(4,2K_R)/c_0$, then $K\ge c_0k/2\ge K_R$, and $K\le k\le r$. With $c_1:=c_Rc_0/2$ we have $c_RK\ge c_1k$ and $c_1\le c_R$, hence
\begin{equation}\label{ci:eq:circuit}
\PP^0_{\Lambda_{12r}}\bigl[O_{h\ge c_1k}(6r,12r)\bigr]\ \ge\ c_1\,p_{k,r}^{\,C_R}.
\end{equation}

\emph{Conclusion.} Let $k_0:=\max(1961,k_1)$. (With this $k_0$ the finite computation in Lemma~\ref{ci:lem:threshold} is not needed. By Definition~\ref{def:rswconst}, $(1-c')^4=486\,c'$, and $x\mapsto(1-x)^4-486x$ is decreasing on $[0,1]$. At $x=\frac1{490}$ it is positive, since $(1-x)^4>1-4x=486x$ there, and at $x=\frac1{100}$ it is negative. So $\frac1{490}<c'<\frac1{100}$. Hence $k_1\ge2K_R/c_0\ge102\cdot200>2942>2(3+c')/c'$, and for $k\ge k_1$ inequality~\eqref{ci:eq:threshold} is the elementary estimate in the proof of Lemma~\ref{ci:lem:threshold}.) For all integers $k\ge k_0$ and $r>2k/\eta$, \eqref{ci:eq:limit} and~\eqref{ci:eq:circuit} give
\[
\PP^0_{\Lambda_{12r}}\bigl[O_{h\ge c_1k}(6r,12r)\bigr]\ \ge\ c_1\Bigl(\frac{c_0^6}{2}\Bigr)^{C_R}\exp\Bigl(-6\eta C_R\,r^2\,\Delta_t\bigl(\tfrac k{\eta r}\bigr)\Bigr).
\]
This is item (i) of Theorem~\ref{thm:B} with $C:=6\eta C_R$ and $c:=\min\bigl(c_1,\,c_1(c_0^6/2)^{C_R}\bigr)$, because $\{h\ge c_1k\}\subset\{h\ge ck\}$. The constants $\eta,c,C,k_0$ do not depend on $t\in(0,2^{-1/2}]$, and no information on the sign of $\Delta_t$ was used. \hfill$\square$
\steps{GB.S57.44, GB.S57.45, GB.S57.46, GB.S57.47, GB.S57.48, GB.S89.1}
\space%
\section{Circuits at every scale, the variance, and the golden point}\label{fin:sec}

Two things are left to do. The first is to pass from part (i) of Theorem~\ref{thm:B}, which bounds from below the probability of one
circuit in one box with zero boundary data, to the statements one wants to use: circuits of every height, at every large scale, in
every domain and for all bounded data (part (ii)), and a logarithmic lower bound on the variance (part (iii)). Both are proved under
Hypothesis~\ref{hyp:Q}, the quadratic bound on the tilt deficit. The second is to check that the transfer matrix whose eigenvalues
are computed in Section~\ref{sec:proofA} is the one that defines the tilt deficit, so that Hypothesis~\ref{hyp:Q} holds at
$t=1/\phi$, where $\phi=(1+\sqrt5)/2$. Theorem~\ref{thm:G} follows.

The idea for part (ii) is that the quadratic bound is exactly what makes the estimate of part (i) independent of the scale: at tilt
$\alpha$ of order $1/r$ the exponent $r^2\Delta_t(\alpha)$ stays bounded above. The idea for part (iii) is a recursion over scales. If a
circuit on which $|h|$ is at least $2$ surrounds a box, an exploration from outside finds a domain that contains the box and has constant boundary data $2$ or $-2$; there the field starts afresh from height $\pm2$ instead of from $0$, so each
bounded factor in the scale adds a fixed amount to the second moment of the height at the centre. The difficulty is that what one learns on
the way concerns $|h|$ and not $h$, and that the boundary data are not controlled in sign, whereas the comparison inequality for $|h|$ is available only for
non-negative data and for $t\le2^{-1/2}$.

The arguments follow Duminil-Copin, Karrila, Manolescu and Oulamara~\cite{DKMO}: Section~4.3 there for circuits, Section~5.1.1 for the
variance. Lipschitz heights have no parity constraint, and this simplifies several places. Pushing the boundary costs no
height, where~\cite{DKMO} lose $2$. Constant boundary data are available, where the six-vertex model has data alternating between two consecutive
values. We also treat in detail two points of the variance bound: how the scales between those of the recursion are reached, and
which box around a point is contained in the domain. Only a \emph{lower} bound on the variance is proved in this paper.

\subsection{Boxes, data and circuits}

Throughout this section $0<t\le2^{-1/2}$, the model is that of Definition~\ref{def:model}, $|v|$ is the sup-norm and $|v|_1$ the
$\ell^1$-norm on $\Z^2$; the latter is the graph distance to $0$. A \emph{path} is a nearest-neighbour path.

\begin{definition}[Boxes, data and circuit events]\label{def:boxes}
For a finite set $D\subset\Z^2$ let $\partial D$ be the set of vertices of $D$ that have a neighbour in $\Z^2\setminus D$. Data $\xi$
are prescribed on a non-empty set $B\subset D$, and it is always assumed that every connected component of $D$ meets $B$; if $B$ is
not named, then $B=\partial D$. For $n\ge1$,
\[
\Lambda_n:=\{v:|v|\le n-1\},\qquad
\partial\Lambda_n:=\{v\notin\Lambda_n:\ v\text{ has a neighbour in }\Lambda_n\}.
\]
Thus $\partial\Lambda_n$ consists of the vertices of norm $n$ other than the four corners $(\pm n,\pm n)$, and it is the boundary, in the
sense above, of the domain $\Lambda_n\cup\partial\Lambda_n$. We write $\PP^\xi_n$ for the measure on this domain with data $\xi$ on
$\partial\Lambda_n$ (so $\PP^0_n$ is the measure $\PP^0_{\Lambda_n}$ of the other sections), $\PP^m_n$ if the data are constant equal to $m$, and $\Lambda_n(x)$, $\partial\Lambda_n(x)$ for the translates by $x$.
For $n<N$ let $A(n,N):=\Lambda_N\setminus\Lambda_n$. A \emph{circuit around} a set $U$ is a simple closed nearest-neighbour polygon
whose bounded side contains $U$, and for real $k$
\[
O_{h\ge k}(n,N):=\{A(n,N)\text{ contains a circuit around }\Lambda_n\text{ on which }h\ge k\};
\]
$O_{|h|\ge k}(n,N)$ is defined in the same way with $|h|$. These events depend only on the heights in $A(n,N)$.
\steps{GB.S89.1}
\end{definition}
The symbol $\partial\Lambda_n$ is the one exception to the notation $\partial D$: it lies outside $\Lambda_n$. The zero data of part (i) of
Theorem~\ref{thm:B} are data on this outer boundary. \steps{GB.S89.1, GB.S123.1}

The following elementary facts relate norms, heights and circuits.

\begin{lemma}[Elementary facts on boxes]\label{fin:lem:boxes}
\begin{enumerate}
\item[(a)] Let $M\ge1$ and let $h$ be $1$-Lipschitz on $\Lambda_M\cup\partial\Lambda_M$ with $|h|\le a$ on $\partial\Lambda_M$. If $|v|=M-i$ with
$1\le i\le M$, then $|h(v)|\le a+i$.
\item[(b)] Let $C$ be a circuit around $\Lambda_n$ contained in the complement of $\Lambda_n$. Every path from a vertex of norm greater than
$\max_{v\in C}|v|$ to a vertex of $\Lambda_n\cup\partial\Lambda_n$ contains a vertex of $C$.
\item[(c)] If $n\le n'<N'\le N$, then $O_{h\ge k}(n',N')\subset O_{h\ge k}(n,N)$, and the same holds with $|h|$.
\item[(d)] The set $\Lambda_n\cup\partial\Lambda_n$ and, for $M\ge1$, the set $\{v:|v|\ge M\}$ are connected.
\end{enumerate}
\steps{GB.S89.2}
\end{lemma}
\begin{proof}
(a) By symmetry $v=(M-i,b)$ with $|b|\le M-i\le M-1$. The straight path of $i$ steps from $v$ to $(M,b)$ stays in $\Lambda_M\cup\partial\Lambda_M$ and
ends in $\partial\Lambda_M$, and $h$ changes by at most $1$ per step.
(b) Suppose the path avoids $C$. A lattice edge with both ends off $C$ does not meet the polygon $C$, so the whole path lies on one
side of $C$ (Theorem~\ref{thm:jordan}). Its first vertex is on the unbounded side, because an axis-parallel ray leads from it to infinity
outside the square $\{|v|\le\max_C|\cdot|\}$, which contains $C$. Its last vertex is on the bounded side: for a vertex of $\Lambda_n$
this is the definition of a circuit around $\Lambda_n$, and a vertex of $\partial\Lambda_n$ off $C$ is joined to $\Lambda_n$ by an edge with both ends off $C$.
This is a contradiction.
(c) A circuit in $A(n',N')$ around $\Lambda_{n'}$ lies in $A(n,N)$ and is around $\Lambda_n\subset\Lambda_{n'}$.
(d) The first set is a box together with vertices adjacent to it. In the second, each vertex is joined, moving outwards along the axis of
a largest coordinate, to the cycle $\{|v|=M'\}$ for every $M'$ at least its norm, and two vertices are joined through a common such cycle.
\steps{GB.S89.2}
\end{proof}

Two consequences of the comparison inequalities will be used repeatedly. We refer to the comparison of boundary conditions for $h$
in Proposition~\ref{prop:fkg}, valid for data of any sign, as \emph{comparison for $h$}. The corresponding statement for $|h|$ requires
non-negative data. Call a function $\zeta:S\to\Z_{\ge0}$ on a set $S$ of vertices \emph{achievable} under $\PP^\xi_D$ if
$\PP^\xi_D[|h|=\zeta\text{ on }S]>0$.

\begin{lemma}[Comparison for $|h|$, and means]\label{fin:lem:abs}
Let $D$ be a finite set with data on $B$ as in Definition~\ref{def:boxes}.
\begin{enumerate}
\item[(a)] Let $0\le\xi\le\xi'$ be admissible data on $B$, let $S\subset D$ be possibly empty, and let $0\le\zeta\le\zeta'$ on $S$, with $\zeta$ achievable
under $\PP^\xi_D$ and $\zeta'$ under $\PP^{\xi'}_D$. For every non-decreasing function $F$ of $|h|$,
\begin{equation}\label{fin:eq:cbcabs}
\E^{\xi'}_D\bigl[F(|h|)\,\big|\,|h|=\zeta'\text{ on }S\bigr]\ \ge\ \E^{\xi}_D\bigl[F(|h|)\,\big|\,|h|=\zeta\text{ on }S\bigr].
\end{equation}
Moreover $\E^{\xi}_D[F(|h|)]\ge\E^{\xi}_D[F(|h|)\mid Z]$ for every non-increasing event $Z$ of $|h|$ with $\PP^\xi_D[Z]>0$.
\item[(b)] If the data satisfy $0\le\xi\le M$ with $M$ an integer, then $0\le\E^\xi_D[h(x)]\le M$ for every $x\in D$. For zero data
$\E^0_D[h(x)]=0$.
\end{enumerate}
\steps{GB.S89.3, GB.S89.4}
\end{lemma}
\begin{proof}
Part (a) is contained in Proposition~\ref{prop:absfkg} (for its last inequality take $C=\emptyset$ and $F'=1-\mathbf 1_Z$ in~\eqref{tl:eq:fkgabs}); this is where $t\le2^{-1/2}$ is used. Part (b) is the analogue of~\cite[Corollary~2.3]{DKMO}, with
the same proof: the weight is invariant under $h\mapsto-h$, so $\E^{-\xi}_D[h(x)]=-\E^\xi_D[h(x)]$, and since $-\xi\le\xi$, comparison
for $h$ gives $2\E^\xi_D[h(x)]\ge\E^\xi_D[h(x)]+\E^{-\xi}_D[h(x)]=0$. The upper bound is the lower bound for $M-h$, and for zero data
$\xi=-\xi$.
\steps{GB.S89.3, GB.S89.4, GB.S123.11, GB.S123.16}
\end{proof}

A device that goes with (a) is \emph{clipping}. If $h$ is $1$-Lipschitz, then so is
\[
\mathrm{clip}(h):=\max(-1,\min(h,1)),
\]
it has the same data if these are zero, and $|\mathrm{clip}(h)|=\min(|h|,1)$. Hence, under zero data, if $\zeta$ is achievable on $S$, so is $\min(\zeta,1)$.
Together with \eqref{fin:eq:cbcabs} this allows us, under zero data and for increasing functions of $|h|$, to replace an arbitrary conditioning on $|h|$ by one with $|h|\le1$, in the favourable
direction. \steps{GB.S89.10, GB.S89.11}

\subsection{Circuits of every height in every domain: proof of Theorem~\ref{thm:B} (ii)}\label{sec:proofBii}

We prove the statement in the following form, which specifies the data that are allowed.

\begin{proposition}[Circuits at every scale]\label{fin:prop:circuits}
Let $0<t\le2^{-1/2}$ and assume Hypothesis~\ref{hyp:Q} at $t$. For all $k,\ell>0$ there are $c(t,k,\ell)>0$ and $n_1(t,k,\ell)$ such that
\[
\PP^\xi_D\bigl[O_{h\ge k}(n,2n)\bigr]\ \ge\ c(t,k,\ell)
\]
for all $n\ge n_1$, every finite $D\subset\Z^2$ containing $\Lambda_{2n}$, and all admissible data $\xi$ with $|\xi|\le\ell$ on a non-empty set
$B\subset\partial D$ that meets every connected component of $D$. More generally, $B\subset D$ may be any set that meets every component of $D$ and does not
meet $\Lambda_{2n-1}$.
\steps{GB.S89.7}
\end{proposition}

This is the analogue for Lipschitz heights of~\cite[Theorem~1.4]{DKMO}, and the proof follows theirs. It has three steps: zero data and
special scales, where part (i) of Theorem~\ref{thm:B} is combined with the hypothesis; all scales, still with zero data; and general domains and data, by pushing the
boundary to the box. Three changes are made. The last step loses no height, because the minimal extension of non-negative data is
itself non-negative. The data in the first two steps are constant. And the reduction ends in the box $\Lambda_{2n-1}$ rather than $\Lambda_{2n}$,
whose outer boundary need not be contained in $D$. \steps{GB.S89.6, GB.S89.7}

\begin{lemma}[Zero data]\label{fin:lem:zerodata}
\begin{enumerate}
\item[(a)] Assume Hypothesis~\ref{hyp:Q} at $t$. For every integer $H\ge1$ there are $c_1=c_1(t,H)>0$ and $r_1=r_1(t,H)$ such that
$\PP^0_{12r}[O_{h\ge H}(6r,12r)]\ge c_1$ for all integers $r\ge r_1$.
\item[(b)] Let $n\ge1$, let $r:=\lceil n/6\rceil$ and let $H\ge12$ be an integer. Then
\[
\PP^0_{2n-1}\bigl[O_{h\ge H-11}(n,2n-1)\bigr]\ \ge\ \PP^0_{12r}\bigl[O_{h\ge H}(6r,12r)\bigr],
\]
where for $n=1$ the event on the left is read as empty (the right side is then $0$).
\end{enumerate}
\steps{GB.S89.5, GB.S89.6}
\end{lemma}
\begin{proof}
(a) Let $\eta,c,C,k_0$ be the constants of Theorem~\ref{thm:B}~(i), and let $C_Q\ge0$ and $\alpha_0>0$ be such that $\Delta_t(\alpha)\le C_Q\alpha^2$ for
$0<\alpha<\alpha_0$. Fix an integer $K\ge k_0$ with $cK\ge H$, and let $r$ be larger than $2K/\eta$ and $K/(\eta\alpha_0)$. Then
$\alpha:=K/(\eta r)$ is smaller than $1/2$ and than $\alpha_0$, and
\[
\PP^0_{12r}\bigl[O_{h\ge H}(6r,12r)\bigr]\ge\PP^0_{12r}\bigl[O_{h\ge cK}(6r,12r)\bigr]
\ge c\exp\Bigl[-C\,r^2\,C_Q\,\frac{K^2}{\eta^2r^2}\Bigr]=c\exp\Bigl[-\frac{C\,C_Q\,K^2}{\eta^2}\Bigr]=:c_1 .
\]
The two factors $r^2$ cancel: this is where the quadratic form of the hypothesis is used. %

(b) Since $n\le6r\le n+5$, the number $i:=12r-(2n-1)$ lies in $\{1,\dots,11\}$. Under $\PP^0_{12r}$ a vertex with $h\ge H\ge12$ has norm at
most $12r-12\le2n-2$, by Lemma~\ref{fin:lem:boxes}~(a). So a circuit realising $O_{h\ge H}(6r,12r)$ lies in
$\Lambda_{2n-1}\setminus\Lambda_{6r}$, and $O_{h\ge H}(n,2n-1)$ occurs. By the same lemma $h\le i\le11$ on $\partial\Lambda_{2n-1}$. By the Markov property
(Proposition~\ref{prop:markov}), conditionally on the heights off $\Lambda_{2n-1}$ the law in $\Lambda_{2n-1}$ is $\PP^\chi_{2n-1}$ with data
$\chi\le11$, and by comparison for $h$ and a shift of the heights by $11$,
\[
\PP^\chi_{2n-1}\bigl[O_{h\ge H}(n,2n-1)\bigr]\le\PP^{11}_{2n-1}\bigl[O_{h\ge H}(n,2n-1)\bigr]
=\PP^0_{2n-1}\bigl[O_{h\ge H-11}(n,2n-1)\bigr].
\]
Averaging over $\chi$ gives the claim.
\steps{GB.S89.5, GB.S89.6, GB.S57.47, GB.S123.5, GB.S123.8, GB.S123.11}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fin:prop:circuits}, that is, of Theorem~\ref{thm:B} (ii)]
Heights and data are integers, so we may replace $k$ by $\lceil k\rceil$ and $\ell$ by $\lfloor\ell\rfloor$; we allow $\ell=0$. If $B\subset\partial D$, then
$B$ does not meet $\Lambda_{2n-1}$, because the neighbours of a vertex of $\Lambda_{2n-1}$ lie in $\Lambda_{2n}\subset D$. Shifting the heights by $\ell$,
\[
\PP^\xi_D\bigl[O_{h\ge k}(n,2n)\bigr]=\PP^{\xi+\ell}_D\bigl[O_{h\ge k+\ell}(n,2n)\bigr],\qquad \xi+\ell\ge0 .
\]
The domain $D_0:=\Lambda_{2n-1}\cup\partial\Lambda_{2n-1}$ is contained in $\Lambda_{2n}\subset D$, and $D_0\setminus\partial D_0=\Lambda_{2n-1}$ does not meet
$B$; here $\partial D_0$ is the boundary relative to $\Z^2$, which Corollary~\ref{cor:push} allows. We push the boundary from $D$ to $D_0$: apply Corollary~\ref{cor:push} to $D_0\subset D$ with the lower bound $m=0$ for the data $\xi+\ell$, the height
$k+\ell>0$ and, as the family of connected sets, the circuits in $A(n,2n-1)$ around $\Lambda_n$. Let $\chi$ be the minimal data on $\partial D_0$ given
by that corollary; they satisfy $\chi\ge0$. Using also Lemma~\ref{fin:lem:boxes}~(c) and comparison for $h$,
\begin{align*}
\PP^{\xi+\ell}_D\bigl[O_{h\ge k+\ell}(n,2n)\bigr]
&\ge\PP^{\xi+\ell}_D\bigl[O_{h\ge k+\ell}(n,2n-1)\bigr]
\ge\tfrac12\,\PP^{\chi}_{D_0}\bigl[O_{h\ge k+\ell}(n,2n-1)\bigr]\\
&\ge\tfrac12\,\PP^0_{2n-1}\bigl[O_{h\ge k+\ell}(n,2n-1)\bigr].
\end{align*}
Put $H:=k+\ell+11\ge12$. By Lemma~\ref{fin:lem:zerodata}, (b) and then (a), the last expression is at least $\frac12c_1(t,k+\ell+11)$ as soon as
$\lceil n/6\rceil\ge r_1(t,k+\ell+11)$.
\steps{GB.S89.7, GB.S123.22, GB.S123.11}
\end{proof}

\subsection{The recursion for the second moment}\label{fin:ssec:recursion}

We turn to the variance. For $n\ge1$ let $X_n$ be the set of functions $\xi:\partial\Lambda_n\to\{-1,0,1\}$ such that no two adjacent vertices of
$\partial\Lambda_n$ carry the values $-1$ and $+1$, and put
\begin{equation}\label{fin:eq:vn}
v_n:=\min_{\xi\in X_n}\E^\xi_n\bigl[h(0)^2\bigr].
\end{equation}
This is the quantity used in~\cite[Section~5.1.1]{DKMO}, where the data take odd values on odd faces and even values on even faces. We show that $v_n$ grows at least
logarithmically, and then compare the variance in a general domain with $v_n$. The plan is that of~\cite{DKMO}; its stages are listed in
Table~\ref{fin:tab:stages}. \steps{GB.S89.8}

\begin{table}[ht]
\centering\small
\begin{tabular}{p{0.30\textwidth}p{0.62\textwidth}}
\toprule
stage & purpose\\
\midrule
averaging (Lemma~\ref{lem:vn}) & for zero data, whatever is known about $|h|$ outside $\Lambda_n$, the second moment at the centre is at least $v_n$\\
many scales (Lemma~\ref{fin:lem:dyadic}) & a circuit with $|h|\ge k$ exists with probability close to $1$ if the annulus is thick\\
zero data (Lemma~\ref{fin:lem:zero}) & replacing the minimising data by zero data costs at most $1$\\
exploration (Lemmas~\ref{fin:lem:explore}, \ref{fin:lem:law}) & for $k\ge2$, if there is a circuit with $|h|\ge k$ around $\Lambda_n$, then $\Lambda_n$ lies in a domain with \emph{constant} data $k$ or $-k$\\
recursion (Lemma~\ref{lem:vnrecursion}) & with $k=2$: $v_{Rn}\ge v_n+1$ for a fixed factor $R$\\
growth (Lemma~\ref{fin:lem:growth}) & $v_m\ge c_v\log m$ at every large scale $m$\\
\bottomrule
\end{tabular}
\caption{The stages of the lower bound on the second moment.}\label{fin:tab:stages}
\end{table}

\begin{lemma}[Averaging]\label{lem:vn}
\begin{enumerate}
\item[(a)] $X_n$ is exactly the set of $\{-1,0,1\}$-valued admissible data on $\partial\Lambda_n$ for the domain $\Lambda_n\cup\partial\Lambda_n$.
\item[(b)] Let $D$ be a finite set, $x\in D$ and $n\ge1$ with $\Lambda_n(x)\cup\partial\Lambda_n(x)\subset D$, and let the data be zero on a set $B$ (meeting every component
of $D$) that does not meet $\Lambda_n(x)$. Put $S:=D\setminus\Lambda_n(x)$. For every $\zeta$ achievable on $S$ under $\PP^0_D$,
\[
\E^0_D\bigl[h(x)^2\,\big|\,|h|=\zeta\text{ on }S\bigr]\ge v_n .
\]
Consequently $\E^0_D[h(x)^2\mathbf 1_G]\ge v_n\,\PP^0_D[G]$ for every event $G$ that is a function of $|h|$ on $S$; in particular $\E^0_D[h(x)^2]\ge v_n$.
\end{enumerate}
\steps{GB.S89.8, GB.S89.10}
\end{lemma}
\begin{proof}
(a) Data on $\partial\Lambda_n$ extend to a $1$-Lipschitz function if and only if $|\xi(u)-\xi(v)|\le d(u,v)$ for all $u,v$, with $d$ the graph distance of
$\Lambda_n\cup\partial\Lambda_n$; an extension is then $\max_u(\xi(u)-d(\cdot,u))$. For $\{-1,0,1\}$-valued data this is a condition only at $d(u,v)=1$, where it
excludes exactly the pairs $(-1,1)$.

(b) Take $x=0$. The function $\zeta_0:=\min(\zeta,1)$ is achievable, by clipping. As the data are zero, \eqref{fin:eq:cbcabs} applies with $\zeta_0\le\zeta$ and
shows that the conditional expectation does not increase if $\zeta$ is replaced by $\zeta_0$. The new expectation is an average, over the values of $h$ on
$S$ compatible with $|h|=\zeta_0$, of $\E^0_D[h(0)^2\,|\,h\text{ on }S]$. By the Markov property the latter equals $\E^\xi_n[h(0)^2]$, where
$\xi$ is the restriction of $h$ to $\partial\Lambda_n\subset S$; it is admissible with values in $\{-1,0,1\}$, so $\xi\in X_n$ and the value is at least
$v_n$. Summing over the $\zeta$ for which $G$ holds gives the second claim.
\steps{GB.S89.8, GB.S89.10, GB.S89.3, GB.S123.8}
\end{proof}
The argument is that of~\cite[proof of (5.7)]{DKMO}; stated for general $D$ and $G$, it serves at all three places where such a bound
is needed. \steps{GB.S89.10}

Proposition~\ref{fin:prop:circuits} gives circuits with a probability that is positive but possibly small. The next lemma, which is
the analogue of~\cite[(5.2)]{DKMO}, improves this to a probability close to $1$ by using many scales. The scales are not
independent, but a failure to find a circuit of large $|h|$ at the outer scales is information on $|h|$ only, and by clipping a further
failure is, given $|h|=\zeta$ at the outer scales, at most as likely as given $|h|=\min(\zeta,1)$ there; from such heights, at most $1$ in absolute value, the next scale has its chance again.

\begin{lemma}[Circuits over many scales]\label{fin:lem:dyadic}
Assume Hypothesis~\ref{hyp:Q} at $t$. For every integer $k\ge1$ there are $\delta=\delta(t,k)\in(0,\frac12]$ and an integer $n_0=n_0(t,k)$ such that for
all $n>n_0$ and $i\ge1$
\[
\PP^0_{2^in}\bigl[O_{|h|\ge k}(n,2^in)^c\bigr]\le(1-\delta)^i .
\]
\steps{GB.S89.11}
\end{lemma}
\begin{proof}
Proposition~\ref{fin:prop:circuits} for the domain $\Lambda_{2n}\cup\partial\Lambda_{2n}$ with zero data on $\partial\Lambda_{2n}$ and height $k+1$ (and $\ell=1$)
provides $n_0$ and $\delta\in(0,\frac12]$ with $\PP^0_{2n}[O_{h\ge k+1}(n,2n)]\ge\delta$ for all $n>n_0$. We use induction on $i$, for all $n>n_0$ at once. For
$i=1$ the claim holds because $O_{h\ge k+1}(n,2n)\subset O_{|h|\ge k}(n,2n)$.

Let $i\ge2$. If there is no circuit in $A(n,2^in)$, there is none in $A(2n,2^in)$ and none in $A(n,2n)$. By the induction hypothesis for
$(2n,i-1)$ the first of these has probability at most $(1-\delta)^{i-1}$, and it is a function of $|h|$ on $S:=A(2n,2^in)$. So it suffices to show that
\[
\PP^0_{2^in}\bigl[O_{|h|\ge k}(n,2n)^c\,\big|\,|h|=\zeta\text{ on }S\bigr]\le1-\delta\qquad\text{for every achievable }\zeta .
\]
The event is non-increasing in $|h|$, so by clipping and \eqref{fin:eq:cbcabs} the probability does not decrease when $\zeta$ is replaced by $\min(\zeta,1)$. Now
$S$ contains $\partial\Lambda_{2n}$; given $h$ on $S$ with $|h|=\min(\zeta,1)$, the law in $\Lambda_{2n}$ is $\PP^\xi_{2n}$ with $\xi\in\{-1,0,1\}$, and
\[
\PP^\xi_{2n}\bigl[O_{|h|\ge k}(n,2n)^c\bigr]\le\PP^\xi_{2n}\bigl[O_{h\ge k}(n,2n)^c\bigr]
\le\PP^{-1}_{2n}\bigl[O_{h\ge k}(n,2n)^c\bigr]=\PP^0_{2n}\bigl[O_{h\ge k+1}(n,2n)^c\bigr]\le1-\delta ,
\]
by inclusion, comparison for $h$, a shift by $1$ and the choice of $\delta$.
\steps{GB.S89.11, GB.S89.2, GB.S89.3, GB.S89.7, GB.S123.8, GB.S123.11}
\end{proof}

The minimising data in \eqref{fin:eq:vn} may have both signs, so \eqref{fin:eq:cbcabs} does not apply to them. As in~\cite[(5.4)]{DKMO}, a shift makes them
non-negative. Here a shift by $1$ suffices and costs $1$; in~\cite{DKMO}, whose heights have a parity, the shift is by $2$ and costs $4$.

\begin{lemma}[From minimal data to zero data]\label{fin:lem:zero}
For all $N\ge n\ge1$: $\ v_N\ge\E^0_N[h(0)^2]-1\ge v_n-1$.
\steps{GB.S89.13}
\end{lemma}
\begin{proof}
Let $\xi\in X_N$ minimise $\E^\xi_N[h(0)^2]$. Replacing $\xi$ by $-\xi$ if necessary we may assume $\E^\xi_N[h(0)]\le0$. Then
\[
v_N=\E^\xi_N\bigl[(h(0)+1)^2\bigr]-2\,\E^\xi_N[h(0)]-1\ \ge\ \E^\xi_N\bigl[(h(0)+1)^2\bigr]-1=\E^{\xi+1}_N\bigl[h(0)^2\bigr]-1\ \ge\ \E^0_N\bigl[h(0)^2\bigr]-1,
\]
the last step by \eqref{fin:eq:cbcabs} with $S=\emptyset$, since $\xi+1\in\{0,1,2\}$. The second inequality is Lemma~\ref{lem:vn}~(b) for the domain
$\Lambda_N\cup\partial\Lambda_N$.
\steps{GB.S89.13, GB.S89.3, GB.S89.10}
\end{proof}
The two inequalities together say that $v$ is almost monotone in the scale. We record it because we use it in Lemma~\ref{fin:lem:growth}
to pass from the scales reached by the recursion, the analogue of~\cite[Lemma~5.1]{DKMO}, to all scales. \steps{GB.S89.13}

\paragraph{Exploration from outside.} On the event that a circuit with $|h|\ge k$ exists, \cite{DKMO} condition on the outermost one. We explore
instead the vertices that can be reached from the boundary through small heights; what remains around the origin is, for $k\ge2$, a domain on whose inner boundary
$h$ is constant. Because the data there are exactly constant, no comparison of boundary conditions is needed at this point.

Let $k\ge1$ and $N>n\ge1$, and let $h$ be $1$-Lipschitz on $\Lambda_N\cup\partial\Lambda_N$ with $h=0$ on $\partial\Lambda_N$. Let $\mathrm{Ext}$ be the set
of vertices of $\Lambda_N\cup\partial\Lambda_N$ that are joined to $\partial\Lambda_N$ by a path in $\{|h|\le k-1\}$ inside $\Lambda_N\cup\partial\Lambda_N$, so that
$\partial\Lambda_N\subset\mathrm{Ext}$, and let
\[
E:=\bigl\{\mathrm{Ext}\cap(\Lambda_n\cup\partial\Lambda_n)=\emptyset\bigr\}.
\]
On $E$ let $D_0$ be the connected component of $\Z^2\setminus\mathrm{Ext}$ that contains the connected set $\Lambda_n\cup\partial\Lambda_n$, let
$\partial D_0$ be its boundary in the sense of Definition~\ref{def:boxes}, and let $D_0':=D_0\setminus\partial D_0$. See Figure~\ref{fig:fin-explore}.
\begin{figure}[ht]\centering
\includegraphics{fig_fin_explore.pdf}
\caption{The explored region $\mathrm{Ext}$ and the domain $D_0$, on whose inner boundary, for $k\ge2$, $h$ is constant, equal to $k$ or to $-k$.}\label{fig:fin-explore}
\end{figure}
\steps{GB.S89.14, GB.S89.15}

\begin{lemma}[The explored region]\label{fin:lem:explore}
In this setting let $k\ge2$ be an integer in (b)--(d).
\begin{enumerate}
\item[(a)] $O_{|h|\ge k}(n,N)\subset E$, and $E$ is a function of $|h|$ on $(\Lambda_N\cup\partial\Lambda_N)\setminus\Lambda_n$.
\item[(b)] If $E$ holds, then $D_0\subset\Lambda_N$, and $D_0$ and $\Z^2\setminus D_0$ are connected.
\item[(c)] If $E$ holds, then $h$ is constant on $\partial D_0$, with value $k$ or $-k$.
\item[(d)] If $E$ holds, then $\Lambda_n\subset D_0'$, and every neighbour of a vertex of $D_0'$ outside $D_0'$ lies in $\partial D_0$.
\end{enumerate}
\steps{GB.S89.14, GB.S89.15}
\end{lemma}

The point that needs an argument is (c). That $|h|=k$ on $\partial D_0$ is immediate, because $h$ changes by at most $1$ when one crosses from
$\mathrm{Ext}$ into $D_0$. That the sign is the same everywhere comes from planarity: the inner boundary of a connected set with connected
complement is itself connected if diagonal steps are allowed, and over a diagonal step the height cannot change from $k$ to $-k$ when $k\ge2$.

\begin{proof}
(a) Let $C$ be a circuit around $\Lambda_n$ in $A(n,N)$ with $|h|\ge k$ on $C$. A path in $\{|h|\le k-1\}$ from $\partial\Lambda_N$ to
$\Lambda_n\cup\partial\Lambda_n$ would contain a vertex of $C$ by Lemma~\ref{fin:lem:boxes}~(b), which is impossible. For the second claim, $E$ fails if and
only if there is a path in $\{|h|\le k-1\}$ from $\partial\Lambda_N$ to $\Lambda_n\cup\partial\Lambda_n$. The first vertex of such a path in
$\Lambda_n\cup\partial\Lambda_n$ is in $\partial\Lambda_n$, so $E$ fails if and only if there is such a path that ends in $\partial\Lambda_n$ and avoids $\Lambda_n$; this is a
condition on $|h|$ off $\Lambda_n$.

(b) A path in $\Z^2\setminus\mathrm{Ext}$ that starts in $\Lambda_N$ cannot leave $\Lambda_N$, since its first vertex outside would be in
$\partial\Lambda_N\subset\mathrm{Ext}$. So $D_0\subset\Lambda_N$. The set $U:=\mathrm{Ext}\cup\{|v|\ge N\}$ is connected, because every vertex of $\mathrm{Ext}$ is joined to
$\partial\Lambda_N$ inside $\mathrm{Ext}$ and $\{|v|\ge N\}$ is connected; and it is disjoint from $D_0$. A vertex outside $U\cup D_0$ lies in a component of
$\Z^2\setminus\mathrm{Ext}$ other than $D_0$; this component contains a vertex adjacent to $\mathrm{Ext}$, so the vertex is joined to $U$ outside $D_0$. Hence
$\Z^2\setminus D_0$ is connected.

(c) Let $v\in\partial D_0$ have a neighbour $u\notin D_0$. Then $u\in\mathrm{Ext}$, since otherwise $u$ would belong to the component $D_0$. As
$v\in\Lambda_N\setminus\mathrm{Ext}$ is adjacent to $u\in\mathrm{Ext}$, we have $|h(v)|\ge k$, and $|h(v)|\le|h(u)|+1\le k$. So $|h|=k$ on $\partial D_0$. By (b) and the
planar fact in Lemma~\ref{lem:parity} on boundaries of connected sets with connected complement, $\partial D_0$ is connected by nearest-neighbour and diagonal steps. The two
ends of such a step are neighbours or have a common neighbour in the box $\Lambda_N$, so their heights differ by at most $2<2k$, and the signs agree.

(d) All neighbours of a vertex of $\Lambda_n$ lie in $\Lambda_n\cup\partial\Lambda_n\subset D_0$, so $\Lambda_n\subset D_0'$. If $v\in D_0'$ has a neighbour $w\notin D_0'$,
then $w\in D_0$ because $v\notin\partial D_0$, and so $w\in\partial D_0$.
\steps{GB.S89.14, GB.S89.15, GB.S89.2, GB.S123.37}
\end{proof}

\begin{lemma}[The law inside the explored region]\label{fin:lem:law}
Let $k\ge2$ be an integer and $N>n\ge1$. Under $\PP^0_N$ and on $E$, conditionally on $\mathrm{Ext}$ and on $h$ off $D_0'$, the law of $h$ on $D_0'$ is that of the model on $D_0'$
with \emph{constant} data $sk$ on the set of vertices outside $D_0'$ adjacent to $D_0'$, where $s\in\{-1,1\}$ is the sign in
Lemma~\ref{fin:lem:explore}~(c). Moreover
\begin{equation}\label{fin:eq:split}
\E^0_N\bigl[h(0)^2\mathbf 1_E\bigr]\ge(k^2+v_n)\,\PP^0_N[E],\qquad
\E^0_N\bigl[h(0)^2\mathbf 1_{E^c}\bigr]\ge v_n\,\PP^0_N[E^c].
\end{equation}
\steps{GB.S89.16, GB.S89.17, GB.S89.18}
\end{lemma}
\begin{proof}
Fix a set $A$ such that $\{\mathrm{Ext}=A\}\cap E$ has positive probability. It determines $D_0$ and $D_0'$. The event $\{\mathrm{Ext}=A\}$ says that
$|h|\le k-1$ on $A$, that $|h|\ge k$ on the vertices of $\Lambda_N\setminus A$ adjacent to $A$, that $\partial\Lambda_N\subset A$, and that every vertex of $A$ is joined to
$\partial\Lambda_N$ inside $A$. So it depends on $h$ only at the vertices of $A$ and at those of $\Lambda_N\setminus A$ adjacent to $A$. None of these is in
$D_0'$: the set $D_0$ does not meet $A$, and a vertex of $D_0$ adjacent to $A$ is in $\partial D_0$. Hence $\{\mathrm{Ext}=A\}$ is a function of $h$ off $D_0'$, and the Markov
property gives the law of the model on $D_0'$ with the values of $h$ on its outer boundary as data. By Lemma~\ref{fin:lem:explore}~(d) and (c) this outer
boundary lies in $\partial D_0$, where $h=sk$.

For the first inequality in \eqref{fin:eq:split} let $D_1$ be the union of $D_0'$ and its outer boundary. By what we have just shown, the left side is the
expectation of $\mathbf 1_E$ times the second moment of $h(0)$ in $D_1$ with constant data $sk$, where $D_1$ and $s$ depend on the configuration. A shift by $sk$ gives
\[
\E^{sk}_{D_1}\bigl[h(0)^2\bigr]=\E^0_{D_1}\bigl[(h(0)+sk)^2\bigr]=k^2+\E^0_{D_1}\bigl[h(0)^2\bigr]\ge k^2+v_n .
\]
The mixed term vanishes by Lemma~\ref{fin:lem:abs}~(b). The last step is Lemma~\ref{lem:vn}~(b) in $D_1$, which applies because
$\Lambda_n\subset D_0'$, hence $\partial\Lambda_n\subset D_1$, the data set does not meet $\Lambda_n$, and every component of $D_1$ meets the data set. The second inequality is Lemma~\ref{lem:vn}~(b) in
$\Lambda_N\cup\partial\Lambda_N$ with $G=E^c$, which is a function of $|h|$ off $\Lambda_n$ by Lemma~\ref{fin:lem:explore}~(a).
\steps{GB.S89.16, GB.S89.17, GB.S89.18, GB.S123.8, GB.S89.4, GB.S89.10}
\end{proof}

The recursion is now a matter of adding the two inequalities. It is the analogue of~\cite[Lemma~5.1]{DKMO}. There the choice $k=4$ pays for the
loss of $4$; here the loss is $1$ and $k=2$ suffices.

\begin{lemma}[The recursion]\label{lem:vnrecursion}
Assume Hypothesis~\ref{hyp:Q} at $t$. There are integers $R\ge2$ and $n_0$ such that $v_{Rn}\ge v_n+1$ for all $n>n_0$.
\steps{GB.S89.19}
\end{lemma}
\begin{proof}
Take $k=2$, let $\delta$ and $n_0$ be as in Lemma~\ref{fin:lem:dyadic}, choose $i\ge1$ with $(1-\delta)^i\le\frac12$ and put $R:=2^i$. Let $n>n_0$ and $N=Rn$. By
Lemma~\ref{fin:lem:explore}~(a), $\PP^0_N[E]\ge\PP^0_N[O_{|h|\ge2}(n,N)]\ge\frac12$. By Lemma~\ref{fin:lem:zero} and \eqref{fin:eq:split},
\[
v_{Rn}\ge\E^0_N\bigl[h(0)^2\bigr]-1\ge(4+v_n)\,\PP^0_N[E]+v_n\,\PP^0_N[E^c]-1=v_n+4\,\PP^0_N[E]-1\ge v_n+1 .
\]
\steps{GB.S89.19, GB.S89.11, GB.S89.13, GB.S89.14, GB.S89.17, GB.S89.18}
\end{proof}

\begin{lemma}[Logarithmic growth]\label{fin:lem:growth}
Assume Hypothesis~\ref{hyp:Q} at $t$. There are $c_v>0$ (depending on $t$) and $M_0$ such that $v_m\ge c_v\log m$ for all $m\ge M_0$.
\steps{GB.S89.20}
\end{lemma}
\begin{proof}
With $R$ and $n_0$ as in Lemma~\ref{lem:vnrecursion} and $n_*:=n_0+1$, iteration gives $v_{R^jn_*}\ge v_{n_*}+j\ge j$ for $j\ge0$. For $m\ge n_*$ let
$j:=\lfloor\log(m/n_*)/\log R\rfloor$, so that $R^jn_*\le m$. The two inequalities of Lemma~\ref{fin:lem:zero} together take us from the scale $R^jn_*$ to $m$:
\[
v_m\ge v_{R^jn_*}-1\ge j-1\ge\frac{\log(m/n_*)}{\log R}-2 ,
\]
which is at least $(\log m)/(2\log R)$ for $m$ large.
\steps{GB.S89.20, GB.S89.13, GB.S89.19}
\end{proof}

\subsection{The lower bound on the variance: proof of Theorem~\ref{thm:B} (iii)}\label{sec:proofBiii}

\begin{proposition}[Logarithmic lower bound on the variance]\label{fin:prop:var}
Let $0<t\le2^{-1/2}$ and assume Hypothesis~\ref{hyp:Q} at $t$. There is $c(t)>0$ such that
\[
\mathrm{Var}^\xi_D(h(x))\ \ge\ c(t)\,\log d(x,\partial D)-4\ell^2
\]
for every finite $D\subset\Z^2$, every $x\in D$ and all admissible data $\xi$ on $\partial D$ with $|\xi|\le\ell$. Here $d$ is the graph distance of $\Z^2$, and for
$x\in\partial D$ the right side is read as $-\infty$.
\steps{GB.S89.22}
\end{proposition}

In contrast to Proposition~\ref{fin:prop:circuits}, the data are given here on all of $\partial D$. This is the analogue of the lower bound
in~\cite[Corollary~1.5]{DKMO}, and the reduction to $v_m$ is theirs. We use, as there, the graph distance, and work in the sup-norm box around $x$ of about half the radius
$d(x,\partial D)$, which lies in $D$. For small distances, where the growth of $v_m$ says nothing, we
use the following crude bound.

\begin{lemma}[A bound at every distance]\label{fin:lem:small}
Let $D$ be a finite set with zero data on $B$ and let $x\in D\setminus B$. Then $\E^0_D[h(x)^2]\ge\varepsilon_t:=2t^4/(1+2t^4)$.
\steps{GB.S89.21}
\end{lemma}
\begin{proof}
Let $S:=D\setminus\{x\}$. By \eqref{fin:eq:cbcabs}, conditioning on $|h|=\zeta$ on $S$ gives at least the value obtained by conditioning on $h=0$ on $S$. In the latter case
$h(x)$ takes the values $-1,0,1$ with weights $t^a,1,t^a$, where $a\in\{1,\dots,4\}$ is the number of neighbours of $x$ in $D$; here $a\ge1$ because the component of $x$ meets
$B$. So the second moment is $2t^a/(1+2t^a)\ge\varepsilon_t$. Average over $\zeta$.
\steps{GB.S89.21, GB.S89.3}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fin:prop:var}, that is, of Theorem~\ref{thm:B} (iii)]
Replacing $\ell$ by its integer part we may assume that $\ell$ is an integer, and we may assume $d:=d(x,\partial D)\ge1$. Since $0\le\xi+\ell\le2\ell$,
Lemma~\ref{fin:lem:abs}~(b) gives $0\le\E^{\xi+\ell}_D[h(x)]\le2\ell$, and with \eqref{fin:eq:cbcabs} for $S=\emptyset$, as in~\cite[(5.1)]{DKMO},
\begin{equation}\label{fin:eq:var}
\mathrm{Var}^\xi_D(h(x))=\mathrm{Var}^{\xi+\ell}_D(h(x))\ge\E^{\xi+\ell}_D\bigl[h(x)^2\bigr]-4\ell^2\ge\E^0_D\bigl[h(x)^2\bigr]-4\ell^2 .
\end{equation}
It remains to bound $\E^0_D[h(x)^2]$ from below by $c(t)\log d$. By Lemma~\ref{fin:lem:small} it is at least $\varepsilon_t$.

Let $d\ge2$ and $m:=\lfloor d/2\rfloor$. Every vertex of $\Lambda_m(x)\cup\partial\Lambda_m(x)$ is at graph distance at most $2m-1\le d-1$ from $x$: either both coordinates of
the difference have modulus at most $m-1$, or one is $\pm m$ and the other has modulus at most $m-1$. Every vertex $y$ at graph distance at most $d-1$ from $x$
is in $D\setminus\partial D$: a shortest path from $x$ to $y$ starts in $D\setminus\partial D$, and as long as it is there its next vertex is in $D$, and hence in
$D\setminus\partial D$, since its distance to $x$ is smaller than $d$. So Lemma~\ref{lem:vn}~(b) applies and $\E^0_D[h(x)^2]\ge v_m$.

Let $c_v$ and $M_0$ be as in Lemma~\ref{fin:lem:growth}, and $d_0:=\max(6,M_0^2)$. If $d\ge d_0$, then $m\ge(d-1)/2\ge\sqrt d\ge M_0$, and so
$v_m\ge c_v\log m\ge\frac{c_v}2\log d$. If $1\le d<d_0$, then $\varepsilon_t\ge(\varepsilon_t/\log d_0)\log d$. The claim holds with
$c(t):=\min(c_v/2,\ \varepsilon_t/\log d_0)$.
\steps{GB.S89.22, GB.S89.3, GB.S89.4, GB.S89.10, GB.S89.20, GB.S89.21}
\end{proof}

\subsection{The two transfer matrices}\label{fin:ssec:interface}

We now set $t=1/\phi$. Hypothesis~\ref{hyp:Q} concerns the numbers $\Lambda_N(w)$ of Lemma~\ref{lem:perron}, the Perron eigenvalues of the transfer matrix $T_w$ that
adds a row to a cylinder of circumference $N$ in the sector of winding $w$. (They have nothing to do with the boxes $\Lambda_n$.) Section~\ref{sec:proofA} computes
instead the Perron eigenvalue $\Lambda_G(N,w)$ of the symmetric matrix $G_{N,w}$ of Definition~\ref{def:golden}. The two matrices differ only in how the weight of
the horizontal edges is shared between consecutive rows. What we use from Section~\ref{sec:proofA} is Theorem~\ref{thm:A}~(i) and~(ii), with the constants $C_1=19\log\phi$ and $C_A$ named there.
There is no condition on the parity of $N$ or $w$. \steps{GA.2, GA.6}

\begin{lemma}[The interface]\label{lem:interface}
Let $t=1/\phi$, and let $C_1$ and $C_A$ be the constants of Theorem~\ref{thm:A}.
\begin{enumerate}
\item[(a)] $\Lambda_N(w)=\Lambda_G(N,w)$ for all $N\ge3$ and $|w|<N$.
\item[(b)] Let $\alpha\in(0,\frac12)$, let $N\ge\max(3,\,2/(1-2\alpha))$ be an integer and $w_N:=2\lceil\alpha N\rceil$. Then $w_N<N$ and
\[
\frac1N\bigl[\log\Lambda_N(0)-\log\Lambda_N(w_N)\bigr]\ \le\ C_A\Bigl(2\alpha+\frac2N\Bigr)^2+\frac{2C_1}N .
\]
\end{enumerate}
\steps{GB.S89.30, GB.S89.31}
\end{lemma}
\begin{proof}
(a) is contained in Lemma~\ref{ba:lem:ident}. (b) We have $w_N<2\alpha N+2\le N$, so Corollary~\ref{ba:cor:Q} applies and gives the claim.
\steps{GB.S89.30, GB.S89.31, GA.2, GA.6, GA.7, GA.9}
\end{proof}

\subsection{Proof of Theorem~\ref{thm:G}}\label{sec:proofG}

\begin{proposition}[The quadratic bound at the golden point]\label{fin:prop:Q}
$\Delta_{1/\phi}(\alpha)\le4C_A\,\alpha^2$ for every $\alpha\in(0,\frac12)$. In particular Hypothesis~\ref{hyp:Q} holds at $t=1/\phi$.
\steps{GB.S89.32}
\end{proposition}
\begin{proof}
This is the second statement of Corollary~\ref{ba:cor:Q}: take the upper limit $N\to\infty$ in Lemma~\ref{lem:interface}~(b) at fixed $\alpha$.
\steps{GB.S89.32, GB.S123.5, GA.7}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:G}]
Since $\phi^2=\phi+1>2$, we have $0<1/\phi<2^{-1/2}$, so parts (i)--(iii) of Theorem~\ref{thm:B} are available at $t=1/\phi$. By
Proposition~\ref{fin:prop:Q} the hypothesis of parts (ii) and (iii) is satisfied there.

Proposition~\ref{fin:prop:circuits} gives the circuits: for all $k,\ell>0$ there are $c(k,\ell)>0$ and $n_1$ such that $\PP^\xi_D[O_{h\ge k}(n,2n)]\ge c(k,\ell)$
for all $n\ge n_1$, every finite $D$ containing $\Lambda_{2n}$, and all admissible data with $|\xi|\le\ell$ on $\partial D$, or on a non-empty subset of $\partial D$ that meets every
connected component of $D$. Proposition~\ref{fin:prop:var} gives the lower bound on the variance: there is $c>0$ such that
$\mathrm{Var}^\xi_D(h(x))\ge c\log d(x,\partial D)-4\ell^2$ for every finite $D$, every $x\in D$ and all admissible data with $|\xi|\le\ell$ on all of $\partial D$, where $d$ is the
graph distance of $\Z^2$ and the right side is read as $-\infty$ if $x\in\partial D$.
\steps{GB.S89.32, GB.S89.33, GB.S89.34, GB.S89.7, GB.S89.22, GB.S57.47, GA.6}
\end{proof}

For zero data the second statement reads $\mathrm{Var}^0_D(h(x))\ge c\log d(x,\partial D)$. The value $t=1/\phi$ enters the proof through
Theorem~\ref{thm:A} and through the inequality $1/\phi\le2^{-1/2}$. We do not claim a converse, namely that delocalisation implies Hypothesis~\ref{hyp:Q}. \steps{GB.S89.33}
\space%
\section{Shift-invariant Gibbs measures}\label{gm:sec}

The theorems proved so far concern finite domains. This section draws a consequence for the model on all of $\Z^2$: if $t\le2^{-1/2}$ and the smallest second moment $v_m$ of~\eqref{fin:eq:vn} tends to infinity with the scale, then no Gibbs measure of the model is
invariant under two independent translations (Theorem~\ref{gm:thm:nogibbs}). By Lemma~\ref{fin:lem:growth} this applies under Hypothesis~\ref{hyp:Q}, and so at $t=1/\phi$; this is Corollary~\ref{gm:cor:nogibbs}.
At $t=1/\phi$ this is, for the present model, the statement conjectured for the square lattice in~\cite[Section~4.2]{Lam22}; the conjecture concerns a class of potentials that contains this model for $\frac12\le t\le1$, and we obtain it at this one value of $t$ only.
The argument of this section was proposed, in outline, in a referee report on an earlier version of this paper written by an AI system of another model family; how it was checked, and what was changed, is described in Appendix~\ref{app:produced}.

The idea is to play an invariant measure against the finite-volume bound. Suppose that there is an invariant Gibbs measure; by averaging over finitely many translates we may take it invariant under all translations, and then ergodic. Two things are then known about it. Its height at a vertex has a finite second moment. And one of the two sets $\{h<0\}$ and $\{h\ge0\}$ has no infinite cluster, since in the plane both cannot
percolate at the same time. Say it is $\{h<0\}$. If we explore the surface from far away, following the negative heights, the exploration stops before it reaches a given box, and what remains around the box is a finite domain whose boundary heights are all $\ge0$. The second moment at the centre of the box is then at least what it would be with zero boundary data, that is, at
least $v_m$, for every $m$. This contradicts its being finite.

We do not apply Theorem~\ref{thm:B}~(iii) with the boundary heights as data. Its bound contains the term $-4\ell^2$, where $\ell$ bounds the data, and the heights that the exploration finds have a sign but no bound. What is used instead is the comparison of one-signed data with zero data.

The difficulty lies in the statement that $\{h<0\}$ and $\{h\ge0\}$ do not both percolate. The proof that we follow starts from the uniqueness of the infinite cluster, and this is usually shown by opening a box: one changes the configuration inside the box and connects several infinite clusters there. Here the constraint $|h(u)-h(v)|\le1$ stands in the way.
A vertex with a neighbour of height $-2$ cannot be given a height $\ge0$, whatever one does at the vertex itself. We therefore raise the surface in a whole box at once, to the height of a cone that stands on the boundary of the box (Lemma~\ref{gm:lem:cone}).

In contrast to the rest of the paper, this section relies on printed theorems of some depth, by Sheffield~\cite{She05} and by Duminil-Copin, Raoufi and Tassion~\cite{DCRT19}, which we quote without proof. One further theorem of~\cite{She05}, which could replace a step of the argument, contains what we take to be a misprint in a hypothesis; it is discussed in Remark~\ref{gm:rem:misprint} and is not cited in the proof. Theorems~\ref{thm:G}, \ref{thm:B} and~\ref{thm:A} do not depend on this section.

\subsection{Definition and statement}\label{gm:ssec:statement}

A \emph{height function on $\Z^2$} is a function $h:\Z^2\to\Z$ with $|h(u)-h(v)|\le1$ for all nearest neighbours $u,v$. For a finite set $V\subset\Z^2$ let
\[
\partial^+V:=\{u\in\Z^2\setminus V:\ u\text{ has a nearest neighbour in }V\},\qquad \overline V:=V\cup\partial^+V .
\]
This is the outer vertex boundary of Definition~\ref{def:model}; for a box, $\partial^+\Lambda_n=\partial\Lambda_n$ in the notation of Definition~\ref{def:boxes}.

\begin{definition}[Gibbs measures]\label{gm:def:gibbs}
A \emph{Gibbs measure} of the model with weight $t$ is a probability measure $\mu$ on the set of height functions on $\Z^2$, with the $\sigma$-field generated by the maps $h\mapsto h(x)$, such that for every finite non-empty $V\subset\Z^2$, conditionally on the heights off $V$, the restriction of $h$ to $\overline V$ has the law
$\PP^\xi_{\overline V}$ of Definition~\ref{def:model}, with data $\xi:=h|_{\partial^+V}$ on $\partial^+V$. Let $\mathcal L\subset\Z^2$ be a sublattice of rank two. The measure $\mu$ is \emph{$\mathcal L$-invariant} if $h$ and $h(\,\cdot+w)$ have the same law for every $w\in\mathcal L$, and an $\mathcal L$-invariant measure is \emph{$\mathcal L$-ergodic} if every event that is invariant
under these translations has probability $0$ or $1$.
\end{definition}

\begin{theorem}[Divergence of the second moment excludes invariant Gibbs measures]\label{gm:thm:nogibbs}
Let $0<t\le2^{-1/2}$ and suppose that $v_m\to\infty$ as $m\to\infty$, with $v_m$ as in~\eqref{fin:eq:vn}. Then there is no Gibbs measure that is invariant under the translations of a sublattice of $\Z^2$ of rank two.
\end{theorem}
By Lemma~\ref{fin:lem:zero}, $v_N\ge v_n-1$ for $N\ge n$, so that $v_m\to\infty$ as soon as $v_m$ is unbounded.

\begin{proof}[Proof of Corollary~\ref{gm:cor:nogibbs}, given Theorem~\ref{gm:thm:nogibbs}]
Under Hypothesis~\ref{hyp:Q} at $t\in(0,2^{-1/2}]$ Lemma~\ref{fin:lem:growth} gives $v_m\ge c_v\log m$ for all large $m$, so that Theorem~\ref{gm:thm:nogibbs} applies. For $t=1/\phi$ we have $t<2^{-1/2}$, and the hypothesis holds by Proposition~\ref{fin:prop:Q}.
\end{proof}

\begin{remark}[What is not claimed]\label{gm:rem:limits}
The theorem does not say that the model has no Gibbs measure. For every $t\in(0,1]$ the point mass on the height function $h_0(x,y)=x$ is one. Indeed, let $V$ be finite, let $(x,y)\in V$, and let $h=h_0$ off $V$. The row of $(x,y)$ leaves $V$ on the left at a vertex $(x-i,y)$ and on the right at a vertex $(x+j,y)$, with $i,j\ge1$, so that
$h(x,y)\le(x-i)+i=x$ and $h(x,y)\ge(x+j)-j=x$. So $h_0$ is the only height function with these values off $V$. This measure is invariant under the vertical translations; two independent translations are therefore needed in the theorem. Nor does the theorem exclude \emph{gradient} Gibbs measures, that is, laws of the height differences only: the
differences of $h_0$ are invariant under all translations.
\end{remark}

\subsection{The plan, and what is taken from the literature}\label{gm:ssec:plan}

The proof uses the following two facts about an ergodic measure. They hold in the whole range $0<t\le1$; the restriction $t\le2^{-1/2}$ enters only in the comparison~\eqref{gm:eq:compare}, in both of its inequalities.

\begin{proposition}[Two facts on ergodic Gibbs measures]\label{gm:prop:inputs}
Let $0<t\le1$ and let $\mu$ be a Gibbs measure that is $\Z^2$-invariant and $\Z^2$-ergodic.
\begin{enumerate}
\item[(a)] $\E_\mu[h(x)^2]<\infty$ for every $x\in\Z^2$.
\item[(b)] Either $\mu$-almost surely $\{h<0\}$ has no infinite cluster, or $\mu$-almost surely $\{h\ge0\}$ has none.
\end{enumerate}
\end{proposition}
Here and below, a \emph{cluster} of a set of vertices is a connected component of the graph that it induces in $\Z^2$ with nearest-neighbour edges. Table~\ref{gm:tab:stages} lists the stages of the proof with the printed results on which they rest.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}@{}}
\toprule
Stage & Purpose & Printed results used\\
\midrule
exploration and comparison (Section~\ref{gm:ssec:proof}) & derive the theorem from Proposition~\ref{gm:prop:inputs} & \cite[Lemma~3.2.4]{She05} (ergodic decomposition)\\[2pt]
extremality (Lemma~\ref{gm:lem:extremal}) & finite moments, hence Proposition~\ref{gm:prop:inputs}~(a), and positive association in infinite volume & \cite[Theorems~6.3.1, 8.7.3, 9.1.1, Lemmas~4.2.3, 8.2.5, 9.2.1]{She05}; \cite[Theorem~5.1, Corollaries~5.2, 5.3]{Lam22}\\[2pt]
cone (Lemma~\ref{gm:lem:cone}) & make $h\ge0$ on a large box at the price of a positive factor in the probability & none (part~(d) uses Lemma~\ref{gm:lem:extremal})\\[2pt]
uniqueness (Lemma~\ref{gm:lem:unique}) & each of $\{h<0\}$, $\{h\ge0\}$ has at most one infinite cluster & none (argument of~\cite{BK89})\\[2pt]
no coexistence (Section~\ref{gm:ssec:coexist}) & not both have one: Proposition~\ref{gm:prop:inputs}~(b) & \cite[Theorem~1.5]{DCRT19}\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Theorem~\ref{gm:thm:nogibbs}.}\label{gm:tab:stages}
\end{table}

\paragraph{Credit.} The argument is put together from two papers. Its skeleton is Section~5 of Lammers~\cite{Lam22}: an invariant Gibbs measure is extremal, hence has log-concave one-point laws and is positively associated; the exploration along one of the two level sets; the cone; and the exclusion of coexistence. The last step, in which the second moment
under the invariant measure is compared with that for zero boundary data, is the second half of the proof of Theorem~2.7 of Lammers and Ott~\cite[p.~85]{LO24}. Neither paper gives the theorem as it stands. The delocalisation theorem of~\cite{Lam22} is for graphs of maximum degree three, and derives the contradiction from the mean of $h$ and not from its second moment; at the last stage it uses that degree. The
theorem of~\cite{LO24} is for symmetric potentials that are finite at every integer and super-Gaussian \cite[Definition~2.3]{LO24}, which excludes the constraint $|h(u)-h(v)|\le1$. Our changes are these. The comparison with zero data rests on Proposition~\ref{prop:absfkg}, which holds under the constraint for $t\le2^{-1/2}$. The cone, which in~\cite[proof of Lemma~5.6]{Lam22} is used for heights
that change by an odd amount across every edge (and is invoked there on p.~547 for other potentials), is written out here for heights that may stay constant, and we read off from it that it opens exactly a box; this is what the count of~\cite{BK89} needs. Finally, the theorems that exclude coexistence concern percolation on edges together with its dual, or two sets that are both connected; we connect them with the clusters of $\{h<0\}$ and $\{h\ge0\}$ by filling holes.

\subsection{Proof of Theorem~\ref{gm:thm:nogibbs} from the two facts}\label{gm:ssec:proof}

\begin{proof}[Proof of Theorem~\ref{gm:thm:nogibbs}]
Suppose that there is a Gibbs measure $\mu_0$ that is invariant under a sublattice $\mathcal L$ of rank two.

\emph{Reduction to all translations.} For $w\in\Z^2$ let $\mu_w$ be the law of $h(\,\cdot+w)$ under $\mu_0$. By the invariance of $\mu_0$ it depends only on the coset of $w$ modulo $\mathcal L$. Let $D\subset\Z^2$ contain one element of each of the finitely many cosets, and put
\[
\bar\mu:=\frac1{|D|}\sum_{w\in D}\mu_w .
\]
The translation by a vector $v\in\Z^2$ turns $\mu_w$ into $\mu_{w+v}$, and $w\mapsto w+v$ permutes the cosets. So $\bar\mu$ is $\Z^2$-invariant. It is a Gibbs measure: each $\mu_w$ is one, because translations carry the laws $\PP^\xi_{\overline V}$ into each other; and Definition~\ref{gm:def:gibbs} requires, for every finite non-empty $V$, every event $A$ that depends on the heights
on $\overline V$ and every event $B$ determined by the heights off $V$, that the probability of $A\cap B$ be the integral over $B$ of $\PP^\xi_{\overline V}(A)$ with $\xi=h|_{\partial^+V}$, a condition that is linear in the measure and therefore passes to averages. The measure $\bar\mu$ is a mixture of $\Z^2$-invariant and $\Z^2$-ergodic Gibbs measures \cite[Lemma~3.2.4, pp.~31--32, in the form for invariant
measures]{She05}. So there is a Gibbs measure $\mu$ that is $\Z^2$-invariant and $\Z^2$-ergodic. From now on we use only $\mu$; in particular we do not claim positive association for $\bar\mu$, since mixing need not preserve it.

\emph{Choice of the sign.} The weight does not
change under $h\mapsto-1-h$. This map exchanges $\{h<0\}$ and $\{h\ge0\}$ and turns $\mu$ into a measure with the same properties. By Proposition~\ref{gm:prop:inputs}~(b) we may therefore assume that $\mu$-almost surely $\{h<0\}$ has no infinite cluster.

\emph{Exploration.} Fix $m\ge1$ and let $N>m+1$. Reveal the heights off $\Lambda_N$. Then, as long as some vertex that has not been revealed has a revealed neighbour of negative height, reveal the height of the first such vertex, in an order of $\Lambda_N$ fixed beforehand. The procedure stops after finitely many steps; let $R\supset\Z^2\setminus\Lambda_N$ be the set of revealed vertices. Since every
decision is based on revealed heights, for each possible value $A$ of $R$ the event $\{R=A\}$ is determined by the heights on $A$. Let
\[
G_N:=\{R\cap\Lambda_m=\emptyset\}.
\]
If a vertex of $\Lambda_m$ is revealed, then it has a neighbour of negative height that was revealed before it. This neighbour is off $\Lambda_N$ or was itself revealed because of an earlier one, and so on. So there is a path in $\{h<0\}$ from the complement of $\Lambda_N$ to a vertex of $\Lambda_m\cup\partial\Lambda_m$. The clusters of $\{h<0\}$ that meet the finite set
$\Lambda_m\cup\partial\Lambda_m$ are almost surely finite, and there are finitely many of them; so almost surely there is no such path once $N$ is large. Hence $\mu(G_N)\to1$ as $N\to\infty$.

\emph{The unexplored domain.} On $G_N$ let $U$ be the connected component of $\Z^2\setminus R$ that contains the connected set $\Lambda_m$. It is contained in $\Lambda_N$. A vertex of $\partial^+U$ is revealed, since otherwise it would belong to $U$; and its height is $\ge0$, since otherwise its neighbour in $U$ would have been revealed. The set $U$ is a function of $R$, and
$\{R=A\}$ and the heights on $\partial^+U\subset A$ are determined by the heights off $U$. There are finitely many possible sets $A$. So the defining property of a Gibbs measure, applied to $V=U$ for each of them, shows: conditionally on $R$ and on the heights off $U$, on the event $G_N$ the law of $h$ on $\overline U$ is $\PP^\xi_{\overline U}$ with data $\xi:=h|_{\partial^+U}\ge0$.

\emph{Comparison.} We claim that on $G_N$
\begin{equation}\label{gm:eq:compare}
\E^\xi_{\overline U}\bigl[h(0)^2\bigr]\ \ge\ \E^0_{\overline U}\bigl[h(0)^2\bigr]\ \ge\ v_m .
\end{equation}
The first inequality is Lemma~\ref{fin:lem:abs}~(a), with no conditioning ($S=\emptyset$), for the data $0\le\xi$ and the non-decreasing function $h(0)^2$ of $|h|$; this uses $t\le2^{-1/2}$. The second, whose proof uses it as well, is Lemma~\ref{lem:vn}~(b) for the domain $\overline U$, the point $x=0$, the scale $m$ and zero data on $B=\partial^+U$. Its hypotheses hold: $\Lambda_m\subset U$ gives
$\Lambda_m\cup\partial\Lambda_m\subset\overline U$, the set $\partial^+U$ does not meet $\Lambda_m$, and $\overline U$ is connected and meets $\partial^+U$.

Taking expectations we obtain $\E_\mu[h(0)^2]\ge v_m\,\mu(G_N)$. Let $N\to\infty$ and then $m\to\infty$. As $v_m\to\infty$, $\E_\mu[h(0)^2]=\infty$, which contradicts Proposition~\ref{gm:prop:inputs}~(a).
\end{proof}
The exploration is that of~\cite[Lemma~5.5]{Lam22}, where it serves to show that the mean of $h(0)$ is $\ge0$. The comparison~\eqref{gm:eq:compare} is the step of~\cite[p.~85]{LO24} in the form that our model allows.

\subsection{Extremality, moments and positive association}\label{gm:ssec:extremal}

An event is a \emph{tail event} if for every finite $V$ it is determined by the heights off $V$. A Gibbs measure for which all tail events have probability $0$ or $1$ is called \emph{extremal}. For an extremal measure, properties of the finite-volume laws such as log-concavity and positive association pass to the limit. The next lemma says that ergodic measures are extremal. For heights in the plane this is a deep theorem
of Sheffield about height \emph{differences}; the lemma adds the passage from differences to heights.

\begin{lemma}[Ergodic measures are extremal]\label{gm:lem:extremal}
Let $0<t\le1$ and let $\mu$ be an $\mathcal L$-invariant and $\mathcal L$-ergodic Gibbs measure, $\mathcal L$ of rank two.
\begin{enumerate}
\item[(a)] $\mu$ is extremal.
\item[(b)] For every $x$ the law of $h(x)$ under $\mu$ is log-concave. There are $C,c>0$ with $\mu(|h(x)|>s)\le Ce^{-cs}$ for all $x\in\Z^2$ and $s\ge0$. In particular $\E_\mu[h(x)^2]<\infty$.
\item[(c)] $\mu(A\cap B)\ge\mu(A)\,\mu(B)$ for all increasing events $A$ and $B$, whether or not they depend on finitely many heights only.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This is \cite[Theorem~5.1]{Lam22}. It is stated there for every convex symmetric potential on the integers that may take the value $+\infty$ \cite[Definition~2.3]{Lam22}, and on every shift-invariant planar graph; no condition on the degree is made at that point. Our potential is $\mathsf V(0)=0$, $\mathsf V(\pm1)=\log(1/t)\ge0$ and $\mathsf V(k)=\infty$ for $|k|\ge2$. In~\cite{Lam22} the theorem is
derived in one sentence from Sheffield's theorem on gradient measures. Since much rests on it, we write the derivation out.

In the terminology of~\cite[Section~1.1.4]{She05} $\mathsf V$ is a Lipschitz simply attractive potential; values in $[0,\infty]$ are allowed there. A \emph{gradient Gibbs measure} is the analogue of a Gibbs measure for the law of the height differences, and the \emph{slope} of an invariant one is the vector $u$ for which $h(w)-h(0)$ has mean $\langle u,w\rangle$ for every $w\in\mathcal L$. The law
$\mu^\nabla$ of the height differences under $\mu$ is an $\mathcal L$-ergodic gradient Gibbs measure. Its slope is $0$: for $w\in\mathcal L$ and $j\ge1$ the variable $(h(jw)-h(0))/j$ is bounded, it has mean $\langle u,w\rangle$, and it tends to $0$ in probability as $j\to\infty$, because $h(jw)$ and $h(0)$ have the same law; so $\langle u,w\rangle=0$ for all $w\in\mathcal L$. The slope $0$ lies in
the open set $U_\Phi$ of slopes to which Sheffield's theorems apply, because this set contains all $u$ with $|u_1|,|u_2|<1$: the linear functions with these slopes have finite energy \cite[Lemma~4.2.3]{She05}. By the variational principle \cite[Theorem~6.3.1]{She05}, which covers Lipschitz simply attractive potentials with integer heights, $\mu^\nabla$ is a minimal gradient phase. By \cite[Theorem~9.1.1]{She05} it is
extremal: every tail event that is invariant under $h\mapsto h+1$ has $\mu$-probability $0$ or $1$.

It remains to pass from differences to heights. Let $H(h)$ be the lower limit, as $n\to\infty$, of the average of $h$ over $\Lambda_n$. Clearly $H(h+k)=H(h)+k$ for $k\in\Z$, and $H$ does not change if $h$ is changed at finitely many vertices. Since $\mu^\nabla$ is the law of the differences under a Gibbs measure (it is \emph{smooth}), and is a minimal phase of slope $0$, \cite[Theorem~8.7.3]{She05} states that $H$ is a
height offset variable in the sense of~\cite[Section~8.4]{She05}; this means, besides the two properties just named, that $H$ is almost surely finite and, the slope being $0$, almost surely unchanged by the translations of $\mathcal L$. By ergodicity there is a constant $c_0$ with $H=c_0$ $\mu$-almost surely. Now let $A$ be a tail event, and put
\[
A':=\bigcup_{j\in\Z}\bigl\{h:\ H(h)=c_0+j\ \text{ and }\ h-j\in A\bigr\}.
\]
This is a tail event, because each of the countably many sets in the union is one; and it is invariant under $h\mapsto h+1$, which only shifts the index $j$. So $\mu(A')\in\{0,1\}$ by the preceding paragraph. As $H=c_0$ almost surely, $\mu(A)=\mu(A')$.

(b) For extremal Gibbs measures the law of $h(x)$ is log-concave with exponentially decreasing tails \cite[Lemma~8.2.5 and its proof]{She05}, \cite[Corollary~5.2]{Lam22}. By invariance there are only finitely many different laws among those of the $h(x)$, $x\in\Z^2$, so that $C$ and $c$ can be chosen uniformly.

(c) This is \cite[Lemma~9.2.1]{She05}, \cite[Corollary~5.3]{Lam22}: in finite volume it is Proposition~\ref{prop:fkg}, and since $\mu$ is extremal, for every event $A$ the conditional probabilities of $A$ given the heights off $\Lambda_n$ converge to $\mu(A)$ almost surely.
\end{proof}
Part~(b) contains Proposition~\ref{gm:prop:inputs}~(a). Part~(c) concerns $h$ and not $|h|$; positive association of $|h|$ is used in this section only in finite domains, for~\eqref{gm:eq:compare}.

\subsection{Technical part: why the two level sets do not both percolate}\label{gm:ssec:coexist}

This subsection proves Proposition~\ref{gm:prop:inputs}~(b), in three steps: the cone, the uniqueness of the infinite cluster, and the exclusion of coexistence. Recall that $\Lambda_n=\{|v|\le n-1\}$ with $|\cdot|$ the sup-norm, and that $|v|=n$ on $\partial\Lambda_n$.

\paragraph{Raising the surface to a cone.} Let $n\ge1$, let $h$ be a height function on $\Z^2$ and let $m_n:=\min_{\partial\Lambda_n}h$. We put
\[
h^{(n)}(v):=\max\bigl(h(v),\ m_n+n-|v|\bigr)\quad(v\in\Lambda_n),\qquad h^{(n)}(v):=h(v)\quad(v\notin\Lambda_n).
\]
The second function in the maximum is a cone whose value on $\partial\Lambda_n$ is the smallest height found there. If this height is not too negative, the cone is $\ge0$ on a large box.

\begin{lemma}[The cone]\label{gm:lem:cone}
\begin{enumerate}
\item[(a)] $h^{(n)}$ is a height function, it is equal to $h$ off $\Lambda_n$, and $h^{(n)}\ge h$.
\item[(b)] If $m_n\ge-n$, then $\{h^{(n)}\ge0\}=\{h\ge0\}\cup\Lambda_p$ with $p:=\min(n,\,n+m_n+1)\ge1$.
\item[(c)] Let $0<t\le1$ and let $\mu$ be a Gibbs measure. If $B$ is an event with $\mu(h^{(n)}\in B)>0$, then $\mu(B)>0$.
\item[(d)] Let $\mu$ be as in Lemma~\ref{gm:lem:extremal}. Then $\mu$-almost surely $m_n\ge-n/2$ for infinitely many $n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The function $v\mapsto m_n+n-|v|$ changes by at most $1$ along every edge, and on $\partial\Lambda_n$ it equals $m_n\le h$. So on $\Lambda_n\cup\partial\Lambda_n$ the function $h^{(n)}$ is the maximum of two functions that change by at most $1$ along edges, and on $\partial\Lambda_n$ it is $h$. No edge joins $\Lambda_n$ to a vertex outside $\Lambda_n\cup\partial\Lambda_n$.

(b) For $v\in\Lambda_n$ the cone is $\ge0$ at $v$ if and only if $|v|\le n+m_n$. Together with $|v|\le n-1$ this is $|v|\le p-1$.

(c) Conditionally on the heights off $\Lambda_n$, finitely many height functions are possible, namely those that agree with the given heights off $\Lambda_n$, and each of them has positive probability, since $t>0$. If $\mu(h^{(n)}\in B)>0$, then with positive probability the heights off $\Lambda_n$ are such that $g^{(n)}\in B$ for one of these
functions $g$. By~(a) $g^{(n)}$ is itself one of them. So the conditional probability of $B$ is positive with positive probability.

(d) By Lemma~\ref{gm:lem:extremal}~(b) and a union bound over the $4(2n-1)$ vertices of $\partial\Lambda_n$, $\mu(m_n<-n/2)\le8nCe^{-cn/2}\to0$. So the event that $m_n\ge-n/2$ for infinitely many $n$ has probability at least $\limsup_n\mu(m_n\ge-n/2)=1$.
\end{proof}
Part~(c) takes the place of insertion tolerance. For $t=1$ all height functions with the same values off $\Lambda_n$ are equally likely; for $t<1$ they are not, but only positivity is needed.

\begin{lemma}[Uniqueness of the infinite cluster]\label{gm:lem:unique}
Let $0<t\le1$ and let $\mu$ be an $\mathcal L$-invariant and $\mathcal L$-ergodic Gibbs measure, $\mathcal L$ of rank two. Then $\mu$-almost surely each of the sets $\{h\ge0\}$ and $\{h<0\}$ has at most one infinite cluster.
\end{lemma}
The proof follows Burton and Keane~\cite[Theorem~2]{BK89}: if there were several infinite clusters, a box could be opened that connects them; if there were infinitely many, such boxes would have a positive density, and a cluster would branch more often than its intersection with the boundary of a large box allows. Their theorem assumes finite energy: every change of the random set in
a finite box turns events of positive probability into events of positive probability. The constraint on the heights does not give us this property, and Lammers~\cite[Lemma~5.6]{Lam22} replaces it by the cone. Our boxes are the boxes $\Lambda_p$ of Lemma~\ref{gm:lem:cone}~(b), which lie entirely in $\{h^{(n)}\ge0\}$. This matters for the count: a box in which a cluster has several separate pieces may leave three infinite pieces when it is removed without being a place where the cluster branches, and
arbitrarily many disjoint boxes of this kind can belong to a single branching.
\begin{proof}
The claim for $\{h<0\}$ is the claim for $\{h\ge0\}$ under the law of $-1-h$, which has the same properties as $\mu$. Let $\mathcal N\in\{0,1,2,\dots\}\cup\{\infty\}$ be the number of infinite clusters of $\{h\ge0\}$. It is invariant under translations, hence almost surely constant.

\emph{The case $2\le\mathcal N<\infty$.} Choose $m$ such that with positive probability $\Lambda_m$ meets all infinite clusters of $\{h\ge0\}$. By Lemma~\ref{gm:lem:cone}~(d) there is an $n\ge2m$ such that with positive probability in addition $m_n\ge-n/2$. Then $p\ge\min(n,\frac n2+1)\ge m$, so that $\Lambda_p\supset\Lambda_m$, and by Lemma~\ref{gm:lem:cone}~(b)
$\{h^{(n)}\ge0\}=\{h\ge0\}\cup\Lambda_p$. An infinite cluster of this set still has an infinite component when the finite set $\Lambda_p$ is removed; so it contains an infinite cluster of $\{h\ge0\}$. All of these are joined through the connected set $\Lambda_p$. Hence $\{h^{(n)}\ge0\}$ has exactly one infinite cluster. By Lemma~\ref{gm:lem:cone}~(c) $\mu(\mathcal N=1)>0$, a contradiction.

\emph{The case $\mathcal N=\infty$: branching boxes exist.} For $p\ge1$ let $F_p$ be the event that $\Lambda_p\subset\{h\ge0\}$ and that the cluster $C$ of $\{h\ge0\}$ that contains $\Lambda_p$ is such that $C\setminus\Lambda_p$ has at least three infinite components. Choose $m$ such that with positive probability $\Lambda_m$ meets three infinite clusters $C_1,C_2,C_3$ of $\{h\ge0\}$, and then $n\ge2m$ such that with
positive probability also $m_n\ge-n/2$. In this case let $C$ be the cluster of $\{h^{(n)}\ge0\}=\{h\ge0\}\cup\Lambda_p$ that contains $\Lambda_p\supset\Lambda_m$. It contains $C_1$, $C_2$ and $C_3$. Each $C_i\setminus\Lambda_p$ has an infinite component, and components for different $i$ are not joined in $C\setminus\Lambda_p\subset\{h\ge0\}$. So $h^{(n)}\in F_p$, for a random $p\in\{m,\dots,n\}$. For one fixed
$p$ this has positive probability, and Lemma~\ref{gm:lem:cone}~(c) gives $\mu(F_p)>0$.

\emph{Branching boxes have positive density.} Fix this $p$. The boxes $\Lambda_p+w$ with $w\in2p\,\mathcal L$ are disjoint, and there is $c>0$ such that for all large $r$ at least $cr^2$ of them are contained in $\Lambda_r$. Call such a box $z=\Lambda_p+w\subset\Lambda_r$ a \emph{branching box} if $h(\,\cdot+w)\in F_p$. By invariance the expected number of branching boxes in
$\Lambda_r$ is at least $cr^2\mu(F_p)$.

\emph{There are few branching boxes.} We show that there are never more than $|\partial\Lambda_r|=4(2r-1)$ branching boxes in $\Lambda_r$; for large $r$ this is a contradiction. A branching box is contained in exactly one cluster of $\{h\ge0\}$. Fix a cluster $C$ that contains at least one, and let $Y:=C\cap\partial\Lambda_r$. Contract each of the branching boxes contained in $C$ to one vertex (by definition they lie in $\Lambda_r$, so there are finitely many), and let $C'$ be the connected graph
that $C$ becomes. Let $z$ be one of these boxes. The others are connected and disjoint from $z$, so each of them lies in one component of $C\setminus z$, and the components of $C'\setminus z$ correspond to those of $C\setminus z$. At least three of them are infinite. Each of these contains a vertex adjacent to $z\subset\Lambda_r$ and vertices outside $\Lambda_r$, and therefore contains a vertex of $\partial\Lambda_r$, that is, of
$Y$. Now take a spanning tree of $C'$ and let $\mathcal S$ be the smallest subtree that contains the finite non-empty set $Y$; it is finite, and all its leaves are in $Y$. As $Y$ has points in three different components of $C'\setminus z$, the vertex $z$ belongs to $\mathcal S$ and has degree at least $3$ in it. A finite tree has fewer vertices of degree at least $3$ than leaves. So $C$
contains at most $|Y|$ branching boxes. Different clusters have disjoint sets $Y$, and summing over them gives the claim.
\end{proof}

\paragraph{Excluding coexistence.} The theorem that we need says that in the plane a positively associated and invariant random set and its complement cannot both be infinite and connected. The sets $\{h\ge0\}$ and $\{h<0\}$ need not be connected, even if each of them has only one infinite cluster. We therefore fill the holes of one of them, in a way that respects the order of height functions.

\begin{proof}[Proof of Proposition~\ref{gm:prop:inputs}~(b)]
The events that $\{h<0\}$ has an infinite cluster and that $\{h\ge0\}$ has one are invariant under all translations, so each has probability $0$ or $1$. Suppose that both have probability $1$. By Lemma~\ref{gm:lem:unique} each set then has almost surely exactly one infinite cluster.

\emph{The filled set.} For every height function $h$ let $C^-(h)$ be the union of the infinite clusters of $\{h<0\}$ and $C^+(h)$ that of the infinite clusters of $\{h\ge0\}$, and let
\[
T(h):=\text{the union of those connected components of }\Z^2\setminus C^-(h)\text{ that meet }C^+(h).
\]
The set $T(h)$ is increasing in $h$. Indeed, let $h\le h'$. Then $\{h'<0\}\subset\{h<0\}$ and $\{h\ge0\}\subset\{h'\ge0\}$, hence $C^-(h')\subset C^-(h)$ and $C^+(h)\subset C^+(h')$. A component of $\Z^2\setminus C^-(h)$ that meets $C^+(h)$ is a connected subset of $\Z^2\setminus C^-(h')$ that meets $C^+(h')$, so it is contained in $T(h')$.

Almost surely $T$ and $\Z^2\setminus T$ are both infinite and connected. For $C^+$ is infinite, connected and disjoint from $C^-$, so that $T$ is the one component of $\Z^2\setminus C^-$ that contains it. And $\Z^2\setminus T$ consists of the infinite connected set $C^-$ and of the other components of $\Z^2\setminus C^-$, each of which has a neighbour in $C^-$.

\emph{From vertices to edges.} Let $\omega$ be the set of edges of $\Z^2$ with both ends in $T$, and $\omega^*$ the set of the dual edges of all other edges. Almost surely $\omega$ has exactly one infinite component, because $T$ is infinite and connected and every edge of $\omega$ joins two vertices of $T$. So has $\omega^*$: every edge that is not in $\omega$ has an end point outside $T$, so that its dual edge is one of the four dual edges around a vertex of
$\Z^2\setminus T$; these four belong to $\omega^*$ and form a cycle; the cycles of two neighbours have a dual edge in common; and $\Z^2\setminus T$ is infinite and connected. Hence the edges of $\omega^*$ form one infinite component.

\emph{The contradiction.} The law of $\omega$ is invariant under all translations of $\Z^2$, since $\mu$ is. As $T$ is increasing in $h$ and $\omega$ is increasing in $T$, for every increasing set $\mathcal A$ of edge configurations $\{\omega\in\mathcal A\}$ is an increasing event for $h$. So Lemma~\ref{gm:lem:extremal}~(c) gives $\mu(\omega\in\mathcal A\cap\mathcal B)\ge\mu(\omega\in\mathcal A)\,\mu(\omega\in\mathcal B)$ for all increasing sets $\mathcal A$, $\mathcal B$. By
a theorem of Duminil-Copin, Raoufi and Tassion \cite[Theorem~1.5]{DCRT19}, on a planar, locally finite, doubly periodic graph there is no translation-invariant measure on sets of edges that is positively associated in this sense and for which almost surely $\omega$ and $\omega^*$ both have a unique infinite component. This contradiction proves~(b).
\end{proof}

\begin{remark}[Other sublattices, and a misprint]\label{gm:rem:misprint}
Lemmas~\ref{gm:lem:extremal} and~\ref{gm:lem:unique} hold for every sublattice $\mathcal L$ of rank two, and the reduction to $\Z^2$-invariant measures in Section~\ref{gm:ssec:proof} could be avoided with a theorem of Sheffield \cite[Theorem~9.3.1]{She05} on random subsets of $\Z^2$, which is stated for invariance under $\mathcal L$. As we read it, it implies that a positively associated random set with an $\mathcal L$-invariant law cannot have the property that
almost surely the set and its complement are both infinite and connected; applied to $T$, it gives Proposition~\ref{gm:prop:inputs}~(b) for $\mathcal L$-ergodic measures. The first hypothesis of that theorem reads, in print, that the measure $\rho$ satisfies the FKG inequality, ``i.e., there exist no two increasing events $A$ and $B$ of $\Gamma$ for which $\rho(A)\rho(B)<\rho(A\cap B)$''. We take the direction of this inequality to be a misprint and
read $\rho(A)\rho(B)>\rho(A\cap B)$, so that the hypothesis is positive association: this is the FKG inequality as defined in \cite[Section~9.2, p.~130]{She05}, and it is what is verified where the theorem is applied \cite[p.~134]{She05}. As printed, the condition with $A=B$ would leave only increasing events of probability $0$ or $1$. The statement of \cite[Theorem~9.1.1]{She05}, which we use in Lemma~\ref{gm:lem:extremal} and which is derived there from Theorem~9.3.1, does not contain this inequality.
\end{remark}
\space%
\section{The golden point: Bethe ansatz and the quadratic tilt bound}\label{ba:sec:main}

This section proves Theorem~\ref{thm:A}: at $t=1/\phi$ the free energy of the model on a cylinder is, up to an error $O(1/W)$ on
circumference $W$, an explicit function $p$ of the slope, and $p(0)-p(\nu)\le C\nu^2$ near slope zero. This gives
Hypothesis~\ref{hyp:Q}, the only information about $t=1/\phi$, besides $t\le2^{-1/2}$, that the rest of the paper uses. %
The one idea is \emph{fusion}. The row-to-row transfer matrix of Lipschitz heights is not a six-vertex transfer matrix, but at
$t=1/\phi$ it is, up to normalisation, an additive scalar and a diagonal change of basis, the product of two commuting six-vertex transfer matrices, restricted to a symmetric subspace. The six-vertex
matrices act on a chain with twice as many sites, and they can be treated by the Bethe ansatz.

For the six-vertex model with weights $a=b=1$ the corresponding input of \cite{DKMO} is their Theorem~1.6, taken from
\cite{DKKMT}. It cannot be quoted here, for a reason that is also the source of the main difficulty: fusion
produces a \emph{staggered} chain, whose odd and even columns carry different weights, while \cite{DKKMT} treats the homogeneous
one. We therefore carry out every stage for the staggered chain. Where the argument of \cite{DKKMT} carries over we follow it and say so. The main differences are that the
eigenvector is built by the algebraic Bethe ansatz (\cite{DKKMT} uses the coordinate form), that existence and uniqueness of
the roots come from the variational function of Yang and Yang \cite[(27)]{YY66}, the Yang--Yang action (an alternative that \cite[Remark~13]{DKKMT} indicates), that the proof that the Bethe
eigenvalue is the largest one starts from another point (Section~\ref{ba:ssec:perron}), and that the final estimate is an upper
bound by comparison instead of an asymptotic formula (Section~\ref{sec:proofA}); an asymptotic formula, which no other proof uses, is in Section~\ref{ba:ssec:smallslope}. The stages are the following.

\begin{center}\small
\begin{tabular}{p{0.17\textwidth}p{0.37\textwidth}p{0.36\textwidth}}
\toprule
stage & what it gives & why it is needed\\
\midrule
fusion (Prop.~\ref{prop:fusion}) & golden transfer matrix $=$ product of two six-vertex matrices minus a scalar (up to the factor $\kappa^{-W}$, conjugation by $\mathrm D$, restriction to $\mathrm{Sym}$) & replaces the model by a solvable one\\
Bethe roots (Prop.~\ref{prop:betheroots}) & existence, uniqueness, order, analyticity & makes the Bethe eigenvalue well defined\\
algebraic Bethe ansatz (Thm.~\ref{thm:aba}) & a vector that is an eigenvector \emph{if} it is not zero & produces the Bethe eigenvalue\\
Perron property (Prop.~\ref{prop:perronBA}) & the Bethe eigenvalue is the largest one & only the largest eigenvalue is a free energy\\
dominance (Prop.~\ref{prop:dominance}) & $\log$ of the eigenvalue is an explicit multiple of $W$ plus a sum over the roots, up to $O(1)$ & prepares the limit\\
continuum equation (Prop.~\ref{prop:rho}) & the limiting density of the roots, in closed form at half filling & defines $p$\\
condensation (Prop.~\ref{prop:condensation}) & sums over roots, divided by $2W$, are integrals, up to $O(1/W)$ & $p_W=p+O(1/W)$\\
dressing (Sect.~\ref{sec:proofA}) & $p(0)-p(\nu)\le C_A\nu^2$ & the quadratic bound\\
\bottomrule
\end{tabular}
\end{center}

Long computations are in Appendix~\ref{ba:app}. Throughout this section and that appendix,
\begin{equation}\label{ba:eq:const}
g:=\frac{\pi}{5},\qquad \phi=\frac{1+\sqrt5}{2}=2\cos g,\qquad t=\frac1\phi,\qquad \zeta:=\pi-g=\frac{4\pi}5,\qquad
\kappa:=\frac{5}{16}\,\phi^3 .
\end{equation}
Everything special about this point comes from the relation $5g=\pi$, in the form
\begin{equation}\label{ba:eq:five}
\begin{gathered}
\sin 3g=\sin 2g=\phi\sin g,\qquad \sin 4g=\sin g,\qquad \cos3g=-\cos2g,\\
\cos g=\phi^2\cos 2g,\qquad (\sin g\sin2g)^2=\tfrac5{16}.
\end{gathered}
\end{equation}
The integer $W\ge2$ is the circumference, all chains are periodic, the \emph{Perron eigenvalue} of a square matrix with non-negative entries
is its spectral radius, written $\operatorname{spr}$, and such a matrix is \emph{primitive} if some power of it has only positive entries. \steps{GA.1}

\subsection{The golden transfer matrix}\label{ba:ssec:golden}

We first fix the transfer matrix in a symmetric form, by splitting the weight of each horizontal edge equally between the two steps
that see it.

\begin{definition}[Golden transfer matrix]\label{def:golden}
Let $W\ge2$ and $|n|\le W$. A \emph{golden height function} is $h:\Z\times\Z\to\Z$ with $h(j+W,r)=h(j,r)+n$ and
$|h(u)-h(v)|\le1$ on every nearest-neighbour edge; the weight of its restriction to finitely many consecutive rows is $t$ to the number of non-flat edges in and between these rows, edges being counted modulo $(W,0)$. The states of a row are the step
sequences
\[
S_n:=\Bigl\{\boldsymbol d\in\{-1,0,1\}^W:\ \sum_j d_j=n\Bigr\},\qquad d_j=h(j+1)-h(j),
\]
that is, the heights of a row modulo a global shift. For $\boldsymbol d,\boldsymbol d'\in S_n$ let
\[
\mathrm V(\boldsymbol d',\boldsymbol d):=\sum_{\delta}t^{\sum_j|\delta_j|},\qquad \delta\in\{-1,0,1\}^{\Z/W},\quad \delta_{j+1}-\delta_j=d'_j-d_j\ \text{ for all }j ,
\]
where $\delta_j=h'(j)-h(j)$ is the vertical step, and let $\mathrm D$ be the diagonal matrix with entries $t^{\frac12\sum_j|d_j|}$. Then
\[
G_{W,n}:=\mathrm D\mathrm V\mathrm D,\qquad \Lambda_G(W,n):=\operatorname{spr}(G_{W,n}),\qquad p_W(n):=\frac1W\log\Lambda_G(W,n).
\]
\steps{GA.2}
\end{definition}

\begin{lemma}[Basic properties]\label{ba:lem:golden}
$G_{W,n}$ is symmetric and primitive, and $\Lambda_G(W,-n)=\Lambda_G(W,n)$. Moreover $\frac1{WR}\log\operatorname{Tr}G_{W,n}^R$ and, for vectors $u,v$
with positive entries, $\frac1{WR}\log(u^{\mathrm T}G_{W,n}^Rv)$ converge to $p_W(n)$ as $R\to\infty$. \steps{GA.8}
\end{lemma}
\begin{proof}
Replacing $\delta$ by $-\delta$ gives $\mathrm V(\boldsymbol d,\boldsymbol d')=\mathrm V(\boldsymbol d',\boldsymbol d)$, and changing the sign of $\boldsymbol d$ and $\delta$ together
conjugates $G_{W,n}$ to $G_{W,-n}$. The set $S_n$ is not empty, and $\delta=0$ shows that the diagonal entries are positive. For
irreducibility let $h,h''$ be two rows with the same winding $n$, and move $h$ to
$h_1:=\max(h-1,\min(h+1,h''))$. This is again a $1$-Lipschitz row of winding $n$, the step from $h$ to $h_1$ is allowed, and
$|h''-h_1|=\max(|h''-h|-1,0)$ at every site; since $h''-h$ is periodic, finitely many such steps reach $h''$. An irreducible
matrix with a positive diagonal entry is primitive. By the Perron--Frobenius theorem $\Lambda_G$ is then a simple eigenvalue, strictly
larger than the modulus of every other one, so that $\operatorname{Tr}G^R$ and $u^{\mathrm T}G^Rv$ are $\Lambda_G^R$ times factors with positive finite limits. \steps{GA.8}
\end{proof}

The next lemma is the link with the rest of the paper, where the cylinder of Definition~\ref{def:cyl} has circumference $N$ and
$\Lambda_N(w)$ is the Perron eigenvalue of the matrix $T_w$ of Lemma~\ref{lem:perron}.

\begin{lemma}[The same eigenvalue]\label{ba:lem:ident}
Let $t=1/\phi$, $N\ge2$ and $|w|\le N$, and let $T_w$ be the matrix of Lemma~\ref{lem:perron}, defined by the same formula if $|w|=N$. Then
$T_w=\mathrm V\mathrm D^2$, with the index order (old row, new row), and $G_{N,w}=\mathrm DT_w\mathrm D^{-1}$; in particular $\Lambda_N(w)=\Lambda_G(N,w)$, where for $|w|=N$ (a $1\times1$ matrix) $\Lambda_N(w)$ denotes its spectral radius. \steps{GA.9}
\end{lemma}
\begin{proof}
Row profiles modulo constants are the step sequences in $S_w$. The admissible offsets $c$ between a row $r$ and the next row $r'$ correspond one to one to the
sequences $\delta_j=r'(j)+c-r(j)$, and the vertical weight is $t^{\sum|\delta_j|}$; all horizontal edges of the new row are counted in $T_w$. So
$T_w(\boldsymbol d,\boldsymbol d')=\mathrm V(\boldsymbol d',\boldsymbol d)\,\mathrm D(\boldsymbol d',\boldsymbol d')^2$, which is $\mathrm V\mathrm D^2$ because $\mathrm V$ is symmetric. Conjugation by $\mathrm D$ gives
$\mathrm D\mathrm V\mathrm D$, and similar matrices have the same spectral radius. \steps{GA.9}
\end{proof}

\subsection{Fusion: the golden matrix as a product of six-vertex matrices}\label{ba:ssec:fusion}

Let $\mathbb C^2$ have the basis $|0\rangle$ (``up'') and $|1\rangle$ (``down''). For $0<\gamma<\pi/2$, the \emph{anisotropy}, and a real or complex \emph{spectral parameter} $u$, let
\begin{equation}\label{ba:eq:R}
R(u)=R(u;\gamma)=\begin{pmatrix}\sin(u+\gamma)&0&0&0\\0&\sin u&\sin\gamma&0\\0&\sin\gamma&\sin u&0\\0&0&0&\sin(u+\gamma)\end{pmatrix}
\end{equation}
in the basis $|00\rangle,|01\rangle,|10\rangle,|11\rangle$ of $\mathbb C^2\otimes\mathbb C^2$: these are the weights $a=\sin(u+\gamma)$, $b=\sin u$, $c=\sin\gamma$ of the
six-vertex model; in the usual notation $\Delta:=(a^2+b^2-c^2)/(2ab)$, which here equals $\cos\gamma$ (not to be confused with the tilt deficit $\Delta_t$). Write $R_{ij}$ for $R$ acting on factors $i,j$ of a tensor product. The chain has $2W$ sites and a \emph{stagger} $s\ge0$: put $\theta_j=0$ for odd
$j$ and $\theta_j=s$ for even $j$. With an auxiliary copy of $\mathbb C^2$ numbered $0$, define
\begin{equation}\label{ba:eq:T}
T_0(u):=R_{01}(u+\theta_1)R_{02}(u+\theta_2)\cdots R_{0,2W}(u+\theta_{2W}),\qquad t_s(u):=\operatorname{Tr}_0T_0(u).
\end{equation}
The operator $t_s(u)$ on $(\mathbb C^2)^{\otimes 2W}$ is the row-to-row transfer matrix of a six-vertex model with alternating columns. It commutes with the number $M$ of down spins; the
\emph{sector} with $M$ down spins has magnetisation $S^z:=W-M$. \steps{GA.3}

Two facts about these matrices are used. By the Yang--Baxter equation \cite[(2.7)]{KMT99}, verified by exact computer algebra in our normalisation (see the supplement\annot{, step \st{GA.11}}), the matrices $t_s(u)$ and $t_s(w)$ commute for all $u,w$.
And in each sector $t_s(u)$ has non-negative entries and is primitive as long as all the angles that occur lie in $(0,\pi)$ (Lemma~\ref{ba:lem:six}). \steps{GA.10, GA.11, GA.12}

\paragraph{The mechanism.} Fusion goes back to Kulish, Reshetikhin and Sklyanin~\cite{KRS81} (see the historical notes of~\cite{Fad96}). For the rational
$GL(N)$-invariant $R$-matrices they build solutions of the Yang--Baxter equation in higher representations by tensoring fundamental ones and
(anti)symmetrising, using that the fundamental matrix is a multiple of a projector at particular values of the spectral parameter
\cite[Section~2]{KRS81}; they remark that the proof uses only this projector property and the identity $P^2=P$. Here the mechanism rests on the
degeneration $R(-\gamma)=-2\sin\gamma\,P^-$, where $P^-$ is the projection on the antisymmetric vector of $\mathbb C^2\otimes\mathbb C^2$. At this
value the Yang--Baxter equation says that a pair of six-vertex lines whose spectral parameters differ by $\gamma$ preserves the symmetric
subspace, spanned by
\[
e_1:=|00\rangle,\qquad e_0:=|01\rangle+|10\rangle,\qquad e_{-1}:=|11\rangle .
\]
Such a pair behaves like one line that carries three states instead of two, which are to be read as the steps $1,0,-1$ of a height function. Doubling the vertical lines requires
the stagger $s=\gamma$; doubling the horizontal line means multiplying two transfer matrices whose parameters differ by $\gamma$. A golden step across a
vertex is thus made of $2\times2$ six-vertex vertices (Figure~\ref{fig:fusion}).
\begin{figure}[ht]\centering
\includegraphics{fig_fusion.pdf}
\caption{A fused vertex is a $2\times2$ block of six-vertex vertices (left) and a face of the height model (right).}\label{fig:fusion}
\end{figure}

\begin{proposition}[Fusion]\label{prop:fusion}
Let $W\ge2$.
\begin{enumerate}
\item[(i)] For $0<\gamma<\pi/2$, at stagger $s=\gamma$ and for all $v$,
\begin{equation}\label{ba:eq:fusion}
t_\gamma(v)\,t_\gamma(v+\gamma)=T^{(1)}(v+\gamma)+\bigl[\sin v\,\sin(v+\gamma)\sin(v+2\gamma)\sin(v+3\gamma)\bigr]^W\,\mathrm{Id},
\end{equation}
where $T^{(1)}(v+\gamma):=\operatorname{Tr}_{\mathrm{Sym}(ab)}\prod_{k=1}^WZ_k$ with
$Z_k:=R_{a,2k-1}(v)R_{a,2k}(v+\gamma)R_{b,2k-1}(v+\gamma)R_{b,2k}(v+2\gamma)$, each $Z_k$ preserving the symmetric subspace $\mathrm{Sym}(ab)$ of the auxiliary pair $a,b$.
At $\gamma=v=g$ the scalar is $(5/16)^W$.
\item[(ii)] Let $\gamma=s=g$, let $\mathrm{Sym}$ be the tensor product of the symmetric subspaces of the site pairs $(2k-1,2k)$, and identify $\boldsymbol d\in S_n$, $|n|\le W$, with
$e_{\boldsymbol d}:=e_{d_1}\otimes\dots\otimes e_{d_W}\in\mathrm{Sym}$. Then $T^{(1)}(2g)$ preserves $\mathrm{Sym}\cap\{S^z=n\}$ and acts on it, in this basis, as $\kappa^W\,\mathrm D^{-1}G_{W,n}\mathrm D$.
\item[(iii)] For $|n|\le W$, with the spectral radii taken in the full sector $S^z=n$ of the chain of $2W$ sites at $\gamma=s=g$,
\begin{equation}\label{ba:eq:perronlevel}
\Lambda_G(W,n)=\kappa^{-W}\Bigl[\operatorname{spr}(t_g(g))\,\operatorname{spr}(t_g(2g))-\Bigl(\frac5{16}\Bigr)^W\Bigr].
\end{equation}
\end{enumerate}
\steps{GA.13, GA.15, GA.16, GA.17, GA.18}
\end{proposition}

\paragraph{Why $t=1/\phi$.} Part (i) holds for every anisotropy; with the choice $v=\gamma$ made in part (ii), it is part (ii) that singles out the golden ratio. At $\gamma=g=\pi/5$ and $v=g$ the angles that
enter a fused vertex are $g,2g,3g,4g$, and by~\eqref{ba:eq:five} the relation $5g=\pi$ folds their sines onto two values, $\sin g$ and $\phi\sin g$. As a result the nineteen non-zero weights of the
fused vertex take the single form (see the supplement\annot{, step \st{GA.16}})
\begin{equation}\label{ba:eq:nineteen}
Z\,(e_\alpha\otimes e_m)=\sum_{\beta,m'}f(\beta,m';\alpha,m)\,e_\beta\otimes e_{m'},\qquad
f(\beta,m';\alpha,m)=\kappa\,t^{|\alpha|+|m|}\,\mathbf 1\{\alpha-\beta=m'-m\},
\end{equation}
where $Z$ is any of the $Z_k$ at $v=\gamma=g$, acting on $\mathrm{Sym}(ab)\otimes\mathrm{Sym}(2k-1,2k)$. This is the weight of a face of the height model: a factor $t$ for each of the two edges that are not flat, whatever the sign of the step. \steps{GA.1, GA.16}
Two entries show what is at stake. For $\alpha=m=1$ only the weight $a$ occurs in the four vertices, and for $\alpha=1$, $m=-1$ with unchanged output only the weight $b$; at $v=\gamma$ these entries are
\[
\sin2\gamma\,\sin^23\gamma\,\sin4\gamma\qquad\text{and}\qquad \sin\gamma\,\sin^22\gamma\,\sin3\gamma .
\]
In the height model two equal and two opposite steps must have the same weight. If both products are positive they are equal exactly when $\sin3\gamma\sin4\gamma=\sin\gamma\sin2\gamma$, that is, when
$\sin5\gamma\,\sin2\gamma=0$; for $0<\gamma<\pi/2$ this equation has the two roots $\pi/5$ and $2\pi/5$, and at $2\pi/5$ both products are equal and negative, so it is the condition that both are positive which leaves $\gamma=\pi/5$. There both products are $\phi^3\sin^4g=\kappa t^2$. This argument is for the choice $v=\gamma$ only.

The weights~\eqref{ba:eq:nineteen} are a point of the nineteen-vertex family that Nienhuis \cite[p.~939]{Nie90} describes as the model proposed by Zamolodchikov and Fateev~\cite{ZF80}.
 In Nienhuis's
parametrisation of that family \cite[(9), (16), (17)]{Nie90} it is the point $\varphi=4\pi/5$, $\chi=0$ (Nienhuis's angle $\varphi$, not the golden ratio $\phi$); Nienhuis describes the family as critical for real parameters. That the present model with $t=1/\phi$ is a point of the family of Zamolodchikov and Fateev was observed by Truong and den Nijs \cite[pp.~L647--L648]{TdN86}, who read off the weights of the height model, up to the sign of one of them, at the value $2\pi/5$ of their parameter; the general dictionary between such vertex models and height models is in \cite[Part~II, Section~3]{SAA83}.
The formula~\eqref{ba:eq:nineteen} and Proposition~\ref{prop:fusion} exhibit the height weights as fused six-vertex weights, which is the form that we need; neither fusion nor the Bethe ansatz is used in that letter. %
For the same point den Nijs~\cite[p.~L551]{dN85} had predicted, from its self-duality under the duality transformation of the five-state clock model, a rough surface with the exact roughness parameter $K_G=2\pi/5$ (see the introduction). Theorem~\ref{thm:G} agrees with these predictions; it does not determine the constant in front of the logarithm.
Den Nijs and Rommelse~\cite[Section~IV.G]{dNR89} discuss the position of the soluble subspace in the phase diagram of the model with interactions around each face.

\begin{proof}[Proof of Proposition~\ref{prop:fusion}, {\rm(ii)} and {\rm(iii)}]
Part (i) is a computation with the projections $P^-$, $P^+$ on the antisymmetric and the symmetric subspace of a pair of factors and is proved in Appendix~\ref{ba:app:six}, together with the invariance of $\mathrm{Sym}$ under $t_g(u)$; the formula \eqref{ba:eq:nineteen} is verified by exact computer algebra over
$\mathbb Q(\sqrt5)$: all $81$ coefficients and the invariance of $\mathrm{Sym}(ab)\otimes\mathrm{Sym}(2k-1,2k)$ (see the supplement\annot{, step \st{GA.16}}).

For (ii), $e_1,e_0,e_{-1}$ contain $0,1,2$ down spins, so $e_{\boldsymbol d}$ has $S^z=\sum_kd_k$. By \eqref{ba:eq:nineteen} the coefficient of $e_{\boldsymbol d'}$ in $T^{(1)}(2g)e_{\boldsymbol d}$ is
\[
\sum_{\alpha_1,\dots,\alpha_W\in\{1,0,-1\}}\ \prod_{k=1}^Wf(\alpha_k,d'_k;\alpha_{k+1},d_k),\qquad \alpha_{W+1}:=\alpha_1 .
\]
A term is non-zero only if $\alpha_{k+1}-\alpha_k=d'_k-d_k$ for all $k$, which is the condition on the vertical steps $\delta$ in Definition~\ref{def:golden}; it then equals $\kappa^Wt^{\sum|\alpha_k|+\sum|d_k|}$. The sum
is $\kappa^W\mathrm V(\boldsymbol d',\boldsymbol d)\mathrm D(\boldsymbol d,\boldsymbol d)^2$, and $\mathrm V\mathrm D^2=\mathrm D^{-1}(\mathrm D\mathrm V\mathrm D)\mathrm D$.

For (iii) the point is that one positive vector serves all three matrices. Let $v>0$ be the Perron vector of $G_{W,n}$ and $w:=\sum_{\boldsymbol d}(\mathrm D^{-1}v)_{\boldsymbol d}\,e_{\boldsymbol d}$. By (ii),
$T^{(1)}(2g)w=\kappa^W\Lambda_Gw$, and this eigenvalue is simple on $\mathrm{Sym}\cap\{S^z=n\}$. The matrices $t_g(g)$ and $t_g(2g)$ preserve $\mathrm{Sym}$ and commute with each other, hence with
$T^{(1)}(2g)=t_g(g)t_g(2g)-(5/16)^W$; so $w$ is an eigenvector of both, with eigenvalues $\mu_1,\mu_2$ say, and $\kappa^W\Lambda_G=\mu_1\mu_2-(5/16)^W$. In the full sector $w$ has only positive entries, because every spin
configuration occurs in exactly one $e_{\boldsymbol d}$, with coefficient $1$. A matrix with non-negative entries that has a positive eigenvector has the corresponding eigenvalue as its spectral radius.
Hence $\mu_1=\operatorname{spr}(t_g(g))$ and $\mu_2=\operatorname{spr}(t_g(2g))$. \steps{GA.16, GA.17, GA.18}
\end{proof}

\subsection{The Bethe roots}\label{ba:ssec:roots}

It remains to compute two largest eigenvalues in the sector with $M=W-|n|$ down spins. The Bethe ansatz expresses eigenvalues through $M$ numbers $x_1,\dots,x_M$ solving a system of equations. In this
subsection we solve the system. Let $0<\gamma<\pi/2$, $0\le s\le\gamma$, $A_\pm:=(\gamma\pm s)/2$, and
\begin{equation}\label{ba:eq:psi}
\psi(x):=\arctan(\tan A_-\tanh x)+\arctan(\tan A_+\tanh x),\qquad \Theta(x):=\arctan(\cot\gamma\,\tanh x).
\end{equation}
For $1\le M\le W$ the \emph{logarithmic Bethe equations} for $x\in\R^M$ are
\begin{equation}\label{ba:eq:BE}
E_j(x):=W\psi(x_j)+\sum_{k=1}^M\Theta(x_j-x_k)+\pi J_j=0,\qquad J_j:=j-\frac{M+1}2,\qquad j=1,\dots,M .
\end{equation}
With $u_j:=\frac\pi2-\frac{\gamma+s}2+ix_j$ and $Q(u):=\prod_{j=1}^M\sin(u-u_j)$ ($Q=1$ if $M=0$), put
\begin{gather}
\mathrm a(u):=[\sin(u+\gamma)\sin(u+s+\gamma)]^W,\qquad \mathrm d(u):=[\sin u\,\sin(u+s)]^W,\label{ba:eq:ad}\\
\Lambda_{\mathrm{BA}}(u):=\mathrm a(u)\frac{Q(u-\gamma)}{Q(u)}+\mathrm d(u)\frac{Q(u+\gamma)}{Q(u)}\qquad\text{where }Q(u)\ne0. \label{ba:eq:LBA}
\end{gather}
When the parameters matter we write $\Lambda_{\mathrm{BA}}(u;\gamma,s,M)$, and $\Lambda_{\mathrm{BA}}(u;W,n)$ if $\gamma=s=g$ and $M=W-|n|$. \steps{GA.4}

\begin{proposition}[Bethe roots]\label{prop:betheroots}
Let $0<\gamma<\pi/2$, $0\le s\le\gamma$ and $1\le M\le W$.
\begin{enumerate}
\item[(i)] The system \eqref{ba:eq:BE} has exactly one solution $x\in\R^M$. It satisfies $x_1>x_2>\dots>x_M$ and $x_{M+1-j}=-x_j$.
\item[(ii)] If $s=\sigma\gamma$ with $\sigma\in[0,1]$ fixed, $x$ is a real-analytic function of $\gamma\in(0,\pi/2)$; for fixed $\gamma$ it extends real-analytically in $s$ to a neighbourhood of $[0,\gamma]$.
\item[(iii)] For $j\ne k$ the numbers $\sin(u_j-u_k)$, $\sin(u_j-u_k\pm\gamma)$, $\mathrm a(u_j)$ and $\mathrm d(u_j)$ are not zero, and
\begin{equation}\label{ba:eq:mult}
\mathrm a(u_j)\prod_{k\ne j}\sin(u_j-u_k-\gamma)=\mathrm d(u_j)\prod_{k\ne j}\sin(u_j-u_k+\gamma),\qquad j=1,\dots,M .
\end{equation}
For real $u$, $Q(u)=0$ only if $u=\frac\pi2-\frac{\gamma+s}2$ modulo $\pi$.
\end{enumerate}
\steps{GA.21, GA.22, GA.23}
\end{proposition}

The proof is variational, by a device of Yang and Yang. For the homogeneous chain with $0\le\Delta<1$ and at most half of the spins down, they obtain the roots as the minimum of a function with positive definite second derivatives, and prove that the roots exist, are unique in the prescribed interval, depend analytically on~$\Delta$ and are symmetric \cite[(27) and Theorems~1 and~2]{YY66}. Here $E$ is the gradient of the corresponding function for the staggered chain, called the \emph{Yang--Yang action} after \cite[Remark~13]{DKKMT}:
\begin{equation}\label{ba:eq:YY}
S(x)=\sum_{j=1}^M\bigl[W\Psi(x_j)+\pi J_jx_j\bigr]+\frac12\sum_{j,k=1}^M\Phi_0(x_j-x_k),\qquad \Psi'=\psi,\quad \Phi_0'=\Theta,\quad\Phi_0\text{ even}.
\end{equation}
For $\gamma<\pi/2$ both $\psi$ and $\Theta$ are strictly increasing, so $S$ is strictly convex and has at most one critical point. A critical point exists because $S$ grows linearly in every direction: at infinity the linear terms $\pi J_jx_j$ are beaten by the interaction
and by $W\Psi$, and the limit of $S(rd)/r$ as $r\to\infty$ is at least $\gamma(W-M+1)\sum_j|d_j|>0$ in every direction $d\ne0$. This is where $M\le W$, at most half filling, is used. The order of the roots follows by monotonicity, their symmetry by
uniqueness, and analyticity by the implicit function theorem, the Jacobian of $E$ being the positive definite Hessian of $S$. Part (iii) is \eqref{ba:eq:BE} exponentiated. The details are in
Appendix~\ref{ba:app:roots}. \steps{GA.19, GA.20, GA.21, GA.22, GA.23}

\subsection{The algebraic Bethe ansatz}\label{ba:ssec:aba}

We use the algebraic form of the Bethe ansatz, due to Sklyanin, Takhtajan and Faddeev~\cite{STF79}; see the lectures \cite{Fad96} for the homogeneous isotropic chain and \cite[(2.16)--(2.18)]{KMT99} for the statement in the inhomogeneous case.
Write $T_0(u)=\bigl(\begin{smallmatrix}\mathcal A(u)&\mathcal B(u)\\ \mathcal C(u)&\mathcal D(u)\end{smallmatrix}\bigr)$ as a $2\times2$ matrix in the auxiliary factor, with entries acting on the chain, so that
$t_s(u)=\mathcal A(u)+\mathcal D(u)$, and let $\Omega:=|0\rangle^{\otimes2W}$. The operator $\mathcal B(u)$ creates one down spin.

\begin{theorem}[Bethe ansatz for the staggered chain]\label{thm:aba}
Let $0<\gamma<\pi/2$, $0\le s\le\gamma$, $0\le M\le W$, let $u_1,\dots,u_M$ be given by the solution of \eqref{ba:eq:BE}, and put $\Phi:=\mathcal B(u_1)\cdots\mathcal B(u_M)\Omega$ ($\Phi:=\Omega$ if $M=0$). Then
$t_s(u)\Phi=\Lambda_{\mathrm{BA}}(u)\Phi$ for every real $u$ with $Q(u)\ne0$. If $\Phi\ne0$, then $\Lambda_{\mathrm{BA}}(u)$ is an eigenvalue of $t_s(u)$ in the sector with $M$ down spins. \steps{GA.27}
\end{theorem}
\begin{proof}
The Yang--Baxter equation gives exchange relations that carry $\mathcal A(u)$ and $\mathcal D(u)$ through a product of $\mathcal B$'s, and $\mathcal A(u)\Omega=\mathrm a(u)\Omega$, $\mathcal D(u)\Omega=\mathrm d(u)\Omega$. The result (Lemma~\ref{ba:lem:AD}) is
$\Phi$ times a scalar plus ``unwanted'' vectors $\Phi_j=\mathcal B(u)\prod_{k\ne j}\mathcal B(u_k)\Omega$. It applies because the relevant sines do not vanish, by Proposition~\ref{prop:betheroots}~(iii) and $Q(u)\ne0$. In the sum
$\mathcal A(u)+\mathcal D(u)$ the scalar is
\[
\mathrm a(u)\prod_k\frac{\sin(u-u_k-\gamma)}{\sin(u-u_k)}+\mathrm d(u)\prod_k\frac{\sin(u-u_k+\gamma)}{\sin(u-u_k)}=\Lambda_{\mathrm{BA}}(u),
\]
and the coefficient of $\Phi_j$ is
\[
\frac{\sin\gamma}{\sin(u-u_j)}\Bigl[\mathrm a(u_j)\prod_{k\ne j}\frac{\sin(u_j-u_k-\gamma)}{\sin(u_j-u_k)}-\mathrm d(u_j)\prod_{k\ne j}\frac{\sin(u_j-u_k+\gamma)}{\sin(u_j-u_k)}\Bigr],
\]
which is zero by \eqref{ba:eq:mult}. Each $\mathcal B$ lowers $S^z$ by one, so $\Phi$ has $M$ down spins. \steps{GA.24, GA.25, GA.26, GA.27}
\end{proof}

\subsection{The Bethe eigenvalue is the Perron eigenvalue}\label{ba:ssec:perron}

Theorem~\ref{thm:aba} leaves two questions open: whether $\Phi\ne0$, and whether the eigenvalue is the largest one. For the homogeneous chain
both are answered in \cite[Theorem~5]{DKKMT}. (Another way to the first is the determinant formula for the norm of Bethe vectors, given for the XXZ chain by Gaudin, McCoy and Wu, who say that their arguments do not constitute a proof and check it for two and three down spins~\cite[p.~419]{GMW81}, and proved by Korepin~\cite{Kor82}; see also~\cite{KMT99}, and~\cite[Section~1.3]{DKKMT}, where it is named as a way to treat long chains. An earlier form of our proof relied on it; the present one does not.) The strategy is one of continuity in the anisotropy. Yang and Yang used it to prove that for every $\Delta<1$ and at most half of the spins down the ground state of the XXZ Hamiltonian is given by Bethe's hypothesis \cite[Theorem~6]{YY66}: they start from $\Delta=0$, where the solution is explicit, and use that the ground state is nondegenerate \cite[Theorem~4]{YY66} and that the exceptional values of $\Delta$, among them those where their wave function vanishes, are finite in number. In general terms: move the anisotropy to a point where everything is explicit, and return by continuity, using that the Perron eigenvalue is isolated and that $\Phi$, being analytic,
vanishes at most at isolated points.
We use the same strategy with a different starting point. For $\Delta\ge0$, the range relevant here, the starting point in \cite{DKKMT} is the free-fermion point $\gamma=\pi/2$ ($\Delta=0$).
We start from $\gamma\to0$, with $s=\sigma\gamma$ and $u=\gamma$ shrinking in proportion. There $R(c\gamma;\gamma)/\gamma$ tends to $c+P$, with $P$ the exchange of the two factors, which commutes with
the sum of the two operators $|1\rangle\langle0|$ on these factors. The limiting transfer matrix therefore has an eigenvector that can be written down in every sector, the uniform superposition of all configurations with $M$ down spins, and this vector is positive.

\begin{lemma}[Small anisotropy]\label{ba:lem:small}
Fix $W$, $0\le M\le W$ and $\sigma\in[0,1]$, put $s=\sigma\gamma$, and let $\gamma\to0^+$.
\begin{enumerate}
\item[(i)] If $M\ge1$, the solution $x(\gamma)$ of \eqref{ba:eq:BE} converges to a point $x^0\in\R^M$.
\item[(ii)] In the sector with $M$ down spins $\gamma^{-2W}t_{\sigma\gamma}(\gamma)$ converges to a primitive matrix $V^0$ with non-negative entries, and $\operatorname{spr}(V^0)=\rho_0:=(2(2+\sigma))^W+(1+\sigma)^W$, a simple eigenvalue.
\item[(iii)] Let $\Phi(\gamma)$ be the vector of Theorem~\ref{thm:aba} and $S^-$ the sum over the sites of the operators $|1\rangle\langle0|$. Then
$\gamma^{-M}\Phi(\gamma)\to\bigl[\prod_{j=1}^M(\cosh x_j^0)^{2W-1}\bigr](S^-)^M\Omega\ne0$.
\end{enumerate}
\steps{GA.28, GA.29, GA.30}
\end{lemma}

The proof is in Appendix~\ref{ba:app:small}. The delicate part is (i), since at $\gamma=0$ the function $\Theta$ degenerates to a step function: the roots stay bounded and apart because they converge to the minimiser of the
limiting energy $W\sum_j\log\cosh x_j-\sum_{j<k}\log\sinh(x_j-x_k)$.

\begin{lemma}[An eigenvalue along the whole path]\label{ba:lem:path}
For fixed $W$, $0\le M\le W$ and $\sigma\in[0,1]$, the zeros of $\gamma\mapsto\Phi(\gamma)$ have no accumulation point in $(0,\pi/2)$. For every $\gamma\in(0,g]$ the number
$\Lambda_{\mathrm{BA}}(\gamma;\gamma,\sigma\gamma,M)$ is defined, continuous in $\gamma$, and an eigenvalue of $t_{\sigma\gamma}(\gamma)$ in the sector with $M$ down spins. \steps{GA.31, GA.32}
\end{lemma}
\begin{proof}
The entries of $\mathcal B(u)$ are trigonometric polynomials in $u,\gamma,s$, and the $u_j$ are real-analytic in $\gamma$ by Proposition~\ref{prop:betheroots}~(ii), so $\Phi$ is real-analytic; it is not identically zero by Lemma~\ref{ba:lem:small}~(iii). This gives
the first claim. By Proposition~\ref{prop:betheroots}~(iii), $Q(\gamma)=0$ would need $\gamma=\pi/(3+\sigma)\ge\pi/4>g$, so $\Lambda_{\mathrm{BA}}$ is defined and continuous on $(0,g]$. Where $\Phi(\gamma)\ne0$ it is an eigenvalue by Theorem~\ref{thm:aba}. The continuous function
$\det(\Lambda_{\mathrm{BA}}-t_{\sigma\gamma}(\gamma))$ on the sector thus vanishes on a dense set of $\gamma$, hence everywhere. \steps{GA.31, GA.32}
\end{proof}

\begin{proposition}[The Bethe eigenvalue is the largest]\label{prop:perronBA}
For every $\gamma\in(0,g]$, $\sigma\in[0,1]$ and $0\le M\le W$, $\Lambda_{\mathrm{BA}}(\gamma;\gamma,\sigma\gamma,M)$ is the Perron eigenvalue of $t_{\sigma\gamma}(\gamma)$ in the sector with $M$ down spins. In particular
$\Lambda_{\mathrm{BA}}(g;g,s,M)=\operatorname{spr}(t_s(g))$, the spectral radius being that in this sector, at $\gamma=g$ for every $s\in[0,g]$. \steps{GA.33}
\end{proposition}
\begin{proof}
Let $r(\gamma)$ be the Perron eigenvalue and $\Lambda(\gamma)$ the Bethe eigenvalue. The angles $\gamma,2\gamma,(1+\sigma)\gamma,(2+\sigma)\gamma$ lie in $(0,\pi)$, so the matrix is primitive and $r(\gamma)$ is a simple eigenvalue. We show that
$\mathcal S:=\{\gamma\in(0,g]:\Lambda(\gamma)=r(\gamma)\}$ contains an interval $(0,\gamma_1)$ and is closed and open in $(0,g]$.

\emph{Small $\gamma$.} Here $\gamma^{-2W}\mathrm a(\gamma)\to(2(2+\sigma))^W$ and $\gamma^{-2W}\mathrm d(\gamma)\to(1+\sigma)^W$. By Lemma~\ref{ba:lem:small}~(i) the $u_j$ tend to $\frac\pi2+ix_j^0$, so $Q(0),Q(\gamma),Q(2\gamma)$ have the same
non-zero limit (for $M=0$, $Q=1$), and $\gamma^{-2W}\Lambda(\gamma)\to\rho_0$. By part (ii) of that lemma also $\gamma^{-2W}r(\gamma)\to\rho_0$, and $\rho_0$ is a simple eigenvalue of the limit. So for small $\gamma$ a fixed disc around
$\rho_0$ contains exactly one eigenvalue of $\gamma^{-2W}t_{\sigma\gamma}(\gamma)$, and both numbers, being eigenvalues in it, coincide.

\emph{Closed and open.} Both functions are continuous, so $\mathcal S$ is closed in $(0,g]$. If $\gamma'\in\mathcal S$, some disc around the simple eigenvalue $r(\gamma')$ contains exactly one eigenvalue for all $\gamma$ near $\gamma'$; by continuity it contains both
$r(\gamma)$ and $\Lambda(\gamma)$, which therefore coincide. Since $(0,g]$ is connected, $\mathcal S=(0,g]$. \steps{GA.32, GA.33}
\end{proof}

\begin{corollary}[Exact formula for the golden eigenvalue]\label{ba:cor:exact}
At $\gamma=s=g$, for $W\ge2$ and $|n|\le W$, the numbers $\Lambda_{\mathrm{BA}}(g;W,n)$ and $\Lambda_{\mathrm{BA}}(2g;W,n)$ are the Perron eigenvalues of $t_g(g)$ and $t_g(2g)$ in the sector $S^z=|n|$, and
\[
\Lambda_G(W,n)=\kappa^{-W}\Bigl[\Lambda_{\mathrm{BA}}(g;W,n)\,\Lambda_{\mathrm{BA}}(2g;W,n)-\Bigl(\frac5{16}\Bigr)^W\Bigr].
\]
\steps{GA.34, GA.35}
\end{corollary}
\begin{proof}
The value $u=g$ is Proposition~\ref{prop:perronBA} with $\sigma=1$. For $u=2g$ we use that the same Bethe vector serves both parameters. Take $\gamma_i\uparrow g$ with $\Phi(\gamma_i)\ne0$ and $\sigma=1$. By Theorem~\ref{thm:aba} and
Proposition~\ref{prop:perronBA}, $\Phi(\gamma_i)$ is an eigenvector of $t_{\gamma_i}(\gamma_i)$ for its simple Perron eigenvalue, hence a multiple of a positive vector. Now $Q(2\gamma)=0$ only for $\gamma=\pi/6$ in $(0,\pi/2)$, so
$Q(2\gamma_i)\ne0$ for $\gamma_i$ near $g$, and $\Phi(\gamma_i)$ is also an eigenvector of $t_{\gamma_i}(2\gamma_i)$, with eigenvalue $\Lambda_{\mathrm{BA}}(2\gamma_i)$. That matrix has non-negative entries, so this eigenvalue is its spectral radius. Let $i\to\infty$; both
sides are continuous. (The limit is needed because we do not know from Lemma~\ref{ba:lem:path} that $\Phi(g)\ne0$.) The formula is \eqref{ba:eq:perronlevel} for $n\ge0$, and $\Lambda_G(W,n)=\Lambda_G(W,|n|)$. \steps{GA.34, GA.35}
\end{proof}

\subsection{Dominance}\label{ba:ssec:dom}

From here on $\gamma=s=g$. The Bethe eigenvalue is a sum of two terms, and a logarithm of a sum is inconvenient. The next proposition shows that the first term dominates, with an error that is of order one before division by $W$. Let
\begin{equation}\label{ba:eq:ell}
\ell(x):=\frac12\log\frac{\cos^2g+\sinh^2x}{\cos^22g+\sinh^2x}.
\end{equation}

\begin{proposition}[Dominance]\label{prop:dominance}
Let $W\ge2$, $|n|\le W$, $M=W-|n|$, and let $x_1,\dots,x_M$ be the Bethe roots at $\gamma=s=g$. Then $\Lambda_{\mathrm{BA}}(2g)=\Lambda_{\mathrm{BA}}(g)$, and
\begin{equation}\label{ba:eq:dom}
p_W(n)=-\log\kappa+2\log(\sin2g\,\sin3g)+\frac2W\sum_{j=1}^M\ell(x_j)+e_W,\qquad |e_W|\le\frac{3\log\phi}W .
\end{equation}
\steps{GA.36, GA.38}
\end{proposition}
\begin{proof}
\emph{The two eigenvalues agree.} Here $u_j=\frac\pi2-g+ix_j$ and the set of roots is symmetric, so $Q(\pi-2g-u)=\prod_j\sin(u_j-u)=(-1)^MQ(u)$. Since $5g=\pi$, this gives $Q(2g)=(-1)^MQ(g)$ and $Q(3g)=(-1)^MQ(0)$, and
\eqref{ba:eq:five} gives $\mathrm a(2g)=\mathrm d(g)$, $\mathrm d(2g)=\mathrm a(g)$; also $Q(g)\ne0$. Hence
\[
\Lambda_{\mathrm{BA}}(2g)=\mathrm a(2g)\frac{Q(g)}{Q(2g)}+\mathrm d(2g)\frac{Q(3g)}{Q(2g)}=\mathrm d(g)\frac{Q(2g)}{Q(g)}+\mathrm a(g)\frac{Q(0)}{Q(g)}=\Lambda_{\mathrm{BA}}(g).
\]

\emph{The moduli.} Write $\Lambda_{\mathrm{BA}}(g)=T_1+T_2$ with $T_1=\mathrm a(g)Q(0)/Q(g)$ and $T_2=\mathrm d(g)Q(2g)/Q(g)$. From $|\sin(\vartheta-ix)|^2=\sin^2\vartheta+\sinh^2x$ one finds, factor by factor,
$|Q(0)/Q(g)|=\exp(\sum_j\ell(x_j))$ and, because $\cos^23g=\cos^22g$, $|Q(2g)/Q(g)|=1$. So
\[
|T_1|=(\sin2g\sin3g)^W\exp\Bigl(\sum_j\ell(x_j)\Bigr),\qquad |T_2|=(\sin g\sin2g)^W,\qquad |T_2|^2=\Bigl(\frac5{16}\Bigr)^W .
\]
Since $\ell\ge0$, the ratio $r:=|T_2|/|T_1|$ is at most $(\sin g/\sin3g)^W=\phi^{-W}$.

\emph{Conclusion.} By Corollary~\ref{ba:cor:exact}, $\kappa^W\Lambda_G=\Lambda_{\mathrm{BA}}(g)^2-|T_2|^2$: the scalar left over from fusion is exactly the square of the subdominant term. As a Perron eigenvalue $\Lambda_{\mathrm{BA}}(g)$ is positive, so it equals $|T_1+T_2|$ and lies in
$|T_1|\,[1-r,1+r]$; therefore $\kappa^W\Lambda_G\in|T_1|^2[1-2r,1+2r]$. For $W\ge2$, $1-2r\ge1-2\phi^{-2}=\phi^{-3}>0$. Taking logarithms, $W|e_W|\le-\log(1-2r)\le3\log\phi$. \steps{GA.36, GA.37, GA.38}
\end{proof}

\subsection{The continuum equation}\label{ba:ssec:cont}

Let $W\to\infty$ such that $M/(2W)$ has a limit in $(0,\frac12]$. One expects that the roots, each counted with weight $1/(2W)$, fill an interval $[-q,q]$, where $q\in(0,\infty]$ depends on the limit, with a density. Differentiating \eqref{ba:eq:BE} suggests which one. Let
\[
\xi:=\frac{\psi'}{2\pi},\qquad k:=\frac{\Theta'}{\pi}\qquad(\gamma=s=g),
\]
explicitly $\xi(x)=\frac1{2\pi}\frac{\sin2g}{\cosh2x+\cos2g}$ and $k(x)=\frac1\pi\frac{\sin2g}{\cosh2x-\cos2g}$. Both are positive and even, $\int k=\frac35$ and $\int\xi=\frac15$. For $q\in[0,\infty]$ let $\rho(\cdot|q)$ be the bounded solution on $\R$ (it exists and is unique, Proposition~\ref{prop:rho}~(i)) of
\begin{equation}\label{ba:eq:Cq}
\rho(x|q)-\int_{-q}^qk(x-y)\,\rho(y|q)\,dy=\xi(x),\qquad x\in\R,
\end{equation}
and write $\rho:=\rho(\cdot|\infty)$, $\ m(q):=\int_{-q}^q\rho(x|q)\,dx$, $\ F(q):=\int_{-q}^q\ell(x)\rho(x|q)\,dx$. \steps{GA.5, GA.39}

\begin{proposition}[The density of the roots]\label{prop:rho}
\begin{enumerate}
\item[(i)] For every $q\in[0,\infty]$ equation \eqref{ba:eq:Cq} has exactly one bounded solution. It is continuous, even and integrable, and $0<\xi(x)\le\rho(x|q)\le\rho(x|q')\le\rho(x)$ for $q\le q'$.
\item[(ii)] With $\kappa_1:=\cos(\pi/8)/\zeta$ and $y=5x/4$,
\begin{equation}\label{ba:eq:rho}
\rho(x)=\kappa_1\frac{\cosh y}{\cosh2y+\cos(\pi/4)},\qquad \int_\R\rho=\frac12,\qquad \frac{\kappa_1}2e^{-5|x|/4}\le\rho(x)\le2\kappa_1e^{-5|x|/4}.
\end{equation}
\item[(iii)] For $q\in[0,\infty)$, $\ \frac12-m(q)=\frac52\int_{|x|>q}\rho(x|q)\,dx$, and $1-2m(q)\ge4\int_q^\infty\rho(x)\,dx$.
\item[(iv)] $m:[0,\infty]\to[0,\frac12]$ is a strictly increasing homeomorphism, and $F$ is continuous on $[0,\infty)$.
\end{enumerate}
\steps{GA.40, GA.41, GA.42, GA.43}
\end{proposition}

For the homogeneous chain, Yang and Yang \cite[Section~2]{YY66b} show that the corresponding equation has exactly one solution for every $\Delta<1$ and every cut-off, that for $0\le\Delta<1$ the solution is positive and the magnetisation decreases as the cut-off grows, and, for $-1\le\Delta<1$, the identity that corresponds to the first part of (iii) \cite[(24b$'$)]{YY66b}; see also \cite[Proposition~23]{DKKMT}, and \cite[(72)]{DKKMT}, where the identity appears in the proof of Proposition~24 for $-1<\Delta\le0$. Compared with the homogeneous chain at the same anisotropy, only the source $\xi$ changes.
Because $k>0$ and $\int k<1$, everything in (i) can be read off the Neumann series $\rho(\cdot|q)=\sum_jk_q^{\,j}\xi$, where $k_q$ is the integral operator in \eqref{ba:eq:Cq}. For $q=\infty$ the equation is a convolution equation, which the
Fourier transform solves; the decay rate $5/4=\pi/\zeta$ of $\rho$ is what makes the final estimate quadratic. The proofs are in Appendix~\ref{ba:app:cont}.

We can now define the limiting free energy. For $\nu\in[-1,1]$ let $q_\nu\in[0,\infty]$ be the unique number with $m(q_\nu)=\frac12(1-|\nu|)$, and put
\begin{equation}\label{ba:eq:p}
p(\nu):=-\log\kappa+2\log(\sin2g\,\sin3g)+4F(q_\nu).
\end{equation}
At slope zero $q_0=\infty$: the roots spread over the whole line. \steps{GA.5, GA.43}

\subsection{Condensation of the Bethe roots}\label{ba:ssec:cond}

\begin{proposition}[Condensation]\label{prop:condensation}
Let $W\ge2$, $1\le M\le W$, let $x_1,\dots,x_M$ be the Bethe roots at $\gamma=s=g$, and let $q\in(0,\infty]$ be defined by $m(q)=M/(2W)$. For every absolutely continuous $f:\R\to\R$ with $f'\in L^1(\R)$,
\begin{equation}\label{ba:eq:cond}
\Bigl|\frac1{2W}\sum_{j=1}^Mf(x_j)-\int_{-q}^qf(y)\rho(y|q)\,dy\Bigr|\le\frac1W\,\|f'\|_{L^1(\R)} .
\end{equation}
\steps{GA.52}
\end{proposition}

What matters is that the error is $O(1/W)$ uniformly in $M$, up to and including half filling $M=W$, where $q=\infty$ and the density has no compact support: the slope-zero free energy
is the one we need. For the homogeneous chain condensation itself was known before \cite{DKKMT}: that paper credits Gusev~\cite{Gus80} and Dorlas and Samsonov~\cite{DS09} (for $0<\Delta<1$, the latter also for large negative $\Delta$) and Kozlowski~\cite{Koz18} (for all $\Delta<1$, including half filling), see \cite[Section~1.3]{DKKMT}. Gusev's theorems are stated for $0<\Delta<1$ and fillings strictly below one half, so that half filling is not among them~\cite[Theorems~1 and~2]{Gus80}. According to Kozlowski~\cite[p.~4]{Koz18}, a boundedness property used by Gusev was not established by him, so that his proof was incomplete; Gusev's paper contains a proposition, argued in its second appendix, that keeps the roots away from the ends of their interval at these fillings~\cite[Proposition~2]{Gus80}. We have not checked that argument and do not judge between the two. \cite{DKKMT} adds the error bound $O(1/W)$ at half filling for $-1<\Delta<1$. Its Theorem~3 is the statement with this rate for the homogeneous chain, and our proof follows theirs for $0\le\Delta<1$ (their Section~2.1 and Lemma~9). %

The idea is to control the roots one by one rather than their empirical measure. Let the \emph{quantiles} $\chi(z)$ be the points at which the counting function
$H(x)=\frac{M+1}2+2W\int_0^x\rho(y|q)\,dy$ equals $z$. One expects the $i$-th root from the left near $\chi(i)$, and one shows that it lies between
$\chi(i-1)$ and $\chi(i+1)$; such a configuration is called \emph{interlaced} (ends included), and \emph{strictly} interlaced if the ends are excluded. For interlaced points \eqref{ba:eq:cond} is immediate, because each $y$ lies in at most two of the
intervals $(\chi(i-1),\chi(i+1))$.

Interlacement is obtained from Brouwer's fixed point theorem, as in \cite[Section~2]{DKKMT}, where it is noted that a fixed point method was used before for the existence of Bethe roots, by Griffiths, who applied Brouwer's theorem to the isotropic antiferromagnetic chain~\cite[Appendix~A, p.~A774]{Gri64}. Freeze the interaction: given an interlaced $\lambda'$, let $\mu_i$ solve
$\psi(\mu_i)+\frac1W\sum_j\Theta(\mu_i-\lambda'_j)=\frac{\pi}{W}(i-\frac{M+1}2)$. A fixed point of $\lambda'\mapsto\mu$ solves the Bethe equations, so by uniqueness it is the root vector. It remains to
see that $\mu$ is again interlaced. By the integrated form of \eqref{ba:eq:Cq},
\[
2\pi\,[H(\mu_i)-i]=-2\Bigl[\sum_j\Theta(\mu_i-\lambda'_j)-2W\int_{-q}^q\Theta(\mu_i-y)\rho(y|q)\,dy\Bigr],
\]
a comparison of a sum over interlaced points with the corresponding integral, for a monotone function of total variation $6\pi/5$ (this is the variation of $2\Theta$). A count with cells of mass one, with one half cell at one end for each of the two bounds, bounds such a difference by $\frac32$ times the variation. So
\[
|H(\mu_i)-i|<\frac1{2\pi}\cdot\frac32\cdot\frac{6\pi}5=\frac9{10}<1 ,
\]
which is interlacement, in fact strict. The margin is small; counting with whole cells would give the factor $2$ and fail. The complete argument, including the choice of a compact convex set on which to apply Brouwer's theorem, is in Appendix~\ref{ba:app:cond}. \steps{GA.44, GA.45, GA.46, GA.47, GA.48, GA.49, GA.50, GA.51, GA.52}

\subsection{The quadratic bound; proof of Theorem~\ref{thm:A}}\label{sec:proofA}

We first collect the stages into the uniform formula for the free energy, then prove the quadratic bound.

\begin{proposition}[Free energy in terms of the slope]\label{ba:prop:uniform}
Let $C_1:=19\log\phi$. For all $W\ge2$ and $|n|\le W$, $\ |p_W(n)-p(n/W)|\le C_1/W$. \steps{GA.53}
\end{proposition}
\begin{proof}
Let $M=W-|n|$. Then $M/(2W)=\frac12(1-|n|/W)$, so the $q$ of Proposition~\ref{prop:condensation} is $q_{n/W}$. The function $\ell=\frac12\log\frac{\cosh2x+\cos2g}{\cosh2x+\cos4g}$ is even, smooth, non-increasing on $[0,\infty)$ and tends to $0$, so
$\|\ell'\|_1=2\ell(0)=2\log\frac{\cos g}{\cos2g}=4\log\phi$. If $M\ge1$, Proposition~\ref{prop:condensation} with $f=\ell$ gives
\[
\Bigl|\frac2W\sum_j\ell(x_j)-4F(q)\Bigr|\le\frac4W\,\|\ell'\|_1=\frac{16\log\phi}W ,
\]
and if $M=0$ both terms on the left are zero. Add the error $3\log\phi/W$ of Proposition~\ref{prop:dominance}. \steps{GA.53}
\end{proof}

It remains to compare $F(\infty)$ with $F(q)$ when $q=q_\nu$ is large. Both the integrand $\rho(\cdot|q)$ and the domain change with $q$. The \emph{dressing identity} absorbs the first change into a new weight function.

\begin{lemma}[Dressing identity]\label{ba:lem:dressing}
Let $G:=\sum_{j\ge0}k^{*j}*\ell$ (with $k^{*0}*\ell:=\ell$). The series converges in $L^1$ and uniformly, $G\ge0$ is even, $G-k*G=\ell$, and for $q\in[0,\infty)$
\begin{equation}\label{ba:eq:dress}
F(\infty)-F(q)=\int_{|x|>q}G(x)\,\rho(x|q)\,dx .
\end{equation}
\steps{GA.54}
\end{lemma}
\begin{proof}
The first statements hold because $\ell\ge0$ is even, bounded and integrable, and $k>0$ is even with $\|k\|_1=\frac35$. Put $r_q:=\rho(\cdot|q)\mathbf 1_{|x|>q}$ and $Y:=\rho-\rho(\cdot|q)$. By \eqref{ba:eq:Cq}, $\rho=\xi+k*\rho$ and
$\rho(\cdot|q)=\xi+k*(\rho(\cdot|q)-r_q)$, so $Y=k*Y+k*r_q$, whose unique bounded solution is
\begin{equation}\label{ba:eq:dress1}
\rho-\rho(\cdot|q)=\sum_{j\ge1}k^{*j}*r_q .
\end{equation}
Hence $F(\infty)-F(q)=\int\ell Y+\int\ell r_q=\int\ell\sum_{j\ge0}k^{*j}*r_q=\int G\,r_q$, by Tonelli's theorem and the evenness of $k$. \steps{GA.54}
\end{proof}

Identity \eqref{ba:eq:dress} is the one with which \cite[Section~7.2]{DKKMT} begins; there the dressed weight $G$ is defined through the resolvent kernel, and we write it as a Neumann series. From here \cite{DKKMT} obtains an asymptotic formula by contour shifts and a half-line integral equation; we take this up in Section~\ref{ba:ssec:smallslope}. For Theorem~\ref{thm:A} we need
only an upper bound, and it follows from a comparison: the free energy weight $\ell$ is at most a constant times the source $\xi$ of the density, so the dressed weight $G$ is at most the same constant times the density $\rho$.

\begin{lemma}[Comparison of the dressed weight with the density]\label{ba:lem:G}
For all $x$, $\ 0\le G(x)\le C_*\,\rho(x)$ with
\[
C_*:=\frac{\ell(0)}{\xi(0)}=\frac{4\pi\log\phi}{\tan(\pi/5)}<8.33 .
\]
\steps{GA.55}
\end{lemma}
\begin{proof}
Let $X:=\cosh2x+\cos2g$ and $\varepsilon:=\cos2g-\cos4g>0$, so that $X-\varepsilon=\cosh2x+\cos4g>0$. Then $\ell=-\frac12\log(1-\varepsilon/X)$ and $\xi=\sin2g/(2\pi X)$, and
\[
\frac{\ell}{\xi}=\frac{\pi}{\sin2g}\,X\Bigl(-\log\Bigl(1-\frac\varepsilon X\Bigr)\Bigr)=\frac\pi{\sin2g}\sum_{j\ge0}\frac{\varepsilon^{j+1}X^{-j}}{j+1}
\]
is non-increasing in $X$, hence largest at $x=0$, where $\ell(0)=2\log\phi$ and $\xi(0)=\tan g/(2\pi)$. So $\ell\le C_*\xi$. As $k>0$, $G=\sum_jk^{*j}*\ell\le C_*\sum_jk^{*j}*\xi=C_*\rho$. \steps{GA.55}
\end{proof}

\begin{proposition}[Quadratic bound]\label{ba:prop:quad}
For every $\nu\in[-1,1]$,
\[
0\le p(0)-p(\nu)\le C_A\nu^2,\qquad C_A:=5C_*=\frac{20\pi\log\phi}{\tan(\pi/5)}<41.62 .
\]
\steps{GA.56}
\end{proposition}
\begin{proof}
Both sides will be compared with $e^{-5q/2}$. Let $\nu\ne0$ and $q:=q_\nu<\infty$. By \eqref{ba:eq:p}, \eqref{ba:eq:dress}, Lemma~\ref{ba:lem:G}, $\rho(\cdot|q)\le\rho$ and the upper bound in \eqref{ba:eq:rho},
\[
0\le p(0)-p(\nu)=4\int_{|x|>q}G\,\rho(\cdot|q)\le8C_*\int_q^\infty\rho^2\le8C_*(2\kappa_1)^2\int_q^\infty e^{-5x/2}\,dx=\frac{64}5\,C_*\kappa_1^2\,e^{-5q/2}.
\]
On the other hand, by Proposition~\ref{prop:rho}~(iii) and the lower bound in \eqref{ba:eq:rho},
\[
|\nu|=1-2m(q)\ge4\int_q^\infty\rho\ge4\cdot\frac{\kappa_1}2\cdot\frac45\,e^{-5q/4}=\frac85\,\kappa_1e^{-5q/4},\qquad\text{so}\qquad \nu^2\ge\frac{64}{25}\,\kappa_1^2e^{-5q/2}.
\]
Divide. For $\nu=0$ there is nothing to prove. \steps{GA.56}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
(iii) \emph{The exact formula} for $\Lambda_G(W,n)$ and the Perron property of its two factors are Corollary~\ref{ba:cor:exact}. (i) The \emph{uniform estimate} is Proposition~\ref{ba:prop:uniform}. \emph{Continuity of $p$ and the limit:} $F$ is continuous on $[0,\infty)$ and $\nu\mapsto q_\nu$ is continuous by
Proposition~\ref{prop:rho}~(iv), so $p$ is continuous at every $\nu\ne0$, where $q_\nu<\infty$; at $\nu=0$ continuity is Proposition~\ref{ba:prop:quad}. If $W_i\to\infty$, $|n_i|\le W_i$ and $n_i/W_i\to\nu$, then
\[
|p_{W_i}(n_i)-p(\nu)|\le\frac{C_1}{W_i}+|p(n_i/W_i)-p(\nu)|\longrightarrow0,
\]
with no condition on the parity of $W_i$ or $n_i$, and the limit does not depend on the sequence. (ii) \emph{The quadratic bound} is Proposition~\ref{ba:prop:quad}. The consequence for the tilt deficit, and with it \emph{Hypothesis~\ref{hyp:Q}}, is the next corollary. \steps{GA.6, GA.35, GA.53, GA.56, GA.57}
\end{proof}

\begin{corollary}[The tilt deficit at the golden point]\label{ba:cor:Q}
Let $t=1/\phi$, and let $C_A$ and $C_1$ be the constants of Propositions~\ref{ba:prop:quad} and~\ref{ba:prop:uniform}. For every integer $N\ge2$ and $\alpha\in(0,\frac12)$ with $2\lceil\alpha N\rceil\le N$,
\[
\frac1N\bigl[\log\Lambda_N(0)-\log\Lambda_N(2\lceil\alpha N\rceil)\bigr]\le C_A\Bigl(2\alpha+\frac2N\Bigr)^2+\frac{2C_1}N .
\]
Hence the tilt deficit of Definition~\ref{def:tilt} satisfies $\Delta_{1/\phi}(\alpha)\le4C_A\alpha^2$ for every $\alpha\in(0,\frac12)$, and Hypothesis~\ref{hyp:Q} holds at $t=1/\phi$. \steps{GA.7}
\end{corollary}
\begin{proof}
Put $w:=2\lceil\alpha N\rceil$, so $0<w\le N$ and $w/N<2\alpha+2/N$. By Lemma~\ref{ba:lem:ident} the left side is $p_N(0)-p_N(w)$, which by Proposition~\ref{ba:prop:uniform} is at most $p(0)-p(w/N)+2C_1/N$, and by Proposition~\ref{ba:prop:quad}
$p(0)-p(w/N)\le C_A(w/N)^2$. For fixed $\alpha<\frac12$ the condition $2\lceil\alpha N\rceil\le N$ holds for all $N\ge2/(1-2\alpha)$; take the upper limit over $N$. \steps{GA.7}
\end{proof}

\subsection{Small slopes: the coefficient is $\pi/5$}\label{ba:ssec:smallslope}

Proposition~\ref{ba:prop:quad} is explicit and holds at every slope, but its constant is far from the true one near slope zero. We now determine the behaviour of $p$ there exactly. No other proof in this paper uses the result.

\begin{proposition}[The free energy at small slopes]\label{ba:prop:pi5}
There is a constant $C$ such that
\begin{equation}\label{ba:eq:pi5}
\Bigl|\,p(0)-p(\nu)-\frac\pi5\,\nu^2\Bigr|\le C\,\nu^4\qquad\text{for every }\nu\in[-1,1].
\end{equation}
\end{proposition}

\begin{corollary}[The tilt deficit at small tilts]\label{ba:cor:deficit}
Let $t=1/\phi$ and let $C$ be the constant of \eqref{ba:eq:pi5}. For every $\alpha\in(0,\frac12)$ the upper limit in Definition~\ref{def:tilt} is a limit, $\Delta_{1/\phi}(\alpha)=p(0)-p(2\alpha)$, and
\[
\Bigl|\Delta_{1/\phi}(\alpha)-\frac{4\pi}5\,\alpha^2\Bigr|\le16\,C\,\alpha^4 .
\]
For finite width, with $C_1=19\log\phi$ as in Proposition~\ref{ba:prop:uniform},
\[
\Bigl|\,p_W(0)-p_W(n)-\frac\pi5\Bigl(\frac nW\Bigr)^2\Bigr|\le C\Bigl(\frac nW\Bigr)^4+\frac{2C_1}W\qquad\text{for all }W\ge2\text{ and }|n|\le W .
\]
\end{corollary}

\emph{What this says and what it does not say.} The constant $C_A<41.62$ of Theorem~\ref{thm:A}~(ii) is valid for all $\nu$ and is more than sixty times the small-slope value $\pi/5=0.6283\ldots$; a constant that is valid on all of $[-1,1]$ cannot be smaller than the ratio $(p(0)-p(\nu))/\nu^2$ at $\nu=1$, which is $4F(\infty)=0.80032$ to the digits shown.
The value $\pi/5$ is the number $K_G/2$ of den Nijs's prediction $K_G=2\pi/5$ quoted in the introduction: he expects the largest eigenvalues for the windings $0$ and $m$ on a strip of width $N$ to have logarithms that differ by about $\frac12K_Gm^2/N$ \cite[pp.~L551--L552, L555]{dN85}, which is $\frac12K_G\nu^2$ per site at the slope $\nu=m/N$.
That prediction is for fixed $m$ and $N\to\infty$, a regime that Corollary~\ref{ba:cor:deficit} does not reach, because there $(n/W)^2$ is smaller than the error $2C_1/W$. The corollary does reach windings that grow faster than $\sqrt W$: divided by $(n/W)^2$, its error for finite width is $C(n/W)^2+2C_1W/n^2$, so that $(W/n)^2\,[p_W(0)-p_W(n)]\to\pi/5$ when $W\to\infty$ with $\sqrt W\ll|n|\ll W$. Proposition~\ref{ba:prop:pi5} is a statement about the free energy only. It does not give the constant in front of the logarithm in the variance, neither as an upper nor as a lower bound, and it says nothing about any other weight $t$.
The coefficient $\pi/5$ is not a new number. Den Nijs obtained $K_G=2\pi/5$ from self-duality \cite[p.~L551]{dN85} and compared $\frac12K_G=\pi/5$ with the extrapolated amplitude $0.628318(1)$ of the step free energy \cite[p.~L555]{dN85}; Noh and Kim compared the equivalent value $g=\frac15$ of the Gaussian coupling with the Hessian of the free energy, in the slope and in the conjugate field, on strips of width up to $10$ \cite[p.~13]{NK97}. These are a renormalisation-group prediction and numerical data; we are not aware of a proof in the literature.

\emph{The idea.} When $\nu$ is small the end point $q=q_\nu$ of the root distribution is large. By the dressing identity, $p(0)-p(\nu)$ depends only on the density $\rho(\cdot|q)$ outside $[-q,q]$, and so does $\nu$ itself, by Proposition~\ref{prop:rho}~(iii). Seen from the end point $q$, and divided by its size, this outer part of the density converges as $q\to\infty$ to the solution $f_\infty$ of an equation on the half-line $(0,\infty)$; the other end point is too far away to be felt. The leading order of $\nu$ is given by the total mass $\int f_\infty$, and that of $p(0)-p(\nu)$ by the exponential moment $\int e^{-5x/4}f_\infty(x)\,dx$. We do not have to solve the half-line equation, because an identity ties the second number to the square of the first. The part that needs care is the passage to the limit: it has to be made with an exponential weight and with an error of relative size $O(\nu^2)$.

For the homogeneous chain this route is that of Yang and Yang \cite[(50)--(69)]{YY66b}. They reduce the expansion near magnetisation zero to the half-line equation, solve it by a Wiener--Hopf factorisation, and find that the factors cancel in the ratio of the exponential moment to the square of the mass, which gives the coefficient of the square of the magnetisation in closed form \cite[(66$'$)--(69)]{YY66b}.
In \cite[Section~7.2 and Proposition~25]{DKKMT} the half-line equation is used in a proof stated for $|\Delta|<1$, and the coefficient is left as an integral of its solution. Here the source and the weight $\ell$ are those of the staggered chain. The kernel $k$ is that of the homogeneous chain at the same anisotropy, and in place of the factorisation we use an integration by parts (Lemma~\ref{ba:lem:moment}).
For the six-vertex model with $a=b=1$ and $1\le c\le2$ the second derivative of the free energy in the slope was evaluated in~\cite[Theorem~4.4 and Section~24]{DKLM26} through the same ratio; our parameter corresponds to $\zeta=4\pi/5$, outside the range $\zeta\le2\pi/3$ treated there. The derivation given here was proposed in the referee report named in Appendix~\ref{app:produced}.

\emph{The half-line equation.} Put
\[
a:=\frac\pi\zeta=\frac54,\qquad R_k:=\sum_{j\ge1}k^{*j},\qquad \epsilon_q:=\kappa_1e^{-aq},\qquad f_q(x):=\frac{\rho(q+x\,|\,q)}{\epsilon_q}\quad(q\ge0,\ x\ge0).
\]
In this subsection $C$ also stands for constants that may change from line to line and do not depend on $q\ge0$, $x\ge0$ or $\nu$. The first lemma collects what we need about the resolvent kernel $R_k$, the density $\rho$ and the dressed weight $G$ of Lemma~\ref{ba:lem:dressing}: all three decay at the rate $a$, and for the last two the leading constants are explicit.

\begin{lemma}[Exponential tails]\label{ba:lem:tails}
\begin{enumerate}
\item[(i)] The series for $R_k$ converges in $L^1(\R)$ and uniformly; $R_k$ is continuous, even and non-negative, $\int_\R R_k=\frac32$, the Fourier transform of $R_k$ is positive on $\R$, and $R_k(x)\le Ce^{-a|x|}$.
\item[(ii)] For $x\ge0$,
\[
\Bigl|\frac{\rho(x)}{\kappa_1}-e^{-ax}\Bigr|\le2e^{-3ax}\qquad\text{and}\qquad\Bigl|\frac{G(x)}{\kappa_1}-\frac{8\pi}5\,e^{-ax}\Bigr|\le C\,e^{-3ax}.
\]
\end{enumerate}
\end{lemma}

By \eqref{ba:eq:dress1}, $\rho(\cdot|q)+R_k*(\rho(\cdot|q)\mathbf 1_{|\cdot|>q})=\rho$. We take this at the point $q+x$ with $x\ge0$ and split the convolution into the contributions of $y>q$ and $y<-q$. As $\rho(\cdot|q)$ is even, division by $\epsilon_q$ gives
\begin{equation}\label{ba:eq:half}
f_q(x)+\int_0^\infty R_k(x-y)f_q(y)\,dy+\int_0^\infty R_k(2q+x+y)f_q(y)\,dy=\frac{\rho(q+x)}{\epsilon_q},\qquad x\ge0 .
\end{equation}
The second integral comes from the far end point. As $q\to\infty$ it tends to zero, and the right side tends to $e^{-ax}$ by Lemma~\ref{ba:lem:tails}~(ii). The limiting equation is
\begin{equation}\label{ba:eq:halflimit}
f(x)+\int_0^\infty R_k(x-y)f(y)\,dy=e^{-ax},\qquad x>0 .
\end{equation}

\begin{lemma}[The half-line limit]\label{ba:lem:halfline}
There are $\delta\in(0,a)$ and a non-negative solution $f_\infty$ of \eqref{ba:eq:halflimit} such that $e^{\delta x}f_\infty(x)$ is square integrable on $(0,\infty)$ and
\[
\int_0^\infty|f_q-f_\infty|\,dx\le C\,\epsilon_q^2\qquad\text{for all }q\ge0 .
\]
The numbers $A:=\int_0^\infty f_\infty(x)\,dx$ and $B:=\int_0^\infty e^{-ax}f_\infty(x)\,dx$ are finite and positive.
\end{lemma}

Both lemmas are proved in Appendix~\ref{ba:app:halfline}: the first by Fourier transforms and a shift of contour, the second by coercivity: the convolution operator in \eqref{ba:eq:halflimit} is non-negative, so that the identity plus this operator is coercive, and this coercivity survives multiplication by a slowly growing exponential. The next lemma is the point of the argument. Of the right side of \eqref{ba:eq:halflimit} only the rate $a$ enters it, and of the kernel, besides its symmetry, only the total mass $\frac32$.

\begin{lemma}[Moment identity]\label{ba:lem:moment}
$\displaystyle B=\frac a2\Bigl(1+\int_\R R_k\Bigr)A^2=\frac{5a}4\,A^2=\frac{25}{16}\,A^2 .$
\end{lemma}
\begin{proof}
The idea is to test the integrated equation against $f:=f_\infty$. Write $\langle u,v\rangle:=\int_0^\infty uv\,dx$, and for $x\in\R$ and $x\ge0$ respectively let
\[
\overline R(x):=\int_x^\infty R_k(z)\,dz,\qquad \overline f(x):=\int_x^\infty f(z)\,dz .
\]
Then $\overline f(0)=A$ and, by Cauchy--Schwarz, $\overline f(x)\le Ce^{-\delta x}$; also $0\le\overline R\le\frac32$, and $\overline R(x)\le Ce^{-ax}$ for $x\ge0$. So all the integrals below converge, and Tonelli's theorem allows us to exchange them.

\emph{The equation integrated from $x$ to $\infty$.} Since $\frac{d}{dy}\overline R(x-y)=R_k(x-y)$, an integration by parts gives, for $x\ge0$,
\[
\int_x^\infty\!\!\int_0^\infty R_k(z-y)f(y)\,dy\,dz=\int_0^\infty f(y)\,\overline R(x-y)\,dy=A\,\overline R(x)+\int_0^\infty R_k(x-y)\overline f(y)\,dy .
\]
Integrating \eqref{ba:eq:halflimit} over $(x,\infty)$ we therefore obtain
\begin{equation}\label{ba:eq:tailhalf}
\overline f(x)+\int_0^\infty R_k(x-y)\overline f(y)\,dy=\frac{e^{-ax}}a-A\,\overline R(x),\qquad x\ge0 .
\end{equation}

\emph{The equation integrated over the half-line.} As $R_k$ is even, $\int_0^\infty R_k(x-y)\,dx=\int_{-y}^\infty R_k=\frac32-\overline R(y)$. Hence \eqref{ba:eq:halflimit} gives
\begin{equation}\label{ba:eq:fRbar}
A+\frac32A-\langle f,\overline R\rangle=\frac1a .
\end{equation}

\emph{Conclusion.} Multiply \eqref{ba:eq:halflimit} by $\overline f$ and integrate. On the right side an integration by parts gives $\int_0^\infty e^{-ax}\overline f(x)\,dx=(A-B)/a$. On the left side the kernel $R_k(x-y)$ is symmetric, so that we may let the operator act on $\overline f$ instead of $f$ and use \eqref{ba:eq:tailhalf} and then \eqref{ba:eq:fRbar}:
\[
\frac{A-B}a=\Bigl\langle f,\ \frac{e^{-a\,\cdot}}a-A\,\overline R\Bigr\rangle=\frac Ba-A\,\langle f,\overline R\rangle=\frac Ba-\frac52A^2+\frac Aa .
\]
So $2B/a=\frac52A^2$, which is the claim, since $1+\int R_k=\frac52$ and $a=\frac54$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ba:prop:pi5}]
We expand $\nu$ and $p(0)-p(\nu)$ in $\epsilon_q$ and divide. Let $\nu\ne0$ and $q:=q_\nu<\infty$, so that $m(q)=\frac12(1-|\nu|)$. By Proposition~\ref{prop:rho}~(iii), evenness and Lemma~\ref{ba:lem:halfline},
\begin{equation}\label{ba:eq:nuexp}
|\nu|=1-2m(q)=5\int_{|x|>q}\rho(x|q)\,dx=10\,\epsilon_q\int_0^\infty f_q(x)\,dx=10\,\epsilon_q\bigl(A+O(\epsilon_q^2)\bigr).
\end{equation}
For the free energy, \eqref{ba:eq:p}, \eqref{ba:eq:dress} and evenness give
\[
p(0)-p(\nu)=4\bigl[F(\infty)-F(q)\bigr]=8\int_q^\infty G(x)\rho(x|q)\,dx=8\,\epsilon_q\int_0^\infty G(q+x)f_q(x)\,dx .
\]
By Lemma~\ref{ba:lem:tails}~(ii), $G(q+x)=\epsilon_q\bigl(\frac{8\pi}5e^{-ax}+O(\epsilon_q^2e^{-3ax})\bigr)$, and $\int_0^\infty f_q$ is bounded in $q$ by Lemma~\ref{ba:lem:halfline}. So
\begin{equation}\label{ba:eq:pexp}
p(0)-p(\nu)=8\,\epsilon_q^2\Bigl(\frac{8\pi}5\,B+O(\epsilon_q^2)\Bigr).
\end{equation}
The constants in the error terms do not depend on $q\ge0$. In the proof of Proposition~\ref{ba:prop:quad} it was shown that $\nu^2\ge\frac{64}{25}\kappa_1^2e^{-5q/2}=\frac{64}{25}\epsilon_q^2$, so that $\epsilon_q^2\le\frac{25}{64}\nu^2$. Hence there is $\nu_0>0$ such that for $0<|\nu|\le\nu_0$ the bracket in \eqref{ba:eq:nuexp} is at least $A/2$, and for these $\nu$ we may divide \eqref{ba:eq:pexp} by the square of \eqref{ba:eq:nuexp}. With Lemma~\ref{ba:lem:moment},
\[
\frac{p(0)-p(\nu)}{\nu^2}=\frac{8}{100}\cdot\frac{8\pi}5\cdot\frac B{A^2}+O(\nu^2)=\frac8{100}\cdot\frac{8\pi}5\cdot\frac{25}{16}+O(\nu^2)=\frac\pi5+O(\nu^2).
\]
This is \eqref{ba:eq:pi5} for $|\nu|\le\nu_0$. For $\nu_0\le|\nu|\le1$ the left side of \eqref{ba:eq:pi5} is bounded, by Proposition~\ref{ba:prop:quad}, and $\nu^4\ge\nu_0^4$; for $\nu=0$ it is zero.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{ba:cor:deficit}]
Let $w:=2\lceil\alpha N\rceil$, which is at most $N$ for all large $N$. By Lemma~\ref{ba:lem:ident} and Proposition~\ref{ba:prop:uniform}, $\frac1N[\log\Lambda_N(0)-\log\Lambda_N(w)]=p_N(0)-p_N(w)$ differs from $p(0)-p(w/N)$ by at most $2C_1/N$. Since $w/N\to2\alpha$ and $p$ is continuous (Theorem~\ref{thm:A}~(i)), the limit exists and equals
$p(0)-p(2\alpha)$; apply \eqref{ba:eq:pi5} with $\nu=2\alpha$. The statement for finite width is Proposition~\ref{ba:prop:uniform}, used at $n$ and at $0$, together with \eqref{ba:eq:pi5} for $\nu=n/W$.
\end{proof}
\space%
\section{Relation to the literature}\label{sec:literature}

Table~\ref{tab:lit} collects the results nearest to Theorem~\ref{thm:G}. In all rows $t$ is the weight of an edge on which the height changes, relative to a flat edge, whatever the notation of the paper cited; ``two-sided'' means upper and lower bounds of
logarithmic order. Some of the papers cited state their results for the loop $O(2)$ model on the hexagonal lattice, whose loops, with orientations, are the level lines of Lipschitz functions on the triangular lattice.

\begingroup\small
\setlength{\LTpre}{6pt}\setlength{\LTpost}{6pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
\caption{The nearest results.}\label{tab:lit}\\
\toprule Model and lattice & Range & Result and main tool & Reference\\ \midrule\endfirsthead
\toprule Model and lattice & Range & Result and main tool & Reference\\ \midrule\endhead
\bottomrule\endfoot
\multicolumn{4}{@{}l}{\emph{Lipschitz functions on lattices other than $\Z^2$}}\\[2pt]
planar shift-invariant graphs of maximum degree three & $\frac12\le t\le1$ (and other convex potentials) & no shift-invariant Gibbs measure; percolation argument that uses degree three & \cite[Theorem~2.5]{Lam22}\\[3pt]
hexagonal, square-octagon and other bi-periodic planar lattices of maximum degree three and dual degree at most $11$, with reflection symmetries & $\frac12\le t\le1$ & two-sided bounds on the variance (hexagonal lattice, zero data) or on the second moment of $2h+1$ (data $\pm1$), in every finite domain; renormalisation inequality for level loops & \cite[Theorems~1.1, 6.1]{Kar23}\\[3pt]
triangular & $t=1$ & two-sided variance bounds; circuits of every height at large scales & \cite[Theorems~1.1, 5.6]{GM21}\\[3pt]
triangular (loop $O(n)$, $1\le n\le2$; $n=2$ is the Lipschitz case) & $t=2^{-1/2}$ for $n=2$ & loops at every scale; positive association and the parafermionic observable & \cite[Theorem~1]{DGPS21}\\[3pt]
triangular & $2^{-1/2}\le t\le1$ & two-sided variance bounds; two coupled percolations & \cite[Theorem~2]{GL25}\\[3pt]
triangular (loop $O(n)$, $1\le n\le2$) & $2^{-1/2}\le t\le1$ & infinitely many loops around every face, almost surely under every translation-invariant Gibbs measure; a theorem on planar site percolation & \cite[Theorem~2]{GHZ25}\\[3pt]
triangular & $2^{-1/2}\le t\le1$ & convergence to the Gaussian free field; preprint & \cite[Theorem~1.2]{OAI26}\\[3pt]
\midrule\multicolumn{4}{@{}l}{\emph{Other height functions on $\Z^2$}}\\[2pt]
six-vertex, $a=b=1$ & $1\le c\le2$ & circuits at every large scale; two-sided variance bounds; free energy from the Bethe ansatz and crossing theory & \cite[Theorems~1.1, 1.4, Corollary~1.5]{DKMO}\\[3pt]
six-vertex & $a,b\le c\le a+b$ & variance tends to infinity; two-sided bounds if $a=b$ & \cite[Theorem~3]{GL25}\\[3pt]
homomorphisms $\Z^2\to\Z$ (square ice) & uniform & no Gibbs measure invariant under even translations & \cite[Theorem~1.2]{CPST21}\\[3pt]
homomorphisms $\Z^2\to\Z$ (square ice) & uniform & two-sided variance bounds on the torus; renormalisation & \cite[Theorem~1.1]{DHLRR}\\[3pt]
solid-on-solid and discrete Gaussian & high temperature & logarithmic lower bound on the mean square height difference; expansion of the Coulomb gas & \cite[(1.20), (7.18)]{FS81}\\[3pt]
solid-on-solid with $|h(u)-h(v)|^p$, $0<p\le2$ & high temperature & logarithmic lower bound on the variance, uniform in the boundary data; expansion of the Coulomb gas & \cite[Theorem~1.1]{OS25}\\[3pt]
finite-valued convex symmetric Lipschitz potentials, shift-invariant planar graphs of maximum degree $m$ & inverse temperature at most $(\log2)/m$ & no shift-invariant Gibbs measure; a hard constraint is outside the class & \cite[Theorem~2.5]{LO24}\\[3pt]
\emph{real-valued} surfaces with a hard constraint, torus & potentials under regularity conditions & logarithmic lower bound on the variance; argument of Mermin--Wagner type & \cite[Theorem~1.1]{MP15}\\[3pt]
\midrule\multicolumn{4}{@{}l}{\emph{Lipschitz functions on $\Z^2$}}\\[2pt]
$\Z^2$ & $t<\sqrt2-1$ & bounded variance for zero data; comparison with the FK--Ising model & \cite[Corollary~3.2]{Kar23}\\[3pt]
$\Z^2$, non-integer slopes in the admissible range & $t\le1$, as we read the theorem & the gradient phase of the given slope is unique and rough & \cite[Theorem~9.1.1, Corollary~9.1.2]{She05}\\[3pt]
$\Z^2$, slope zero (restricted solid-on-solid model) & $t\le1$ & \emph{prediction, not a proof:} transition at $t\approx0.55$ and $t=0.531(2)$, from strips; at $t=1/\phi$ self-duality and logarithmic growth with $K_G=2\pi/5$ & \cite[p.~L-277]{Luck81}; \cite[pp.~L551, L555]{dN85}\\[3pt]
$\Z^2$, slope zero & $t=1/\phi$ & circuits at every large scale; logarithmic lower bound on the variance; no shift-invariant Gibbs measure & Theorem~\ref{thm:G}, Corollary~\ref{gm:cor:nogibbs}\\
\end{longtable}
\endgroup

\paragraph{Why these results do not apply here.} The weight $1/\phi=0.618\ldots$ lies in the range of the first two rows, and among the hypotheses of these theorems it is the one on the degree that the square lattice violates.
The rows on the triangular lattice concern another graph and weights $t\ge2^{-1/2}=0.707\ldots$ The six-vertex height function changes by exactly one across every edge, and its weights are attached to vertices. The dichotomy theory of Lammers~\cite{Lam23} covers the slope-zero
fluctuations of a wide class of height functions on $\Z^2$, for potentials that are finite at every integer; the present potential is infinite outside $\{-1,0,1\}$ and is not in that class.
For Lipschitz functions with $t\le1$ on an arbitrary countably infinite, locally finite, connected graph, Karrila~\cite[Theorems~5.1 and~5.3]{Kar23} proved that the second moment of $2h+1$, with data $\pm1$ for $2h+1$, is either bounded or tends to infinity as the domain grows; these two theorems do not decide which.

\paragraph{The conjecture.} The delocalisation of the present model on $\Z^2$ at slope zero for $\frac12\le t\le1$ is a case of the conjecture printed in~\cite[Section~4.2]{Lam22} and quoted in the introduction. The conjecture is formulated for shift-invariant Gibbs measures;
Theorem~\ref{thm:G} gives, at one value of $t$ in the conjectured range, statements about finite domains, and Corollary~\ref{gm:cor:nogibbs} gives, at the same value, the statement about Gibbs measures. For finite-valued symmetric super-Gaussian potentials Lammers and Ott~\cite[Theorem~2.7]{LO24} proved that the two forms, absence of shift-invariant Gibbs measures and divergence of the second moment for zero data in finite domains, are equivalent; we use the argument for one of the two directions (Section~\ref{gm:ssec:plan}).
We have not found Corollary~\ref{gm:cor:nogibbs} in the literature for Lipschitz functions on $\Z^2$ (Appendix~\ref{app:produced} describes the search); statements of the same form for other models are~\cite[Theorem~2.5]{Lam22} on graphs of maximum degree three and~\cite[Theorem~1.2]{CPST21} for uniform graph homomorphisms.
Earlier, Mi{\l}o\'s and Peled~\cite[p.~43]{MP15} had named integer-valued analogues of the hammock potential, in particular the uniform $M$-Lipschitz model, among surfaces ``for which delocalization is expected but remains unproved''.
Their own theorem is for real-valued surfaces on the torus; Cohen-Alloro and Peled~\cite[Section~6]{CAP20} indicate how it extends to real-valued surfaces with a monotone interaction potential, such as the hammock potential, in finite domains of $\Z^2$ with Dirichlet boundary conditions.
At slope zero, Chandgotia, Peled, Sheffield and Tassy~\cite[p.~627]{CPST21} record that delocalisation is not established in Sheffield's monograph, and give an argument for homomorphism height functions.

\paragraph{The restricted solid-on-solid model.} Statistical physicists know the present model under this name, as a model of the roughening of a crystal surface. The point $t=1/\phi$ was found by den Nijs~\cite{dN85} as the point where the model is self-dual under the duality transformation of the five-state clock model. He places it in the rough phase, above the roughening temperature, and derives from the self-duality the exact value $K_G=2\pi/5$ of the parameter in $(\pi K_G)^{-1}\log r$; for comparison, $K_G=\pi/2$ at the roughening transition
\cite[pp.~L550--L551]{dN85}. His derivation uses the renormalisation theory of the transition and is supported by computations on strips; it is not a proof. Truong and den Nijs~\cite{TdN86} observed that the point lies on the line on which the nineteen-vertex model was solved by Zamolodchikov and Fateev, so that the model is exactly soluble there, and they too place it in the rough phase. So rough behaviour at $t=1/\phi$ had been predicted in physics, and the model was known to be exactly soluble there; what
this paper contributes is a proof of delocalisation. For another model of a crystal surface, the body-centred solid-on-solid model, which is isomorphic to the symmetric six-vertex model, van Beijeren~\cite{vB77} had shown by means of the exact solution of the latter that there is a roughening transition.
On the location of the transition the two literatures state the following: the numerical values are $t=0.548$~\cite[p.~L-277]{Luck81} and $t=0.531(2)$~\cite[p.~L555]{dN85}, and the conjecture of~\cite[Section~4.2]{Lam22} is delocalisation for all $t\ge\frac12$. We have no result on either.

\paragraph{The method.} The first part of our proof is an adaptation of~\cite{DKMO}. The corollary on variance there has the form of our bound, and also contains the upper bound that we do not have. For the six-vertex model itself much more is now known: Duminil-Copin, Kozlowski, Lammers and Manolescu~\cite[Theorem~2.8]{DKLM26} prove that the height function with weights $a=b=1$ and $\sqrt3\le c\le2$ converges in the scaling limit to a multiple of the Gaussian free field. We have no statement of this kind for Lipschitz functions.
The role that the free-energy estimate \cite[Theorem~1.6]{DKMO}, taken from~\cite{DKKMT}, plays there is played here by Hypothesis~\ref{hyp:Q}, which Theorem~\ref{thm:A} supplies at $t=1/\phi$. Pushing of boundary data with the help of $|h|$ was used before for square ice~\cite{DHLRR}. Another way from crossing estimates to a logarithmic variance is the renormalisation of crossing probabilities, introduced for random-cluster models in~\cite{DST17} (see also~\cite{DCT20}) and used for heights in~\cite{DHLRR,Kar23}. It gives a dichotomy between two behaviours; as in~\cite[Section~1.4]{DKMO}, the bound on the free energy makes it unnecessary here.
Karrila~\cite[p.~5]{Kar23} notes that ``random Lipschitz functions $f$ do not satisfy absolute-value FKG; however, $2f+1$ do''. This does not conflict with Proposition~\ref{prop:absfkg}, which asserts positive association of $|h|$ for $t\le2^{-1/2}$ only and is false above that value (Remark~\ref{tl:rem:sharp}).
The Bethe-ansatz part follows~\cite{DKKMT} where that argument carries over to a staggered chain; the differences are listed at the beginning of Section~\ref{ba:sec:main}. The Bethe ansatz and the ground state of the chains of higher spin obtained by fusion were studied in the physics literature by Kirillov and Reshetikhin~\cite{KR87} and by Frahm, Yu and Fowler~\cite{FYF90}, after Takhtajan~\cite{Tak82} and Babujian~\cite{Bab82,Bab83} on the isotropic chains and Sogo~\cite{Sog84} on the anisotropic ones (credited so in~\cite[pp.~397--398]{FYF90}); we need a rigorous statement for one weight only and obtain it from the two six-vertex matrices. A rigorous Bethe-ansatz analysis of another inhomogeneous six-vertex transfer matrix, at low temperature, is in~\cite{FGK25}.
The model at $t=1/\phi$ belongs to the nineteen-vertex family discussed by Nienhuis~\cite{Nie90}, who describes that family as critical
for real parameters; Theorem~\ref{thm:G} agrees with this and with the predictions for this point in~\cite{dN85,TdN86}.

\paragraph{How the literature was searched.} The statement of the introduction that is qualified by ``to our knowledge'' rests on readings of the works cited in this section and on a search of recent preprints, both made by AI systems; Appendix~\ref{app:produced} says what was read,
why the search of recent preprints carries little weight, and how the sources of the model and of the methods were audited.
\space%
\section{Summary and open problems}\label{sec:conclusion}

We have proved that integer-valued Lipschitz functions on the square lattice, with weight $t$ for each edge on which the height changes, are delocalised at $t=1/\phi$: circuits of every given height occur with probability bounded below at all large scales, for bounded data
and in every finite domain that contains the annulus and the box inside it, and the variance has the lower bound $c\log d(x,\partial D)-4\ell^2$ for data on all of $\partial D$ bounded by $\ell$ (Theorem~\ref{thm:G}).
As a consequence, the model on $\Z^2$ at this weight has no Gibbs measure that is invariant under two linearly independent translations (Corollary~\ref{gm:cor:nogibbs}).
The proof separates what is general from what is special. For every $t\in(0,2^{-1/2}]$, a quadratic bound on the tilt deficit implies the circuit and variance estimates, with constants that depend on $t$ (Theorem~\ref{thm:B}), and with them the absence of such Gibbs measures (Corollary~\ref{gm:cor:nogibbs}).
At $t=1/\phi$ the bound is proved by fusion and the Bethe ansatz, which give the free energy at every slope (Theorem~\ref{thm:A}). They also give its behaviour near slope zero, $p(\nu)=p(0)-\frac\pi5\nu^2+O(\nu^4)$ (Proposition~\ref{prop:smallslope}), with the coefficient that den Nijs predicted~\cite{dN85}. This is a statement about the free energy and does not give the constant in front of the logarithm in the variance.

The following questions are open as far as we know. The order is that of increasing difficulty as it appears to us, which is a judgement and not a result.
\begin{enumerate}
\item \emph{An upper bound on the variance at $t=1/\phi$.} For the six-vertex model a bound of the form $C\log d(x,\partial D)+4\ell^2$ is part of \cite[Corollary~1.5]{DKMO}. We have not carried out the corresponding argument for Lipschitz functions. Karrila~\cite[Theorem~6.3~(ii)]{Kar23} obtains upper bounds for lattices of degree three from circuit estimates; we have not examined whether that argument can be carried over to $\Z^2$.
\item \emph{Gibbs measures.} At $t=1/\phi$ there is no shift-invariant Gibbs measure (Corollary~\ref{gm:cor:nogibbs}). Lammers's conjecture~\cite[Section~4.2]{Lam22} asserts this for all $\frac12\le t\le1$. For $t\le2^{-1/2}$ it would be enough to show that the second moment $v_m$ is unbounded (Theorem~\ref{gm:thm:nogibbs}), which is weaker than Hypothesis~\ref{hyp:Q}; for $t>2^{-1/2}$ our comparison with zero boundary data is
not available. At $t=1/\phi$ itself we do not know what the other Gibbs measures are. Some exist: the point mass on $h(x,y)=x$ is invariant under one translation and not under two independent ones (Remark~\ref{gm:rem:limits}). Gradient Gibbs measures are not treated here.
\item \emph{The quadratic bound away from the golden point.} By Theorem~\ref{thm:B}, a proof of Hypothesis~\ref{hyp:Q} at some other $t\in(0,2^{-1/2}]$ would give circuits and the variance bound there.
For $t<\sqrt2-1$ the hypothesis fails; this is a remark and not one of the theorems above: by Theorem~\ref{thm:B}~(iii) it would make the variance for zero boundary data unbounded, whereas Karrila~\cite[Corollary~3.2]{Kar23} proved that this variance is bounded there. So the question concerns $\sqrt2-1\le t\le2^{-1/2}$.
The proof in Section~\ref{ba:sec:main} uses an exact identity that we have at $t=1/\phi$ only, and we know of no such identity at the other values; the solvable line of the nineteen-vertex model on which this point lies contains, according to~\cite[pp.~L647--L648]{TdN86}, only one more point of the present model, with $t=\phi>1$. An argument for the quadratic bound that does not pass through an exact solution would be of interest for this reason.
\item \emph{The range $2^{-1/2}<t\le1$,} which contains the uniform Lipschitz functions. Here positive association of $|h|$ fails (Remark~\ref{tl:rem:sharp}), and with it the tool by which we push boundary data. We do not know whether the conclusion of Theorem~\ref{thm:B} needs the restriction $t\le2^{-1/2}$.
\item \emph{The transition.} For zero boundary data the variance is bounded for $t<\sqrt2-1$~\cite[Corollary~3.2]{Kar23}, and delocalisation is conjectured for $t\ge\frac12$~\cite[Section~4.2]{Lam22}. In physics the roughening transition of this model was estimated numerically at $t\approx0.55$, from strips of width up to $5$, with uncertainties that the author says he cannot estimate honestly~\cite[p.~L-277]{Luck81}, and at $t\approx0.53$ by den Nijs, from strips of width up to $10$ and a fit that assumes the Kosterlitz--Thouless form; simple extrapolations in the same letter, against which he warns, give $t$ near $0.525$~\cite[pp.~L552--L555]{dN85}. Both estimates lie above $\frac12$, so that each differs from the conjecture on the interval between $\frac12$ and the estimate; we do not judge between them. For the values in between we know of no result that decides the case of slope zero.
\end{enumerate}
\space%
\section*{Acknowledgements}\label{sec:ack}
\addcontentsline{toc}{section}{Acknowledgements}
\paragraph{Use of AI systems.} The proof presented in this paper and the text were produced by AI systems (Anthropic Claude models: Claude Fable~5.2 as the directing agent, with Claude Opus, Sonnet and Haiku sub-agents), which also did most of the verification, under the direction of the author, who set the goal, the strategy and the scope of the work and takes responsibility for it. The refereeing of the
paper was done by AI systems of two model families, the second of which read the proofs but not the introductory sections; the structured proof from which it was written was checked by AI systems of the same two families.
 The author has not independently verified every step of the proof. Appendix~\ref{app:produced} describes in detail how the work was produced and checked, and what was not done.

\paragraph{Support.} The author was supported by the U.S. Department of Energy, Office of Science, under the Funding Opportunity Announcement Scientific Discovery through Advanced Computing: High Energy Physics, LAB 22-2580, and by the National Science Foundation under Grant No.~2139536 (Characteristic Science Applications for the Leadership Class Computing Facility).
Any opinions, findings and conclusions or recommendations expressed in this material are those of the author(s) and do not necessarily reflect the views of the National Science Foundation.
The computations for this work, which are the finite verifications and the test computations mentioned in Appendix~\ref{app:produced}, were carried out on the Big Red~200 supercomputer at Indiana University.
This research was supported in part by Lilly Endowment, Inc., through its support for the Indiana University Pervasive Technology Institute.
Access to the OpenAI Codex tool used for the independent checks described in Appendix~\ref{app:produced} was provided by Indiana University through its ChatGPT Edu licence.
The usage credits for the Anthropic Claude models that served as the main agents of this work were supplied by the author.
\space%

\space%
\appendix
\section{How this work was produced and checked}\label{app:produced}

\paragraph{Use of AI systems.} The work was initiated and directed by the author, who set its goal and decided its strategy and scope. The proof, the structured proof from which this paper was written, and most of their verification were produced by AI systems (Anthropic Claude models: Claude Fable~5.2 as the directing agent, with Claude Opus, Sonnet and Haiku sub-agents; part of the verification was done by an OpenAI model, see below) under that direction. The paper was drafted by them and
revised at the author's direction. The author has not independently verified every step of the proof; the checks that stand behind it are those described in this appendix. The author takes responsibility for this work and for its presentation.

All verifying and refereeing described here was done by AI systems (``AI-refereed''). The words ``verifier'', ``auditor'', ``referee'' and ``refereed'' below always mean this, and not peer review by a journal. Most checks carried a \emph{control}: a false statement or a false line was planted in the copy that the reader received, unknown to the reader, and
the check counts as controlled only if the reader reports it.

\paragraph{Two texts.} The proof was worked out in ordinary prose and then rewritten as a \emph{structured proof}: numbered steps, each with a statement, the list of the steps it uses, and a proof that may use only those. A script checks the lists. The proof of Theorem~\ref{thm:G} needs 250 of these steps. None of them quotes a printed theorem as an input beyond textbook facts, and none
is recorded as a gap; four are finite verifications by computer in exact arithmetic, two of them inequalities between integer parts and two of them algebraic identities at the golden point.
The present paper was written from the structured proof and is meant to be readable without it. Where the paper refers to ``the supplement'', which it does for finite verifications by computer, for examples and for one remark that is not used, the structured proof is meant. It is supplied as supplementary material (\href{https://doi.org/10.5281/zenodo.25545261}{doi:10.5281/zenodo.25545261}), together with an annotated version of this paper, in which statements and proofs are marked with the steps from which they were written, and with the scripts named below.

\paragraph{Checks of the structured proof by the same model family.} Each of the 250 steps was read once by a fresh model instance that saw the step and the steps it cites. Eleven false lines had been planted in these copies, and all eleven were reported; only the eleven steps on curves in the plane were read without a planted line.
Defects were found and repaired in this round, among them a missing statement and proof of the crossing theorem of Section~\ref{sec:rsw}, and the repaired steps were read again. A second round, by readers asked to break the argument, treated the parts judged to carry most weight (the chain leading to Theorem~\ref{thm:A} and selected steps of the crossing theory, of the circuit argument and of its
geometry); it did not break them.

\paragraph{Checks of the structured proof by another model family.} OpenAI's \texttt{gpt-6.2-sol}, through the Codex tool run by the author, then examined all 250 steps, in two runs, on the two versions of the text that were current at the time.
\begin{itemize}
\item The first run covered 81 steps in 26 packets. It reported all three planted false lines. It raised 51 objections. On examination 33 came from the way the packets were cut (a hypothesis stated elsewhere in the full text), 17 were defects of wording, and one was a gap in a proof, for which the argument was supplied. None was an error that reached a case used in the proof.
\item The second run covered the other 169 steps in 29 files. It reported all four planted false lines. It raised 52 objections: 14 came from the packets, 35 were defects of wording, and three were gaps in proofs, for which arguments were supplied. None was found to affect Theorem~\ref{thm:G}.
\end{itemize}
Each objection was examined by one AI reader of the first family. The repairs from the two runs, and later those that the refereeing of this paper called for, were entered in three successive versions of the text, and the changes of each were read by a fresh verifier on a copy with a planted false line; the planted line was reported each time.
Of the 20 repaired steps the first of these verifiers judged 19 correct; the twentieth was the one with the planted line. It also found that a step which uses the repaired ones needed a further sentence, which was added and read only by the AI system that coordinated the work. The second found one small gap, in a statement that is not used, which was closed in the third version. The third found none.

\paragraph{An adversarial referee report by another model family, and two additions that came from it.} After the text was complete, the author asked OpenAI's \texttt{gpt-6.3-astra} for an adversarial referee report on it. The report claimed no counterexample and no fatal gap. Its requests on presentation were examined one by one by an AI agent of the family that wrote the paper, and thirteen small clarifications were entered; none changes a statement. The report also proposed two arguments that were not in the paper: the derivation of the coefficient $\frac\pi5$ of Proposition~\ref{prop:smallslope}, and, in outline, the deduction of Corollary~\ref{gm:cor:nogibbs}. Each was first checked line by line, with independent numerical or exact tests, by an AI verifier of the family that wrote the paper, then written out for the paper by a second AI agent, and then read once more by an AI referee. For the corollary the outline had gaps in its infinite-volume inputs, which the verifier filled, and one step of the verifier's text (the count of trifurcation boxes) was wrong as written; the writer found this and replaced it (Lemmas~\ref{gm:lem:cone} and~\ref{gm:lem:unique}). Unlike Theorem~\ref{thm:G}, these two additions have no steps in the structured proof of the supplement; Corollary~\ref{gm:cor:nogibbs} rests in addition on printed theorems of Sheffield~\cite{She05} and of Duminil-Copin, Raoufi and Tassion~\cite{DCRT19}, whose proofs we did not check. The author then asked the same system for a second report, on the revised text. It claimed no fatal error. It pointed out that the marked vertices of the example in Section~\ref{geo:ssec:hulls} had been placed on the wrong row and that an inequality in a cited theorem is misprinted (Remark~\ref{gm:rem:misprint}), and it proposed the reduction to all translations in Section~\ref{gm:ssec:proof} and the closed form of Remark~\ref{ba:rem:Gclosed}. An AI agent of the family that wrote the paper tested these points, the example and the closed form with its own programs, and drafted the changes; a further AI referee of that family then read the changed parts line by line on a copy with one planted error, which it found, and found no other error. For both additions an AI agent searched the literature, including recent AI-generated preprints; it did not search MathSciNet, zbMATH or citation indices, and the statements `we are not aware of' and `we have not found' in the text mean no more than this.

\paragraph{Checks of this paper.}
\begin{itemize}
\item \emph{Comparison with the steps.} The body of the paper was written in six parts by six AI writers from the structured proof. Six auditors then compared 398 passages, item by item, with the steps they render, on copies with 32 planted alterations; all 32 were reported. The auditors also found omitted clauses, unmarked asides and imprecise sentences, which were repaired.
\item \emph{AI refereeing.} Fifteen referees, who saw only the paper, read Sections~\ref{tl:sec:tools}--\ref{ba:sec:main} and Appendices~\ref{tl:app:tools}--\ref{ba:app} in fifteen batches, with thirty planted false lines. All thirty were reported; two of them were graded as defects of wording and not as errors. No statement or proof of the true text was judged wrong or incomplete. The referees asked for clarifications of wording and
of hypotheses, which led to 71 edits, and two of them, as well as a verifier of the structured proof, raised independently the same mathematical point, the meaning of a strip measure when data are also given on a finite set; a clause with a proof was added (Proposition~\ref{prop:striptools}~(f)) and verified once.
\item \emph{The planted places.} Since a referee who finds a planted line has not judged the true one, the thirty places were refereed once more in their true form by a further referee: all thirty were judged correct.
\item \emph{Attributions.} The sentences of the body that say what a cited work contains were compared with the cited pages: of 109 such claims, 21 were found inaccurate and were corrected. In a second pass on the tone of these sentences, 76 were read again and 24 reworded. The locators of the paper~\cite{DKMO} were compared with its published version. For~\cite{GM21,MP15,DGPS21,CPST21,DHLRR} the statements cited were read again in the published versions; where this paper cites a theorem of theirs, its number is the same as in the arXiv version. For~\cite{CAP20,KMT99,Tim13} the published versions, supplied by the author, were obtained last; the section and equation numbers cited were looked up in them by one AI system, and the statements were not read again there.
\item \emph{Computations.} Two steps of the part on the golden point rest on exact computer algebra: the Yang--Baxter equation in our normalisation and the $81$ coefficients of the fused vertex. For the Yang--Baxter equation the computer algebra used was SymPy~\cite{Meu17}. One of the referees reproduced the coefficients numerically at high precision. The explanation of the value $1/\phi$ in Section~\ref{ba:ssec:fusion} was checked once by an auditor with a script. The supplementary material contains four self-contained Python scripts, written and run by AI systems, with their outputs: they check the Yang--Baxter equation in our normalisation and the $81$ entries of the fused block; the integer thresholds of Lemmas~\ref{ci:lem:threshold} and~\ref{rsw:lem:const}; the enlarged example of Section~\ref{geo:ssec:hulls}; and, in floating point, the closed form of Remark~\ref{ba:rem:Gclosed}. They are not the programs named in the structured proof, and they do not replace proofs.
\end{itemize}

\paragraph{What these controls show.} A planted false line tests whether the reader attends to every line. It does not measure how many errors of a subtler kind remain, and a reader who reports all planted lines may still miss a real one: the second model family raised justified objections, among them four gaps in proofs, to steps that the first had passed.
All verifiers of the first family are instances of closely related models and may share blind spots.

\paragraph{The literature.} The statement in the introduction that is qualified by ``to our knowledge'' rests on the following work, done on 21 and 22 December 2026.
\begin{itemize}
\item The seven texts judged nearest, \cite{DKMO,Kar23,Lam22,Lam23,GL25,GM21,OAI26}, were read from the first page to the last, by one AI reader each. Eight more, \cite{CPST21,MP15,CAP20,DGPS21,GHZ25,DHLRR,LO24} and Sheffield's monograph~\cite{She05}, were read by one further AI reader, most of them in full and the monograph in part; its record counts nine texts, seven read in full and two in part, without naming them; this is one more than the list above, and we cannot say which text is missing from it. The readers looked at statements and hypotheses; they did not check proofs. They read the arXiv versions of~\cite{CPST21,MP15,CAP20,DGPS21,DHLRR,GM21}.
\item None of these texts was found to state or imply delocalisation of the present model on $\Z^2$ at slope zero, for any $t$. That Sheffield's theorem applies to the model at non-integer slopes is an inference of the reader and not a sentence of the book.
\item A first keyword search, with eight queries in five open sources (arXiv, Hexagon, the OpenAI collection of preprints, Zenodo and GitHub) over 400 days and with further queries in arXiv over a longer period, found nothing on the present model on $\Z^2$. About half of the requests to arXiv failed, so that this search was incomplete.
\item A second keyword search, for preprints of the preceding 180 days, including AI-generated ones, was made with four queries in the same five sources. It returned nothing. This shows little: one of the twenty requests failed, a query meant as a test, on delocalisation in the six-vertex model, also returned nothing, and the
preprint~\cite{OAI26}, which was known to us, was not returned by any query.
\item On 22 December 2026, after the checks of this paper described above, one AI system audited the citations. It compared the paper with eleven earlier texts of the proof and with our records, in order to find works whose results had been replaced by proofs of our own, and it looked for the sources of the devices of the proof and of its overall plan, many of which had been written down by AI systems without a source. Its list of missing or incomplete citations has 24 items. The most serious one is that the
model and the point $t=1/\phi$ are known in the literature on surface roughening, the self-duality of the point through~\cite{dN85} and its exact solvability through~\cite{TdN86}: our own early records mentioned the former, and the paper mentioned neither. The missing works that could be found in open sources were then collected, others were supplied by the author, and one more AI system entered the citations. It read \cite{dN85} and~\cite{TdN86} in full and the other works that were at hand at the passages cited.
\item The two keyword searches above did not use the name of the model in physics. The audit made one query with it, in the same five sources and over 400 days, which returned nothing. The older physics literature on the roughening transition has not been searched systematically for a proof; we found none in the passages of it that we read. An AI system does not recall all sources of what it writes, so that further omissions are possible.
\end{itemize}

\paragraph{What was not done.}
\begin{itemize}
\item The step-by-step checks were made by AI systems; the author has not checked every step.
\item The second model family examined the structured proof before its last two revisions; the repairs of those revisions have not been examined by it.
\item The checks by the second model family described above concern the structured proof. The text of this paper was then examined by the same model, \texttt{gpt-6.2-sol}, through the Codex tool run by the author, in 22 packets that cover Sections~\ref{tl:sec:tools}--\ref{ba:sec:main}, the appendices of proofs and the formal statements of Section~\ref{sec:results}; the packets were cut before the abstract, the introduction, Sections~\ref{sec:overview}, \ref{sec:literature} and~\ref{sec:conclusion} and this appendix were written, and that family has not read them. Six packets were sent in two copies, one of them with one planted false line. Five of the six planted lines were reported. The sixth, in the proof of Proposition~\ref{prop:stripcross}, was judged correct, for a reason that is false; so a packet without objection is weak evidence that it has no error. The objections were each judged against the full text by one AI reader of the first family: of the 84 that concern the true text, fourteen were answered by a passage that the packet did not contain, 59 were defects of wording, and eleven were inferences that the text did not justify, in the proofs of auxiliary statements; for these an argument was added, and no statement was changed. None was judged an error of a statement. The changes of the text that resulted (84 replacements: some objections needed more than one, the fourteen answered elsewhere none) were read once, in their places, by one further AI reader of the first family, on a copy with one planted false line, which it reported; it asked for two changes of wording. The second family has not seen the repairs.%
\item The formal statements of Section~\ref{sec:results} were not in the fifteen batches; they were compared with the steps by an auditor and later with the body by one further referee, on a copy with two planted errors, both reported. Drafts of the abstract, the introduction, Sections~\ref{sec:overview}, \ref{sec:literature} and~\ref{sec:conclusion}, the acknowledgements and this appendix were compared with the body and with our records by one reader. It reported the three false sentences planted in its copy, but it had come across a list of them, so that this reading counts as one without a control. After the frame was entered in the paper, one further reader compared it sentence by sentence with the body, the held papers and our records, on a copy with three planted false sentences of which it could not know; it reported all three, and six imprecise sentences, which were corrected. Those corrections have been read by no further reader, and no reader has been asked to explain the proof back from the overview alone.
\item The fifteen figures other than the diagram of Figure~\ref{fig:proof} (thirteen in the body, two in Appendix~\ref{tl:app:tools}) were drawn by a script after the refereeing. One reader then compared them with the captions and statements and found none misleading; it named three with a line or label that hides something and four with a caption that explains too little. Two of the figures and two of the captions were changed; these changes have not been read again, and the other remarks are open.
\item The clarifications and repairs of wording made after the refereeing were read by no second referee, apart from the clause on strip measures. The objections of the second model family were each judged by one reader of the first.
\item The structured proof has open points of wording, listed in the last part of the supplementary file; none of them concerns a gap in a step on which Theorem~\ref{thm:G} depends. The supplementary file was set in plain text from the working files by a script, which replaced local file names and the numbers of AI agents; no reader has compared the typeset file with the working files.
\item With few exceptions each work of the literature was read by one reader, and the proofs of cited works were not checked. Of~\cite{DKKMT} and of some other works only the parts cited were read. The paper of Zamolodchikov and Fateev~\cite{ZF80} could not be obtained and is cited through Nienhuis~\cite{Nie90} and through Truong and den Nijs~\cite{TdN86}.
\item Some works were first entered from bibliographic records, without having been read. They have since been obtained and read by one further AI reader, and the sentences that carry them were corrected to what the pages say: in full~\cite{Bab82,CW76,ES88,GMW81,Gus80,McS34,Sog84,Sut67,Tak82}; at the passages concerned~\cite{Bab83,Gri64,Kes86,Lie67,Lie67F,Lie67K,Meu17}. Two works not cited before, \cite{dN85c} and~\cite{Luck81}, were read in full and entered at the same time. All these are cited for credit and history; no proof in this paper uses a statement of theirs. For~\cite{DCT20,DST17,KST23,Koz18,Tas16} we read the arXiv version and not the published one, and for~\cite{STF79} the Russian original.
\item The citations entered after the audit, and the sentences that carry them, were compared with the cited passages by the AI system that entered them and then by a second AI reader. The corrections and the further citations that followed this second reading, including those made when the works of the preceding item were read, were compared with the passages by the AI system that entered them and then by a further AI reader, on a copy with one planted false number, which it reported; it asked for two sentences on den Nijs's extrapolations to say that he warns against them, and for one further credit, which were entered.
\end{itemize}
\space%
\section{Proofs of the basic properties}\label{tl:app:tools}

This appendix proves what Section~\ref{tl:sec:tools} left open. Section~\ref{tl:app:perron} treats the transfer matrix. Sections~\ref{tl:app:holley} to~\ref{tl:app:push} complete the correlation inequalities and the pushing of boundary conditions on
finite graphs. Section~\ref{tl:app:strip} passes to infinite strips. Sections~\ref{tl:app:parity} to~\ref{tl:app:dual} contain the planar part: parity counts, the structure of face domains, and duality. The only
analytic inputs are the Perron--Frobenius theorem (used in Lemma~\ref{lem:perron}) and Kolmogorov's extension theorem (used in Proposition~\ref{prop:strip}); the statements about curves in the plane come from
Appendix~\ref{tl:app:jordan}, which does not depend on the present one.

\subsection{The transfer matrix of a sector}\label{tl:app:perron}

The only point of Lemma~\ref{lem:perron} that is not immediate is that $T_w$ is irreducible.

\begin{proof}[Proof of Lemma~\ref{lem:perron}]
The set of profiles modulo constants is finite and not empty. A height function of winding $w$ modulo constants is a sequence of $M$ profiles modulo constants together with
the relative offsets $c$ of consecutive rows, so $Z^{[w]}_{N,M}=u^{\mathrm T}T_w^{M-1}\mathbf 1$, where $u([r])>0$ is the horizontal weight of the
first row. By the Perron--Frobenius theorem it is enough that $T_w$ is primitive. The diagonal entries are positive (repeat the row), so
only irreducibility is left. Given two profiles $p,q$, move $p$ towards $q$ by $p_0:=p$ and
$p_{s+1}:=\max(p_s-1,\min(q,p_s+1))$. Maxima and minima of $1$-Lipschitz functions of winding $w$ are again such functions, so every
$p_s$ is a profile; $|p_{s+1}-p_s|\le1$, so $T_w([p_s],[p_{s+1}])>0$; and at every $x$ the distance $|p_s(x)-q(x)|$ drops by $1$ until it
is $0$. Since $p-q$ is periodic, $p_s=q$ after finitely many steps.
\steps{GB.S123.4}
\end{proof}

\subsection{The four functions inequality and the lattice conditions}\label{tl:app:holley}

Lemma~\ref{tl:lem:holley} follows from the four functions inequality of Ahlswede and Daykin \cite[Theorem~1 and its Corollary]{AD78}; see also \cite[Theorem~2.1]{KR80}.
 We need it on a product of finite chains, where the classical induction on the number of factors is short.

\begin{lemma}[Four functions inequality]\label{tl:lem:fourfunctions}
Let $L=L_1\times\dots\times L_m$ be a product of finite sets of integers, with coordinatewise $\vee$ and $\wedge$, and let $f_1,f_2,f_3,f_4:L\to[0,\infty)$ satisfy
$f_1(a)f_2(b)\le f_3(a\vee b)f_4(a\wedge b)$ for all $a,b\in L$. Then
\[
\Bigl(\sum_L f_1\Bigr)\Bigl(\sum_L f_2\Bigr)\le\Bigl(\sum_L f_3\Bigr)\Bigl(\sum_L f_4\Bigr).
\]
\steps{GB.S123.9}
\end{lemma}
\begin{proof}
Let $m=1$. For $i\in L$ the hypothesis with $a=b=i$ is $f_1(i)f_2(i)\le f_3(i)f_4(i)$. For $i<j$ put $p:=f_1(i)f_2(j)$, $q:=f_1(j)f_2(i)$, $R:=f_3(j)f_4(i)$ and $S:=f_3(i)f_4(j)$. The hypothesis gives $p\le R$, $q\le R$ and
$pq=[f_1(i)f_2(i)][f_1(j)f_2(j)]\le f_3(i)f_4(i)f_3(j)f_4(j)=RS$. If $R=0$ then $p=q=0$. If $R>0$, then $(R-p)(R-q)\ge0$ gives $R(p+q)\le R^2+pq\le R^2+RS$, so $p+q\le R+S$. Summing the diagonal inequalities and those for all
pairs $i<j$ gives the claim.

Let $m>1$ and sum over the last coordinate: $F_i(a'):=\sum_{z\in L_m}f_i(a',z)$. For fixed $a',b'$ the functions $f_1(a',\cdot)$, $f_2(b',\cdot)$, $f_3(a'\vee b',\cdot)$, $f_4(a'\wedge b',\cdot)$ on $L_m$ satisfy the hypothesis with $m=1$, so
$F_1(a')F_2(b')\le F_3(a'\vee b')F_4(a'\wedge b')$. Now induct on $m$.
\steps{GB.S123.9}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{tl:lem:holley}]
All sums run over a finite box $L$. (a) Adding a constant to $F$ we may assume $F\ge0$. Put $f_1:=F\mu_1$, $f_2:=\mu_2$, $f_3:=F\mu_2$, $f_4:=\mu_1$, each being $0$ where the measure is $0$. If $\mu_1(a)\mu_2(b)>0$, the hypothesis gives $\mu_2(a\vee b)>0$, so
$F(a)\le F(a\vee b)$ and $f_1(a)f_2(b)\le F(a\vee b)\,\mu_2(a\vee b)\,\mu_1(a\wedge b)=f_3(a\vee b)f_4(a\wedge b)$. Lemma~\ref{tl:lem:fourfunctions} gives $\E_{\mu_1}[F]\le\E_{\mu_2}[F]$.

(b) Adding a constant to $F'$ we may assume $F'>0$. Put $\mu_1:=\mu$ and $\mu_2:=F'\mu/\E_\mu[F']$. If $\mu(a)\mu(b)>0$, then $\mu(a\vee b)>0$ and $F'(a\vee b)\ge F'(b)$, so
\[
\mu_2(a\vee b)\,\mu(a\wedge b)\ \ge\ \frac{F'(b)\,\mu(a)\,\mu(b)}{\E_\mu[F']}=\mu(a)\,\mu_2(b).
\]
Part (a) gives $\E_\mu[F]\le\E_\mu[FF']/\E_\mu[F']$.
\steps{GB.S123.10}
\end{proof}

\subsection{The lattice inequality for \texorpdfstring{$|h|$}{|h|}}\label{tl:app:abs}

We first prove the formula for the law of $|h|$ in the generality used in Lemma~\ref{tl:lem:superm}, then the supermodularity of the cycle number, and then combine them.

\begin{lemma}[Cluster weight]\label{tl:lem:cluster}
Let $G=(V,E)$ be a finite graph with weights $t_e\in(0,1]$, and $B_+\subset V$. For $g:V\to\Z_{\ge0}$ let
\[
M(g):=\mathbf 1\{|g(u)-g(v)|\le1\text{ for all }uv\in E\}\ \prod_{e=uv\in E:\,g(u)\ne g(v)}t_e\ \ \cdot\ 2^{c(g)},
\]
$c(g)$ being the number of connected components (clusters) of the subgraph induced on $\{g\ge1\}$ that contain no vertex of $B_+$. Then $M(g)$ is the sum of $\prod_{e=uv:\,h(u)\ne h(v)}t_e$ over the $1$-Lipschitz $h:V\to\Z$ with
$|h|=g$ and $h\ge0$ on $B_+$. Consequently, for data $\xi\ge0$ on $B=B_+$, and for $C\subset V$ and $\zeta:C\to\Z_{\ge0}$ such that $\{|h|=\zeta\text{ on }C\}$ has positive $\PP^\xi_G$-probability, the law of $|h|$ under
$\PP^\xi_G[\,\cdot\mid|h|=\zeta\text{ on }C]$ is proportional to $M(g)\,\mathbf 1\{g=\xi\text{ on }B,\ g=\zeta\text{ on }C\}$.
\steps{GB.S123.13}
\end{lemma}
\begin{proof}
If $h$ is $1$-Lipschitz and $uv$ is an edge with $|h(u)|,|h(v)|\ge1$, then $h(u),h(v)$ have the same sign, since otherwise $|h(u)-h(v)|\ge2$. So $h$ has a constant sign on each cluster of $\{g\ge1\}$, and the sign is $+$ if the cluster meets $B_+$.
Conversely, let $g$ satisfy $|g(u)-g(v)|\le1$ on every edge and choose a sign for every cluster, $+$ for those that meet $B_+$. The resulting $h$ is $1$-Lipschitz: inside a cluster $|h(u)-h(v)|=|g(u)-g(v)|$; an edge with $g(u)=0$ has $|h(u)-h(v)|=g(v)\le1$; no edge
joins two clusters. In both cases $h(u)\ne h(v)$ iff $g(u)\ne g(v)$. So all $2^{c(g)}$ choices have the same weight and their sum is $M(g)$. If $g$ is not $1$-Lipschitz there is no such $h$, because $\bigl||h(u)|-|h(v)|\bigr|\le|h(u)-h(v)|$. The last claim follows,
since for $\xi\ge0$ the conditions $h\ge0$ on $B$ and $|h|=\xi$ on $B$ together say $h|_B=\xi$.
\steps{GB.S123.13}
\end{proof}

\begin{lemma}[The cycle number is monotone and supermodular]\label{tl:lem:nullity}
For a finite multigraph with vertex set $V'$ and an edge set $F$ let $\nu(F):=|F|-|V'|+\operatorname{comp}(V',F)$, where $\operatorname{comp}$ is the number of connected components. Then $\nu$ is non-decreasing in $F$, and
$\nu(F_1\cup F_2)+\nu(F_1\cap F_2)\ge\nu(F_1)+\nu(F_2)$.
\steps{GB.S123.14}
\end{lemma}
\begin{proof}
For an edge $e\notin F$, $\nu(F\cup\{e\})-\nu(F)$ is $1$ if the ends of $e$ are connected in $F$ and $0$ otherwise. So $\nu$ is non-decreasing, and this increment is itself non-decreasing in $F$. Add the edges of $F_2\setminus F_1$ one by one, in the same order, to $F_1$ and to
$F_1\cap F_2$. Each increment over $F_1$ is at least the one over $F_1\cap F_2$, so $\nu(F_1\cup F_2)-\nu(F_1)\ge\nu(F_2)-\nu(F_1\cap F_2)$.
\steps{GB.S123.14}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{tl:lem:superm}]
We may assume $M(x),M(y)>0$. Then $x$ and $y$ are $1$-Lipschitz, so are $x\vee y$ and $x\wedge y$, and all four values are positive. Let $a_e:=\log(1/t_e)$; the hypothesis is $2a_e\ge\log2$.

\emph{Slicing.} Let $S_j(x):=\{x\ge j\}$ and let $\partial S$ be the set of edges with exactly one end in $S$. For a $1$-Lipschitz $x$ and an edge $uv$, $\mathbf 1[x(u)\ne x(v)]=|x(u)-x(v)|=\sum_{j\ge1}\mathbf 1[uv\in\partial S_j(x)]$. With $\operatorname{cut}(S):=\sum_{e\in\partial S}a_e$ and $c(S)$ the
number of components of the induced graph $G[S]$ without a vertex of $B_+$,
\[
\log M(x)=-\sum_{j\ge1}\operatorname{cut}(S_j(x))+\log2\cdot c(S_1(x)).
\]
Moreover $S_j(x\vee y)=S_j(x)\cup S_j(y)$ and $S_j(x\wedge y)=S_j(x)\cap S_j(y)$. So it is enough that $\varphi:=-\operatorname{cut}$ and $\psi:=-\operatorname{cut}+\log2\cdot c$ are supermodular, that is, satisfy
$f(A\cup A')+f(A\cap A')\ge f(A)+f(A')$ for all vertex sets $A,A'$. Sums of supermodular functions are supermodular, and additive functions $S\mapsto\sum_{v\in S}c_v+\mathrm{const}$ satisfy the condition with equality.

\emph{The edge term.} Let $E(S)$ be the set of edges with both ends in $S$. As $E(A\cap A')=E(A)\cap E(A')$ and $E(A\cup A')\supset E(A)\cup E(A')$, the function $S\mapsto\sum_{e\in E(S)}c_e$ is supermodular whenever all $c_e\ge0$. Since
\begin{equation}\label{tl:eq:cut}
\operatorname{cut}(S)=\sum_{v\in S}\sum_{e\ni v}a_e-2\sum_{e\in E(S)}a_e ,
\end{equation}
$\varphi$ is supermodular.

\emph{The number of clusters.} Let $G'$ be $G$ with one more vertex $r$ and one more edge $vr$ for every $v\in B_+$; put $V':=V\cup\{r\}$ and let $E'(S\cup r)$ be the set of edges of $G'$ with both ends in $S\cup\{r\}$, so $|E'(S\cup r)|=|E(S)|+|S\cap B_+|$. In the graph
$(V',E'(S\cup r))$ one component contains $r$ and all clusters of $G[S]$ that meet $B_+$; there are the $c(S)$ other clusters; and the vertices of $V\setminus S$ are isolated. So $\operatorname{comp}(V',E'(S\cup r))=c(S)+1+|V\setminus S|$, and by the definition of $\nu$
\[
c(S)=\nu(E'(S\cup r))-|E(S)|-|S\cap B_+|+|S| .
\]
With \eqref{tl:eq:cut} this gives \eqref{tl:eq:psi}: up to an additive function of $S$,
\[
\psi(S)=\sum_{e\in E(S)}(2a_e-\log2)+\log2\cdot\nu(E'(S\cup r)).
\]
The first term is supermodular because $2a_e-\log2\ge0$. For the second put $F_1:=E'(A\cup r)$ and $F_2:=E'(A'\cup r)$. Then $E'((A\cap A')\cup r)=F_1\cap F_2$ and $E'((A\cup A')\cup r)\supset F_1\cup F_2$, and Lemma~\ref{tl:lem:nullity} (monotone, then supermodular) gives
\[
\nu(E'((A\cup A')\cup r))+\nu(F_1\cap F_2)\ \ge\ \nu(F_1\cup F_2)+\nu(F_1\cap F_2)\ \ge\ \nu(F_1)+\nu(F_2).
\]
So $\psi$ is supermodular.
\steps{GB.S123.15}
\end{proof}

\subsection{Least extensions and pushing}\label{tl:app:push}

For six-vertex heights the corresponding formula for the least extension is given in \cite[Section 2.3]{DKMO}; for real-valued Lipschitz functions on a subset of a metric space, McShane extends by the supremum of the same form, with the distance multiplied by the Lipschitz constant~\cite[Theorem~1, p.~838]{McS34}.
 We include a proof for Lipschitz heights, since we need the formula also on strips, where $B$ is infinite.

\begin{lemma}[Least extension]\label{tl:lem:minext}
Let $G$ be a finite graph or a strip $\Z\times\{0,\dots,n\}$, $B$ a set of vertices and $\xi:B\to\Z$, bounded if $B$ is infinite, with $|\xi(y)-\xi(z)|\le d_G(y,z)$ for all $y,z\in B$.
\begin{enumerate}
\item[(a)] For an integer $m\le\inf\xi$, the function $\zeta(x)=\max(m,\max_{y\in B}(\xi(y)-d_G(x,y)))$ is a height function with $\zeta|_B=\xi$, and $\zeta\le h$ for every height function $h\ge m$ with $h|_B=\xi$.
\item[(b)] If $B$ meets every component, $x\mapsto\max_{y\in B}(\xi(y)-d_G(x,y))$ is the least height function that extends $\xi$. So for an arbitrary $\xi:B\to\Z$, bounded if $B$ is infinite (the condition on $\xi$ above is not assumed in this sentence), $\xi$ is admissible iff $|\xi(y)-\xi(z)|\le d_G(y,z)$ for all $y,z\in B$.
\end{enumerate}
\steps{GB.S123.20}
\end{lemma}
\begin{proof}
For fixed $y$ the function $x\mapsto\xi(y)-d_G(x,y)$ is $1$-Lipschitz (identically $-\infty$ on other components), and a maximum of $1$-Lipschitz functions is $1$-Lipschitz; a maximum over the empty set is $-\infty$, and every other maximum is attained, since the values are $-\infty$ or integers bounded above. So $\zeta$ is a height function; in (b) the maximum is finite, because $B$ meets the component of $x$. At $x\in B$ the term $y=x$ gives $\xi(x)$, the
other terms are at most $\xi(x)$ by hypothesis, and $m\le\xi(x)$. If $h$ is a height function with $h|_B=\xi$, then $h(x)\ge\xi(y)-d_G(x,y)$ along a geodesic. So $h\ge\zeta$ if also $h\ge m$. Every height function satisfies the condition on $\xi$.
\steps{GB.S123.20}
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:push}]
The proof follows \cite[proof of Corollary 2.7]{DKMO}; the gain is that $\zeta\ge m$ here, against $\zeta\ge m-1$ there. Let $\zeta(x):=\max(m,\max_{y\in B'}(\xi'(y)-d_{G'}(x,y)))$ on $D'$, and let $A$ be the event in question. It depends on $h|_D$ only, and connected subsets
of $G$ are connected in $G'$. Proposition~\ref{prop:push} on $G'$, with data set $B'$ and larger set $B'\cup\partial D$, gives
\[
\PP^{\xi'}_{G'}[A]\ \ge\ \tfrac12\,\PP^{\zeta|_{B'\cup\partial D}}_{G'}[A],
\]
without the factor $\frac12$ if every $C\in\mathcal C$ meets $B'$. By the Markov property (Proposition~\ref{prop:markov}(b) with $U:=D\setminus\partial D$, $H:=G$, $W:=B'\cup\partial D$) the law of $h|_D$ under $\PP^{\zeta|_{B'\cup\partial D}}_{G'}$ is $\PP^{\zeta|_{\partial D}}_G$.

On $\partial D$ we have $\zeta\ge\xi$: on $\partial D\cap B'$ both are $\xi'$, and elsewhere every term of the maximum that defines $\xi$ is at most the corresponding term of $\zeta$, because $d_{G'}\le d_G$ on $D$. As $A$ is increasing, comparison of data gives $\PP^{\zeta|_{\partial D}}_G[A]\ge\PP^\xi_G[A]$. Finally
$\PP^\xi_G$ is defined, that is, every component of $G$ meets $\partial D$: a component of $G$ without a vertex of $\partial D$ contains every edge of $G'$ at its vertices, so it would be a component of $G'$ without a vertex of $B'$.
\steps{GB.S123.22}
\end{proof}

\begin{lemma}[Two variants of pushing]\label{tl:lem:pushvariant}
Let $0<t\le2^{-1/2}$.
\begin{enumerate}
\item[(a)] (Low heights.) In the setting of Corollary~\ref{cor:push} let instead $\xi'\le m'$ and $j<m'$, $m',j$ integers. Then the probability of $\{\exists\,C\in\mathcal C:h\le j\text{ on }C\}$ under $\PP^{\chi}_G$, with $\chi$ the largest admissible data $\le m'$ on $\partial D$
that agree with $\xi'$ on $\partial D\cap B'$, is at most $2$ times its probability under $\PP^{\xi'}_{G'}$, and the factor $2$ may be removed if every $C\in\mathcal C$ meets $B'$.
\item[(b)] (Sets that are not connected.) In Proposition~\ref{prop:push} with $m=0$ and in Corollary~\ref{cor:push} with $m=0$, the factor $1$ also holds for a family $\mathcal C$ of finite vertex sets that are not connected, provided every component, in the graph concerned, of every $C\in\mathcal C$
contains a vertex of $B$ (respectively $B'$) whose datum is positive.
\end{enumerate}
\steps{GB.S123.22, GB.S123.23}
\end{lemma}
\begin{proof}
(a) is Corollary~\ref{cor:push} for $-h$. (b) In the proof of Proposition~\ref{prop:push} connectedness of $C$ is used only to fix the sign of $h$ on $C$. Under the present hypothesis, if $|h|\in A$ with witness $C$, every component $Q$ of $C$ contains a vertex $y$ of $B$ with $h(y)=\xi(y)>0$, and
$|h|\ge k\ge1$ on the connected set $Q$; so $h>0$ on $Q$. Hence $h=|h|$ on $C$ and $\PP^\xi_G[h\in A]=\PP^\xi_G[|h|\in A]$; the other steps are unchanged. The proof of Corollary~\ref{cor:push} uses Proposition~\ref{prop:push} once, on $G'$ with data set $B'$, and components of $C$ in $G$ are contained in
components of $C$ in $G'$.
\steps{GB.S123.22, GB.S123.23}
\end{proof}
Part (a) concerns decreasing events of the stated form only.

\subsection{Strip measures}\label{tl:app:strip}

Let $\xi$ be data on the rows of $\mathrm{Strip}_n$ as in Section~\ref{tl:ssec:strip}, with $|\xi|\le K$. Let $\mathcal S_x$ be the set of \emph{columns} at $x$, that is, of $1$-Lipschitz functions $c:\{0,\dots,n\}\to\Z$ with $c(0)=\xi(x,0)$ and $c(n)=\xi(x,n)$. By \eqref{tl:eq:stripdata} it is not empty, and
it has at most $3^n$ elements. The existence of the strip measure rests on the next lemma: over a distance $r=n+2K+2$ every column can be followed by every other one, at a cost that is bounded uniformly.

\begin{lemma}[Uniform positivity of blocks of columns]\label{tl:lem:blocks}
Put $r:=n+2K+2$. For every $x$, $a\in\mathcal S_x$, $b\in\mathcal S_{x+r}$ the set of height functions on $\{x,\dots,x+r\}\times\{0,\dots,n\}$ with data $\xi$ on the rows and $a,b$ on the end columns is not empty. Let $W_x(a,b)$ be the sum over these $h$ of $t$ to the number of non-flat edges, not counting the
edges inside the two end columns. Then
\[
m_0\le W_x(a,b)\le M_0,\qquad m_0:=t^{2r(n+1)}>0,\quad M_0:=3^{nr},
\]
uniformly in $x$, $a$, $b$ and $\xi$.
\steps{GB.S123.24, GB.S123.25}
\end{lemma}
\begin{proof}
By Lemma~\ref{tl:lem:minext}(b) it is enough that the data $(\xi,a,b)$ on the boundary of the rectangle differ at any two vertices by at most their $\ell^1$-distance $d$. An entry of a column satisfies $|c(j)|\le K+\min(j,n-j)\le K+n/2$.
Left against right column: $|a(j)-b(j')|\le2K+n\le r\le d$.
Left column against bottom row: $|a(j)-\xi(x+i,0)|\le|a(j)-a(0)|+|\xi(x,0)-\xi(x+i,0)|\le j+i=d$; in the same way for the top row and for the right column.
Bottom against top row: $|\xi(y,0)-\xi(y',n)|\le|y-y'|+|\xi(y',0)-\xi(y',n)|\le|y-y'|+n=d$. Inside a row or a column this is the Lipschitz condition.

There are $r(n+1)$ horizontal edges and $(r-1)n$ vertical edges in interior columns, together at most $2r(n+1)$, so $W_x\ge m_0$. There are at most $3^{n(r-1)}$ choices of the interior columns, each of weight at most $1$, so $W_x\le M_0$.
\steps{GB.S123.25}
\end{proof}
The first estimate of this proof needs only $q-p\ge n+2K$ for columns at $p$ and $q$; this is the condition under which $\PP^{\xi;a,b}_{[p,q]}$ was said to be defined.
\steps{GB.S123.24}

\begin{proof}[Proof of Proposition~\ref{prop:strip}]
An earlier form of this proof took the contraction from a theorem of Birkhoff: a positive linear map whose image has finite diameter in the projective metric of the cone is a contraction for that metric \cite[Section~4, Lemma~1]{Bir57}. The argument given now is direct and does not use it. The idea is a coupling by minorisation. Enlarging the box by $r$ columns on each side makes the law of the two inner side columns contain a fixed multiple of the uniform law, whatever the outer side columns are.

Fix the window $\{-w,\dots,w\}\times\{0,\dots,n\}$. For $m\ge w$ with $2m\ge r$ let $D(m)$ be the maximum, over $c,c'\in\mathcal S_{-m}$ and $d,d'\in\mathcal S_m$, of the total variation distance between the laws on the window under $\PP^{\xi;c,d}_{[-m,m]}$ and $\PP^{\xi;c',d'}_{[-m,m]}$. For
$p\le-m$ and $q\ge m$ the Markov property says that the window law under $\PP^{\xi;a,b}_{[p,q]}$ is a mixture of the window laws under $\PP^{\xi;c,d}_{[-m,m]}$, with $(c,d)$ the pair of columns at $-m$ and $m$. So two such window laws differ by at most $D(m)$, and $D$ is non-increasing.

We claim that, for $m>\max(r,w)$,
\begin{equation}\label{tl:eq:contraction}
D(m+r)\le(1-\varepsilon_1)\,D(m),\qquad\varepsilon_1:=(m_0/M_0)^4\,t^{2n}.
\end{equation}
Under $\PP^{\xi;a,b}_{[-m-r,m+r]}$ the law of $(c,d)$ is proportional to
\[
W_{-m-r}(a,c)\,v(c)\,Z(c,d)\,v(d)\,W_m(d,b),
\]
where $v(c)\in[t^n,1]$ is $t$ to the number of non-flat vertical edges of $c$, and $Z(c,d)$ is the sum over the columns strictly between $-m$ and $m$. Splitting off the first and the last $r$ columns,
\[
Z(c,d)=\sum_{c_1,d_1}W_{-m}(c,c_1)\,Q(c_1,d_1)\,W_{m-r}(d_1,d)
\]
with $Q\ge0$ independent of $(c,d)$. By Lemma~\ref{tl:lem:blocks} each of the four factors $W$ changes by a factor of at most $M_0/m_0$ when $(c,d)$ varies. So the probabilities satisfy $p(c,d)\ge\varepsilon_1\,p(c',d')$ for all pairs, and averaging over $(c',d')$,
$p(c,d)\ge\varepsilon_1/(|\mathcal S_{-m}||\mathcal S_m|)$. Hence, for every $(a,b)$, the law of $(c,d)$ is $\varepsilon_1$ times the uniform law plus $1-\varepsilon_1$ times another law. The first part is the same for all $(a,b)$, so two window laws differ by at most $(1-\varepsilon_1)D(m)$, which is
\eqref{tl:eq:contraction}.

Therefore $D(m)\to0$. The window laws are uniformly Cauchy, and their limits are consistent when $w$ increases; each lives on finitely many height functions of the window. Kolmogorov's extension theorem gives $\PP^\xi_{\mathrm{Strip}}$, and uniqueness is clear.

\emph{Positivity.} Let $g$ be the restriction to the window of a height function on $\mathrm{Strip}_n$ that equals $\xi$ on the rows, and fix $m>w+r$. Under each $\PP^{\xi;c,d}_{[-m,m]}$ the function $g$ has positive probability: join the column at $-m$ to the first window column, and the last window column to the one
at $m$, by Lemma~\ref{tl:lem:blocks}, in blocks of $r$ columns and one block of between $r$ and $2r-1$ columns, for which the same proof gives positivity. There are finitely many $(c,d)$, so the mixture is bounded below.

\emph{Translations.} The translate of $\PP^\xi_{\mathrm{Strip}}$ by $\ell$ satisfies the characterisation for the translated data, which equal $\xi$; here it matters that $p,q$ are arbitrary and not symmetric.
\steps{GB.S123.26}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:striptools}]
We pass to the limit in boxes $\PP^m:=\PP^{\xi;a_m,b_m}_{[-m,m]}$. By Proposition~\ref{prop:strip} the limit does not depend on the side columns $a_m,b_m$, and the point is to choose them so that the finite statements apply.

(a) Let $f$ be local on $U$ and $g$ bounded, depending on finitely many vertices off $U$. The Markov property in the box gives $\E^m[fg]=\E^m\bigl[g\,\E^{h|_S}_D[f]\bigr]$. As $h|_S$ takes finitely many values, all functions are local, and the identity passes to the limit. Local $g$ generate the $\sigma$-algebra off $U$.

\emph{Side columns.} For an integer $m_0\le\inf\xi$ let $\zeta_\xi(y):=\max(m_0,\max_z(\xi(z)-d(y,z)))$, $z$ running over the two rows. This is a height function on the strip with $\zeta_\xi=\xi$ on the rows (Lemma~\ref{tl:lem:minext}). Take for $a_m,b_m$ its values on the columns $\mp m$. For $\xi\le\xi'$ and the same $m_0$ these side columns
are ordered; for $\xi\ge0$ and $m_0=0$ they are non-negative; and for $m_0=\inf\xi$ they satisfy $\inf\xi\le\zeta_\xi\le\sup\xi$, so that Corollary~\ref{tl:cor:mean} applies in the box with the bounds assumed for $\xi$. The height $h(x)$ is a bounded local function, because $|h(x)|\le K+n$.

(b), (c), (d). For local functions the finite statements (Propositions~\ref{prop:fkg} and~\ref{prop:absfkg}, Corollary~\ref{tl:cor:mean}, Lemma~\ref{lem:signs}) are inequalities between expectations of local functions, and they pass to the limit. For (d) the inequality is
\[
\E^m\bigl[\mathbf 1\{h>0\text{ on }\Gamma_1\cup\Gamma_2\}\,g(|h|)\bigr]\ \ge\ \tfrac14\,\E^m\bigl[\mathbf 1\{|h|\ge1\text{ on }\Gamma_1\cup\Gamma_2\}\,g(|h|)\bigr]
\]
for bounded local $g\ge0$. In the limit this says that the finite measures $\mu_1:=\PP^\xi_{\mathrm{Strip}}[h>0\text{ on }\Gamma_1\cup\Gamma_2,\ |h|\in\cdot\,]$ and $\mu_2:=\frac14\PP^\xi_{\mathrm{Strip}}[|h|\ge1\text{ on }\Gamma_1\cup\Gamma_2,\ |h|\in\cdot\,]$ satisfy $\mu_1\ge\mu_2$ on all events that depend on finitely many values of $|h|$. These events form an algebra that generates the $\sigma$-algebra of $|h|$, and every event of this $\sigma$-algebra is approximated by events of the algebra up to an arbitrarily small $(\mu_1+\mu_2)$-measure. So $\mu_1\ge\mu_2$ on the whole $\sigma$-algebra, which is the almost sure bound (d). Conditional statements with $C$ finite are quotients whose denominators have a positive limit, by Proposition~\ref{prop:strip}. Increasing local unions are limits of increasing sequences of local events, so monotone convergence applies; the statements for complements follow from
$\PP[A^c]=1-\PP[A]$, and those for unions of decreasing local events by applying the others to $-h$, with data $-\xi$.

(e) Let $m_0$ be the integer called $m$ in Proposition~\ref{prop:push}, and let $\zeta:=\zeta_\xi$ with this $m_0$. In the box $[-m,m]$ take as data set $B_m$ the row vertices and the side columns of the box, with data $\xi$ and $\zeta$. The least extension of these data that is $\ge m_0$ is $\zeta$ itself. It is $\le\zeta$, because $\zeta$ is a height
function $\ge m_0$ with these data. It is $\ge\zeta$: if the maximum in $\zeta(x)$ is attained at a row vertex $z$ outside the box, a geodesic from $x$ to $z$ crosses a side column at some $y$, and $\zeta(y)-d(x,y)\ge\xi(z)-d(y,z)-d(x,y)=\zeta(x)$. So Proposition~\ref{prop:push} in the box reads
\[
\PP^m[A_J\mid h=\zeta\text{ on }B'\setminus B]\ \le\ 2\,\PP^m[A_J]
\]
for the event $A_J$ of every finite subfamily $\mathcal C_J$ of $\mathcal C$ all of whose sets lie in the box, with factor $1$ if every $C$ meets a row. Let $m\to\infty$; the event $\{h=\zeta\text{ on }B'\setminus B\}$ has positive limiting probability by Proposition~\ref{prop:strip}. Then let $\mathcal C_J$ increase to the countable family $\mathcal C$.
This is Proposition~\ref{prop:push} on the strip, where $\PP^{\zeta|_{B'}}$ means $\PP^\xi_{\mathrm{Strip}}$ conditioned on $h=\zeta$ on the finite set $B'\setminus B$. The variant of Lemma~\ref{tl:lem:pushvariant} is obtained in the same way.

For Corollary~\ref{cor:push} take for $B'\setminus B$ the set $\partial D$ minus the rows. We first identify the law of $h|_D$ given $h=\zeta$ on this set. Put $U:=D\setminus\partial D$, a finite set of vertices off the rows. By hypothesis every edge of the strip with an end in $U$ is an edge of $D$; so all neighbours of $U$ are in $D$, and those not in $U$ are in $\partial D$. By (a), given $h$ off $U$, the law of $h|_U$ has weights proportional to the product of the factors of the edges with an end in $U$. The other edges of $D$ join two vertices of $\partial D$ and contribute constants. So the law of $h|_D$ given $h$ off $U$ is $\PP_D^{h|_{\partial D}}$. (This measure is defined: a component of $D$ without a vertex of $\partial D$ would be a finite component of the strip.) It depends on $h|_{\partial D}$ only, and averaging over the heights off $D$ shows that the law of $h|_D$ given $h=\zeta$ on $\partial D$ minus the rows is $\PP_D^{\zeta|_{\partial D}}$. Now conclude with comparison of data on the finite graph $D$, as in the proof of that corollary: on $\partial D$ the function $\zeta$ is at least the least data of $D$, since distances in $D$ are at least distances in the strip.

(f) Let $W$ be a window that contains $T$, and $H:=\{h=\nu\text{ on }T\}$. Some height function on the strip has the data $\xi$ and $\nu$; its restriction to $W$ has positive probability by Proposition~\ref{prop:strip}, so $\pi:=\PP^\xi_{\mathrm{Strip}}[H]>0$. Let $\varepsilon$ be the total variation distance between the laws on $W$ under
$\PP^{\xi;a,b}_{[p,q]}$ and $\PP^\xi_{\mathrm{Strip}}$. It tends to $0$ as $p\to-\infty$, $q\to\infty$, uniformly in $a,b$, and $\PP^{\xi;a,b}_{[p,q]}[H]\ge\pi-\varepsilon$ is positive once $\varepsilon<\pi$. Conditioning the measure of a finite graph on $H$ restricts its weights to $h=\nu$ on $T$ and renormalises them, so it gives the measure
with the additional data $\nu$. For every event $A$ that depends on $h|_W$,
\[
\bigl|\PP^{\xi;a,b}_{[p,q]}[A\mid H]-\PP^\xi_{\mathrm{Strip}}[A\mid H]\bigr|\ \le\ \frac{2\varepsilon}{\pi}.
\]
This is the convergence claimed. For the inequalities choose the side columns as before, with the maximum in $\zeta_\xi$ taken over the rows and $T$ (with the value $\nu(z)$ at $z\in T$) and with $m_0$ at most all values of the data. The data of the box, $\nu$ on $T$ included, are then the restriction of a height function, they are ordered if the given data are, and for
$m_0$ the least value of $\xi$ and $\nu$ they lie between the least and the greatest of these values. So Proposition~\ref{prop:fkg} and Corollary~\ref{tl:cor:mean} apply in the box to bounded local functions and pass to the limit. Increasing local unions, complements and unions of decreasing local events are treated as in (b).
\steps{GB.S123.27}
\end{proof}

\subsection{Parity counts and the connectivity of boundaries}\label{tl:app:parity}

The statements of this subsection come from one remark. If $S$ is a set of vertices of a plane graph, a closed walk changes between $S$ and its complement an even number of times; so every closed boundary walk of a face contains an even number of edges with exactly one end in $S$, an edge that is traversed twice counting twice. We write
$\partial_{\mathrm e}S$ for the set of edges with exactly one end in $S$. \steps{GB.S123.35}

Statements like (b) below are standard in percolation theory: for $\Z^2$ see the remark in~\cite[p.~40]{Rus78}, and for general graphs Tim\'ar~\cite{Tim13}, who generalises theorems of Kesten~\cite[Lemma~(2.23), p.~139]{Kes86} (for a finite set of $\Z^d$ that is connected through steps allowing diagonals, the exterior boundary is connected through nearest neighbours) and of Deuschel and Pisztora~\cite[Lemma~2.1]{DP96} on $\Z^d$. We give the short parity proof.

\begin{lemma}[Parity lemma]\label{lem:parity}
\begin{enumerate}
\item[(a)] (An even dual set is a cut.) Let $\Gamma$ be a finite set of edges of $\Z^2$ such that every unit plaquette has an even number of its sides in $\Gamma$. Let $S$ be the set of vertices $v$ such that the ray $\{v+(s,0):s\ge0\}$ contains an odd number of edges of $\Gamma$. Then $S$ is finite and $\partial_{\mathrm e}S=\Gamma$.
\item[(b)] (Boundaries are connected.) Let $D_0$ be a finite non-empty set of vertices of $\Z^2$ such that $D_0$ and $\Z^2\setminus D_0$ are nn-connected. Then any two edges of $\partial_{\mathrm e}D_0$ are joined by a sequence of edges of $\partial_{\mathrm e}D_0$ in which consecutive edges are sides of a common plaquette. The
inner vertex boundary $\{v\in D_0:v\text{ has a neighbour outside }D_0\}$ and the outer vertex boundary $\{u\notin D_0:u\text{ has a neighbour in }D_0\}$ are $*$-connected.
\item[(c)] (Crossing a strip.) On the strip $\Z\times\{0,\dots,M-1\}$, $M\ge2$, let $A$ be a vertex set that contains every vertex with $x\le X$ and no vertex with $x\ge X'$. Then the set of ends outside $A$ of the edges of $\partial_{\mathrm e}A$ (strip edges) contains a $*$-path from row $0$ to row $M-1$ whose steps are inside
plaquettes of the strip. The same holds if $A$ contains every vertex with $x\ge X'$ and none with $x\le X$.
\end{enumerate}
\steps{GB.S123.36, GB.S123.37, GB.S123.38}
\end{lemma}
\begin{proof}
(a) Let $\rho(v)$ be the number of edges of $\Gamma$ on the ray of $v$, and $e_1,e_2$ the unit vectors. For a horizontal edge, $\rho(v)-\rho(v+e_1)=\mathbf 1[(v,v+e_1)\in\Gamma]$. For a vertical edge $(v,v+e_2)$ add up, over the plaquettes with lower side $(v+ie_1,v+(i+1)e_1)$, $i\ge0$, the numbers of their sides in $\Gamma$. Only finitely many
terms are not $0$, and the sum is even. The edge $(v,v+e_2)$ is counted once, every vertical edge further right twice, and every horizontal edge of the two rays once. So $\mathbf 1[(v,v+e_2)\in\Gamma]+\rho(v)+\rho(v+e_2)$ is even. Hence an edge is in $\partial_{\mathrm e}S$ iff it is in $\Gamma$.

$S$ is finite: a row without edges of $\Gamma$ contains no vertex of $S$. Let all edges of $\Gamma$ have abscissae greater than $X$. For $v$ with abscissa at most $X$ the edge $(v,v+e_2)$ is not in $\Gamma$, so $\rho(v)$ and $\rho(v+e_2)$ have the same parity, and far up it is even. So no such vertex is in $S$. A vertex to the right of all edges of $\Gamma$ has
$\rho=0$.

(b) By the remark above every plaquette has an even number of sides in $\partial_{\mathrm e}D_0$. Suppose $\partial_{\mathrm e}D_0=\Gamma_1\cup\Gamma_2$ with both parts non-empty and no plaquette having sides in both. Then every plaquette has an even number of sides in $\Gamma_1$, and (a) gives a finite $S$ with $\partial_{\mathrm e}S=\Gamma_1$. No edge inside $D_0$ or
inside $\Z^2\setminus D_0$ is in $\Gamma_1$, so each of these two connected sets is contained in $S$ or disjoint from it. $S$ is finite and not empty, so $S=D_0$, and $\Gamma_1=\partial_{\mathrm e}D_0$, a contradiction. For the vertex boundaries: every vertex of the inner boundary is the $D_0$-end of an edge of $\partial_{\mathrm e}D_0$, and if two such edges are sides
of one plaquette, their $D_0$-ends are corners of it, so they are equal or $*$-adjacent. The same holds for the ends outside $D_0$.

(c) $\partial_{\mathrm e}A$ is finite. Consider the multigraph whose nodes are the plaquettes of the strip and two further nodes, ``below'' and ``above'', and in which every edge $e\in\partial_{\mathrm e}A$ links the nodes on its two sides; an edge of row $0$ has ``below'' on one side, an edge of row $M-1$ has ``above''. Every plaquette has even degree. The degree of ``below'' is the number
of edges of row $0$ in $\partial_{\mathrm e}A$, which is odd, because row $0$ starts in $A$ on the left and ends outside $A$ on the right; the same holds for ``above''. Keep only the nodes that carry a link, together with ``below'' and ``above''; they are finitely many, as $\partial_{\mathrm e}A$ is finite. In this finite multigraph every component has an even number of nodes of odd degree. So there is a simple path from ``below'' to ``above'', with links $e_1,\dots,e_\ell$, whose intermediate nodes are plaquettes; $\ell\ge2$, since no
edge lies in both rows. The ends outside $A$ of $e_i$ and $e_{i+1}$ are corners of the plaquette between them, hence equal or $*$-adjacent inside it. The end of $e_1$ is in row $0$ and that of $e_\ell$ in row $M-1$. The mirror form follows by the reflection $x\mapsto-x$.
\steps{GB.S123.35, GB.S123.36, GB.S123.37, GB.S123.38}
\end{proof}

\subsection{The structure of face domains}\label{tl:app:face}

We now justify Definition~\ref{def:facedomain}: the filled region is a union of vertices, edges and plaquettes, its outer boundary is traversed by one closed walk, and the measure on it is the conditional law of the ambient model.

\begin{lemma}[The filled region]\label{tl:lem:fill}
Let $\omega$ be a closed nn-walk, $G=G(\omega)$ its face domain and $\mathcal U:=\R^2\setminus\operatorname{Fill}(\omega)$.
\begin{enumerate}
\item[(a)] $\operatorname{Fill}(\omega)$ is the union of the vertices, edges and face plaquettes of $G$; it is compact and connected; $\mathcal U$ is open and connected.
\item[(b)] The bounded faces of $G$ are exactly the open face plaquettes, and the unbounded face is $\mathcal U$. All four sides of a face plaquette are in $E_F$.
\item[(c)] $G$ is connected.
\item[(d)] An edge of $E_F$ that is not traversed by $\omega$ has face plaquettes on both sides.
\end{enumerate}
\steps{GB.S123.30}
\end{lemma}
\begin{proof}
A bounded component of the open set $\R^2\setminus\omega$ is a union of open plaquettes, open edges and vertices, because $\omega$ consists of vertices and edges. Being open, it contains with an open edge the two adjacent open plaquettes, and with a vertex the four edges and four plaquettes at it; so its closure consists of closed plaquettes. Hence
$\operatorname{Fill}(\omega)$ is $\omega$ together with closed plaquettes, which gives the first claim of (a), and (d), since an edge of $E_F$ not on $\omega$ has its open segment in a bounded component. The boundary of every bounded component lies in $\omega$, which is connected, so $\operatorname{Fill}(\omega)$ is connected. Compactness is clear.

(b) The four sides of a plaquette in the closed set $\operatorname{Fill}(\omega)$ are in it. A point of $\operatorname{Fill}(\omega)$ off $G$ lies in an open plaquette contained in $\operatorname{Fill}(\omega)$, which is a component of the complement of $G$. $\mathcal U$ is connected and disjoint from $G$, so it lies in one face, and all other points off $G$ are in face plaquettes.

(c) From a vertex $v$ of $G$ off $\omega$ walk along a horizontal grid line to the first vertex of $\omega$; it exists because $v$ lies in a bounded component. The open edges passed start at vertices off $\omega$, so they lie in the same bounded component. This is a path in $E_F$ to $\omega$, and $\omega$ is connected.
\steps{GB.S123.30}
\end{proof}

The outer boundary walk needs more care, because the boundary of $\operatorname{Fill}(\omega)$ may touch itself. We walk around the region at a small distance: at distance $s$ in the sup norm, $0<s<1/2$, there are no pinches, and the resulting curve is a simple polygon (Figure~\ref{fig:tl-tracks}).

\begin{figure}[ht]\centering
\includegraphics{fig_tl_tracks.pdf}
\caption{A face domain with a pinch vertex and a dangling edge, two tracks around it, and the corners $w_j$ of its outer boundary walk.}\label{fig:tl-tracks}
\end{figure}

\begin{lemma}[Outer boundary walk and tracks]\label{tl:lem:outer}
Let $G=G(\omega)$. If $G$ is a single vertex, $\omega_{\mathrm{out}}$ is the walk of length $L=0$. Suppose now that $G$ has at least one edge. An \emph{outer side} is a pair $(e,p)$ with $e\in E_F$ and $p$ a plaquette adjacent to $e$ that is not a face plaquette. A \emph{corner} at a vertex $v$ of $G$ is a connected component of a small open disc around $v$ minus $\operatorname{Fill}(\omega)$; it lies between two consecutive half-edges of $G$ at $v$, possibly the same one.
\begin{enumerate}
\item[(a)] Traverse each outer side with $p$ on a fixed hand, and pass from the outer side that ends at a corner to the outer side that starts there. This permutation of the outer sides is \emph{one} cycle.
\item[(b)] The resulting closed walk $\omega_{\mathrm{out}}=(w_0,\dots,w_L=w_0)$, $L$ the number of outer sides, traverses every outer side exactly once; its occurrences $w_j$ correspond one to one to the corners; it uses only edges of $\omega$; and a vertex of $G$ is on $\omega_{\mathrm{out}}$ iff not all four plaquettes at it are face plaquettes.
\item[(c)] For $0<s<1/2$ the \emph{track} $T_s:=\{x\in\mathcal U:\operatorname{dist}_\infty(x,\operatorname{Fill}(\omega))=s\}$ ($\operatorname{dist}_\infty$ is the distance in the sup norm of $\R^2$) is a simple closed polygon that visits the outer sides and corners in the order of $\omega_{\mathrm{out}}$. For $w_j$ and a suitable point $x_j$ of $T_s$ in the corner $j$ the straight segment from $w_j$ to $x_j$ (the \emph{spoke}) lies, except for its end $w_j$, in the corner $j$ and off
$\operatorname{Fill}(\omega)$, meets $T_s$ only at $x_j$, and meets every $T_{s'}$, $s'<s$, exactly once, passing from one side of it to the other.
\end{enumerate}
\steps{GB.S123.31}
\end{lemma}
\begin{proof}
Write $\mathcal F:=\operatorname{Fill}(\omega)$.

\emph{Local form of $T_s$.} By Lemma~\ref{tl:lem:fill}(a), near a vertex $v$ the set $\mathcal F$ is a union of half-edges and quarter plaquettes, and a corner is an open sector of $90$, $180$, $270$ or $360$ degrees between two half-edges of $G$. So $T_s$ consists of two kinds of pieces. For each outer side $(e,p)$ there is the segment in $p$ parallel to $e$ at distance $s$, over the part of $e$
at distance at least $s$ from its ends. For each corner at $v$ there is the arc of the boundary of the square $\{|x-v|_\infty\le s\}$ inside the corner, between the two points $v+s(\pm1,\pm1)$ next to the bounding half-edges (a single point for $90$ degrees). As $s<1/2$, pieces of different outer sides and corners are disjoint, except that each end point of a corner arc is also an end of the segment of one of the
two outer sides that meet there (for $90$ degrees the arc is one point, which is a common end of both segments). So $T_s$ is a disjoint union of simple closed polygons, one for each cycle of the permutation in (a).

\emph{Spokes.} The segment from $v$ to a point $x$ of the corner arc lies in the corner, and its point at parameter $\lambda\in(0,1)$ is on the corner arc of $T_{\lambda s}$. Followed past the corner (a segment along an outer side, the corner arc, a segment along an outer side; for $90$ degrees the arc is one point), $T_{s'}$ with $s'=\lambda s$ turns strictly monotonically about $v$ from the side of one bounding half-edge to the side of the other; so it meets the segment from $v$ to $x$ only there and crosses it from one side to the other.

\emph{One cycle.} Suppose $T:=T_{1/4}$ has components $C_1,\dots,C_\ell$ with $\ell\ge2$. $\mathcal U$ is open and connected, so a polygonal path in $\mathcal U$ joins $C_1$ to another component, and it contains a sub-path $\eta$ that starts on some $C_i$, ends on some $C_j$, $j\ne i$, and has no other point on $T$. $\mathcal U\setminus T$ is the disjoint union of the open sets
$N:=\{0<\operatorname{dist}_\infty(x,\mathcal F)<1/4\}$ and $N^+:=\{\operatorname{dist}_\infty(x,\mathcal F)>1/4\}$. $N$ is a disjoint union of open sets $N_1,\dots,N_\ell$, $N_i$ being the part swept by the tracks $T_s$, $s<1/4$, of the cycle $i$, and the closure of $N_i$ meets $T$ only in $C_i$. (The sets $N_i$ are open: for $s$ in a compact subinterval of $(0,1/4)$ the parts swept by different cycles are disjoint compact sets.) So the interior of $\eta$ lies in $N^+$.

By Theorem~\ref{thm:jordan} the complement of the polygon $C_i$ has two components, and near every point of $C_i$ its two sides lie in different ones. $\mathcal F$ is connected and disjoint from $C_i$; let $\mathcal V$ be the component that contains it. Every point of $N_i$ is joined to $\mathcal F$ inside $N_i\cup\mathcal F$, so $N_i\subset\mathcal V$. $N_i$ is one side of $C_i$, so the other side, the
side of $N^+$ on which $\eta$ starts, lies in the other component. Since $\eta$ does not meet $C_i$ again, its end point on $C_j$ lies in the other component, too. But this end point is joined to $\mathcal F$ inside $C_j\cup N_j\cup\mathcal F$, which is disjoint from $C_i$, so it lies in $\mathcal V$. This contradiction proves (a) and, with the local form, (c).

(b) By Lemma~\ref{tl:lem:fill}(d) an outer side has its edge on $\omega$. A vertex with a corner is an occurrence, and a vertex has no corner iff all four plaquettes at it are face plaquettes.
\steps{GB.S123.31, GB.S123.29}
\end{proof}

\begin{lemma}[The measure on a face domain]\label{tl:lem:facemeasure}
Propositions~\ref{prop:markov}, \ref{prop:fkg}, \ref{prop:absfkg}, \ref{prop:push}, Corollaries~\ref{tl:cor:mean}, \ref{cor:push} and Lemma~\ref{lem:signs} hold for the measure $\PP^\xi_G$ of a face domain $G$. Let the vertices of $G$ lie in an ambient finite graph $\mathcal A$, which is either a finite set of vertices of $\Z^2$ with all its nn-edges, or a cylinder $O_{N,M}$ in
which $\operatorname{Fill}(\omega)$ embeds, with its balanced measure and the additive constant fixed as in Proposition~\ref{prop:markov}. Write $V(G)$ for the vertex set of $G$ and $V(\omega_{\mathrm{out}})$ for the set of vertices of $\omega_{\mathrm{out}}$. Then every edge of $G$ is an edge of $\mathcal A$, and:
\begin{enumerate}
\item[(a)] every edge of $\mathcal A$ with an end in $V(G)\setminus V(\omega_{\mathrm{out}})$ lies in $E_F$;
\item[(b)] an edge of $\mathcal A$ between two vertices of $G$ that is not in $E_F$ (a \emph{chord}) joins two vertices of $\omega_{\mathrm{out}}$;
\item[(c)] let $V(\omega_{\mathrm{out}})\subset\Delta\subset V(G)$, and let the data of $\mathcal A$ avoid $V(G)\setminus\Delta$. Given $h=g$ on $(\mathcal A\setminus V(G))\cup\Delta$, the law of $h|_{V(G)}$ is $\PP^{g|_\Delta}_G$. This holds more generally for every non-empty $\Delta\subset V(G)$ such that every edge of $\mathcal A$ with an end in
$V(G)\setminus\Delta$ is in $E_F$, in words: no free vertex of $G$ is an end of a chord or has an ambient neighbour outside $G$;
\item[(d)] if $\operatorname{Fill}(\omega)\subset\operatorname{Fill}(\omega')$, then $G=G(\omega)$ is a subgraph of $G'=G(\omega')$, and Corollary~\ref{cor:push} applies to $G$ in $G'$ with $\partial D$ replaced by any set $\Delta$ with $V(\omega_{\mathrm{out}})\subset\Delta\subset V(G)$ and $B'\cap V(G)\subset\Delta$.
\end{enumerate}
\steps{GB.S123.33}
\end{lemma}
\begin{proof}
The listed statements were proved for an arbitrary finite graph with data on a set that meets every component, and $G$ is connected. (a) A vertex of $G$ that is not on $\omega_{\mathrm{out}}$ has four face plaquettes around it (Lemma~\ref{tl:lem:outer}(b)), so its four edges are sides of face plaquettes, hence in $E_F$. (b) follows from (a). (c) is
Proposition~\ref{prop:markov} with $U:=V(G)\setminus\Delta$ and $H:=G$; its hypothesis on the edges is (a), or the more general condition itself. Chords between vertices of $\Delta$ have constant factors, positive on the conditioning event. (d) The inclusions are clear from the definitions. By (a), applied to $G$ in a finite box of $\Z^2$ that contains the vertices of $G'$ and all their neighbours, every edge of $G'$ with an end in $V(G)\setminus V(\omega_{\mathrm{out}})$ is in $E_F$ of $G$, so
the hypotheses of Corollary~\ref{cor:push} hold.
\steps{GB.S123.33}
\end{proof}

\subsection{Duality and separation}\label{tl:app:dual}

We prove Lemma~\ref{lem:duality} in two halves. The first is a parity count, the second uses the tracks of Lemma~\ref{tl:lem:outer} and the Jordan curve theorem. The corresponding statement for six-vertex heights is \cite[Remark 3.2]{DKMO}, and for site percolation on matching pairs of graphs, in a region bounded by a Jordan curve, \cite[Proposition~2.2]{Kes82}.

\begin{lemma}[At least one crossing]\label{tl:lem:atleast}
Let $(G;A_1,A_2,A_3,A_4)$ be a quad, $k$ an integer and $h$ any integer function on the vertices of $G$. If there is no crossing of $\{h\ge k\}$ from $A_1$ to $A_3$ in $G$, there is a $*$-crossing of $\{h<k\}$ from $A_2$ to $A_4$ in $G$.
\steps{GB.S123.39}
\end{lemma}
The proof follows the interface around the set reached from $A_1$. The interface may run along $A_1$, where it leaves $G$; auxiliary nodes $\tau_j$, one for each step of the arc $A_1$, keep track of it there (Figure~\ref{fig:tl-parity}).

\begin{figure}[ht]\centering
\includegraphics{fig_tl_parity.pdf}
\caption{The parity count behind duality: full dots are the set $A$, open dots the labels of the links, and $\tau_2,\tau_3$ auxiliary nodes along $A_1$. The trail of links (thick) starts below the arc $A_2$ and ends above the arc $A_4$, and its labels form a $*$-path of $\{h<k\}$ (dotted).}\label{fig:tl-parity}
\end{figure}

\begin{proof}
If $G$ is one vertex $v$, all arcs are $\{v\}$, $h(v)<k$ by hypothesis, and $v$ is the $*$-crossing. Let $L\ge1$, and let $A$ be the set of vertices of $G$ that are joined to a vertex of $A_1$ by an nn-path in $G$ on which $h\ge k$. Then $h\ge k$ on $A$; a vertex that is adjacent in $G$ to $A$ but not in $A$ has $h<k$; a vertex of $A_1$ that is not in $A$ has $h<k$; and by hypothesis $A$ contains no vertex of $A_3$.

\emph{The multigraph.} Its nodes are the face plaquettes of $G$, nodes $\tau_j$ for $i_0\le j<i_1$, and two nodes $F_2,F_4$. Each edge of $G$ has two sides, and each side is a face plaquette or an outer side $(w_j,w_{j+1})$ of $\omega_{\mathrm{out}}$, which occurs there exactly once. The node of a side is the face plaquette, or $\tau_j$ if $i_0\le j<i_1$, or $F_2$ if $i_1\le j<i_2$, or $F_4$ if $i_3\le j<i_4$. There are two
kinds of links, each with a label:
\begin{enumerate}
\item[(I)] every edge of $G$ with exactly one end in $A$ links the nodes of its two sides (possibly a loop); its label is its end that is not in $A$. Such an edge has no outer side with $i_2\le j<i_3$, because there both ends are in $A_3$, hence not in $A$;
\item[(II)] for $i_0\le j\le i_1$ with $w_j\notin A$ there is a link between $\tau_{j-1}$ and $\tau_j$, where $\tau_{i_0-1}:=F_4$ and $\tau_{i_1}:=F_2$; its label is $w_j$.
\end{enumerate}
All labels have $h<k$.

\emph{Degrees.} The degree of a face plaquette is the number of its sides with exactly one end in $A$, which is even. The degree of $\tau_j$ is $\mathbf 1[\text{exactly one of }w_j,w_{j+1}\text{ is in }A]+\mathbf 1[w_j\notin A]+\mathbf 1[w_{j+1}\notin A]$, also even. The degree of $F_2$ is the number of changes of membership in $A$ along $w_{i_1},\dots,w_{i_2}$ plus $\mathbf 1[w_{i_1}\notin A]$. The
number of changes has the parity of $\mathbf 1[w_{i_1}\in A]+\mathbf 1[w_{i_2}\in A]$, and $w_{i_2}\in A_3$ is not in $A$; so the degree is congruent to $\mathbf 1[w_{i_1}\in A]+\mathbf 1[w_{i_1}\notin A]=1$. In the same way the degree of $F_4$ is odd: the changes along $w_{i_3},\dots,w_{i_4}=w_{i_0}$, with $w_{i_3}\in A_3$, plus $\mathbf 1[w_{i_0}\notin A]$.

\emph{The path.} So $F_2$ and $F_4$ are the only nodes of odd degree, hence they lie in one component, and there is a simple path from $F_2$ to $F_4$ whose intermediate nodes are face plaquettes and nodes $\tau_j$. Consecutive links at a face plaquette have labels that are corners of it, hence equal or joined by a $*$-step in $G$. Consecutive links at $\tau_j$ have labels in $\{w_j,w_{j+1}\}$, hence equal or
joined by an edge of $G$. So the labels, after deletion of consecutive repetitions, form a $*$-path in $G$ on which $h<k$. The first link is at $F_2$: either it is of kind (I) with an outer side of $A_2$, and its label is in $A_2$, or it is of kind (II) with $j=i_1$ and label $w_{i_1}\in A_2$. In the same way the label of the last link is in $A_4$.
\steps{GB.S123.39}
\end{proof}

\begin{lemma}[At most one crossing]\label{tl:lem:atmost}
Let $(G;A_1,A_2,A_3,A_4)$ be a quad. An nn-path in $G$ from $A_1$ to $A_3$ and a $*$-path in $G$ from $A_2$ to $A_4$ have a common vertex.
\steps{GB.S123.40}
\end{lemma}
We close the first path outside $\operatorname{Fill}(\omega)$, along a track, to a polygon $C$, and show that a second track, closer to $\operatorname{Fill}(\omega)$, joins the two ends of the second path while crossing $C$ exactly once.
\begin{proof}
Suppose the nn-path $P$ and the $*$-path $Q$ have no common vertex. We may take $P$ simple. Let $P$ go from $w_a$ to $w_b$ with $i_0\le a\le i_1$, $i_2\le b\le i_3$, and $Q$ from $w_c$ to $w_d$ with $i_1\le c\le i_2$, $i_3\le d\le i_4=i_0+L$. As $w_c$ and $w_d$ are not on $P$, $a<c<b<d<a+L$. In particular $L\ge1$, and $a$ and $b$ are different corners.

Let $C$ be the closed curve that consists of $P$ from $w_a$ to $w_b$, the spoke from $w_b$ to a point $x_b$ of $T_{1/4}$, the part of $T_{1/4}$ from $x_b$ back to $x_a$ through the corners $b-1,\dots,a+1$, which include $c$, and the spoke from $x_a$ to $w_a$. By Lemma~\ref{tl:lem:outer} the spokes and the track lie outside $\operatorname{Fill}(\omega)$ except for $w_a,w_b$, and they meet each other only at $x_a,x_b$, except that the two spokes have the common end $w_a=w_b$ if these are the same vertex (then the simple path $P$ is this one vertex). In both cases $C$ is a
simple closed polygon.

$Q$ does not meet $C$: an edge of $Q$ in $E_F$ could meet $P$ only in common vertices, and there are none; a diagonal of a face plaquette has its open segment in the open plaquette, which contains no point of $G$; and $Q$ lies in $\operatorname{Fill}(\omega)$. So $w_c$ and $w_d$ are on the same side of $C$, that is, in the same component of $\R^2\setminus C$.

Let $y_c,y_d$ be the points of $T_{1/8}$ on spokes at the corners $c$ and $d$. The segment from $w_c$ to $y_c$ does not meet $C$, since in the corner $c$ the polygon $C$ is the arc of $T_{1/4}$, and $w_c$ is not on $P$. The segment from $w_d$ to $y_d$ does not meet $C$, since $C$ does not enter the corner $d$. So $y_c$ and $y_d$ are on the same side of $C$. Now follow $T_{1/8}$ from $y_c$ in the direction of increasing index to
$y_d$. It passes the corners $c+1,\dots,d$, among them $b$ and not $a$. It is disjoint from $P$, being outside $\operatorname{Fill}(\omega)$, and from $T_{1/4}$. So it meets $C$ exactly once, on the spoke at the corner $b$, and passes there from one side to the other. By Theorem~\ref{thm:jordan}(c), $y_c$ and $y_d$ are on different sides of $C$, a contradiction.
\steps{GB.S123.40, GB.S123.29}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:duality}]
At least one of (H), (L) occurs by Lemma~\ref{tl:lem:atleast}. If both did, the two paths would have a common vertex by Lemma~\ref{tl:lem:atmost}, and there $h\ge k$ and $h<k$.
\steps{GB.S123.41}
\end{proof}

We end with three separation statements; later sections use them without quoting the lemma by its number. They allow us to pass from curves that meet in the plane to paths that share a vertex.

\begin{lemma}[Separation]\label{tl:lem:separation}
\begin{enumerate}
\item[(a)] If two lattice nn-paths, as curves in the plane, have a common point, they have a common vertex.
\item[(b)] In a quad $(G;A_1,\dots,A_4)$ an nn-path in $G$ from $A_1$ to $A_3$ and an nn-path in $G$ from $A_2$ to $A_4$ have a common vertex.
\item[(c)] Let $C$ be an nn-circuit around a vertex set $S$. Every nn-path of $\Z^2$ from a vertex of $S$ to a vertex that is on $C$ or in the unbounded component of $\R^2\setminus C$ contains a vertex of $C$. In particular a circuit in $\Lambda_N\setminus\Lambda_n$ around $\Lambda_n$, $n\ge1$, meets every nn-path from $\Lambda_n$ to the complement of $\Lambda_N$.
\end{enumerate}
\steps{GB.S123.44}
\end{lemma}
\begin{proof}
(a) Two distinct unit edges meet at most in a common end; if the paths share an edge they share its ends. (b) is a case of Lemma~\ref{tl:lem:atmost}, since an nn-path in $G$ is a $*$-path in $G$. (c) If the path had no vertex on $C$, by (a) it would not meet the polygon $C$, so it would stay in the component that contains $S$, the bounded one. For the last claim, the points outside
the smallest box that contains $C$ are in the unbounded component.
\steps{GB.S123.44, GB.S123.29}
\end{proof}
For paths that are not inside a common quad, (a) requires an argument why the two curves meet; where this is used later, it is given.
\space%
\section{The Jordan curve theorem for the curves of this paper}\label{tl:app:jordan}

The planar arguments of this paper use two kinds of curves: closed polygons, for instance lattice circuits, and simple lattice crossings of a strip, extended to infinity by a vertical ray at each end. For both we need that the complement has exactly two components, a rule that says when a path changes
from one to the other, and names for the two sides. For closed polygons the first statement is the Jordan curve theorem for polygons \cite[Theorem 4.1.1]{Die}, and it is a special case of the theorem for general closed curves, for which Maehara~\cite{Mae84} gives a short proof. The bi-infinite curves and the local crossing rule are not covered by these
statements as they stand. We therefore give one elementary proof for both kinds. It has two halves: locally a curve has two sides, so the complement has at most two components
(Lemma~\ref{tl:lem:atmosttwo}); and the parity of the number of crossings of a ray distinguishes two components (Lemma~\ref{tl:lem:ray}). Three supplements follow: how plaquettes lie along a lattice curve, what a chord outside a polygon does, and why a closed walk that winds around a point contains a circuit around it.

In this appendix a \emph{component} is a connected component of an open subset of $\R^2$; it is open and path-connected. $\mathbb D(z,r)$ is the open disc, and $\alpha^\circ$ is an arc $\alpha$ without its two ends.

\subsection{Curves}

\begin{definition}[Curves]\label{tl:def:curve}
A \emph{piece} is a closed segment of positive length, or a vertical ray $\{x\}\times(-\infty,y]$ (a \emph{down} ray) or $\{x\}\times[y,\infty)$ (an \emph{up} ray). A \emph{curve} $\mathcal K$ is a union of finitely many pieces of one of two kinds:
\begin{enumerate}
\item[(P)] a \emph{closed polygon}: segments $[v_0,v_1],\dots,[v_{m-1},v_0]$, $m\ge3$;
\item[(B)] a \emph{bi-infinite curve}: the down ray from $v_0$, segments $[v_0,v_1],\dots,[v_{m-1},v_m]$, the up ray from $v_m$, $m\ge1$.
\end{enumerate}
Here the \emph{vertices} $v_0,v_1,\dots$ are distinct, two pieces that follow each other in the list (cyclically in (P)) meet only in their common vertex, and any other two pieces are disjoint.
\steps{GJ.1}
\end{definition}
So a point of $\mathcal K$ is interior to exactly one piece, or it is a vertex, which is an end of exactly two pieces and lies on no other piece. $\mathcal K$ is closed and connected. Two pieces at a vertex may be collinear; we then call the vertex straight.
\steps{GJ.1}

\begin{lemma}[Lattice paths give curves]\label{tl:lem:latticecurves}
\begin{enumerate}
\item[(a)] Two different unit lattice edges meet at most in a common end; a lattice edge and a diagonal of a plaquette meet at most in a common end; two different diagonals meet at most in a common end, or they are the two diagonals of one plaquette. A lattice point lies on an edge or a diagonal only as an end.
\item[(b)] Let $y_0<y_1$ be integers and $g$ a simple polygonal arc in the strip $y_0\le y\le y_1$ of $\R^2$ with first point $f$ on $y=y_0$ and last point $f'$ on $y=y_1$. Then
\[
\hat g:=g\ \cup\ (\text{down ray from }f)\ \cup\ (\text{up ray from }f')
\]
is a curve of kind (B). This applies to every lattice path with distinct vertices, with nn-steps and possibly diagonal steps, that does not use both diagonals of one plaquette.
\item[(c)] An nn-circuit is a curve of kind (P).
\end{enumerate}
\steps{GJ.2}
\end{lemma}
\begin{proof}
(a) A point of an open unit edge has exactly one non-integer coordinate, and the integer coordinate together with the integer part of the other determines the edge; so different open edges are disjoint and contain no lattice point. An open diagonal lies in one open plaquette, where both coordinates are non-integer; so it meets no edge and no lattice point, and diagonals of different plaquettes meet
at most in ends.

(b) The down ray meets the strip only in $f$ and the up ray only in $f'$, and $f\ne f'$ since $y_0<y_1$. So the rays are disjoint from each other and meet $g$ only in $f$ and $f'$. As $f$ is an end of the simple arc $g$, it lies on the first segment only; the same holds for $f'$ and the last segment. A lattice path as described is a simple polygonal arc by (a): its steps meet only in common ends, and as the
vertices are distinct, only consecutive steps have one.

(c) The sides are different edges, because $L\ge4$ and the vertices are distinct. By (a) they meet only in common ends, and only cyclically consecutive sides have one.
\steps{GJ.2}
\end{proof}

\subsection{Two sides, and no more than two components}

\begin{lemma}[Local form]\label{tl:lem:localform}
Let $\mathcal K$ be a curve and $z\in\mathcal K$. There is $r(z)>0$ such that for $0<r\le r(z)$ the set $\mathcal K\cap\mathbb D(z,r)$ is the union of two different radii, and $\mathbb D(z,r)\setminus\mathcal K$ is the disjoint union of two non-empty connected open sets, the \emph{sectors} at $z$. Every point of $\mathcal K\cap\mathbb D(z,r)$ is in the closure of both sectors.
\steps{GJ.3}
\end{lemma}
\begin{proof}
Take $r(z)$ smaller than the distance from $z$ to every piece that does not contain $z$ and to every end, other than $z$, of a piece that contains $z$; there are finitely many pieces and each is closed. If $z$ is interior to a piece, only this piece meets the disc, in two opposite radii. If $z$ is a vertex, only the two pieces at $z$ meet the disc, each in one radius, and the radii are different because the
two pieces meet only in $z$. Two different radii cut the disc into two open sectors, and each radius borders both.
\steps{GJ.3}
\end{proof}

\begin{lemma}[At most two components]\label{tl:lem:atmosttwo}
Let $\mathcal K$ be a curve. The boundary of every component $\mathcal W$ of $\R^2\setminus\mathcal K$ is $\mathcal K$, and for every $z\in\mathcal K$ the component $\mathcal W$ contains at least one sector at $z$. $\R^2\setminus\mathcal K$ has at most two components.
\steps{GJ.4}
\end{lemma}
\begin{proof}
Let $\mathcal E:=\mathcal K\cap\overline{\mathcal W}$, a closed set. It is not empty: join a point $p\in\mathcal W$ by a segment to a point of $\mathcal K$, and let $z$ be the first point of $\mathcal K$ on it; the part before $z$ is connected, misses $\mathcal K$ and contains $p$, so it is in $\mathcal W$, and $z\in\overline{\mathcal W}$. If $z\in\mathcal E$, the disc $\mathbb D(z,r(z))$ meets $\mathcal W$, in a point off $\mathcal K$, so
$\mathcal W$ meets a sector at $z$ and, the sector being connected and off $\mathcal K$, contains it. By Lemma~\ref{tl:lem:localform} every point of $\mathcal K$ in this disc is in the closure of that sector, hence in $\mathcal E$. So $\mathcal E$ is open in $\mathcal K$, and since $\mathcal K$ is connected, $\mathcal E=\mathcal K$. The boundary of a component of the open set $\R^2\setminus\mathcal K$ contains no point of
$\R^2\setminus\mathcal K$, so it is contained in $\mathcal K$, and it is therefore $\mathcal E=\mathcal K$. Finally fix one $z\in\mathcal K$. Different components are disjoint, so they contain different sectors at $z$, and there are only two.
\steps{GJ.4}
\end{proof}

\begin{lemma}[Ray parity]\label{tl:lem:ray}
Let $\mathcal K$ be a curve and $u=(u_1,u_2)$ a vector with $u_1>0$ that is not parallel to any piece of $\mathcal K$. There is a locally constant function $\chi_{\mathcal K}:\R^2\setminus\mathcal K\to\{0,1\}$, the parity of the number $n(p)$ of pieces that the ray from $p$ in direction $u$ hits, with a half-open rule at vertices given in the proof. There are a point $z$ interior to a
piece and an $\varepsilon_0>0$ such that for $0<\varepsilon<\varepsilon_0$ the points $z-\varepsilon u$ and $z+\varepsilon u$ lie in different sectors at $z$ and have different values of $\chi_{\mathcal K}$.
\steps{GJ.5}
\end{lemma}
\begin{proof}
Put $\lambda(q):=u_1q_y-u_2q_x$, the \emph{level} of $q$; it is constant exactly along the lines of direction $u$, and it is injective on each piece. On a down ray from $v$ it takes the values $(-\infty,\lambda(v)]$, on an up ray $[\lambda(v),\infty)$, since $u_1>0$. For a piece $s$ let $J(s)$ be $\lambda(s)$ without its maximum, if it has one. For $p\notin\mathcal K$ the piece $s$ is \emph{counted} for $p$ if
$\lambda(p)\in J(s)$ and the unique point $q=p+\tau u$ of $s$ at the level of $p$ has $\tau>0$; $\tau\ne0$, as $p\notin\mathcal K$. Let $n(p)$ be the number of counted pieces and $\chi_{\mathcal K}:=n\bmod2$.

\emph{Locally constant.} Fix $p_0\notin\mathcal K$ and let $p$ be close to $p_0$. Let first $s$ be a piece with no end at the level $\lambda(p_0)$. Either $\lambda(p_0)$ is not in the closed set $\lambda(s)$, and $s$ is not counted for $p$ near $p_0$; or $\lambda(p_0)$ is interior to $\lambda(s)$, $\tau$ is a continuous function of $p$ near $p_0$ and not $0$, and the contribution of $s$ is constant. Let now $s$ have an end $v$
with $\lambda(v)=\lambda(p_0)$; this end is unique, and $v=p_0+\tau_vu$ with $\tau_v\ne0$. For $p$ near $p_0$ the point of $s$ at the level of $p$, if there is one, is near $v$, so its $\tau$ has the sign of $\tau_v$. If $\tau_v<0$, $s$ is not counted. If $\tau_v>0$ and $\lambda\ge\lambda(v)$ on $s$ (``$s$ goes up''), $s$ is counted iff $\lambda(p)\ge\lambda(v)$; if $s$ goes down, it is counted iff $\lambda(p)<\lambda(v)$. Exactly
two pieces end at $v$. For $\tau_v>0$ they contribute together $2$ or $0$ if both go up or both go down, and $1$ on either side of the level if one goes up and one down. So the parity of their contribution is constant near $p_0$. Sum over the finitely many such $v$.

\emph{Jump.} Choose a piece $s$ and a point $z$ interior to $s$ whose level is different from the levels of all vertices. For small $\varepsilon$ the segment from $z-\varepsilon u$ to $z+\varepsilon u$ meets $\mathcal K$ only in $z$, and its two ends have the same level. A piece other than $s$ is counted for both or for neither, since its point at this level, if any, is not on the short segment. $s$ is counted for $z-\varepsilon u$ and not for
$z+\varepsilon u$. So $n$ differs by $1$. The sectors at $z$ are two half-discs separated by the line of $s$, and $u$ is not parallel to $s$, so the two points are in different sectors.
\steps{GJ.5}
\end{proof}

\subsection{The theorem}

A path that meets $\mathcal K$ at $z$ \emph{passes} at $z$ if just before and just after $z$ it runs in different sectors at $z$. A straight line through a point $z$ at which $\mathcal K$ is straight, not parallel to $\mathcal K$ there, passes at $z$.

\begin{theorem}[Jordan curve theorem for polygons and bi-infinite curves]\label{thm:jordan}
Let $\mathcal K$ be a curve of kind (P) or (B).
\begin{enumerate}
\item[(a)] $\R^2\setminus\mathcal K$ has exactly two components, and $\mathcal K$ is the boundary of each. So the closure of a component $\mathcal W$ is $\mathcal W\cup\mathcal K$.
\item[(b)] For every $z\in\mathcal K$ the two sectors at $z$ lie in different components. The function $\chi_{\mathcal K}$ is constant on each component, with different values. If $f:\R^2\setminus\mathcal K\to\{0,1\}$ is locally constant and has different values on the two sectors at one point of $\mathcal K$, then $f=\chi_{\mathcal K}$ or $f=1-\chi_{\mathcal K}$.
\item[(c)] (Crossing rule.) If a path with ends off $\mathcal K$ meets $\mathcal K$ at finitely many parameter values, passes at $\ell$ of these and stays in one sector at the others, then its ends are in the same component iff $\ell$ is even.
\item[(d)] (Closed polygons.) Let $\mathcal K=C$ be a closed polygon and $Q$ the smallest closed axis-parallel rectangle that contains it. One component $I(C)$ of $\R^2\setminus C$ is bounded (the \emph{inside}), the other, $X(C)$, is unbounded (the \emph{outside}); $\R^2\setminus Q\subset X(C)$, $I(C)\subset Q$, and $\operatorname{Fill}(C)=I(C)\cup C$, where, as for closed walks in Definition~\ref{def:facedomain}, $\operatorname{Fill}(C)$ is the complement of the unbounded component of $\R^2\setminus C$.
Let $p\notin C$. If some ray from $p$ misses $C$, $p$ is outside. If some ray from $p$ meets $C$ in finitely many points and passes at each of them, $p$ is inside iff their number is odd. A connected set disjoint from $C$ lies in $I(C)$ or in $X(C)$.
\item[(e)] (Crossings of a strip.) Let $\mathcal K=\hat g$ be as in Lemma~\ref{tl:lem:latticecurves}(b), $a$ and $a'$ the abscissae of $f$ and $f'$, and $x_-,x_+$ the minimum and the maximum of $x$ on $g$. One component, $\mathrm{Left}(g)$, contains
\[
\{y<y_0,\ x<a\}\ \cup\ \{y>y_1,\ x<a'\}\ \cup\ \{x<x_-\},
\]
and the other, $\mathrm{Right}(g)$, contains
\[
\{y<y_0,\ x>a\}\ \cup\ \{y>y_1,\ x>a'\}\ \cup\ \{x>x_+\}.
\]
A point $(x,y_0)$ off $g$ is in $\mathrm{Left}(g)$ if $x<a$ and in $\mathrm{Right}(g)$ if $x>a$; a point $(x,y_1)$ off $g$ is in $\mathrm{Left}(g)$ if $x<a'$ and in $\mathrm{Right}(g)$ if $x>a'$.
\end{enumerate}
\steps{GJ.6, GJ.7, GJ.8}
\end{theorem}
\begin{proof}
(a) A locally constant function is constant on components. $\chi_{\mathcal K}$ takes both values, so there are at least two components; by Lemma~\ref{tl:lem:atmosttwo} there are at most two, and $\mathcal K$ is the boundary of each.

(b) By Lemma~\ref{tl:lem:atmosttwo} each of the two components contains a sector at $z$, and there are two sectors. $\chi_{\mathcal K}$ is constant on each component and takes both values. $f$ is constant on each component, and its two values belong to different components by the first claim.

(c) Between consecutive parameter values on $\mathcal K$ the path stays in one component, and by (b) the component changes at $z$ iff the path passes at $z$. (If $\mathcal K$ is straight at $z$, the sectors are the two half-discs of its line; this is the remark before the theorem.)

(d) $\R^2\setminus Q$ is connected, unbounded and disjoint from $C$, so it lies in one component $X(C)$. The other component is disjoint from it, so it is in $Q$. $\operatorname{Fill}(C)$ is by definition the complement of the unbounded component. A ray from $p$ leaves $Q$, so its far part is in $X(C)$, and the two criteria follow from (c). A connected set disjoint from $C$ lies in one component.

(e) We have $x_-\le a,a'\le x_+$. $\hat g$ meets $y<y_0$ only in the ray at $x=a$, $y>y_1$ only in the ray at $x=a'$, and the strip in $g$, where $x_-\le x\le x_+$. So the two displayed sets miss $\hat g$. The first is connected, because the half-plane and each of the two quadrants are, and each quadrant meets the half-plane; the same holds for the second. The horizontal line $y=y_0-\frac12$ meets $\hat g$ in one point
only, interior to the down ray, and passes there; its left part is in the first set and its right part in the second. By (c) the two sets lie in different components. A point $(x,y_0)$ off $g$ has $x\ne a$; the open vertical half-line below it misses $\hat g$ and lies in one of the two sets, and the point itself is off $\hat g$, so it is in the same component. For the row $y_1$ go upwards.
\steps{GJ.6, GJ.7, GJ.8}
\end{proof}

Parity functions other than $\chi_{\mathcal K}$ occur in the text, for instance the function of Lemma~\ref{geo:lem:parity}. By (b), every function that is locally constant off $\mathcal K$ and changes across $\mathcal K$ at one point describes the same two sides. The number of points in which a single vertical ray meets $\mathcal K$ is not such a function, since the ray may touch $\mathcal K$ at a vertex or run along a piece; for a ray that meets $\mathcal K$ in finitely many points, (c) says that the points at which it passes are to be counted.

\begin{corollary}[Parity functions]\label{tl:cor:parityfn}
Let $C$ be a closed polygon. There is exactly one locally constant function $\pi_C:\R^2\setminus C\to\{0,1\}$ that is $0$ far away and takes different values on the two sectors at some point of $C$, namely the indicator function of $I(C)$; it takes different values on the two sectors at \emph{every} point of $C$. In particular $\chi_C$ is this function, and a vertex set $S$ disjoint from $C$ lies in $I(C)$ iff
$\pi_C=1$ on $S$; for an nn-circuit $C$ this says that $C$ is around $S$. For $\hat g$ as in part (e) of the theorem, the two classes of any locally constant $\{0,1\}$-valued function that changes across one of the two rays are $\mathrm{Left}(g)$ and $\mathrm{Right}(g)$.
\steps{GB.S123.29, GJ.7, GJ.8}
\end{corollary}
\begin{proof}
The indicator function of $I(C)$ has the stated properties, by parts (a), (b) and (d) of the theorem. A function with these properties is constant on components and takes different values on them, by (b), and it is $0$ on $X(C)$. For $\chi_C$: a point far away from $Q$ in the direction $u$ has $n(p)=0$. The last claim is (b).
\steps{GB.S123.29, GJ.7, GJ.8}
\end{proof}

\subsection{Three supplements}

The first supplement is used when a lattice curve is explored plaquette by plaquette.

\begin{lemma}[Plaquettes and edges at a lattice curve]\label{tl:lem:plaquettes}
Let $\mathcal K$ be a curve that is a union of lattice edges (and rays): an nn-circuit, or $\hat g$ for a simple nn-path $g$ from row $y_0$ to row $y_1$ of a strip. Every open plaquette lies in one component of $\R^2\setminus\mathcal K$. An open lattice edge not contained in $\mathcal K$ lies in one component, and the two plaquettes at it lie in that component. The two plaquettes at a lattice edge contained in $\mathcal K$ lie in
different components. If $\mathcal K=C$ is an nn-circuit, every edge of $C$ borders exactly one plaquette contained in $\operatorname{Fill}(C)$ and one plaquette whose interior is outside.
\steps{GJ.9}
\end{lemma}
\begin{proof}
An open plaquette is connected and contains no point of a lattice edge. An open lattice edge not in $\mathcal K$ misses $\mathcal K$ by Lemma~\ref{tl:lem:latticecurves}(a), and a small disc at its midpoint misses $\mathcal K$ and meets both plaquettes at the edge. If the edge is in $\mathcal K$, the sectors at its midpoint are the two half-discs of its line; they lie in the two plaquettes, and
Theorem~\ref{thm:jordan}(b) applies. For $C$: the closure of an open plaquette in $I(C)$ is in $I(C)\cup C=\operatorname{Fill}(C)$, and an open plaquette in $X(C)$ is disjoint from $\operatorname{Fill}(C)$.
\steps{GJ.9}
\end{proof}

The second supplement describes what happens when a segment outside a polygon joins two of its points: together with one of the two arcs it encloses the new bounded region. For three arcs between two points the corresponding statement is \cite[Lemma 4.1.2]{Die}.

\begin{lemma}[A chord outside a polygon]\label{tl:lem:theta}
Let $\omega$ be a closed polygon with inside $I$ and outside $X$, and let $e$ be a segment with ends $u\ne v$ on $\omega$ and $e^\circ\subset X$. Let $\alpha_1,\alpha_2$ be the two arcs of $\omega$ between $u$ and $v$, and $C_i:=e\cup\alpha_i$. Then $C_1$ and $C_2$ are closed polygons, and $X\setminus e$ has exactly two components, one bounded, $Y$, and one unbounded, $Z$. For one choice of $\{i,j\}=\{1,2\}$,
$Y=I(C_i)$, with boundary $e\cup\alpha_i$, and $Z=X(C_j)$, with boundary $e\cup\alpha_j$.
\steps{GJ.10}
\end{lemma}
The proof compares the three parity functions of $\omega$, $C_1$ and $C_2$; the work is in showing that one of the two polygons $C_1,C_2$ encloses the other arc and not vice versa.
\begin{proof}
Subdivide sides so that $u$ and $v$ are vertices of $\omega$. The segment $e$ meets $\omega$ only in $u$ and $v$. The arc $\alpha_i$ is simple and meets $e$ only in its ends, so it is not a single segment, and $C_i$ is a closed polygon. Let $\chi_\omega,\chi_1,\chi_2$ be the functions of Lemma~\ref{tl:lem:ray} for $\omega,C_1,C_2$, with one common direction that is not parallel to $e$ or to a side of $\omega$. They are the
indicator functions of the insides. Off $\omega\cup e$ the counts satisfy $n_{C_1}+n_{C_2}=n_\omega+2\cdot(\text{contribution of }e)$. So
\begin{equation}\label{tl:eq:theta}
\chi_1=\chi_2\ \text{ on }X\setminus e,\qquad\chi_1\ne\chi_2\ \text{ on }I .
\end{equation}

The arc $\alpha_1^\circ$ is connected and disjoint from $C_2$, so it lies in $I(C_2)$ or in $X(C_2)$; in the same way $\alpha_2^\circ$ lies in $I(C_1)$ or in $X(C_1)$. We use the following fact: if $\alpha_2^\circ\subset I(C_1)$, then $X(C_1)$ misses $C_2=e\cup\alpha_2$, is connected and contains all far points, so $X(C_1)\subset X(C_2)$.

\emph{Not both $\alpha_2^\circ\subset I(C_1)$ and $\alpha_1^\circ\subset I(C_2)$.} Let $z\in\alpha_1^\circ$. There are points of $X(C_1)$ arbitrarily close to $z$, and by the fact they are in $X(C_2)$; but $z$ is in the open set $I(C_2)$.

\emph{Not both $\alpha_2^\circ\subset X(C_1)$ and $\alpha_1^\circ\subset X(C_2)$.} Then $I(C_1)$ misses $C_2$, so it lies in one component of $\R^2\setminus C_2$. Near a point of $e^\circ$, which is in the open set $X$, there are points of $I(C_1)$ off $e$, and there $\chi_2=\chi_1=1$ by \eqref{tl:eq:theta}; so $I(C_1)\subset I(C_2)$. Near a point $z$ of $\alpha_1^\circ$ there are points of $I(C_1)$, and $z$ is in the open set
$X(C_2)$, a contradiction.

So exactly one of the two inclusions into an inside holds; by symmetry let $\alpha_2^\circ\subset I(C_1)$ and $\alpha_1^\circ\subset X(C_2)$. Put $Y:=I(C_2)$ and $Z:=X(C_1)$; both are connected and open. $Y$ misses $C_2$ and $\alpha_1^\circ$, so it misses $\omega\cup e$. Near a point of $e^\circ$ there are points of $Y$ in $X\setminus e$, where $\chi_1=\chi_2=1$; as $Y$ misses $C_1$, $Y\subset I(C_1)$. So $\chi_1=\chi_2$ on $Y$, and
$Y\subset X\setminus e$ by \eqref{tl:eq:theta}. $Z$ misses $C_1$ and $\alpha_2^\circ$, so it misses $\omega\cup e$; $Z\subset X(C_2)$ by the fact, so $\chi_1=\chi_2=0$ on $Z$ and $Z\subset X\setminus e$. Conversely let $p\in X\setminus e$. Then $\chi_1(p)=\chi_2(p)$; if both are $1$, $p\in Y$, and if both are $0$, $p\in Z$. So $X\setminus e$ is the disjoint union of the non-empty connected open sets $Y$ and $Z$, which
are its components. $Y$ is bounded with boundary $C_2$, and $Z$ is unbounded with boundary $C_1$. So $i=2$ and $j=1$.
\steps{GJ.10}
\end{proof}

The last supplement produces circuits. When crossings of four rectangles are joined into a closed walk around an annulus, the walk may intersect itself, and one wants a circuit inside it. For a closed walk $W=(w_0,\dots,w_L=w_0)$ and a point $p$ not on its trace let $\operatorname{wind}(W,p)\in\Z$ be the total change of the angle of $w-p$ along $W$, divided by $2\pi$.

\begin{lemma}[A closed walk that winds contains a circuit]\label{lem:winding}
\begin{enumerate}
\item[(a)] If $C$ is an nn-circuit and $p$ is a point off $C$ with $\operatorname{wind}(C,p)\ne0$, then $p$ lies inside $C$, that is, $p\in I(C)$.
\item[(b)] If $W$ is a closed nn-walk and $\operatorname{wind}(W,p)\ne0$, there is an nn-circuit $C$ with all its vertices and edges among those of $W$ and $\operatorname{wind}(C,p)\ne0$; so $p\in I(C)$.
\item[(c)] If moreover $S$ is a connected set that contains $p$ and is disjoint from $C$, then $S\subset I(C)$.
\end{enumerate}
\steps{GJ.11}
\end{lemma}
\begin{proof}
(a) The function $p\mapsto\operatorname{wind}(C,p)$ is continuous and integer-valued off $C$, so it is constant on $X(C)$. For $p$ outside the rectangle $Q$ of Theorem~\ref{thm:jordan}(d), $C$ lies in an open half-plane whose boundary contains $p$; the angle has a single-valued branch there, so the winding number is $0$. Hence it is $0$ on $X(C)$.

(b) Induct on $L$. If $w_i=w_j$ for some $0\le i<j\le L$ with $(i,j)\ne(0,L)$, then $W$ splits into the closed walks $(w_i,\dots,w_j)$ and $(w_0,\dots,w_i,w_{j+1},\dots,w_L)$, both shorter than $W$, whose winding numbers about $p$ add up to that of $W$. One of them is not $0$, and the induction hypothesis applies to it. Otherwise $w_0,\dots,w_{L-1}$ are distinct. $L$ is even, because each step changes the parity of the sum of the
coordinates; $L=0$ is a constant walk and $L=2$ an edge traversed forth and back, both with winding number $0$. So $L\ge4$ and $W$ is an nn-circuit. Now use (a).

(c) A connected set disjoint from $C$ lies on one side of $C$ (Theorem~\ref{thm:jordan}(d)).
\steps{GJ.11}
\end{proof}
\space%
\section{Proofs for Section~\ref{sec:rsw}}\label{app:rsw}

This appendix contains the parts of Section~\ref{sec:rsw} that were deferred: three planar facts about paths in a slab (\ref{rsw:app:planar}), the pushing lemma in the form we use
(\ref{rsw:app:push}), the reduction and the asymmetric case of the slit inequality (\ref{rsw:app:reduction}--\ref{rsw:app:plus}), the facts on simple polygons which that case uses (\ref{rsw:app:polygons}), the bridging argument in a finite
box (\ref{rsw:app:bridge}), the passage to the annulus (\ref{rsw:app:annulus}) and the constants (\ref{rsw:app:const}). Notation is that of Section~\ref{sec:rsw}. ``Data'' are always admissible, and $t\in(0,2^{-1/2}]$.

\subsection{Paths in a slab}\label{rsw:app:planar}

The first two facts are used again and again: two crossings of a slab whose feet and tops are in opposite order meet, and a path that starts under an arch and leaves it meets the arch. Both follow from the Jordan curve
theorem once one knows that a nearest-neighbour path and a $*$-path that meet as curves have a common vertex. Indeed two different lattice edges meet at most in a common end, and the open diagonal of a plaquette meets no lattice edge and contains no vertex; so a nearest-neighbour path and a $*$-path that have no
common vertex are disjoint as curves.

\begin{lemma}[Two crossings of a slab]\label{rsw:lem:twocross}
Let $\gamma,\rho$ be simple paths in $S(a,b)$ from row $a$ to row $b$, with feet $f_\gamma,f_\rho$ and tops $f'_\gamma,f'_\rho$ (identified with their abscissae). One of them may also have diagonal steps, if it is a simple arc in the plane.
\begin{enumerate}
\item[(a)] A vertex $p$ of row $a$ off $\gamma$ is in $\mathrm{Left}(\gamma)$ if $p<f_\gamma$ and in $\mathrm{Right}(\gamma)$ if $p>f_\gamma$; likewise on row $b$ with $f'_\gamma$.
\item[(b)] If $\gamma$ and $\rho$ have no common vertex and $f_\gamma<f_\rho$, then $f'_\gamma<f'_\rho$, $\widehat\rho\subset\mathrm{Right}(\gamma)$, $\widehat\gamma\subset\mathrm{Left}(\rho)$, $\mathrm{Left}(\gamma)\subset\mathrm{Left}(\rho)$ and $\mathrm{Right}(\rho)\subset\mathrm{Right}(\gamma)$.
\item[(c)] If $f_\gamma\le f_\rho$ and $f'_\gamma\ge f'_\rho$, then $\gamma$ and $\rho$ have a common vertex.
\end{enumerate}
\steps{GB.S4.2}
\end{lemma}
\begin{proof}
(a) The vertical ray going down from $p$ misses $\widehat\gamma$ and ends in the open quadrant to the left, respectively right, of the lower ray of $\widehat\gamma$, which lies in $\mathrm{Left}(\gamma)$, respectively $\mathrm{Right}(\gamma)$, by Theorem~\ref{thm:jordan}. On row $b$ use upward rays.

(b) The curves $\widehat\gamma$, $\widehat\rho$ are disjoint, since the paths are, and the feet and the tops differ. The connected set $\widehat\rho$ contains the ray below $f_\rho$, which is in $\mathrm{Right}(\gamma)$ by (a); so $\widehat\rho\subset\mathrm{Right}(\gamma)$, and (a) on row $b$ gives $f'_\gamma<f'_\rho$. In the same way
$\widehat\gamma\subset\mathrm{Left}(\rho)$. The set $\mathrm{Left}(\gamma)$ is connected, misses $\widehat\rho$ and contains the points far to the left, so it is contained in $\mathrm{Left}(\rho)$; the last inclusion is symmetric.

(c) Without a common vertex, $f_\gamma<f_\rho$, and (b) gives $f'_\gamma<f'_\rho$, a contradiction.
\steps{GB.S4.2}
\end{proof}

\begin{lemma}[Arches]\label{rsw:lem:arch}
Let $\gamma$ be a path in $S(a,b)$ whose first and last vertices $f<f'$ are on row $a$. Let $p$ be a vertex of row $a$ with $f<p<f'$, and $q$ a vertex of row $b$, or a vertex of row $a$ with $q<f$ or $q>f'$. Then every path or $*$-path in the slab from $p$ to $q$ has a common vertex with $\gamma$.
\steps{GB.S4.3}
\end{lemma}
\begin{proof}
We may take $\gamma$ simple and $p,q$ off $\gamma$. Close $\gamma$ by vertical segments from $f$ and $f'$ down to height $a-1$ and the horizontal segment between them at that height. This is a simple closed polygon $\mathcal P$ that meets the slab only in $\gamma$. The ray going down from $p$ crosses $\mathcal P$ exactly once, so $p$ is inside; a vertical ray from $q$, going down if $q$ is on row $a$ and up
if it is on row $b$, misses $\mathcal P$, so $q$ is outside (Theorem~\ref{thm:jordan}). A path or $*$-path from $p$ to $q$ in the slab therefore meets $\mathcal P$, hence $\gamma$. A nearest-neighbour or diagonal step that meets $\gamma$ has an end on $\gamma$: if the step is an edge of $\gamma$, both its ends are, and otherwise it meets $\gamma$ only at a common vertex, since different lattice edges meet only at common ends and open diagonals meet no lattice edge.
\steps{GB.S4.3}
\end{proof}

The third fact is about explorations. In a finite set of vertices the leftmost crossing exists, and one can recognise it by looking only at the crossing and to its left. We need this also in an infinite slab, where a barrier on the left takes the place of finiteness.

Let $J_0,J_1$ be finite intervals of rows $a$ and $b$, $W$ a vertex set of $S(a,b)$, and for $A\subset W$ let $\mathcal F(A)$ be the set of simple paths from $J_0$ to $J_1$ with all vertices in $A$. An element $\gamma$ of $\mathcal F(A)$ is \emph{leftmost} if $\mathrm{Left}(\gamma)\subset\mathrm{Left}(\rho)$ for every $\rho\in\mathcal F(A)$.

\begin{lemma}[The leftmost crossing and what it reveals]\label{rsw:lem:leftmost}
\begin{enumerate}
\item[(a)] There is at most one leftmost element. One exists if $\mathcal F(A)\ne\emptyset$ and either $W$ is finite, or there is a simple path $\beta$ from row $a$ to row $b$ with $\widehat\rho\subset\mathrm{Right}(\beta)$ for every $\rho\in\mathcal F(A)$.
\item[(b)] For a fixed path $\gamma$, whether $\gamma$ is the leftmost element of $\mathcal F(A)$ depends on $A$ only through $A\cap(\gamma\cup\mathrm{Left}(\gamma))$.
\end{enumerate}
The mirror statements hold for rightmost elements and $\mathrm{Right}(\gamma)$.
\steps{GB.S4.4}
\end{lemma}
\begin{proof}
The proof rests on a claim: if a crossing $\rho$ enters the left side of a crossing $\gamma$, then $\gamma$ can be improved, using only vertices on $\gamma$ or to its left.

\emph{Claim.} Let $\gamma,\rho\in\mathcal F(A)$ and suppose $\widehat\rho$ meets $\mathrm{Left}(\gamma)$. Then there is $\gamma^\ast\in\mathcal F(A)$ with vertices in $\gamma\cup\mathrm{Left}(\gamma)$ and $\mathrm{Left}(\gamma^\ast)\subset\mathrm{Left}(\gamma)$, such that at least one open unit plaquette of $\Z\times[a-1,b+1]$ lies in
$\mathrm{Left}(\gamma)\setminus\mathrm{Left}(\gamma^\ast)$.

Let $J$ be a connected component of $\widehat\rho\cap\mathrm{Left}(\gamma)$. Its finite ends are vertices of $\gamma$. If $J$ is bounded with ends $v,w$, replace the part of $\gamma$ between $v$ and $w$ by $J$. If $J$ is unbounded below but not above, it ends at a vertex $v$ of $\gamma$, possibly the foot of $\rho$; follow $\rho$ from its foot to $v$ and then
$\gamma$ from $v$ to its top. The case in which $J$ is unbounded above but not below is symmetric. If $J$ is unbounded in both directions, take $\gamma^\ast:=\rho$. In each case $\gamma^\ast\in\mathcal F(A)$ and $\widehat{\gamma^\ast}\subset\mathrm{Left}(\gamma)\cup\widehat\gamma$. So the connected set $\mathrm{Right}(\gamma)$ misses $\widehat{\gamma^\ast}$ and is contained in
$\mathrm{Right}(\gamma^\ast)$; since $\widehat\gamma$ is the boundary of $\mathrm{Right}(\gamma)$ and $\mathrm{Left}(\gamma^\ast)$ is open, $\mathrm{Left}(\gamma^\ast)\subset\mathrm{Left}(\gamma)$. Finally $J$ contains an open unit edge (perhaps without its ends), or an open unit piece of a ray, lying in $\mathrm{Left}(\gamma)$ between heights $a-1$ and $b+1$. The two open plaquettes at it are in $\mathrm{Left}(\gamma)$, and as it is part of $\widehat{\gamma^\ast}$ one of them is in
$\mathrm{Right}(\gamma^\ast)$. This proves the claim.

(a) For $\rho\in\mathcal F(A)$ let $N(\rho)$ be the number of open plaquettes of $\Z\times[a-1,b+1]$ that lie in $\mathrm{Left}(\rho)$ and to the right of a fixed vertical line to the left of $W$, respectively in $\mathrm{Right}(\beta)$. It is finite. Let $\gamma$ minimise $N$. If some $\widehat\rho$ met $\mathrm{Left}(\gamma)$, the claim would give an element with
smaller $N$; in the case of $\beta$ note that the plaquette found lies at a piece of $\widehat\rho\subset\mathrm{Right}(\beta)$, so it is counted. Hence no $\widehat\rho$ meets $\mathrm{Left}(\gamma)$, and this connected set is contained in $\mathrm{Left}(\rho)$ for every $\rho$. Two leftmost elements have the same left side, hence the same boundary $\widehat\gamma$.

(b) By the claim, $\gamma$ is leftmost if and only if $\gamma\in\mathcal F(A)$ and there is no $\gamma^\ast\in\mathcal F(A)$ with vertices in $\gamma\cup\mathrm{Left}(\gamma)$ whose left side is strictly contained in $\mathrm{Left}(\gamma)$. This condition involves only $A\cap(\gamma\cup\mathrm{Left}(\gamma))$.
\steps{GB.S4.4}
\end{proof}

\subsection{Pushing}\label{rsw:app:push}

Corollary~\ref{cor:push} compares the measure on $D'$ with that on $D$ for the \emph{least} data on $E$ that are at least $m$ and agree with $\xi'$ on $E\cap B'$. Lemma~\ref{lem:pushforms} follows because the data $\chi$ we meet are below these.

\begin{proof}[Proof of Lemma~\ref{lem:pushforms}]
(up) Let $\xi_{\min}$ be the least data on $E$ with $\xi_{\min}=\xi'$ on $E\cap B'$ and $\xi_{\min}\ge m$. The hypotheses give $\chi\le\xi_{\min}$. So the probability under $\PP^\chi_D$ is at most the one under $\PP^{\xi_{\min}}_D$ by comparison (Propositions~\ref{prop:fkg} and~\ref{prop:striptools}), and Corollary~\ref{cor:push}, applied with $D'$ as the large graph, $D$ as the small one and $E$ as its data set, bounds the latter. On a slab
use Proposition~\ref{prop:striptools}.

(down) We repeat the argument for $-h$. The data $\xi_{\max}$ are the largest admissible data on $E$ that are at most $M$ and agree with $\xi'$ on $E\cap B'$ (Lemma~\ref{tl:lem:minext} for $-h$). The event in question is decreasing and $\chi\ge\xi_{\max}$, so by comparison its probability under $\PP^\chi_D$ is at most the one under $\PP^{\xi_{\max}}_D$. Lemma~\ref{tl:lem:pushvariant}(a), which is Corollary~\ref{cor:push} for $-h$, with $m'=M$ and with $E$ as data set, bounds the latter. On a slab use Proposition~\ref{prop:striptools}(e).

\emph{Slab with additional data on a finite set $f$.} Work first in a box $[-L,L]\times\{\text{rows}\}$ that contains $D$ and $f$. On its two side columns put the data $\max(m,\max_y(\xi'(y)-d(\cdot,y)))$ for (up) and $\min(M,\min_y(\xi'(y)+d(\cdot,y)))$ for (down), with $y$ ranging over the rows and $f$ and $d$ the distance in the slab. These are restrictions of height
functions that extend the given data, and they are $\ge m$, respectively $\le M$, as Corollary~\ref{cor:push} requires. Apply (up) and (down) in the box, with the rows, $f$ and the side columns as data set. As $L\to\infty$ the measures of the boxes with the data $\xi'$ on $f$ converge on local events to the slab measure conditioned on $h=\xi'$ on $f$, for every choice of side data (Proposition~\ref{prop:striptools}(f)). The events involve only the finite graph $D$.
\steps{GB.S4.5}
\end{proof}

\subsection{The slit inequality: data, reduction and exploration}\label{rsw:app:reduction}

\begin{lemma}[Slit data and thresholds]\label{rsw:lem:adm}
Let $n\ge2$ and $17s\le n$.
\begin{enumerate}
\item[(a)] The data $\xi$ of \eqref{rsw:eq:slitdata}, for every offset $i$, are admissible, and so are, for $s\ge2$, the data $\zeta$.
\item[(b)] If $k\ge9$ and $\max\xi\ge u$, then $s\ge10$ and $n\ge k$. If $k\ge9$ and $\max\xi<u$, then $\PP^\xi[I_0\overset{h\ge u}{\longleftrightarrow}\tilde I_0]=0$.
\item[(c)] \eqref{rsw:eq:thr} holds. More precisely $u>\ell$ for all $k\ge2$, and $2u\ge k+\ell+2$ holds for $k=3,6,7$ and all $k\ge9$ and fails for $k=1,2,4,5,8$. For $k\ge9$, $\ell\ge3$.
\end{enumerate}
\steps{GB.S4.10, GB.S4.11}
\end{lemma}
\begin{proof}
(a) On each row the data are $1$-Lipschitz. Such data extend to the slab as soon as the values at any two vertices on different rows differ by at most their distance. All values lie in $[1,2+s/2]$, and $1+s/2\le1+n/34\le n$.

(b) From $u\le\max\xi\le2+s/2$ we get $s\ge2u-4\ge3k/2-4$. For $k=9$ this reads $s\ge10$, and $u$ is larger for larger $k$. Then $n\ge17s\ge25k-68\ge k$. The second statement is clear, since vertices of $I_0$ have heights $<u$.

(c) Write $k=4m+r$ with $0\le r\le3$. Then $u=3m+r$ and $\ell=m+1$, so $u+\ell=k+1$, $u-\ell=2m+r-1$ and $2u-(k+\ell+2)=m+r-3$. The first difference is positive unless $m=0$ and $r\le1$; the second is negative exactly for $(m,r)=(0,1),(0,2),(1,0),(1,1),(2,0)$.
\steps{GB.S4.11}
\end{proof}

The rest of this subsection proves Lemma~\ref{rsw:lem:reduction}. The order is: compare $\xi$ with $\zeta$ (first step), explore (Lemma~\ref{rsw:lem:explore}), and condition (last step). The high paths from $I_{\pm2}$ serve as barriers: they force the outer low paths, from $I_{\pm3}$, to stay outside the explored domain.

\begin{lemma}[Exploration of the low crossings]\label{rsw:lem:explore}
Let $k\ge9$, $17s\le n$, $\max\xi\ge u$ and $\alpha\in\{0,+,-\}$. Let $\gamma_L$ be the leftmost path of $\{h\le\ell\}$ from $I_{-1}$ to $\tilde I_{-1}$ and $\gamma_R$ the rightmost one from $I_1$ to $\tilde I_1$, when they exist. The following holds under $\PP^\zeta$, for disjoint simple paths $\gamma$ from $I_{-1}$ to $\tilde I_{-1}$ and $\gamma'$ from $I_1$ to $\tilde I_1$ and the sets $D,E,D^\circ$ defined
from them. Let $\mathcal S_{\rm out}:=\mathcal E_{\le\ell}(-3,\alpha)\cap\mathcal H_{-2}\cap\mathcal H_2\cap\mathcal E_{\le\ell}(3,\alpha)$.
\begin{enumerate}
\item[(a)] On $\mathcal S$ both $\gamma_L$ and $\gamma_R$ exist; if $\mathcal H_0$ occurs as well, they have no common vertex.
\item[(b)] $D$ is finite, every edge of the slab with an end in $D^\circ$ has both ends in $D$, and $\{\gamma_L=\gamma,\gamma_R=\gamma'\}$ is determined by $h$ off $D^\circ$.
\item[(c)] On $\{\gamma_L=\gamma,\gamma_R=\gamma'\}$ the event $\mathcal S_{\rm out}$ is determined by $h$ off $D^\circ$. If it occurs, let $\beta$ be a simple path realising $\mathcal H_{-2}$ and $\rho$ a path realising $\mathcal E_{\le\ell}(-3,\alpha)$. Then $\rho\subset\mathrm{Left}(\beta)\subset\mathrm{Left}(\gamma)$, and $\mathrm{Left}(\rho)\subset\mathrm{Left}(\beta)$ if $\rho$ is simple. The mirror statement holds on the right.
\item[(d)] On $\{\gamma_L=\gamma,\gamma_R=\gamma'\}$, $\mathcal H_0$ is the event $\{I_0\overset{h\ge u}{\longleftrightarrow}\tilde I_0\text{ in }D\}$. For fixed $h$ off $D^\circ$ it is increasing in $h$ on $D^\circ$, while $\mathcal E_{\le\ell}(-1,\alpha)\cap\mathcal E_{\le\ell}(1,\alpha)$ is decreasing.
\end{enumerate}
\steps{GB.S4.13}
\end{lemma}
\begin{proof}
A path realising $\mathcal H_j$, $j\in\{0,\pm2\}$, has heights $\ge u>\ell$, so it has no vertex in common with a path of $\{h\le\ell\}$. At the end points of the slits $\zeta=2<u$, so its foot and top lie strictly inside $I_j$ and $\tilde I_j$.

(c) The foot of $\beta$ is strictly to the right of every foot in $I_{-3}$ and strictly to the left of every foot in $I_{-1}$. By Lemma~\ref{rsw:lem:twocross}~(b), $\widehat\beta\subset\mathrm{Left}(\gamma)$ and $\mathrm{Left}(\beta)\subset\mathrm{Left}(\gamma)$. The path $\rho$ is connected, misses $\widehat\beta$ and has its foot in $\mathrm{Left}(\beta)$, so all of it is in $\mathrm{Left}(\beta)$. (We do not make
$\rho$ simple here, because erasing loops could remove its visits to the lines $L_{-8}$ and $L_3$.) If $\rho$ is simple, Lemma~\ref{rsw:lem:twocross}~(b) also gives $\mathrm{Left}(\rho)\subset\mathrm{Left}(\beta)$. Hence $\mathcal S_{\rm out}$ occurs if and only if paths $\beta,\rho$ with the required heights and intersections exist in $\mathrm{Left}(\gamma)$, and their mirror
images in $\mathrm{Right}(\gamma')$. These sets are disjoint from $D^\circ$.

(a) On $\mathcal S$ there are low paths from $I_{-1}$ to $\tilde I_{-1}$, and by the argument just given a path $\beta$ realising $\mathcal H_{-2}$ has all of them to its right. So Lemma~\ref{rsw:lem:leftmost}~(a) applies. If $\beta_0$ is a simple path realising $\mathcal H_0$, then $\widehat{\gamma_L}\subset\mathrm{Left}(\beta_0)$ and $\widehat{\gamma_R}\subset\mathrm{Right}(\beta_0)$.

(b) Vertices far to the left are in $\mathrm{Left}(\gamma)$ and vertices far to the right in $\mathrm{Right}(\gamma')$, so $D$ is finite. An edge at a vertex $v\in D^\circ$ crosses neither $\widehat\gamma$ nor $\widehat{\gamma'}$, so its other end is on $\gamma\cup\gamma'$ or on the same sides as $v$. The last claim is Lemma~\ref{rsw:lem:leftmost}~(b).

(d) A path realising $\mathcal H_0$ may be taken simple, since erasing loops changes neither its ends nor the bound on the heights. It is disjoint from $\gamma\cup\gamma'$ and starts between their feet, so it runs in $D$ by Lemma~\ref{rsw:lem:twocross}~(b). Monotonicity is clear: raising $h$ keeps a high path, lowering $h$ keeps a low path, and the condition on the lines $L_j$ concerns the trace of the path only.
\steps{GB.S4.13}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{rsw:lem:reduction}]
\emph{From $\xi$ to $\zeta$.} Suppose we know that
\begin{equation}\label{rsw:eq:condhalf}
\PP^\zeta[\mathcal H_0\cap\mathcal S]\le\tfrac12\PP^\zeta[\mathcal S].
\end{equation}
Let $\mathcal L:=\bigcap_{j\in\{\pm1,\pm3\}}\mathcal E_{\le\ell}(j,\alpha)$, so that $\mathcal S=\mathcal L\cap\mathcal H_{-2}\cap\mathcal H_2$. Then
\[
\PP^\zeta[(\mathcal H_{-2}\cap\mathcal H_0\cap\mathcal H_2)^c]\ge\PP^\zeta[\mathcal L]-\PP^\zeta[\mathcal H_0\cap\mathcal S]\ge\tfrac12\PP^\zeta[\mathcal L],
\]
so $\PP^\zeta[\mathcal H_{j}^c]\ge\frac16\PP^\zeta[\mathcal L]$ for some $j\in\{0,\pm2\}$. Since $\tau_j\xi\le\zeta$ (with $\tau_j\xi$ as in the proof of Proposition~\ref{prop:slits}), translation and comparison give $\PP^\xi[\mathcal H_0]=\PP^{\tau_j\xi}[\mathcal H_j]\le\PP^\zeta[\mathcal H_j]\le1-\frac16\PP^\zeta[\mathcal L]$, which is \eqref{rsw:eq:slitineq}.

\emph{Proof of \eqref{rsw:eq:condhalf}.} By Lemma~\ref{rsw:lem:explore}~(a), $\mathcal H_0\cap\mathcal S$ is the disjoint union, over the countably many disjoint pairs $(\gamma,\gamma')$, of its intersections with $\{\gamma_L=\gamma,\gamma_R=\gamma'\}$. Fix a pair and let $\mathcal A:=\mathcal S_{\rm out}\cap\{\gamma_L=\gamma,\gamma_R=\gamma'\}$. This event is determined by $h$ off $D^\circ$, and given
$h$ off $D^\circ$ the law of $h$ in $D$ is $\PP^\chi_D$ with $\chi=h|_E$ (Propositions~\ref{prop:markov} and~\ref{prop:striptools}). Let $F$ be the indicator of $\mathcal E_{\le\ell}(-1,\alpha)\cap\mathcal E_{\le\ell}(1,\alpha)$ and $H$ that of $\{I_0\overset{h\ge u}{\longleftrightarrow}\tilde I_0\text{ in }D\}$, as functions of $h$ on $D^\circ$. By part (d), positive association on
the finite graph $D$, and the assumption \eqref{rsw:eq:half},
\[
\PP^\chi_D[HF]\le\PP^\chi_D[H]\,\PP^\chi_D[F]\le\tfrac12\PP^\chi_D[F]\qquad\text{on }\mathcal A .
\]
Taking the expectation over $\mathcal A$ and summing over $(\gamma,\gamma')$ gives \eqref{rsw:eq:condhalf}.
\steps{GB.S4.12, GB.S4.14}
\end{proof}

\subsection{The slit inequality: the asymmetric cases}\label{rsw:app:plus}

\begin{lemma}[The estimate in $D$ for $\alpha=\pm$]\label{rsw:lem:plus}
Let $k\ge9$, $17s\le n$ and $\max\xi\ge u$. Then \eqref{rsw:eq:half} holds for $\alpha=+$ and for $\alpha=-$, for all $\gamma$, $\gamma'$, $\chi$ described in Lemma~\ref{rsw:lem:reduction}.
\steps{GB.S4.16, GB.S4.17}
\end{lemma}
\begin{proof}
The reflection $x\mapsto s-x$ maps $I_j$ to $I_{-j}$ and $L_j$ to $L_{1-j}$, preserves $\zeta$ and exchanges $\mathcal E_{\le\ell}(j,-)$ with $\mathcal E_{\le\ell}(-j,+)$ and leftmost with rightmost paths (it exchanges $\mathrm{Left}$ and $\mathrm{Right}$ in the definition of a leftmost path). So the case $\alpha=-$ is the mirror image of $\alpha=+$, which we now treat.

The plan is as in the overview after the proof for $\alpha=0$: find the arch piece $\gamma_1$ and the symmetric domain $G_1$; show that a high crossing in $D$ excludes a low path in $G_1$; and estimate the low path by symmetry. Two pushes connect the three domains involved, $D$, a large rectangle $Q$, and $G_1$. Neither costs a factor or a unit of height.

Let $h$ be the configuration that defines $\chi$, let $M_0$ be the set of $x\in I_0$ with $\zeta(x)\ge u$, an interval strictly inside $I_0$, and let $c:=3s$, so $L_3=\{x=c\}$. Let $\mathcal H_D:=\{I_0\overset{h\ge u}{\longleftrightarrow}\tilde I_0\text{ in }D\}$. We may assume $\PP^\chi_D[\mathcal H_D]>0$. Every path realising $\mathcal H_D$ starts in $M_0$ and avoids $\gamma\cup\gamma'$, where $\chi\le\ell<u$.

\emph{The path $\gamma$ reaches $L_3$.} Let $\rho$ realise $\mathcal E_{\le\ell}(-3,+)$. By Lemma~\ref{rsw:lem:explore}~(c), $\rho\subset\mathrm{Left}(\gamma)$, and $\rho$ has a vertex $q$ on $L_3$. If $\gamma$ did not meet $L_3$, it would stay in $\{x<c\}$, because its foot does; the horizontal ray from $q$ to the right would miss $\widehat\gamma$, and $q$ would be in $\mathrm{Right}(\gamma)$.

\emph{The arch piece.} A vertex of $\gamma$ on row $0$ has height at most $\ell<u$, so it is not in $M_0$. If one of them were to the right of $M_0$, the part of $\gamma$ from its foot, which is to the left of $M_0$, to this vertex would be an arch over $M_0$, and $\mathcal H_D$ would be impossible by Lemma~\ref{rsw:lem:arch}. So all row-$0$ vertices of $\gamma$ are to the left of $M_0$. Let $w$ be the first
vertex of $\gamma$ on $L_3$, let $(a,0)$ be the last vertex of $\gamma$ on row $0$ before $w$, and $\gamma_1$ the part of $\gamma$ from $(a,0)$ to $w$. Then $a<\min M_0$; $w$ is not on row $0$, since $c>s$; and all vertices of $\gamma_1$ other than its two ends lie in $\{x<c,\ y>0\}$.

\emph{The symmetric domain.} Let $\sigma$ be the reflection $x\mapsto2c-x$, $B:=[a,c]\times\{0\}$ and $B':=[c,2c-a]\times\{0\}$. The closed walk that follows $B$, $B'$, $\sigma(\gamma_1)$ and then $\gamma_1$ backwards is a simple polygon $\omega_1$. Let $G_1$ be its face domain. By Lemma~\ref{rsw:lem:reflpoly}, $(G_1;B',\sigma(\gamma_1),\gamma_1,B)$ is a quad with $\sigma(G_1)=G_1$; $\sigma$ exchanges $B$ with $B'$ and $\gamma_1$ with
$\sigma(\gamma_1)$. On $B'$ we have $\zeta\le2\le\ell$, because $B'$ starts at the right end of $I_2$.

\emph{The rectangle.} Let $Q:=[-X,X]\times[0,n]$ be so large that it contains $D$ and $G_1$. Prescribe data only on $B'':=(\text{rows }0\text{ and }n\text{ of }Q)\cup\gamma_1$, namely $\chi'':=(h\vee\ell)|_{B''}$. These data are admissible, being the restriction of $h\vee\ell$. They satisfy $\ell\le\chi''\le k$, and $\chi''=\ell$ on $\gamma_1\cup B'$.

\emph{First push.} Raise $\chi$ to $\chi\vee\ell$ and apply Lemma~\ref{lem:pushforms} (up) to $D\subset Q$ with data set $E$, $m=\ell$ and $j=u$. The hypotheses hold: $D^\circ$ avoids the rows and $\gamma$; on $E\cap B''$ the data agree; on the rest of $E$, which is part of $\gamma\cup\gamma'$, $\chi\vee\ell=\ell$. Every path considered starts on row $0$, so
\[
\PP^\chi_D[\mathcal H_D]\le\PP^{\chi''}_Q[\mathcal H_D].
\]

\emph{High and low exclude each other.} Let $\mathcal K:=\{\gamma_1\overset{h\le u-1}{\longleftrightarrow}B'\text{ in }G_1\}$. Suppose $\mathcal H_D$ and $\mathcal K$ both occur in $Q$, with a high path $r$ from $x_0\in M_0$ to row $n$ and a low path $q$ from $z\in\gamma_1$ to $z'\in B'$. The part of $\gamma_1$ from $(a,0)$ to $z$ followed by $q$ has heights $\le u-1$ and is an arch from $a$ to $z'$ with $a<x_0<z'$. By Lemma~\ref{rsw:lem:arch}
it meets $r$, a contradiction. Hence $\PP^{\chi''}_Q[\mathcal H_D]\le1-\PP^{\chi''}_Q[\mathcal K]$.

\emph{Second push.} Let $\chi_1$ be the largest data on $\omega_1$ that are at most $k$ and agree with $\chi''$ on $\omega_1\cap B''$, that is, the data $\xi_{\max}$ of Lemma~\ref{lem:pushforms} (down) for $G_1\subset Q$ with $M=k$. The vertices of $G_1$ off $\omega_1$ lie strictly inside the polygon, hence in $0<y<n$ and off $\gamma_1$, so they avoid $B''$; and all four edges at such a vertex belong to $G_1$ (Lemma~\ref{rsw:lem:polygon}). As
$u-1<k$ and every path in $\mathcal K$ meets $\gamma_1\subset B''$, the lemma gives $\PP^{\chi''}_Q[\mathcal K]\ge\PP^{\chi_1}_{G_1}[\mathcal K]$. Moreover $\chi_1=\ell$ on $\gamma_1\cup B'$ and $\ell\le\chi_1\le k$ on all of $\omega_1$.

\emph{Symmetry.} Let $\psi:=u-1-\chi_1$. Every vertex $x$ of $\omega_1$ is in $\gamma_1\cup B'$ or is the mirror image of such a vertex, so one of $\psi(x),\psi(\sigma x)$ equals $u-1-\ell$ and the other is at least $u-1-k$; their sum is non-negative by \eqref{rsw:eq:thr}. Lemma~\ref{lem:symquad}, for the function $u-1-h$ and the opposite arcs $B'$ and $\gamma_1$, gives $\PP^{\chi_1}_{G_1}[\mathcal K]\ge\frac12$. Altogether
$\PP^\chi_D[\mathcal H_D]\le\frac12$.

The path $\gamma$ may touch row $n$ before its top, so that $\gamma_1$ and $\sigma(\gamma_1)$ may have vertices on row $n$. This does no harm: the row belongs to $B''$, the data there are between $\ell$ and $k$, and they equal $\ell$ on $\gamma_1$.
\steps{GB.S4.4, GB.S4.16, GB.S4.17}
\end{proof}

\subsection{Simple polygons}\label{rsw:app:polygons}

The face domain of a closed walk (Definition~\ref{def:facedomain}) can be degenerate: its boundary walk may repeat vertices, and the ambient lattice may contain edges between its vertices that are not edges of the domain, which we call \emph{chords}. For simple polygons the first does not happen, and chords can occur only between boundary vertices. The previous subsection uses the first lemma and the first two statements of the second; the statements
on chords complete the picture.

\begin{lemma}[Face domain of a simple lattice polygon]\label{rsw:lem:polygon}
Let $\omega$ be a simple lattice polygon and $G$ its face domain. Every edge of $\omega$ borders exactly one plaquette inside $\omega$ and one outside. An edge of $G$ borders an outside plaquette if and only if it is an edge of $\omega$, and the outer boundary walk of $G$ is $\omega$, traversed once. A vertex of $G$ off $\omega$ has its four neighbours, its four edges and its four plaquettes in $G$.
\steps{GB.S4.24}
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:jordan} the complement of $\omega$ has a bounded and an unbounded component, and near an edge of $\omega$ they lie on its two sides; each open plaquette is in one of them. This is the first claim. An edge of $G$ not on $\omega$ has its open segment in the bounded component, so both its plaquettes are inside; with the first claim, the edges at the unbounded face of $G$ are exactly those of $\omega$, and at each
vertex of $\omega$ exactly two of them meet. A vertex of $G$ off $\omega$ is in the bounded component together with a neighbourhood, which gives the last claim.
\steps{GB.S4.24}
\end{proof}

\begin{lemma}[The reflected arch]\label{rsw:lem:reflpoly}
Let $a<c$ and $y_w>0$ be integers and $\gamma_1$ a simple path from $(a,0)$ to $w=(c,y_w)$ whose other vertices all lie in $\{x<c,\ y>0\}$. Let $\sigma$ be the reflection $x\mapsto2c-x$, $B=[a,c]\times\{0\}$, $B'=[c,2c-a]\times\{0\}$. The closed walk $\omega_1$ formed by $B$, $B'$, $\sigma(\gamma_1)$ and $\gamma_1$ reversed is a simple polygon; so Lemma~\ref{rsw:lem:polygon} applies, and the four pieces are four consecutive arcs of the
outer boundary walk of its face domain. A chord of the face domain has an end on $\gamma_1\cup\sigma(\gamma_1)$, and none joins $\gamma_1\setminus\{w\}$ to $\sigma(\gamma_1)\setminus\{w\}$. A plaquette with all four corners in the domain and none on $\gamma_1\cup\sigma(\gamma_1)$ is inside $\omega_1$; and if a $*$-path has all its vertices in the domain and off $\gamma_1\cup\sigma(\gamma_1)$, then its straight steps are edges of the
domain and its diagonal steps cross inside plaquettes.
\steps{GB.S4.26}
\end{lemma}
\begin{proof}
The path $\gamma_1$ lies in $\{x\le c\}$ and meets $x=c$ only at $w$; $\sigma(\gamma_1)$ lies in $\{x\ge c\}$ and meets $x=c$ only at $w$. They meet row $0$ only at $(a,0)$ and $(2c-a,0)$, and $B$, $B'$ share only $(c,0)$. So consecutive pieces share exactly their junction, and no vertex is visited twice.

By Lemma~\ref{rsw:lem:polygon} both ends of a chord are on $\omega_1$. If neither were on $\gamma_1\cup\sigma(\gamma_1)$, both would be on the segment $B\cup B'$ and the chord would be an edge of $\omega_1$. A nearest-neighbour step does not lead from $x<c$ to $x>c$. Next, let an outside plaquette have its four corners in the domain and off $\gamma_1\cup\sigma(\gamma_1)$. Its sides are not chords, so they are edges of the domain that border an outside
plaquette, hence edges of $\omega_1$ on row $0$; but two of them are vertical. Finally, a straight step of the $*$-path is not a chord, and two diagonal neighbours are not both on row $0$, so one of them is off $\omega_1$ and all plaquettes at it are inside.
\steps{GB.S4.26}
\end{proof}

\begin{remark}[Quads between two crossings]\label{rsw:rem:quads}
The same facts hold for the polygon formed by two vertex-disjoint simple crossings $\lambda_1,\lambda_2$ of a slab $S(a,b)$, $b-a\ge2$, that meet the rows only at their ends, and the row segments $\beta$, $\tau$ between their feet and between their tops, where the foot and the top of $\lambda_1$ are to the left of those of $\lambda_2$. It is a simple polygon with four consecutive arcs. A chord has both adjacent plaquettes outside and an end on
$\lambda_1\cup\lambda_2$, and it never joins $\lambda_1$ to $\lambda_2$. The statements on plaquettes and $*$-paths hold with $\lambda_1\cup\lambda_2$ in place of $\gamma_1\cup\sigma(\gamma_1)$. They persist after a rotation by $\pi/2$, and on a cylinder of circumference at least $3$ as long as different vertices of the domain have different images, which are $*$-adjacent only if the vertices are. That a chord cannot join $\lambda_1$ to $\lambda_2$ is
seen as follows. Let $e$ be such a chord. Its open segment is in the outside $X$ of the polygon, so by Lemma~\ref{tl:lem:theta} $X\setminus e$ has a bounded component $Y$, whose boundary is $e$ together with one of the two arcs of the polygon between the ends of $e$. One end is on $\lambda_1$ and the other on $\lambda_2$, so this arc contains all of $\beta$ or all of $\tau$; say $\beta$. Let $z$ be the midpoint of an edge of $\beta$. The open half-plane $\mathcal D$ below the slab is connected and unbounded and misses the polygon, so $\mathcal D\subset X$, and near $z$ the points of $X$ are those of $\mathcal D$ (Theorem~\ref{thm:jordan}(b)). As $z$ is in the boundary of $Y\subset X$, $Y$ meets $\mathcal D$. But $\mathcal D$ is connected and misses $e$, so $\mathcal D\subset Y$, and $Y$ would be unbounded. The remaining details are in the supplement\annot{ (steps \st{GB.S4.24}--\st{GB.S4.26})}. We do not use this remark in the proofs of this section.
\steps{GB.S4.24, GB.S4.25, GB.S4.26}
\end{remark}

\subsection{Bridging}\label{rsw:app:bridge}

We prove \eqref{rsw:eq:cond} for $k\ge9$, $s\ge1$, $51s\le n$ and $n\ge k$. We work in a finite box, so that conditioning on $|h|$ involves finitely many heights only. (In \cite{DKMO} the two paths are explored in the infinite strip.) For integers $w>2s$ and $m\ge w+k$ let $\PP_m$ be the measure on the box $Q_m:=[-m,m]\times[-n,2n]$ with zero data on its outer layer (the vertices on its four sides), and let
$Q:=[-w,w]\times[0,n]$. Let $\mathcal T_w$ be the event that $I_{-1}$ is joined to $\tilde I_{-1}$, and $I_1$ to $\tilde I_1$, by paths in $Q$ with $|h|\ge k$, and $\mathcal B_w$ the event that $I_{-1}$ is joined to $I_1$ in $Q$ with $|h|\ge\kappa$. Fix two disjoint paths $\gamma,\gamma'$ that are possible as the explored paths of Lemma~\ref{rsw:lem:bridgeexpl}, and let $D^\circ$ and $\zeta$ be as defined there. For every value of $|h|$ off $D^\circ$ that is compatible with these explored paths, the chain is
\begin{equation}\label{rsw:eq:chain}
\PP_m[\mathcal B_w\mid|h|\text{ off }D^\circ]\ \ge\ \PP_m[\mathcal B_w\mid|h|=\zeta\text{ off }D^\circ]\ \ge\ \tfrac14\PP^\zeta_D[\mathcal B_D]\ \ge\ \tfrac14c' ,
\end{equation}
with one lemma for each of the first two inequalities and two for the last.

\begin{lemma}[Exploration of the two crossings of $|h|\ge k$]\label{rsw:lem:bridgeexpl}
On $\mathcal T_w$ let $\gamma$ be the leftmost path of $\{|h|\ge k\}$ in $Q$ from $I_{-1}$ to $\tilde I_{-1}$ and $\gamma'$ the rightmost one from $I_1$ to $\tilde I_1$. If they share a vertex, $\mathcal B_w$ occurs. If they are disjoint, let $D$ be the set of vertices of $S(0,n)$ on $\gamma\cup\gamma'$ or in $\mathrm{Right}(\gamma)\cap\mathrm{Left}(\gamma')$, let $E$ consist of $\gamma\cup\gamma'$ and the vertices of $D$ on rows $0$ and $n$, and
$D^\circ:=D\setminus E$. The event that $\gamma$ and $\gamma'$ are these two paths is determined by $|h|$ on $Q_m\setminus D^\circ$. With $\zeta(x):=\max(k-d(x,\gamma\cup\gamma'),0)$, $d$ the distance in $Q_m$, every possible value $f$ of $|h|$ on $Q_m\setminus D^\circ$ compatible with this event satisfies
\[
\PP_m\big[\mathcal B_w\,\big|\,|h|=f\text{ on }Q_m\setminus D^\circ\big]\ge\PP_m\big[\mathcal B_w\,\big|\,|h|=\zeta\text{ on }Q_m\setminus D^\circ\big].
\]
\steps{GB.S4.33}
\end{lemma}
\begin{proof}
If the paths meet, their union joins $I_{-1}$ to $I_1$ with $|h|\ge k\ge\kappa$. Otherwise $D\subset Q$, since vertices of $S(0,n)$ to the left of $Q$ are in $\mathrm{Left}(\gamma)$ and those to the right in $\mathrm{Right}(\gamma')$. As in Lemma~\ref{rsw:lem:explore}~(b), all edges at $D^\circ$ end in $D$, and by Lemma~\ref{rsw:lem:leftmost}~(b), applied to the finite set $Q$, the event is determined by $|h|$ on $\gamma\cup\gamma'$, to the left of
$\gamma$ and to the right of $\gamma'$.

The function $|h|$ is $1$-Lipschitz and at least $k$ on $\gamma\cup\gamma'$, so $f\ge\zeta$. The value $\zeta$ is possible: $\zeta$ is $1$-Lipschitz, and it vanishes on the outer layer of $Q_m$, because the rows $-n$, $2n$ are at distance at least $n\ge k$ from $S(0,n)$ and the columns $\pm m$ at distance at least $m-w\ge k$ from $Q$. As $\mathcal B_w$ is increasing in $|h|$, the comparison for $|h|$ in its conditional form
(Proposition~\ref{prop:absfkg}) gives the claim.
\steps{GB.S4.33}
\end{proof}

\begin{lemma}[Choice of signs]\label{rsw:lem:bridgesign}
In the setting of Lemma~\ref{rsw:lem:bridgeexpl} with $\gamma,\gamma'$ disjoint, let $\PP^\zeta_D$ be the measure on the induced graph $D$ with data $\zeta$ on $E$, and let $\mathcal B_D$ be the event that $Q$ contains a path from $I_{-1}$ to $I_1$ with $h\ge\kappa$, where $h:=\zeta$ on $Q\setminus D$. Then
$\PP_m[\mathcal B_w\mid|h|=\zeta\text{ on }Q_m\setminus D^\circ]\ge\frac14\PP^\zeta_D[\mathcal B_D]$.
\steps{GB.S4.34}
\end{lemma}
\begin{proof}
Condition on $|h|=\zeta$ on $Q_m\setminus D^\circ$. Each of $\gamma$, $\gamma'$ is connected and carries $|h|=k\ge1$, so it lies in one cluster of $\{|h|\ge1\}$, and by Lemma~\ref{lem:signs} both are positive with conditional probability at least $\frac14$. On that event $h=\zeta$ on $Q_m\setminus D^\circ$. Indeed, let $\zeta(x)\ge1$ and follow a shortest path from $x$ to $\gamma\cup\gamma'$. At each of its vertices $y$, inside $D^\circ$ or not, $|h(y)|\ge k-d(y,\gamma\cup\gamma')\ge
k-d(x,\gamma\cup\gamma')\ge1$; so $h$ keeps its sign along the path and is positive at $x$. Given $h=\zeta$ off $D^\circ$, the law of $h$ in $D$ is $\PP^\zeta_D$ by the Markov property (Proposition~\ref{prop:markov}), and $\mathcal B_w$ contains $\mathcal B_D$.
\steps{GB.S4.34}
\end{proof}

\begin{lemma}[If there is no bridge, there is a low path across]\label{rsw:lem:bridgedual}
In the setting of Lemma~\ref{rsw:lem:bridgesign}, with $\kappa<k$, let $D^\ast:=D\setminus(\gamma\cup\gamma')$.
\begin{enumerate}
\item[(a)] Every edge and every diagonal step of $S(0,n)$ with an end in $D^\ast$ has its other end in $D$. A vertex of $D^\ast$ on row $0$ has its abscissa strictly between the feet of $\gamma$ and $\gamma'$, one on row $n$ strictly between their tops; so all of them have abscissa in $[-s+1,2s-1]$.
\item[(b)] If $\mathcal B_D$ does not occur, then $D^\ast$ contains a path from row $0$ to row $n$ on which $h\le\kappa$.
\end{enumerate}
\steps{GB.S4.35}
\end{lemma}
\begin{proof}
The paths $\gamma,\gamma'$ may return to the rows after their feet, and $D$ itself may have row vertices far outside $[-s,2s]$, namely on $\gamma\cup\gamma'$. For instance, if $\gamma$ starts with $(-1,0),(-2,0),(-2,1)$ and $s=1$, then $(-2,0)\in D$. Part (a) says that this does not happen for $D^\ast$, and for this reason we use duality in the full rectangle $Q$ and not in $D$.

(a) A step from a vertex of $D^\ast$ crosses neither $\widehat\gamma$ nor $\widehat{\gamma'}$; so it ends on $\gamma\cup\gamma'$ or on the same sides of both. The statement on the rows is Lemma~\ref{rsw:lem:twocross}~(a), and the feet and tops of $\gamma$ are $\ge-s$, those of $\gamma'$ are $\le2s$.

(b) Extend $h$ from $D$ to $Q$ by $\zeta$; the result is $1$-Lipschitz. The rectangle $Q$ is a quad with arcs $I_{-1}$, $I_0$, $I_1$ and $A_4$, the rest of its boundary from $(2s,0)$ around to $(-s,0)$. If $\mathcal B_D$ fails, \eqref{rsw:eq:dual} gives a $*$-path $r$ in $Q$ from $I_0$ to $A_4$ with $h<\kappa$. It avoids $\gamma\cup\gamma'$, where $h=k$. Its first vertex is in $I_0$, between the feet, so it is in $D^\ast$, and by (a) all of
$r$ is in $D^\ast$. Its last vertex is not on row $0$, since $A_4$ has no vertex of row $0$ with abscissa in $[-s+1,2s-1]$; and not on the columns $x=\pm w$, since vertices there that are off $\gamma\cup\gamma'$ are in $\mathrm{Left}(\gamma)$ or in $\mathrm{Right}(\gamma')$. So it is on row $n$. Finally replace each diagonal step of $r$ by two straight steps through a common neighbour in $Q$. The new vertices have heights at most $(\kappa-1)+1=\kappa<k$, so they are off $\gamma\cup\gamma'$, and by (a)
they are in $D^\ast$.
\steps{GB.S4.35}
\end{proof}

\begin{lemma}[The probability of a bridge in $D$]\label{rsw:lem:bridgepush}
In the setting of Lemma~\ref{rsw:lem:bridgesign}, for $k\ge9$, $51s\le n$ and $c_0\in(0,c']$: $\kappa\le\lfloor k/4\rfloor$ and $\PP^\zeta_D[\mathcal B_D]\ge1-x^*= c'$.
\steps{GB.S4.36}
\end{lemma}
\begin{proof}
If $c_0k\le1$, then $\kappa=1\le\lfloor k/4\rfloor$. Otherwise $k>476$, because $c_0\le c'<0.0021$, and $\kappa<c_0k+1\le k/4-1$. Hence $\kappa<k$ and $j:=k-\kappa\ge k-\lfloor k/4\rfloor=u$.

Let $\mathcal C$ be the family of paths in $D^\ast$ from row $0$ to row $n$. By Lemma~\ref{rsw:lem:bridgedual}, and with $h'=k-h$,
\[
1-\PP^\zeta_D[\mathcal B_D]\le\PP^\zeta_D[\exists C\in\mathcal C:h\le\kappa\text{ on }C]=\PP^{\chi}_D[\exists C\in\mathcal C:h'\ge j\text{ on }C],\qquad\chi:=(k-\zeta)|_E .
\]
We compare $\chi$ with the slit data $\xi_3$ of height $k$ for the slits $[-s,2s]\times\{0\}$ and $[-s,2s]\times\{n\}$, that is, $\xi_3\ge1$ everywhere and $\xi_3(x)=\min(k,2+\min(x+s,2s-x))$ for $x\in[-s,2s]$. On $\gamma\cup\gamma'$, wherever these paths meet the rows, $\chi=0<\xi_3$. A vertex $(x,0)$ of $D^\ast$ lies strictly between the feet $f$ of $\gamma$ and $f'$ of $\gamma'$, so
\[
\chi(x)=\min(k,d(x,\gamma\cup\gamma'))\le\min(k,x-f,f'-x)\le\min(k,x+s,2s-x)\le\xi_3(x),
\]
and the same holds on row $n$ with the tops. So $\chi\le\xi_3$ on the row vertices of $D$, and $\chi=0$ on the rest of $E$. Now push the boundary from $D$ to the slab $S(0,n)$ with data $\xi_3$ (Lemma~\ref{lem:pushforms} (up) with $m=0$; by Lemma~\ref{rsw:lem:bridgedual}~(a) all edges at $D^\circ$ are in $D$, and $D^\circ$ has no vertex on the rows; every component of $D$ meets $E$, as one sees by going up a column). Every path in $\mathcal C$ meets row $0$, so there is no
factor $2$, and it starts and ends in the two slits. Hence
\[
1-\PP^\zeta_D[\mathcal B_D]\le\PP^{\xi_3}_{S(0,n)}\big[[-s,2s]\times\{0\}\overset{h\ge u}{\longleftrightarrow}[-s,2s]\times\{n\}\big]\le x^*
\]
by Proposition~\ref{prop:slits} for aligned slits of width $3s$, since $17\cdot3s\le n$.
\steps{GB.S4.36}
\end{proof}

\begin{proof}[Conclusion of the proof of \eqref{rsw:eq:cond}]
By the four lemmas, \eqref{rsw:eq:chain} holds on $\mathcal T_w$ when $\gamma,\gamma'$ are disjoint, and $\mathcal B_w$ occurs on $\mathcal T_w$ when they are not. So $\PP_m[\mathcal B_w]\ge\frac{c'}4\PP_m[\mathcal T_w]$. Both events are local; let $m\to\infty$ (Proposition~\ref{prop:strip}) and then $w\to\infty$, where both increase to the events in \eqref{rsw:eq:cond}.
\steps{GB.S4.37}
\end{proof}

\subsection{From strip to annulus}\label{rsw:app:annulus}

This subsection supplies Steps 2, 3 and 4 of the proof of Theorem~\ref{thm:rsw}; the notation $R$, $S_L$, $S_R$, $\mathcal H(R)$, $\mathcal V_L$, $\mathcal V_R$, $\lambda=\lceil(\kappa+1)/2\rceil$ is from there.

\begin{lemma}[Low crossings beside a high one]\label{rsw:lem:lowsides}
Let $\kappa\ge1$ and $n\geq 2$. Then $\PP^0[\mathcal H(R)\cap\mathcal V_L\cap\mathcal V_R]\ge\frac14\PP^0[\mathcal H(R)]$.
\steps{GB.S4.39, GB.S4.40}
\end{lemma}
\begin{proof}
\emph{What is revealed.} Let $\mathcal X$ be the set of vertices of $R$ joined to the bottom row of $R$ by a $*$-path in $R$ on which $h\le\kappa-1$, and $\mathcal F$ the union of $\mathcal X$ and the vertices of $R$ that are $*$-adjacent to $\mathcal X$. The bottom row is in $\mathcal X$, since the data there are $0$. One finds $\mathcal X$ and $\mathcal F$ by growing $\mathcal X$ from the bottom row and reading only heights on $\mathcal F$, so an
event $\{\mathcal F=f,h|_f=h_f\}$ is determined by $h$ on $f$. It decides whether $\mathcal H(R)$ occurs: by \eqref{rsw:eq:dual} for the rectangle $R$, $\mathcal H(R)$ fails exactly when $\mathcal X$ reaches the top row. And $h\le\kappa+1$ on $\mathcal F$, since a vertex of $\mathcal F$ is at distance at most $2$ in $R$ from one with $h\le\kappa-1$.

\emph{The side squares.} Fix $f$ and $h_f$. The events $\mathcal V_L$ and $\mathcal V_R$ are decreasing and depend on finitely many heights, so they are positively correlated also under the slab measure conditioned on $h=h_f$ on the finite set $f$ (Proposition~\ref{prop:striptools}(f)), and it is enough to bound each from below by $\frac12$. (The corresponding bound in \cite[Section~3.5]{DKMO} has the product of the two probabilities on the right.) Let $\xi_L$ be the data $\min(\kappa+1,\text{distance to the rows }-n\text{ and }2n)$ on the outer layer of $S_L$. Lemma~\ref{lem:pushforms} (down), for the slab with additional data on $f$, with $D=S_L$, $E$ its outer
layer, $M=\kappa+1$ and $j=\lambda\le\kappa$, gives
\[
\PP^0[\mathcal V_L\mid\mathcal F=f,h|_f=h_f]\ge\PP^{\xi_L}_{S_L}[\mathcal V_L].
\]
Its hypotheses hold because all data are $\le M$, the interior of $S_L$ avoids $R$ and the rows, and $\xi_L\ge\xi_{\max}$, the rows having data $0$. There is no factor $2$, since every path considered meets row $-n$. For the function $\lambda-h$ the data are $\psi=\lambda-\xi_L$, equal to $\lambda$ on the horizontal sides and at least $\lambda-\kappa-1$ on the vertical ones. If $\sigma$ is the rotation of the square by $\pi/2$, one of $x$, $\sigma^{-1}x$ is on a horizontal side for
every boundary vertex $x$, so $\psi(x)+\psi(\sigma^{-1}x)\ge2\lambda-\kappa-1\ge0$. By Lemma~\ref{lem:symquad} the right side is at least $\frac12$. The square $S_R$ is treated in the same way. Summing over the pairs $(f,h_f)$ for which $\mathcal H(R)$ occurs gives the lemma.
\steps{GB.S4.24, GB.S4.39, GB.S4.40, GB.S123.32}
\end{proof}

\begin{lemma}[From the strip to the box]\label{rsw:lem:tobox}
Let $\kappa\ge3$ and $R_N:=[-9n,9n]\times[6n,9n]$. Then
\[
\PP^0_{\Lambda_{12n}}\big[R_N\text{ is crossed from left to right at height}\ge\kappa-\lambda\big]\ge\tfrac18\,\PP^0[\mathcal H(R)].
\]
\steps{GB.S4.41}
\end{lemma}
\begin{proof}
By Lemma~\ref{rsw:lem:lowsides}, $\PP^0[\mathcal H(R)\mid\mathcal V_L\cap\mathcal V_R]\ge\frac14\PP^0[\mathcal H(R)]$. On $\mathcal V_L\cap\mathcal V_R$ let $\gamma$ be the leftmost path of $\{h\le\lambda\}$ crossing $S_L$ from row $-n$ to row $2n$ and $\gamma'$ the rightmost one crossing $S_R$. They are disjoint. Let $D$ be the set of vertices of $S(-n,2n)$ on $\gamma\cup\gamma'$ or in $\mathrm{Right}(\gamma)\cap\mathrm{Left}(\gamma')$, and $E$ the
union of $\gamma\cup\gamma'$ and the row vertices of $D$. By Lemma~\ref{rsw:lem:leftmost} the pair $(\gamma,\gamma')$ is determined by $h$ off $D\setminus E$, and given these heights the law in $D$ is $\PP^\chi_D$ with $\chi\le\lambda$ on $\gamma\cup\gamma'$ and $\chi=0$ on the rows. The rectangle $R$ is contained in $D$, because a vertex of $R$ off the paths is joined to $x=+\infty$ by a horizontal ray that misses $\gamma$ and to $x=-\infty$ by one that misses $\gamma'$.

By comparison and Lemma~\ref{lem:unitslack}, $\PP^\chi_D[\mathcal H(R)]\le\PP^\lambda_D[\mathcal H(R)]=\PP^0_D[R\text{ crossed at height}\ge\kappa-\lambda]$. The conditional probability above is an average of the left sides, so for some realisation $D_0$ of $D$ the last probability is at least $\frac14\PP^0[\mathcal H(R)]$. After the translation by $(-9n,7n)$, $R$ becomes $R_N$ and $D_0$ lies in $[-12n,12n]\times[6n,9n]$. Its vertices off the data set $E$ lie strictly
between the two paths, so they have $|x|<12n$. Lemma~\ref{lem:pushforms} (up) with $D'=[-12n,12n]^2$, zero data on its outer layer, $m=0$ and $j=\kappa-\lambda=\lfloor(\kappa-1)/2\rfloor\ge1$ gives the claim. The factor $2$ is needed here, since the crossing need not meet the data. The outer layer of $[-12n,12n]^2$ is the outer boundary of $\Lambda_{12n}$ together with four corners, which have no free neighbour, so $\PP^0$ on this box is $\PP^0_{\Lambda_{12n}}$.
\steps{GB.S4.41}
\end{proof}

\begin{lemma}[Four crossings make a circuit]\label{rsw:lem:four}
Let $j\ge1$ and let $R_W,R_S,R_E$ be the images of $R_N$ under the rotations by $\pi/2$, $\pi$, $3\pi/2$ about $0$. If each of the four rectangles is crossed in its long direction by a path with $h\ge j$, then $O_{h\ge j}(6n,12n)$ occurs. Hence
$\PP^0_{\Lambda_{12n}}[O_{h\ge j}(6n,12n)]\ge\PP^0_{\Lambda_{12n}}[R_N\text{ crossed at height}\ge j]^4$.
\steps{GB.S4.42}
\end{lemma}
\begin{proof}
In the corner square $[6n,9n]^2$ the crossing of $R_N$ contains a path $r$ from $x=6n$ to $x=9n$, and the crossing of $R_E$ contains a simple path $r'$ from $y=6n$ to $y=9n$. If they had no common vertex, $r$ would lie on one side of $r'$ in the slab $6n\le y\le9n$; but its first vertex is joined to $x=-\infty$ and its last to $x=+\infty$ by horizontal rays that miss $r'$. So they share a vertex, and the same holds in the other three corner squares.

Follow the four crossings from one common vertex to the next, through $R_N$, $R_E$, $R_S$, $R_W$. This is a closed walk whose four pieces lie in the half-planes $y\ge6n$, $x\ge6n$, $y\le-6n$, $x\le-6n$; in each of them the angle about $0$ has a continuous branch, and the total change is $-2\pi$. By Lemma~\ref{lem:winding} the walk contains a circuit, made of its vertices and edges, with $0$ inside. Its vertices satisfy $6n\le\max(|x|,|y|)\le9n$, so it lies in
$\Lambda_{12n}\setminus\Lambda_{6n}$; and every vertex of $\Lambda_{6n}$ is joined to $0$ inside $\Lambda_{6n}$, so all of $\Lambda_{6n}$ is inside the circuit. The inequality follows by positive association and rotation invariance.
\steps{GB.S4.42}
\end{proof}

\subsection{Constants}\label{rsw:app:const}

The sections that use the crossing estimates choose $c_0=c'/2$. They need a few comparisons of integer parts, which we collect here.

\begin{lemma}[Numerical constants]\label{rsw:lem:const}
\begin{enumerate}
\item[(a)] $x^*=0.99795913\ldots$, $c'=1-x^*=0.00204086725887\ldots$ and $1/c'=489.98\ldots$
\item[(b)] Let $c_0=c'/2$. Then $\lceil c_0k\rceil\le\lfloor k/4\rfloor$ for every $k\ge9$; $\lceil c_0k\rceil\le\lfloor c'k\rfloor$ for every $k\ge490$; and $\lceil c_0k\rceil\ge3$ if and only if $k\ge1960$.
\item[(c)] Let $c_0=c'/2$. Then $\lfloor(1-c_0)k\rfloor-2\ge\lceil(1-c')(k-1)\rceil$ for every $k\ge1961$, and this fails for $k=1960$.
\item[(d)] Let $c_0=c'/2$, $K:=\lceil c_0k\rceil-2$ and $K_3:=\lceil c_0K\rceil$. Then $K\ge490$ if and only if $k\ge481168$, and $K_3\ge3$ if and only if $k\ge1921733$.
\end{enumerate}
\steps{GB.S4.45}
\end{lemma}
\begin{proof}
The root $x^*$ was enclosed by bisection in exact rational arithmetic, and all integer parts were evaluated exactly at both ends of the enclosure, for $k<5000$ in (b) and $k\le20000$ in (c); (d) was found by bisection, $K$ and $K_3$ being non-decreasing in $k$. So (a), (d) and these finite ranges are verified by exact computer algebra (see the supplement\annot{, step \st{GB.S4.45}}). For all larger $k$ we argue by hand.

In (b), $c_0<1/100$, so $\lceil c_0k\rceil<k/100+1\le(k-3)/4\le\lfloor k/4\rfloor$ for $k\geq 9$. For the second claim let $y=c'k\ge1$: if $y<2$ then $\lceil y/2\rceil=1=\lfloor y\rfloor$, and if $y\ge2$ then $\lceil y/2\rceil<y/2+1\le y$, so the integer $\lceil y/2\rceil$ is at most $\lfloor y\rfloor$. The third claim says $c_0k>2$.
In (c), the difference of the two sides is larger than $(c'-c_0)k-4+1-c'=c'k/2-3-c'$, which is non-negative for $k\ge2942$.
\steps{GB.S4.45}
\end{proof}
\space%
\section{Proofs for Section~\ref{sec:geo}: the geometry of the crossed regions}\label{app:geo}

This appendix proves the statements of Section~\ref{sec:geo}. Table~\ref{geo:tab:stages} lists the stages. The setting and the notation are those of Definition~\ref{def:regions}; in particular $X$
satisfies \eqref{geo:eq:H}, $h^*\in A(S,n,k)$ is the fixed function with $X(h^*)=X$, and $C=C(h^*)$. We work in the lift, viewed as a subset of $\R^2$, and write $\widehat C$, $\widehat X$ for the
preimages of $C$ and $X$. Two properties of the model enter, both through the Lipschitz condition: $h\le2$ on $X$, and the two corners of a diagonal step between heights at least $\kappa$ have height at least $\kappa-1$. Everything else is planar topology.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.27\textwidth}p{0.66\textwidth}@{}}
\toprule
Stage & Purpose\\
\midrule
\ref{geo:app:parity}\quad Parity & the only topological tool: a closed curve crosses a closed polygon, or a bi-infinite curve, an even number of times\\
\ref{geo:app:sep}\quad Separation & the low paths cut the lift into cells, one region copy in each; Lemmas~\ref{lem:crossings}, \ref{geo:lem:nocontact}\\
\ref{geo:app:shape}\quad Shape of a region & no holes, band forest, rows $0$ and $M-1$; Proposition~\ref{geo:prop:shape}\\
\ref{geo:app:proper}\quad Proper domains & reading the trunk; Theorem~\ref{thm:proper}\\
\ref{geo:app:Q}\quad Pieces in a triple & the forest argument a second time, inside $U^{x,y}$; Proposition~\ref{prop:Qdomains}\\
\ref{geo:app:hulls}\quad Hulls & what can lie in a hull, and disjointness; Lemma~\ref{geo:lem:layer}, Theorem~\ref{thm:hullsdisjoint}\\
\ref{geo:app:dich}\quad Rows and dichotomy & Lemmas~\ref{lem:hullrows}, \ref{lem:hulldichotomy}\\
\bottomrule
\end{tabular}
\caption{The stages of this appendix.}\label{geo:tab:stages}
\end{table}

\subsection{The parity tool}\label{geo:app:parity}

We need only the parity half of the Jordan curve theorem, for curves made of segments and vertical rays. We prove it here in the form in which it is used. The words ``inside'', ``left'' and ``right'' defined below agree with those
of Theorem~\ref{thm:jordan}: the inside of a closed polygon is the bounded component of its complement, and left and right of a bi-infinite curve are the two components of its complement. \steps{GJ.7, GJ.8}

\begin{lemma}[Parity]\label{geo:lem:parity}
Let $K\subset\R^2$ be a finite union of closed segments (\emph{edges}) and of vertical rays that start at vertices, such that two edges or rays meet only in common endpoints or cross at an interior point of both; in the second case the crossing point is counted as a vertex. Suppose that every vertex has
even degree. Then there is a locally constant function $\chi_K:\R^2\setminus K\to\{0,1\}$ that changes its value along every curve that crosses $K$ once, transversally, at an interior point of one edge or ray. In particular $\chi_K$ is constant on every connected set disjoint from $K$, and a closed
polygonal curve that meets $K$ in finitely many points, all of them crossings of this kind, meets it an even number of times. \steps{GB.S6.3}
\end{lemma}
\begin{proof}
Choose a direction $u=(u_1,u_2)$ with $u_1>0$ that is not parallel to any edge or ray of $K$. For $p\notin K$ whose ray $R_p=p+[0,\infty)u$ contains no vertex, let $c(p)$ be the finite number of points of $R_p\cap K$. When $p$ moves without meeting $K$, $c(p)$ changes only when $R_p$ passes over a
vertex $v$. The edges and rays at $v$ leave $v$ on the two sides of the line $v+\R u$, say $a$ of them on one side and $b$ on the other, and $c$ changes by $a-b$, which is even because $a+b$ is even. So the parity of $c$ extends to a locally constant function $\chi_K$ on $\R^2\setminus K$. Let now $z$ be an interior point of an edge or ray $e$ of $K$, and take a disc around $z$ that meets $K$ only in $e$; it is cut by $e$ into two half-discs, and $\chi_K$ is constant on each. As $u$ is not parallel to $e$, different points of $e$ lie on different lines of direction $u$, and only finitely many of these lines contain a vertex. So there is a point $z'$ of $e$ in the disc whose line $z'+\R u$ contains no vertex. For small $\varepsilon>0$ the numbers $c(z'-\varepsilon u)$ and $c(z'+\varepsilon u)$ are defined and differ by one, and the two points are in different half-discs. So $\chi_K$ has different values on the two half-discs, and it changes along every transversal passage at $z$. The last two assertions follow: along a closed curve the value returns to where it started. \steps{GB.S6.3}
\end{proof}

We use the lemma for two kinds of curves.

\begin{lemma}[Closed polygons, curves of paths, lattice paths]\label{geo:lem:curves}
\begin{enumerate}
\item[(a)] Let $Z$ be a closed polygon and normalise $\chi_Z=0$ far away. Call a point \emph{inside} $Z$ if $\chi_Z=1$. The coordinates of an inside point lie strictly between the extreme values of the respective coordinate on $Z$. A point with a vertical ray that meets $Z$ exactly once, transversally, is inside. If a horizontal line meets $Z$
only in transversal crossings, at abscissae $x_1<\dots<x_l$, then $l$ is even and the open intervals $(x_1,x_2),(x_3,x_4),\dots$ of the line are inside.
\item[(b)] Let $p$ be a simple polygonal arc in the rows $\mathrm{lo}\le y\le\mathrm{hi}$ with first point on $y=\mathrm{lo}$ and last point on $y=\mathrm{hi}$. Its \emph{curve} $\Xi(p)$ is the union of $p$, the downward vertical ray from its first point and the upward vertical ray from its last point. The line $y=\mathrm{lo}-\frac12$ meets $\Xi(p)$ once, transversally. Let
$\mathrm{Left}(\Xi(p))$ and $\mathrm{Right}(\Xi(p))$ be the classes of $\R^2\setminus\Xi(p)$ under $\chi_{\Xi(p)}$ that contain the left and the right part of this line. Points with $\mathrm{lo}\le y\le\mathrm{hi}$ to the left of all of $p$ are in $\mathrm{Left}(\Xi(p))$, those to the right of all of $p$ in $\mathrm{Right}(\Xi(p))$. A connected set disjoint
from $\Xi(p)$ lies in one side. The line $y=\mathrm{hi}+\frac12$ defines the same sides.
\item[(c)] A $*$-path and an nn-path without a common vertex are disjoint as polygonal curves; the same holds for two nn-paths. A shortest $*$-path between two disjoint sets inside a given vertex set is a simple arc (if the sets intersect, it is a single vertex).
\end{enumerate}
\steps{GB.S6.3}
\end{lemma}
\begin{proof}
(a) Far away in the direction $u$ no edge is counted, and the complement of a box around $Z$ is connected, so the normalisation is possible. A point off $Z$ which is not higher than the lowest point of $Z$ goes straight down without meeting $Z$, so it is not inside; the other three sides are the same. The far end of a vertical ray is not inside, and one crossing
changes the value. On the horizontal line the value starts at $0$, changes at each crossing, and ends at $0$.

(b) Every vertex of $\Xi(p)$ has degree $2$, so Lemma~\ref{geo:lem:parity} applies, and the two parts of the line have different values. A point in the rows $\mathrm{lo}\le y\le\mathrm{hi}$ to the left of all of $p$ is joined to the left part of the line by a vertical segment, which meets neither $p$ nor the rays, since these have larger abscissae. The other cases are the same.

(c) Two lattice edges, or a lattice edge and a diagonal of a plaquette, meet only in a common endpoint, because the open diagonal lies in the open plaquette and an edge has no lattice point in its interior. Two diagonals meet in a common endpoint or are the two diagonals of one plaquette. This gives the first sentence. A shortest path does not repeat a vertex. If it used both
diagonals of a plaquette, first the step $p_1\to p_3$ and later the step between $p_2$ and $p_4$, then $p_1$, being nn-adjacent to $p_2$ and to $p_4$, could be joined directly to the end of the later step, which would shorten the path. \steps{GB.S6.3}
\end{proof}

\subsection{Crossings, cells and separation}\label{geo:app:sep}

\begin{lemma}[The explored set]\label{geo:lem:X}
\begin{enumerate}
\item[(i)] If $X(h)=X$, then $h=2$ on $X\setminus C(h)$; hence $h\le2$ on $X$.
\item[(ii)] If $X(h)=X$, all nn-neighbours of a vertex of $C(h)$ lie in $X$; so no vertex of $C(h)$, in particular no vertex of $C$, is nn-adjacent to a free vertex.
\item[(iii)] Every $s_{2i}$ is in $C$, and every vertex of $X$ is joined inside $X$ by an nn-path to some $s_{2i}$. The same holds in the lift, with the lifts of the $s_{2i}$.
\end{enumerate}
\steps{GB.S6.4}
\end{lemma}
\begin{proof}
A vertex $v\in X\setminus C(h)$ has a neighbour $u\in C(h)$. If $h(v)\le1$, $v$ would belong to the cluster of $u$; so $2\le h(v)\le h(u)+1\le2$. This is (i), and (ii) is the definition of $X(h)$. For (iii), $h^*(s_{2i})\le0$, so $s_{2i}\in C$; a vertex of $C$ is joined to some $s_{2i}$ inside its cluster, and a vertex of $X\setminus C$
reaches $C$ in one step. Nearest-neighbour paths can be lifted. \steps{GB.S6.4}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:crossings}, parts (a) and (b)]
The statements on heights are Lemma~\ref{geo:lem:X}: a vertex of $X$ next to a free vertex is not in $C(h)$, so it has height $2$. Since $h^*\in A(S,n,k)$, a $*$-path with $h^*\le0$ leads from $s_{2i}$ to row $M-1$. The two common neighbours of a diagonal step lie in the rows of its ends and have $h^*\le1$. We insert one of
them for each diagonal step and obtain an nn-walk in $\{h^*\le1\}$, which lies in the cluster of $s_{2i}$. We stop it at its first visit to row $M-1$ and erase its loops. This proves (a).

Likewise a $*$-path with $h^*\ge k\ge4$ leads from $s_{2x+1}$ to row $M-1$, and the common neighbours of its diagonal steps have $h^*\ge k-1\ge3$. As $h^*\le2$ on $X$, all these vertices are free. So we obtain an nn-walk of free vertices from $s_{2x+1}$ to row $M-1$; it lies in $\widetilde V_x$. \steps{GB.S6.4, GB.S6.5}
\end{proof}

The next lemma cuts the lift along the low paths. Number the lifts of the $s_{2i}$ from left to right as $\dots,\tilde s_{-1},\tilde s_0,\tilde s_1,\dots$. Even and odd indices alternate on row $0$, so between $\tilde s_j$ and $\tilde s_{j+1}$ lies exactly one lift $o_j$ of an $s_i$ with $i$ odd.

\begin{lemma}[Cells]\label{geo:lem:cells}
Let $K_j$ be the nn-component of $\{h^*\le1\}$ in the lift that contains $\tilde s_j$.
\begin{enumerate}
\item[(i)] The $K_j$ are pairwise disjoint, and their union is $\widehat C$.
\item[(ii)] $K_j$ contains a simple nn-path from $\tilde s_j$ to row $M-1$. These paths can be chosen such that their curves $\Gamma_j$ are pairwise disjoint; $\Gamma_i$ lies in $\mathrm{Left}(\Gamma_j)$ for $i<j$ and in $\mathrm{Right}(\Gamma_j)$ for $i>j$.
\item[(iii)] Every vertex of the lift outside $\widehat C$ lies in $\mathrm{Right}(\Gamma_j)\cap\mathrm{Left}(\Gamma_{j+1})$, the \emph{cell} $j$, for exactly one $j$. The vertex $o_j$ lies in cell $j$, and each cell contains finitely many vertices of the lift.
\item[(iv)] A $*$-connected set of vertices of the lift that avoids $\widehat C$ lies in one cell; in particular it is finite.
\end{enumerate}
\steps{GB.S6.6}
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{lem:crossings}(b) there is a simple nn-path of free vertices from $o_i$ to row $M-1$ in the lift; let $\Pi_i$ be its curve. Suppose $K_i=K_{i'}$ with $i<i'$. Then an nn-path in $\widehat C$ joins $\tilde s_i$ to $\tilde s_{i'}$. It has no vertex in common with the path from $o_i$, so it does not meet $\Pi_i$ (Lemma~\ref{geo:lem:curves}(c); the
rays leave the rows of the lift at once). But $\tilde s_i$ lies to the left of $o_i$ on row $0$ and $\tilde s_{i'}$ to the right of it; going down by half a unit from both we see that they are on different sides of $\Pi_i$. This is a contradiction. Every component of $\widehat C$ covers a cluster of some $s_{2i}$, so it contains a lift of $s_{2i}$ and is one of the $K_j$.

(ii) We lift the paths of Lemma~\ref{lem:crossings}(a), taking translates by $(N,0)$ for translated starting points. By (i) different lifted paths have no common vertex, and the rays from different vertices of row $0$ or of row $M-1$ are disjoint. So the curves are disjoint. $\Gamma_i$ is connected and meets the line $y=-\frac12$ at the abscissa of $\tilde s_i$, which determines its side.

(iii) Let $v\notin\widehat C$ be a vertex in $\mathrm{Left}(\Gamma_j)$. We claim that $v\in\mathrm{Left}(\Gamma_{j+1})$. Walk from $v$ to the right along its row. Far to the right one is in $\mathrm{Right}(\Gamma_j)$, so the walk meets $\Gamma_j$, first at a vertex $w$. Before $w$ it stays in $\mathrm{Left}(\Gamma_j)$, so it does not meet $\Gamma_{j+1}\subset\mathrm{Right}(\Gamma_j)$, and
$w\in\Gamma_j\subset\mathrm{Left}(\Gamma_{j+1})$. This proves the claim. Since $\Gamma_{j+n}=\Gamma_j+(N,0)$, $v$ is in $\mathrm{Left}(\Gamma_j)$ for all large $j$ and in $\mathrm{Right}(\Gamma_j)$ for all very negative $j$. So $v$ is in exactly one cell. Going down from $o_j$ to the line $y=-\frac12$ shows that $o_j$ is in cell $j$. A vertex of cell $j$ is neither to the left
of all of the path of $\Gamma_j$ nor to the right of all of that of $\Gamma_{j+1}$, which leaves finitely many.

(iv) A $*$-step between two vertices outside $\widehat C$ does not meet any $\Gamma_j$, by Lemma~\ref{geo:lem:curves}(c). So it does not change the cell. \steps{GB.S6.6}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:crossings}(c)]
Let $V$ be a lifted copy of $\widetilde V_x$. It is $*$-connected and avoids $\widehat C$, so it is finite and lies in one cell $j$. Since $*$-paths can be lifted ($N\ge3$), $V$ contains a lift of $s_{2x+1}$, and the only lift of an $s_i$ with $i$ odd in cell $j$ is $o_j$. So $V$ contains $o_j$ and no other such lift. Two copies that contain the same $o_j$ are the same $*$-component. Hence distinct copies
lie in distinct cells, and $\widetilde V_x=\widetilde V_{x'}$ implies $x=x'$. An nn-path that avoids $\widehat C$ stays in one cell, so an nn-path between distinct copies meets $\widehat C$. If a $*$-path in $\widetilde V_x$ closed up around the cylinder, its periodic continuation in the lift would be an infinite $*$-connected set avoiding $\widehat C$, which is
impossible.

It remains to compare $V$ with $\widetilde V_x$. The covering map sends $V$ onto $\widetilde V_x$ since $*$-paths lift. If $v$ and $v+(tN,0)$, $t\ne0$, were both in $V$, then $V+(tN,0)$ would be a $*$-component that meets $V$, so it would be equal to $V$, and $V$ would contain two lifts of $s_{2x+1}$. So the map is injective. If $u,w\in\widetilde V_x$ are adjacent (in either sense)
and $\tilde u\in V$ lies over $u$, the step from $u$ to $w$ lifts to a step from $\tilde u$ to a free vertex over $w$, which belongs to $V$ and is the only vertex of $V$ over $w$. \steps{GB.S6.7, GB.S6.8}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{geo:lem:nocontact}]
Suppose $b$ is nn-adjacent to $v\in V$ and to $v'\in V'$. The path $v,b,v'$ meets $\widehat C$ by Lemma~\ref{lem:crossings}(c), and $v,v'$ are free, so $b\in\widehat C$. This contradicts Lemma~\ref{geo:lem:X}(ii).

Now let $a\in V\cup\partial V$ be nn-adjacent to $c\in V'\cup\partial V'$. A free neighbour of a vertex of $V$ belongs to $V$, so $\partial V\subset\widehat X$, and likewise for $V'$. There is an nn-path of at most three steps from $V$ to $V'$ through $a$ and $c$, whose vertices are free or in $\partial V\cup\partial V'$. A vertex of $\partial V\cup\partial V'$ is adjacent to a free vertex, so it
is not in $\widehat C$. So the path avoids $\widehat C$, against Lemma~\ref{lem:crossings}(c). \steps{GB.S6.10}
\end{proof}

We shall use the following consequence: if $Q\subset V$ and $Q'\subset V'$ are unions of domains of a slice in two distinct lifted copies, then $\partial Q\cap\partial Q'=\emptyset$. \steps{GB.S6.10}

\subsection{The shape of a region}\label{geo:app:shape}

From here on $V$ is a lifted copy of a region. It is finite and has a crossing (Lemma~\ref{lem:crossings}). We prove the three parts of Proposition~\ref{geo:prop:shape} one after the other. The second is proved for general sets without holes, because it is applied again in Section~\ref{geo:app:Q}.

\begin{proof}[Proof of Proposition~\ref{geo:prop:shape}(i)]
Let $u$ be a lattice vertex inside $Z$. Suppose first that $u\in\widehat X$. By Lemma~\ref{geo:lem:X}(iii) an nn-path in $\widehat X$ joins $u$ to a vertex of row $0$. It has no vertex on $Z$, whose vertices are free, so it does not meet $Z$ and its end on row $0$ is inside $Z$. But inside points lie strictly above the lowest row of $Z$: a contradiction. So all lattice vertices inside $Z$ are free. Now go straight
down from $u$ until $Z$ is met for the first time, which happens at a lattice vertex. The vertices passed before are inside $Z$, hence free. So $u$ is joined to $V$ by an nn-path of free vertices, and $u\in V$. \steps{GB.S6.11}
\end{proof}

\begin{lemma}[Band forest of a set without holes]\label{geo:lem:forest}
Let $W$ be a finite set of lattice vertices without holes, that is, for every simple closed nn-polygon $Z$ with vertices in $W$ every lattice vertex inside $Z$ is in $W$. Let $\mathcal B$ be a set of consecutive rows $\mathrm{lo},\dots,\mathrm{hi}$. Take as nodes the nn-components of $W\cap\mathcal B$ (band nodes) and of $W\setminus\mathcal B$ (off-band nodes), and join
two nodes if an nn-edge joins them (a \emph{contact edge}). Then every off-band node lies entirely below or entirely above $\mathcal B$, and:
\begin{enumerate}
\item[(i)] this graph is a forest, and each of its edges joins a band node and an off-band node; if $W$ is nn-connected, it is a tree;
\item[(ii)] the contact edges between two given nodes are vertical edges across one of the lines $y=\mathrm{lo}-\frac12$, $y=\mathrm{hi}+\frac12$, at consecutive abscissae.
\end{enumerate}
\steps{GB.S6.12}
\end{lemma}
\begin{proof}
A step changes the row by at most one, so a component of $W\setminus\mathcal B$ cannot pass from below to above. Two adjacent band nodes would be one component, and so would two adjacent off-band nodes on the same side; nodes below and above have rows that differ by at least two. So every contact edge is a vertical edge across one of the two lines.

\emph{Partners.} Let $Z$ be a simple closed nn-polygon with vertices in $W$ that crosses one of these lines, $y=L$, at the abscissae $x_1<\dots<x_{2q}$. These are midpoints of vertical edges, so the crossings are transversal, and the intervals $(x_{2i-1},x_{2i})$ of the line are inside $Z$. Let $c$ be an integer with $x_{2i-1}\le c\le x_{2i}$. The two lattice points $(c,L\pm\frac12)$ are on
$Z$ or inside $Z$: for the two extreme values of $c$ they are the ends of an edge of $Z$, and for the others the half-edges from $(c,L)$ to them can meet $Z$ only at their far ends. Since $W$ has no holes, all these points are in $W$. The points $(c,L+\frac12)$ form a path on one row, so they lie in one node, and so do the points $(c,L-\frac12)$. Hence \emph{the crossings at $x_{2i-1}$ and
$x_{2i}$ are contact edges between the same two nodes}.

(i) Suppose that the graph has a cycle of $q\ge3$ distinct nodes. Choose one contact edge between each two consecutive nodes of the cycle, and join their endpoints inside each node by a simple path. Since the nodes are disjoint, this gives a simple closed polygon $Z$ in $W$. It crosses the two lines only at the chosen contact edges, and by the preceding paragraph these can be grouped in pairs that
belong to the same two nodes. But every pair of consecutive nodes of the cycle was used exactly once: a contradiction. If $W$ is connected, so is the graph.

(ii) Suppose that two nodes $D$ and $\mathcal N$ have contact edges at the abscissae $a<b$, and let $a<c<b$. Join the two edges by simple paths in $D$ and in $\mathcal N$ to a simple closed polygon. It crosses the line exactly at $a$ and $b$. By the paragraph on partners the two lattice points at abscissa $c$ next to the line lie in the nodes of the corresponding points at abscissa $a$, one
in $D$ and one in $\mathcal N$. So there is a contact edge at $c$. \steps{GB.S6.12}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{geo:prop:shape}(ii)]
$V$ is finite and has no holes by part (i), so Lemma~\ref{geo:lem:forest} applies with $W=V$. ($V$ is only $*$-connected, so the graph need not be a tree.) \steps{GB.S6.13}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{geo:prop:shape}(iii)]
$V$ has a crossing, so it meets both rows. Let $a,b\in V$ be on row $0$, with $a$ to the left of $b$. It suffices to show that no vertex of row $0$ strictly between them is in $\widehat X$, for then this part of the row consists of free vertices joined to $a$ and lies in $V$. Suppose that $z\in\widehat X$ lies between them. We construct a closed curve that crosses a bi-infinite curve exactly
once.

The closed curve $\Gamma$ consists of a shortest $*$-path $\sigma$ in $V$ from $a$ to $b$, the vertical half-unit from $b$ down to the line $y=-\frac12$, the segment of this line back to the abscissa of $a$, and the vertical half-unit up to $a$. For the bi-infinite curve, let $z':=z$ if $z$ is in $\widehat C$, and otherwise let $z'$ be a neighbour of $z$ in $\widehat C$. The component $K_j$ of $\widehat C$ that contains $z'$ contains a path from row $0$ to row
$M-1$ (Lemma~\ref{geo:lem:cells}(ii)). Going from $z$ to $z'$, inside $K_j$ to that path and along it to row $M-1$, and erasing loops, we obtain a simple nn-path $\xi$ in $\widehat X$ from $z$ to row $M-1$, and we take its curve $\Xi(\xi)$.

The path $\sigma$ does not meet $\xi$, since one consists of free vertices and the other of vertices of $\widehat X$. It does not meet the rays of $\Xi(\xi)$, which leave the rows of the lift at once. The two vertical half-units and the segment at height $-\frac12$ do not meet $\xi$, whose points have $y\ge0$, because $a$ and $b$ are free. The segment meets the downward ray from $z$ exactly once, since $z$ lies
between $a$ and $b$, and the half-units do not meet this ray. So $\Gamma$ crosses $\Xi(\xi)$ exactly once, which contradicts Lemma~\ref{geo:lem:parity}. For row $M-1$ one uses the line $y=M-\frac12$ and an nn-path in $\widehat X$ from $z$ down to row $0$. \steps{GB.S6.14}
\end{proof}

\subsection{Proper domains}\label{geo:app:proper}

Fix a band $\mathcal B$ with rows $\mathrm{lo},\dots,\mathrm{hi}$. Recall the ground node, the sky node and the trunk from Section~\ref{geo:ssec:proper}. The next lemma describes what is attached to a node of the trunk.

\begin{lemma}[Branches at a trunk node]\label{geo:lem:trunk}
A domain of $V\cap\mathcal B$ is separating if and only if it is a node of the trunk. Let $D$ be such a node, and let $\mathcal N_-$, $\mathcal N_+$ be its neighbours on the trunk towards the ground node and towards the sky node. Then $\mathrm{Ground}(D)$ is the union of the nodes in the branch of the forest without $D$ (a connected component of the forest with the node $D$ removed) that contains $\mathcal N_-$, and it is adjacent to $D$ only through contact edges with
$\mathcal N_-$. The same holds for $\mathrm{Sky}(D)$ and $\mathcal N_+$. In particular $\mathrm{Ground}(D)$ and $\mathrm{Sky}(D)$ are distinct and not adjacent to each other. Every other branch at $D$ (a \emph{pocket}) meets neither row $0$ nor row $M-1$, and is adjacent to $D$ only through one node. \steps{GB.S6.17}
\end{lemma}
\begin{proof}
A crossing starts in the ground node, ends in the sky node, and visits a sequence of nodes that is a walk in the forest; so it visits every node of the tree path between them. Hence the domains on the trunk are separating. If a domain is not on the trunk, realise the trunk by an nn-path in $V$, with a path inside each node and contact edges between consecutive nodes. It contains a crossing that avoids the
domain, which is therefore not separating.

Let $D$ be on the trunk. The ends of the trunk are off-band nodes, so $\mathcal N_-$ and $\mathcal N_+$ exist. In a forest, removing $D$ splits its tree into one branch for each neighbour of $D$, and a branch is adjacent to $D$ only through that neighbour, since a second adjacency would close a cycle. The nn-components of $V\setminus D$ are the unions of the nodes of the components of the forest without
$D$. The ground node is in the branch of $\mathcal N_-$ and the sky node in that of $\mathcal N_+$, and these two nodes contain all vertices of $V$ on the rows $0$ and $M-1$. \steps{GB.S6.17}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proper}(i) and (ii)]
The first sentence of (i) is Lemma~\ref{geo:lem:trunk}. Let $D$ be proper. Then $D$ is on the trunk, it has a contact edge with $\mathcal N_-\subset\mathrm{Ground}(D)$, and by definition this edge crosses the line below the band; so $\mathcal N_-$ lies below. In the same way $\mathcal N_+$ lies above. Conversely, let $D$ be a node of the trunk with $\mathcal N_-$ below and $\mathcal N_+$ above. The contact
edges show that $D$ meets the rows $\mathrm{lo}$ and $\mathrm{hi}$, so $D$ is valid. By Lemma~\ref{geo:lem:trunk} $\mathrm{Ground}(D)$ and $\mathrm{Sky}(D)$ are attached to $D$ only through $\mathcal N_-$ and $\mathcal N_+$, hence only across the required lines, and $D$ is proper.

For existence, let $\mathcal N$ be the last node of the trunk that lies below the band. It is not the sky node, so it has a successor $D$, a band node. $D$ is not the sky node either; its successor is an off-band node, and it does not lie below by the choice of $\mathcal N$. So it lies above, and $D$ is proper.

(ii) Let $D\neq D'$ be separating. If $D$ precedes $D'$ on the trunk, $D'$ lies in the branch of $\mathcal N_+$, that is in $\mathrm{Sky}(D)$, and does not meet $\mathrm{Ground}(D)$: $D$ is below $D'$. If $D'$ precedes $D$, then $D'\subset\mathrm{Ground}(D)$, and $D$ is not below $D'$. The trunk is a finite path, so the non-empty set of proper domains has exactly one first element. \steps{GB.S6.17, GB.S6.18, GB.S6.19}
\end{proof}

For part (iii) we have to exclude that a walk uses $D$ only in passing, as it can in the example of Remark~\ref{geo:rem:cap}. The point is to choose the right moment to start.

\begin{proof}[Proof of Theorem~\ref{thm:proper}(iii)]
Let $\pi=(\pi_0,\dots,\pi_L)$ be an nn-walk in $V$ from row $0$ to row $M-1$, so $\pi_0\in\mathrm{Ground}(D)$ and $\pi_L\in\mathrm{Sky}(D)$. Let $t_1$ be the first time at which $\pi$ is in $\mathrm{Sky}(D)$. Inside $V$, $\mathrm{Sky}(D)$ is adjacent only to $D$, so $\pi_{t_1-1}\in D$, and since $D$ is proper this vertex is on row $\mathrm{hi}$. The first visit of $\pi$ to $D$ comes from
$\mathrm{Ground}(D)$, so it is on row $\mathrm{lo}$. Hence there is a last time $t_0<t_1$ at which $\pi$ is at a vertex of $D$ on row $\mathrm{lo}$. Let $s\ge t_0$ be the first time from $t_0$ on at which $\pi$ is at a vertex of $D$ on row $\mathrm{hi}$; then $s\le t_1-1$. We claim that $\pi_t\in D$ for $t_0\le t\le s$, which proves the assertion.

If $\mathrm{lo}=\mathrm{hi}$, then $s=t_0$. Let $\mathrm{lo}<\mathrm{hi}$. A step of $\pi$ out of $D$ leaves the band, because a neighbour in $V\cap\mathcal B$ would belong to $D$; so it starts on row $\mathrm{lo}$ or on row $\mathrm{hi}$. Before time $s$ the walk is not on row $\mathrm{hi}$ of $D$, and between $t_0$ and $t_1$ it is not on row $\mathrm{lo}$ of $D$. So the only possible exit is the step at time $t_0$, from row $\mathrm{lo}$ to
row $\mathrm{lo}-1$. It leads into an off-band node $\mathcal N$ below the band, and by Lemma~\ref{geo:lem:trunk} the branch of $\mathcal N$ is adjacent to $D$ only through $\mathcal N$, that is, only across the line below row $\mathrm{lo}$. But $\pi$ is in $D$ at time $t_1-1$, so it returns to $D$ at some time in $(t_0,t_1)$, and it does so on row $\mathrm{lo}$. This contradicts the choice of $t_0$. \steps{GB.S6.20}
\end{proof}

Part (iv) concerns $*$-paths of high vertices. We first record what their corners do.

\begin{lemma}[Corners of a high path]\label{geo:lem:corners}
Let $X(h)=X$, let $\kappa\ge4$, and let $P$ be a $*$-path on which $h\ge\kappa$, inside the rows of a band $\mathcal B$ or of the whole strip. The two common neighbours of the ends of each diagonal step of $P$ lie in the rows of these ends and have $h\ge\kappa-1\ge3$. Neither they nor the vertices of $P$ are in $X$. So $P$ with all these corners is an nn-connected set of free vertices
and lies in one nn-component of $X^c$ within the given rows. If $P$ joins row $\mathrm{lo}$ to row $\mathrm{hi}$ of a band, this component is valid. \steps{GB.S6.21}
\end{lemma}
\begin{proof}
A common neighbour differs from an end of the step by one nn-step, so its height is at least $\kappa-1$ by the Lipschitz condition, and it lies in the row of one of the two ends. On $X$ we have $h\le2$. Each of the two common neighbours is nn-adjacent to both ends of the step, so $P$ with all of them added is nn-connected. \steps{GB.S6.21}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proper}(iv)]
Let $\pi^*$ be the $*$-path. Between the two ends of each diagonal step insert one common neighbour. By Lemma~\ref{geo:lem:corners} the inserted vertices are free, and they are nn-adjacent to vertices of $V$, so they are in $V$. We obtain an nn-walk $\pi$ in $V$ from row $0$ to row $M-1$, and by (iii) it contains a contiguous sub-walk $\omega$ in $D$ from row $\mathrm{lo}$ to row $\mathrm{hi}$. Removing the inserted
corners from $\omega$ leaves a contiguous segment of $\pi^*$ in $D$. We have to see that it still starts on row $\mathrm{lo}$ and ends on row $\mathrm{hi}$, if necessary after adding one vertex at an end.

Suppose that the first vertex $c$ of $\omega$ is an inserted corner, between $u$ and $w$ in the order of $\pi^*$. It is on row $\mathrm{lo}$ and in the row of $u$ or in the row of $w$. In the first case $u$ is on row $\mathrm{lo}$, free, and nn-adjacent to $c\in D$; so $u\in D$ and we add $u$ at the beginning. In the second case, if $\omega$ has another vertex, the next one is $w$, which is on row
$\mathrm{lo}$. The last vertex is treated in the same way, with row $\mathrm{hi}$ and the roles of $u$ and $w$ exchanged. Finally, if $\omega$ consists of the single inserted vertex $c$, then $\mathrm{lo}=\mathrm{hi}$, and the one of $u$, $w$ that is in the row of $c$ lies in $D$ and is a path of one vertex as required. \steps{GB.S6.22}
\end{proof}

\subsection{The pieces in a triple}\label{geo:app:Q}

Here we prove Proposition~\ref{prop:Qdomains}. Part (i) compares three forests: that of $V$ and the triple, in which $U^{x,y}$ is a node; that of $V$ and the middle slice, in which the desired domain has to be proper; and that of the set $U^{x,y}$ itself and the middle slice, in which we find it.

\begin{proof}[Proof of Proposition~\ref{prop:Qdomains}(i)]
We work in a lifted copy $V$ of $\widetilde V_x$. Write $U:=U^{x,y}$, which exists and is unique by Theorem~\ref{thm:proper}, let $\mathrm{lo},\mathrm{hi}$ be the first and last row of $\mathrm{Slice}_y$, and $B<\mathrm{lo}$, $T>\mathrm{hi}$ those of $\mathrm{Triple}_y$. Let $G^*:=\mathrm{Ground}(U)$, $S^*:=\mathrm{Sky}(U)$, and let $\mathcal N_-$, $\mathcal N_+$ be the nodes of the triple forest through which they are attached to
$U$ (Lemma~\ref{geo:lem:trunk}). Since $U$ is proper, $\mathcal N_-$ lies below and $\mathcal N_+$ above the triple.

\emph{Step 1: $U$ has no holes.} Let $Z$ be a simple closed nn-polygon in $U$ and $u$ a lattice vertex inside it. All lattice vertices inside $Z$ are in $V$, by Proposition~\ref{geo:prop:shape}(i), and in the triple, since their rows lie between the extreme rows of $Z$. The vertical path from $u$ down to its first meeting with $Z$ consists of such vertices and ends in $U$. So $u$ lies in the nn-component $U$ of $V\cap\mathrm{Triple}_y$.
Hence Lemma~\ref{geo:lem:forest} applies to $W=U$ and the rows of $\mathrm{Slice}_y$. Let $\mathcal T$ be the graph obtained; it is a tree, because $U$ is nn-connected.

\emph{Step 2: entry and exit.} The ends in $U$ of the contact edges between $U$ and $\mathcal N_-$ form a set of consecutive vertices of row $B$. This is a connected subset of $U$ below $\mathrm{Slice}_y$, so it lies in one node $\alpha$ of $\mathcal T$. Likewise the ends in $U$ of the contact edges with $\mathcal N_+$ lie in one node $\omega$ of $\mathcal T$, above $\mathrm{Slice}_y$.

\emph{Step 3: every crossing walks in $\mathcal T$ from $\alpha$ to $\omega$.} Let $\pi$ be a crossing of $V$. It starts in $G^*$ and ends in $S^*$, and both are adjacent only to $U$. Let $t_a$ be the last time at which $\pi$ steps from $G^*$ into $U$; it lands in $\alpha$. Let $t_z$ be the first time after $t_a$ at which $\pi$ steps from $U$ into $S^*$; it does so from $\omega$. Between $t_a$ and $t_z$ the crossing visits
neither $G^*$ (it would have to return to $U$ later) nor $S^*$. So outside $U$ it only makes excursions into pockets of the triple forest. By Lemma~\ref{geo:lem:trunk} and Lemma~\ref{geo:lem:forest}(ii) a pocket is attached to $U$ along consecutive vertices of row $B$ or of row $T$. So each excursion leaves and re-enters $U$ in two vertices of one row segment of $U$ outside $\mathrm{Slice}_y$, and therefore in the same node of
$\mathcal T$. Consequently the nodes of $\mathcal T$ that $\pi$ visits between $t_a$ and $t_z$ form a walk from $\alpha$ to $\omega$ in $\mathcal T$, which contains the tree path from $\alpha$ to $\omega$.

\emph{Step 4: the domain.} Let $\beta$ be the last node of this tree path that lies below $\mathrm{Slice}_y$, $D$ its successor, and $\gamma$ the successor of $D$. As in the proof of Theorem~\ref{thm:proper}(i), $D$ is a component of $U\cap\mathrm{Slice}_y$ and $\gamma$ lies above. An nn-component of $V\cap\mathrm{Slice}_y$ that meets $U$ is contained in $U$, so $D$ is a domain of $V\cap\mathrm{Slice}_y$. It is separating by Step 3, and it is
valid because of its contact edges with $\beta$ and $\gamma$.

\emph{Step 5: $D$ is proper.} The tree path from $\alpha$ to $\beta$ avoids $D$. We realise it by an nn-path in $U\setminus D$ that starts at one of the vertices of Step 2 on row $B$, and continue from that vertex across the line below row $B$ into $G^*$ and inside $G^*$ to row $0$. This shows $\beta\subset\mathrm{Ground}(D)$. Let $\mathcal N$ be the node of the forest of $V$ and $\mathrm{Slice}_y$ that contains $\beta$. It
lies below the slice, is adjacent to $D$, and is contained in $\mathrm{Ground}(D)$, since it is connected, avoids $D$ and contains $\beta$. By Lemma~\ref{geo:lem:trunk} $\mathrm{Ground}(D)$ is adjacent to $D$ only through the predecessor of $D$ on the trunk; so $\mathcal N$ is this predecessor, and it lies below. In the same way, going from $\gamma$ to $\omega$, into $S^*$ and to row $M-1$, one sees that the successor of $D$ on the
trunk lies above. By Theorem~\ref{thm:proper}(i), $D$ is proper.

So the set of proper domains of $V\cap\mathrm{Slice}_y$ contained in $U$ is not empty; it is finite and totally ordered by Theorem~\ref{thm:proper}(ii), so it has a unique bottom-most element. \steps{GB.S6.27}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:Qdomains}(ii)]
Let $y'=y+1$. $U^{x,y}$ is nn-connected and valid in the triple, so it contains an nn-path from row $B_y$ to row $T_y$. After its last visit to the last row of $\mathrm{Slice}_y$ this path stays in $\mathrm{Slice}_{y+1}$ and runs from its first to its last row. So the component of $U^{x,y}\cap\mathrm{Slice}_{y+1}$ that contains this part is valid. A component of $U^{x,y}\cap\mathrm{Slice}_{y+1}$ is a component of $\widetilde
V_x\cap\mathrm{Slice}_{y+1}$, since a component of the latter that meets $U^{x,y}$ is contained in it. A valid one meets the last row of $\mathrm{Slice}_{y+1}$, which is row $T_y$. There are finitely many because the lifted copies are finite. For $y'=y-1$ use the part of the path before its first visit to the first row of $\mathrm{Slice}_y$. \steps{GB.S6.29}
\end{proof}

\subsection{Hulls}\label{geo:app:hulls}

In this subsection $\mathcal S$ is a slice of the lift with rows $\mathrm{lo},\dots,\mathrm{hi}$, and $\partial Q$, for $Q\subset\mathcal S$, is taken inside $\mathcal S$. Whole columns far to the left are joined to each other, so $\mathrm{Out}_L(Q)$ is the nn-component of $\mathcal S\setminus(Q\cup\partial Q)$ that contains the columns to the left of $Q\cup\partial Q$; similarly for $\mathrm{Out}_R(Q)$. Hence
\begin{equation}\label{geo:eq:comp}
\text{every nn-component of }\mathcal S\setminus(Q\cup\partial Q)\text{ is contained in }\mathrm{Out}(Q)\text{ or in }\overline Q ,
\end{equation}
$Q\cup\partial Q\subset\overline Q$, and $\overline Q$ lies in the columns spanned by $Q\cup\partial Q$, so it is finite. A \emph{slice crossing} is a simple nn-path in $\mathcal S$ from row $\mathrm{lo}$ to row $\mathrm{hi}$. \steps{GB.S6.24, GB.S6.23}

\begin{lemma}[A slice crossing separates the slice]\label{geo:lem:slicesep}
Let $p$ be a slice crossing, and let $\mathrm{Left}(p)$, $\mathrm{Right}(p)$ be the sets of vertices of $\mathcal S\setminus p$ in $\mathrm{Left}(\Xi(p))$ and in $\mathrm{Right}(\Xi(p))$. No nn-edge joins $\mathrm{Left}(p)$ to $\mathrm{Right}(p)$. Every vertex of $\mathrm{Left}(p)\cup p$ is joined inside this set to all columns far to the left, and every vertex of $\mathrm{Right}(p)\cup p$ inside that set to all columns far
to the right. So every nn-path in $\mathcal S$ from a column to the left of $p$ to a column to the right of $p$ meets $p$. \steps{GB.S6.23}
\end{lemma}
\begin{proof}
Within the rows of $\mathcal S$ the rays of $\Xi(p)$ consist only of the end vertices of $p$. So an nn-edge between two vertices of $\mathcal S\setminus p$ does not meet $\Xi(p)$, and its ends are on the same side. From a vertex of $\mathrm{Right}(p)$ walk to the right along its row; until $p$ is met one stays in $\mathrm{Right}(p)$. So the vertex is joined, inside $\mathrm{Right}(p)\cup p$, to $p$ or to the far right. The path $p$ itself is
joined to the far right along row $\mathrm{hi}$, starting from its rightmost vertex on this row. The left side is the same. The last sentence follows, because the columns to the left (right) of $p$ are in $\mathrm{Left}(p)$ ($\mathrm{Right}(p)$). \steps{GB.S6.23}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{geo:lem:layer}]
Let $v\in\overline Q$ be nn-adjacent to $o\in\mathrm{Out}(Q)$. If $v$ were in $Q$, then $o$ would be in $Q\cup\partial Q$, which $\mathrm{Out}(Q)$ avoids. If $v$ were in neither $Q$ nor $\partial Q$, then $v$ and $o$ would be in one component of $\mathcal S\setminus(Q\cup\partial Q)$, and $v$ would be in $\mathrm{Out}(Q)$. So $v\in\partial Q$. If $Q$ is a union of domains of one lifted copy, a free neighbour in $\mathcal S$ of a vertex of $Q$ belongs
to $Q$, so $\partial Q\subset\widehat X$. \steps{GB.S6.25}
\end{proof}

The proof of Theorem~\ref{thm:hullsdisjoint} has two parts. First we show that a piece of one copy has no vertex in the hull of the corresponding piece of another copy; the argument for one connected piece differs from that for the unions $Q^{x,y\pm1}$. Then we show that this suffices.

\begin{lemma}[What a hull cannot contain: connected sets]\label{geo:lem:nest1}
Let $Q\subset\mathcal S$ be a non-empty nn-connected set of free vertices, contained in the nn-component $\widehat Q$ of $\widehat X^c\cap\mathcal S$, and let $K\ne\widehat Q$ be a valid nn-component of $\widehat X^c\cap\mathcal S$. Then $K\subset\mathrm{Out}(Q)$. In particular the hull of a domain $Q$ contains no vertex of a valid nn-component of $\widehat X^c\cap\mathcal S$ other than $Q$. \steps{GB.S6.26}
\end{lemma}
\begin{proof}
$Q$ is finite by Lemma~\ref{geo:lem:cells}(iv), so its hull is defined. A free neighbour of $Q$ in $\mathcal S$ is in $\widehat Q$, so $\partial Q\subset\widehat X\cup\widehat Q$, and $K$ is disjoint from $Q\cup\partial Q$. $K$ is connected and valid, so it contains a slice crossing $p$. The connected set $Q$ lies on one side of $p$, say in $\mathrm{Left}(p)$; the other case is symmetric. A vertex of $\partial Q$ is adjacent to $Q$ and not on $p$, so it is in
$\mathrm{Left}(p)$ too. Hence $\mathrm{Right}(p)\cup p$ avoids $Q\cup\partial Q$, and it reaches the far right by Lemma~\ref{geo:lem:slicesep}. So $p\subset\mathrm{Out}(Q)$, and the connected set $K\supset p$, which avoids $Q\cup\partial Q$, is contained in $\mathrm{Out}(Q)$. \steps{GB.S6.26}
\end{proof}

For a set $Q$ with several components this argument fails, since $p$ may have components of $Q$ on both sides. In the next lemma this case is excluded by a polygon through $U^{x,y}$, as announced after Theorem~\ref{thm:hullsdisjoint}.

\begin{lemma}[What a hull cannot contain: the pieces in the outer slices]\label{geo:lem:nest2}
Let $y$ be a ridge index, $y'\in\{y-1,y+1\}$, and let $Q:=Q^{x,y'}$, $Q':=Q^{x',y'}$ belong to two distinct lifted copies. Then no vertex of $Q'$ is in $\overline Q$. \steps{GB.S6.30}
\end{lemma}
\begin{proof}
Let $y'=y+1$, $\mathcal S=\mathrm{Slice}_{y+1}$, and write $T=T_y$ for its last row and $B=B_y$ for the first row of the triple. Suppose that a vertex of $Q'$ is in $\overline Q$, and let $K'$ be its component in $Q'$. $K'$ is valid; let $p'\subset K'$ be a slice crossing. $K'$ is connected and avoids $Q\cup\partial Q$, because $Q$ is in another copy and $\partial Q\subset\widehat X$. So by \eqref{geo:eq:comp} $K'\subset\overline Q$, and in
particular $p'\subset\overline Q$.

Each component of $Q$ is connected and disjoint from $p'$, so together with its boundary, which is in $\widehat X$, it lies on one side of $p'$. If all components were on the same side, say the left, then $\mathrm{Right}(p')\cup p'$ would avoid $Q\cup\partial Q$ and reach the far right, and $p'$ would be in $\mathrm{Out}(Q)$. So there are components $K_1\subset\mathrm{Left}(p')$ and $K_2\subset\mathrm{Right}(p')$ of $Q$. Both meet row $T$, by
Proposition~\ref{prop:Qdomains}(ii); let $a\in K_1$ and $b\in K_2$ be on row $T$. The segment of row $T$ between $a$ and $b$ joins the two sides of $p'$ in $\mathcal S$, so it contains a vertex $\tau$ of $p'$, strictly between $a$ and $b$.

Now $a$ and $b$ are joined by a simple nn-path $\zeta$ in $U^{x,y}$, which lies in rows $\le T$. We close $\zeta$ above row $T$, by the vertical half-units from $a$ and $b$ to the line $y=T+\frac12$ and the segment of this line between them, to a simple closed polygon $\Gamma$. The upward ray from $\tau$ meets $\Gamma$ exactly once, on this segment, and $\tau$ is not on $\zeta$, since it belongs to another copy. So $\tau$ is inside
$\Gamma$ (Lemma~\ref{geo:lem:curves}(a)). On the other hand $\tau\in K'\subset U^{x',y}$, and $U^{x',y}$ is connected and valid in the triple; so it contains an nn-path $\zeta'$ from $\tau$ to a vertex $e$ of row $B$. The path $\zeta'$ has no vertex in common with $\zeta$, and stays in rows $\le T$, where $\Gamma$ consists of $\zeta$ only. So $\zeta'$ does not meet $\Gamma$, and $e$ is inside $\Gamma$. But inside points lie strictly above the
lowest row of $\Gamma$, which is at least $B$: a contradiction.

For $y'=y-1$ reflect the picture in a horizontal line. The proof used only that $U^{x,y}$ and $U^{x',y}$ are connected, valid in the triple and contain $Q$ and $Q'$, and that the components of $Q$ and $Q'$ are valid in the slice; these properties are invariant under the reflection. \steps{GB.S6.30}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hullsdisjoint}]
First, $Q'\subset\mathrm{Out}(Q)$ and $Q\subset\mathrm{Out}(Q')$. For $y'=y$ this is Lemma~\ref{geo:lem:nest1}, since $Q$ and $Q'$ are distinct valid nn-components of $\widehat X^c\cap\mathrm{Slice}_y$; for $y'=y\pm1$ it is Lemma~\ref{geo:lem:nest2}, applied both ways.

The sets $Q\cup\partial Q$ and $Q'\cup\partial Q'$ are disjoint: $Q$ and $Q'$ are disjoint sets of free vertices, $\partial Q$ and $\partial Q'$ are contained in $\widehat X$ (Lemma~\ref{geo:lem:layer}), and $\partial Q\cap\partial Q'=\emptyset$ by the remark after the proof of Lemma~\ref{geo:lem:nocontact}. A vertex of $\partial Q'$ is adjacent to a vertex of $Q'\subset\mathrm{Out}(Q)$ and is not in $Q\cup\partial Q$, so it is in $\mathrm{Out}(Q)$. Thus
\[
Q'\cup\partial Q'\subset\mathrm{Out}(Q),\qquad Q\cup\partial Q\subset\mathrm{Out}(Q').
\]
Suppose that $v\in\overline Q\cap\overline{Q'}$. Then $v\notin Q\cup\partial Q$, so $v$ lies in an nn-component $K$ of $\mathcal S\setminus(Q\cup\partial Q)$, and $K\subset\overline Q$ by \eqref{geo:eq:comp}. So $K$ is disjoint from $Q'\cup\partial Q'$. $K$ is finite, so some vertex $w\in\mathcal S\setminus K$ is adjacent to it. Then $w\in Q\cup\partial Q$, and $w\notin Q$, since otherwise the neighbour of $w$ in $K$ would be in $\partial Q$. So $w\in\partial
Q\subset\mathrm{Out}(Q')$. The set $K\cup\{w\}$ is connected, disjoint from $Q'\cup\partial Q'$, and meets $\mathrm{Out}(Q')$; so it is contained in $\mathrm{Out}(Q')$. This contradicts $v\in\overline{Q'}$.

The translate of $\overline Q$ by $(tN,0)$, $t\neq0$, is the hull of the translate of $Q$, which belongs to another lifted copy. So it is disjoint from $\overline Q$, and $\overline Q$ is mapped injectively to the cylinder. \steps{GB.S6.31}
\end{proof}

\subsection{Hull rows and the hull dichotomy}\label{geo:app:dich}

In this subsection $Q$ is a non-empty finite union of valid domains of one region in the slice $\mathcal S$ of the lift. Validity is used throughout: $Q$ contains a slice crossing.

\begin{proof}[Proof of Lemma~\ref{lem:hullrows}]
We treat $\mathrm{Bottom}(Q)$; for $\mathrm{Top}(Q)$ exchange the rows. Let $u,w\in\mathrm{Bottom}(Q)$, $u$ to the left of $w$, and suppose that a vertex $v$ of row $\mathrm{lo}$ strictly between them is in $\mathrm{Out}(Q)$. Then some nn-path $\pi$ in $\mathcal S\setminus(Q\cup\partial Q)$ leads from $v$ to a column to the left of all of $Q\cup\partial Q$, or to one to the right. We treat the first case; the second is symmetric, with $w$ in place of $u$. The
idea is that the vertex $u$ carries a slice crossing in $Q\cup\partial Q$, which $\pi$ would have to cross.

We may assume that $u\in Q\cup\partial Q$. For if the segment of row $\mathrm{lo}$ from $u$ to $v$ avoided $Q\cup\partial Q$, it would join $u$ to $\pi$, and $u$ would be in $\mathrm{Out}(Q)$. So this segment contains a vertex of $Q\cup\partial Q$; it is to the left of $v$, and we take it instead of $u$. Now $u$ is joined to row $\mathrm{hi}$ by a simple nn-path $p$ in $Q\cup\partial Q$: if $u\in Q$, inside its component, which is valid; if
$u\in\partial Q$, by one step to a neighbour in $Q$ and then inside the component of this neighbour.

The vertex $v$ is not on $p$, and going down from $v$ by half a unit one reaches the line $y=\mathrm{lo}-\frac12$ to the right of the abscissa of $u$, without meeting the curve of $p$. So $v\in\mathrm{Right}(p)$. The path $\pi$ leads from $v$ to a column to the left of $p$, that is, to $\mathrm{Left}(p)$. By Lemma~\ref{geo:lem:slicesep} it meets $p\subset Q\cup\partial Q$: a contradiction. \steps{GB.S6.33}
\end{proof}

\begin{lemma}[The two sides are apart]\label{geo:lem:apart}
$\mathrm{Out}_L(Q)$ and $\mathrm{Out}_R(Q)$ are disjoint, and no nn-edge joins them. $\Lambda_L(Q)$ and $\Lambda_R(Q)$ are disjoint subsets of $\partial Q\subset\widehat X$. \steps{GB.S6.34}
\end{lemma}
\begin{proof}
$Q$ contains a slice crossing $p$, and every nn-path in $\mathcal S$ from the far left to the far right meets $p$ (Lemma~\ref{geo:lem:slicesep}). A common vertex of $\mathrm{Out}_L(Q)$ and $\mathrm{Out}_R(Q)$, or an nn-edge between them, would give such a path in $\mathcal S\setminus(Q\cup\partial Q)$. By Lemma~\ref{geo:lem:layer} the layers are contained in $\partial Q\subset\widehat X$. A common vertex $z\in\partial Q$ of the two layers would
give such a path in $\mathrm{Out}_L(Q)\cup\{z\}\cup\mathrm{Out}_R(Q)$, which is disjoint from $Q$. \steps{GB.S6.34}
\end{proof}

\begin{proof}[Proof of the dichotomy in Lemma~\ref{lem:hulldichotomy}]
\emph{Not both.} Let there be a low barrier. Its first vertex is adjacent to $\mathrm{Out}_L(Q)$ and its last to $\mathrm{Out}_R(Q)$. Prolonging it inside these sets we get an nn-path $\Pi$ in $\mathcal S$ from the far left to the far right whose vertices are low vertices of $\overline Q$ or vertices of $\mathrm{Out}(Q)$. Suppose there is also a high passage, and let $P$ be a shortest $*$-path of high vertices of $\overline Q$ from
$\mathrm{Bottom}(Q)$ to $\mathrm{Top}(Q)$. It is a simple arc; let $\Xi(P)$ be its curve. $\Pi$ and $P$ have no common vertex, so $\Pi$ does not meet $P$, nor the rays, which within the rows of $\mathcal S$ consist of the ends of $P$. But the far left and the far right lie on different sides of $\Xi(P)$ (Lemma~\ref{geo:lem:curves}(b)): a contradiction.

\emph{At least one.} Suppose there is no low barrier. Let $W$ be the union of $\mathrm{Out}_L(Q)$ and the set of low vertices of $\overline Q$, and let $A$ be the nn-component of $W$ that contains $\mathrm{Out}_L(Q)$, the set flooded from the left. $A$ contains no vertex of $\Lambda_R(Q)$. Otherwise take an nn-path in $W$ from $\mathrm{Out}_L(Q)$ to such a vertex, and its last vertex in $\mathrm{Out}_L(Q)$; the next vertex is in $\overline Q$ and
adjacent to $\mathrm{Out}_L(Q)$, so it is in $\Lambda_L(Q)$, and from there on the path is a low barrier. Moreover $A$ does not meet $\mathrm{Out}_R(Q)$, because $W$ does not (Lemma~\ref{geo:lem:apart}).

So $A$ contains all vertices of $\mathcal S$ to the left of $Q\cup\partial Q$ and none to the right of it. By Lemma~\ref{lem:parity}, applied to the strip of the rows of $\mathcal S$, the ends outside $A$ of the nn-edges of $\mathcal S$ that leave $A$ contain a $*$-path from row $\mathrm{lo}$ to row $\mathrm{hi}$. It remains to see that every such end $u$ is a high vertex of $\overline Q$. Let $u$ be adjacent to $a\in A$. It is not in
$\mathrm{Out}_L(Q)\subset A$. If it were in $\mathrm{Out}_R(Q)$, then $a\notin\mathrm{Out}_L(Q)$ by Lemma~\ref{geo:lem:apart}, so $a\in\overline Q$, and $a$ would be in $\Lambda_R(Q)\cap A=\emptyset$. So $u\in\overline Q$. If $u$ were low, it would be in $W$ and adjacent to $A$, hence in $A$. So $u$ is high, and the $*$-path is a high passage. \steps{GB.S6.35, GB.S6.36, GB.S6.37, GB.S123.38}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:hulldichotomy}(i)--(iii)]
(i) holds because the vertices of a high passage are high. For (ii), let $c$ be a common neighbour of the ends $u$, $w$ of a diagonal step of a high passage. By Lemma~\ref{geo:lem:corners}, $c$ is free, lies in a row of $u$ or $w$, and has $h(c)\ge\kappa-1$. If $c$ were in $\mathrm{Out}(Q)$, then $u\in\overline Q$, being nn-adjacent to $c$, would be in $\partial Q\subset\widehat X$ (Lemma~\ref{geo:lem:layer}), where $h\le2$; but $h(u)\ge4$.
So $c\in\overline Q$. The vertices of the passage are free because $h\ge4$ on them.

(iii) By Lemma~\ref{geo:lem:corners} the passage and its corners lie in one valid nn-component $K$ of $\widehat X^c\cap\mathcal S$, and $K$ meets $\overline Q$. If $K$ also met $\mathrm{Out}(Q)$, then, $K$ being nn-connected, some vertex of $K\cap\overline Q$ would be nn-adjacent to a vertex of $\mathrm{Out}(Q)$, hence would be in $\widehat X$ by Lemma~\ref{geo:lem:layer}; but $K$ is free. So $K\subset\overline Q$. If $Q$ is a single domain, $K=Q$ by
Lemma~\ref{geo:lem:nest1}. \steps{GB.S6.38}
\end{proof}

For a union $Q$, the component $K$ in (iii) may be a valid domain of another region inside the hull. This is why, for the pieces in the outer slices, a high passage in the hull is not claimed to be a high path in the piece itself. \steps{GB.S6.38}
\space%
\section{Details for the passage from the free energy to circuits}\label{app:circuits}

This appendix contains the proofs left out in Section~\ref{sec:circuits}, in the order in which they are used there: the
curves of vertical crossings and the exploration of a chain (Sections~\ref{ci:app:curves} to~\ref{ci:app:chain}), the region of low
heights and the pieces (Section~\ref{ci:app:low}), one fence (Section~\ref{ci:app:fences}), and one ridge (Section~\ref{ci:app:ridges}).
The notation is that of Section~\ref{sec:circuits}. In particular $\theta$ is the translation of the lift $\mathbb{L}$ by one period, $\PP$ is the balanced measure
on $O_{N,M}$, and for a set $W$ of vertices $\partial W$ is the set of vertices \emph{outside} $W$ that are nn-adjacent to $W$; for a piece $Q$ of a slice it is taken inside the slice. For data $\xi$ on $\partial W$ we write
$\PP^\xi_W$ for the Lipschitz law on $W$ with data $\xi$ on $\partial W$.

The following list states, for each exploration, what is fixed, what remains random, and which revealed vertices are adjacent to the random part.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Exploration & Fixed & Random & Revealed vertices next to it\\ \midrule
Switch, Lemma~\ref{ci:lem:explored} & $Y$ and all heights off its projection & $h$ on $Y$ & vertices of the last two fronts, all of height $c_{j+1}$\\[3pt]
Low region, Lemma~\ref{lem:factor} & $X$ and the heights on it & $h$ on the free vertices, independent in different components & vertices of $X$, of height $2$\\[3pt]
Ridges, Lemma~\ref{ci:lem:exp} & $X$, $\mathrm{Exp}$ and the heights on them & $h$ off $X\cup\mathrm{Exp}$ & vertices of $X$, of height $2$, and of $\mathrm{Exp}$, of height at most $k$\\[3pt]
Fences, Lemma~\ref{ci:lem:between} (starting again from $\mathcal{G}_X$, without $\mathrm{Exp}$) & $X$, all sets $E_T(W)$, $E_B(W')$ and the heights on them, such that $\mathcal{F}$ holds & $h$ on the domains $D^{x,y}$ of the good pairs, independent for different pairs & vertices of $X$, of height $2$, and of the sets $L_T(W)$, $L_B(W')$, of height at most $\tau$\\
\bottomrule
\end{tabular}
\end{center}
For one fence, the heights outside the free part $Q^\circ$ of its hull are then replaced by the data~\eqref{ci:eq:xi} on $\partial Q^\circ$: these are $2$ on $X$, and at most $k$ on the free vertices directly below $\mathrm{Bottom}(Q)$ and directly above $\mathrm{Top}(Q)$ (Lemmas~\ref{ci:lem:freepart} and~\ref{ci:lem:pushlow}).

\subsection{Crossings as curves}\label{ci:app:curves}

The \emph{curve} of a vertical crossing $\sigma$ of $\mathbb{L}$, with nn- or $*$-steps, is its polygonal arc together with the downward vertical ray from its first vertex, on
row $0$, and the upward vertical ray from its last vertex, on row $M-1$. By Theorem~\ref{thm:jordan} its complement in the plane has two
components; $\mathrm{Left}(\sigma)$ is the one that contains the points far to the left. For a $*$-path $W$ let $W^+$ be $W$ together with both
common neighbours of the ends of each of its diagonal steps. \steps{GB.S57.1}

\begin{lemma}[Crossings as curves]\label{ci:lem:curves}
Let $\sigma$, $\sigma'$, $\sigma''$ be vertical crossings of $\mathbb{L}$, each a $*$- or an nn-crossing.
\begin{enumerate}
\item[(a)] All vertices of $\mathbb{L}$ far to the left are in $\mathrm{Left}(\sigma)$, all those far to the right in $\mathrm{Right}(\sigma)$.
\item[(b)] An nn-connected set of vertices disjoint from $\sigma$ lies on one side of $\sigma$. An nn-neighbour of a vertex of $\mathrm{Left}(\sigma)$ is in $\mathrm{Left}(\sigma)$ or on $\sigma$; the same holds for the right side.
\item[(c)] If $\sigma<\sigma'$, then $\sigma'$ lies in $\mathrm{Right}(\sigma)$, $\mathrm{Left}(\sigma)\subset\mathrm{Left}(\sigma')$ and $\mathrm{Right}(\sigma')\subset\mathrm{Right}(\sigma)$, and $\sigma$ starts to the left of $\sigma'$. The relation $<$ is transitive. If the curves of $\sigma$ and $\sigma'$ are disjoint, exactly one of $\sigma<\sigma'$ and $\sigma'<\sigma$ holds.
\item[(d)] If $\sigma$ and $\sigma'$ have no common vertex and one of them is an nn-crossing, their curves are disjoint. The curves are also disjoint if both are $*$-crossings and $h\le a$ on one and $h\ge b$ on the other, where $h$ is $1$-Lipschitz and $b-a\ge2$.
\item[(e)] If $\sigma$ is an nn-crossing, every vertex of $\sigma\cup\mathrm{Right}(\sigma)$ is joined to the far right by an nn-path in $\sigma\cup\mathrm{Right}(\sigma)$.
\item[(f)] If $h$ is $1$-Lipschitz and $h\le a$ (or $h\ge b$) on a $*$-path $W$, then $h\le a+1$ (or $h\ge b-1$) on $W^+$, and $W^+$ is nn-connected.
\end{enumerate}
\steps{GB.S57.2}
\end{lemma}
\begin{proof}
(a) The line $y=-\frac12$ meets the curve once, on the downward ray, transversally. So its two ends lie in different components, and a vertex to the left (right) of the whole curve is joined to the left (right) end without meeting the curve.

(b) An nn-edge meets another nn-edge or a diagonal only at a lattice point, and the rays meet the rows of $\mathbb{L}$ only at vertices of $\sigma$. So an nn-edge whose ends are not on $\sigma$ does not meet the curve.

(c) The curve is the boundary of each of its two sides. So $\mathrm{Right}(\sigma')$ together with the curve of $\sigma'$ is connected; it does not meet the curve of $\sigma$, which lies in $\mathrm{Left}(\sigma')$, and it contains the far right. So it lies in $\mathrm{Right}(\sigma)$. This gives the first three claims, the third implying the second by taking complements, and transitivity follows. On the line $y=-\frac12$ the points of $\mathrm{Left}(\sigma')$ are those to the left of the start of $\sigma'$, which gives the claim on the starts. If the
curves are disjoint, $\sigma$ lies on one side of $\sigma'$. If this is the left side, $\sigma<\sigma'$; if it is the right side, the mirror image of the argument shows that $\sigma'$ lies in $\mathrm{Left}(\sigma)$. Both cannot hold.

(d) Two such arcs can meet only at a common vertex or at the centre of a plaquette of which both diagonals are used, one by each arc. The second case needs two $*$-crossings, and then the four corners of the plaquette carry nn-adjacent values $\le a$ and $\ge b$, which is impossible for $b-a\ge2$. Rays of the same direction lie on different vertical lines, because their ends are different vertices of one row; rays of opposite direction lie in $y\le0$ and in $y\ge M-1\ge1$; and a ray meets the rows $0,\dots,M-1$ only in the end of its own arc, which is not on the other arc. So the curves are disjoint.

(e) From the given vertex walk to the right along its row. If the walk does not meet $\sigma$ again, it reaches the far right on the right side. If it does, follow $\sigma$ to a vertex of largest abscissa and walk to the right from there.

(f) A common neighbour of the ends of a step is adjacent to both, and its height differs by at most $1$ from theirs.
\steps{GB.S57.2}
\end{proof}

\subsection{The multiplicity of the fold}\label{ci:app:count}

\begin{lemma}[Counting small sets of edges]\label{ci:lem:count}
Let $l>0$. The number of sets of at most $l$ edges of $O_{N,M}$ is at most $2^{l+2M}N^l$. Hence the map of Lemma~\ref{lem:fold}~(b) is at most $2\cdot4^{2M}(2N)^{4NM/L}$-to-one.
\steps{GB.S57.6}
\end{lemma}
\begin{proof}
Record first how many edges of the set lie in each of the $M$ rows and between each of the $M-1$ pairs of neighbouring rows. This is a sequence of $2M-1$ non-negative integers with sum at most $l$, and there are at most $\binom{\lfloor l\rfloor+2M-1}{2M-1}\le2^{l+2M}$ such sequences. Given the numbers, the positions can be chosen in at most $N^l$ ways,
since each of these $2M-1$ groups consists of $N$ edges. By the proof of Lemma~\ref{lem:fold}~(b), a preimage of a given class is determined by two sets $E_1$, $E_2$ of at most $l=2NM/L$ edges and one bit. So there are at most $2(2^{l+2M}N^l)^2=2\cdot4^{2M}(2N)^{2l}$ preimages, and $2l=4NM/L$.
\steps{GB.S57.6}
\end{proof}

For completeness we write out how the increments of $h$ are recovered in that proof. Let $I(v):=\lfloor(h(v)-a-1)/L\rfloor$ be the number of the monotone piece of $f_a$ on which $h(v)$ lies; $f_a$ falls on the pieces with even number and rises on those with odd number. The parity of $I$ is a function on the cylinder, since $I$ grows
by $2$ when $h$ grows by $2L$. $I$ changes exactly across the edges with heights $s,s+1$, $s\equiv a$ modulo $L$: from odd to even, upwards in $h$, if the edge is in $E_1$, and from even to odd if it is in $E_2$. So across an edge of $E_1$ the end with odd $I$ is the lower one, across an edge of $E_2$ the end with even $I$ is the lower one, and across every other edge the increment
of $h$ is that of $f_a\circ h$ multiplied by $-1$ if $I$ is even and by $+1$ if $I$ is odd. \steps{GB.S57.6}

\subsection{Exploring a chain of crossings}\label{ci:app:chain}

We prove Lemma~\ref{ci:lem:explored} and the three facts used in the proof of Proposition~\ref{prop:chain}. The exploration alternates between two kinds of clusters, and the only properties needed are collected in the
next lemma: just to the right of an explored cluster there is a front, which contains a new crossing.

\begin{lemma}[Fronts]\label{ci:lem:front}
Let $W$ be an nn-connected set of vertices of $\mathbb{L}$ that contains a vertical $*$-crossing $\kappa$ together with $\kappa^+$ and is bounded to the right. Let $A$ be the nn-component of $\mathbb{L}\setminus W$ that contains the far right, and let the \emph{right front} $\mathrm{Fr}$ of $W$ be the set of vertices of $A$ that are nn-adjacent to $W$. Then:
\begin{enumerate}
\item[(a)] every nn-neighbour of a vertex of $A$ is in $A$ or in $W$, and every nn-neighbour of a vertex of $A\setminus\mathrm{Fr}$ is in $A$;
\item[(b)] $A\subset\mathrm{Right}(\sigma)$ for every $*$- or nn-crossing $\sigma$ contained in $W$;
\item[(c)] $\mathrm{Fr}$ contains a vertical $*$-crossing;
\item[(d)] if $\sigma'$ is a vertical $*$-crossing with $\sigma'^+$ disjoint from $W$, and $\sigma<\sigma'$ for an nn-crossing $\sigma$ contained in $W$, then $\sigma'^+\subset A$.
\end{enumerate}
The mirror images of these statements hold for sets that are bounded to the left, with a left component and a \emph{left front}.
\steps{GB.S57.10}
\end{lemma}
\begin{proof}
(a) is the definition of a component and of the front. (b) $A$ is nn-connected, disjoint from $\sigma$, and contains the far right; use Lemma~\ref{ci:lem:curves}~(b).

(c) By (b) with $\sigma=\kappa$, $A$ contains nothing far to the left, and it contains everything far to the right. So it has finitely many boundary edges, and by (a) their ends in $A$ are exactly the vertices of $\mathrm{Fr}$. By Lemma~\ref{lem:parity}, applied to the complement of $A$, these ends contain a $*$-path from row $0$ to row $M-1$.

(d) The set $\sigma'^+$ is nn-connected and contains an nn-crossing $\sigma_1'$. It is disjoint from $\sigma\subset W$ and contains vertices of $\mathrm{Right}(\sigma)$, so $\sigma'^+\subset\mathrm{Right}(\sigma)$ and $\sigma<\sigma'_1$. Now $W$ is nn-connected, disjoint from $\sigma_1'$ and contains $\sigma$, so $W\subset\mathrm{Left}(\sigma_1')$. By Lemma~\ref{ci:lem:curves}~(e) a vertex of $\sigma_1'$ is joined to the far right inside $\sigma_1'\cup\mathrm{Right}(\sigma'_1)$, that is, without meeting $W$. So $\sigma'_1$ meets $A$, and the connected set $\sigma'^+\subset\mathbb{L}\setminus W$ lies in $A$.
\steps{GB.S57.10}
\end{proof}

\paragraph{The construction.} Let $k\ge2$, let $h$ have winding $0$, lifted to a $\theta$-invariant function on $\mathbb{L}$, with $h(\rho)=0$, $\rho=(0,0)$. Fix once and for all an enumeration of the finite $*$-paths of $\mathbb{L}$; ``the first'' crossing with some property refers to it. Recall that $c_i=0$ for even and $c_i=k$ for odd $i$.

Let $W_0$ be the nn-cluster of $\{h\le k-1\}$ that contains $\rho$, and let $g_0$ be the first vertical $*$-crossing that starts at $\rho$ and on which $h=0$; if there is none, the construction stops here, and no front and no further crossing is defined. For $i=0,1,\dots,j$, as long as $W_i$ is bounded to the right, let $\mathrm{Fr}_{i+1}$ be the right front of $W_i$ and $g_{i+1}$ the first vertical $*$-crossing in $\mathrm{Fr}_{i+1}$, and, if $i<j$, let $W_{i+1}$ be the nn-cluster containing $g_{i+1}$ of $\{h\ge1\}$ if $i+1$ is odd, and of $\{h\le k-1\}$ if $i+1$ is even.
Do the same to the left, starting again from $W_0$, with left fronts; this gives $\mathrm{Fr}_{-i-1}$, $g_{-i-1}$ and $W_{-i-1}$. Let $\mathcal{C}_j$ be the event that $g_0$ exists, that $W_0,\dots,W_j$ are bounded to the right and $W_0,W_{-1},\dots,W_{-j}$ to the left, and that $g_{j+1}<\theta g_{-j-1}$. Let $A_+$ be the right component of Lemma~\ref{ci:lem:front} for $W_j$, and $A_-$ the left component for $W_{-j}$. The unexplored region is
\begin{equation}\label{ci:eq:Y}
Y:=(A_+\setminus\mathrm{Fr}_{j+1})\cap\theta(A_-\setminus\mathrm{Fr}_{-j-1}).
\end{equation}

The construction makes sense, and it has the following properties, for all indices for which the objects exist:
\begin{equation}\label{ci:eq:greedy}
g_i^+\subset W_i\ (|i|\le j),\qquad h=c_i\ \text{on}\ \mathrm{Fr}_i\ (i\ne0)\ \text{and on}\ g_i,\qquad c_{i\pm1}\notin h(W_i),\qquad g_i<g_{i+1}.
\end{equation}
Indeed $h\le1\le k-1$ on $g_i^+$ if $c_i=0$ and $h\ge k-1\ge1$ if $c_i=k$, and $g_i^+$ is nn-connected; so $g_i^+\subset W_i$, and Lemma~\ref{ci:lem:front} applies to $W_i$. A vertex $v$ of the front of $W_i$ is adjacent to $W_i$ but not in it. If $W_i$ is a cluster of $\{h\le k-1\}$, then $h(v)\ge k$ and $h(v)\le(k-1)+1$, so $h(v)=k$; if it is a cluster of $\{h\ge1\}$, then $h(v)\le0$ and $h(v)\ge0$, so $h(v)=0$. Both times this is
$c_{i\pm1}$, a value that does not occur in $W_i$. Finally $g_{i+1}$ lies in $\mathrm{Right}(g_i)$ by Lemma~\ref{ci:lem:front}~(b), and the curves are disjoint because the heights differ by $k\ge2$. \steps{GB.S57.11}

\begin{proof}[Proof of Lemma~\ref{ci:lem:explored}, parts (a) and (b)]
On $\mathcal{C}_j$ the crossings are ordered as
\[
g_{-j-1}<g_{-j}<\dots<g_{j+1}<\theta g_{-j-1}<\theta g_{-j}<\cdots,
\]
and so on through all translates.

\emph{$Y$ is away from everything explored.} We claim that for $|i|\le j$ and $z\in\Z$ the set $\theta^z(W_i\cup\partial W_i)$ is disjoint from $Y$. By Lemma~\ref{ci:lem:front}~(b), $Y\subset\mathrm{Right}(g_j)\cap\mathrm{Left}(\theta g_{-j})$. For $i<j$, the set $W_i$ is nn-connected, contains $g_i$, and avoids $g_{i+1}$ because it omits the value $c_{i+1}$. So $W_i\subset\mathrm{Left}(g_{i+1})$ and
$W_i\cup\partial W_i\subset\mathrm{Left}(g_{i+1})\cup g_{i+1}$. As $g_{i+1}\le g_j$, this set does not meet $\mathrm{Right}(g_j)$, and neither do its translates by $\theta^z$, $z<0$. For $i=j$ and $z=0$ the claim is the definition of $A_+\setminus\mathrm{Fr}_{j+1}$; for $i=j$ and $z<0$ we use that $W_j\cup\partial W_j\subset\mathrm{Left}(g_{j+1})\cup g_{j+1}$ for the same reason and that $\theta^zg_{j+1}<g_{-j-1}<g_j$. The case $z\ge1$ is the mirror image.

\emph{$Y$ is finite and projects injectively.} It lies in $\mathrm{Right}(g_j)\cap\mathrm{Left}(\theta g_{-j})$, which contains only finitely many vertices of $\mathbb{L}$. For $z\le-1$, $\theta^zY\subset\mathrm{Left}(\theta^{z+1}g_{-j})$ and $\theta^{z+1}g_{-j}\le g_{-j}\le g_j$; so $\theta^zY$ misses $\mathrm{Right}(g_j)$ and hence $Y$. For $z\ge1$ translate back. No lift of $\rho$ is in $Y$, since $\rho\in W_0$.

\emph{Part (a).} Let $v\in Y$ and let $u$ be nn-adjacent to $v$ in $\mathbb{L}$. By Lemma~\ref{ci:lem:front}~(a), $u\in A_+$ and $u\in\theta A_-$. So if $u\notin Y$, then $u\in\mathrm{Fr}_{j+1}$ or $u\in\theta\mathrm{Fr}_{-j-1}$, where $h=c_{j+1}$. A vertex of the cylinder that is outside the projection of $Y$ and adjacent to it has a lift that is adjacent to a vertex of $Y$ and not in $Y$.

\emph{Part (b).} Let $h^*=h$ off the projection of $Y$. By the claim, $h^*=h$ on $W_0\cup\partial W_0$, so the cluster of $\{h^*\le k-1\}$ at $\rho$ is again $W_0$; the crossings that start at $\rho$ with height $0$ lie in this cluster, for $h$ and for $h^*$, so $g_0$ is the same, and so are the fronts $\mathrm{Fr}_{\pm1}$ and the crossings $g_{\pm1}$. By induction all $W_i$, $\mathrm{Fr}_i$ and $g_i$ are the same. The event $\mathcal{C}_j$ and the set $Y$ are defined through them.
\steps{GB.S57.11, GB.S57.12}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ci:lem:explored}, part (c)]
This part says that the greedy exploration finds a chain whenever there is one. The reason is that a crossing of the chain is a barrier for the clusters: $W_i$ cannot pass the crossing $\gamma_{i+1}$, on which the height is a value that $W_i$ omits.

We first note that for $j\le n-2$ the heights in $J_j$ and in $J_{j+1}$ differ from $c_{j+1}$ by at least $k\ge2$: for even $j$, $c_{j+1}=k$ and $J_j\subset[2k,\infty)$, $J_{j+1}\subset(-\infty,0]$; for odd $j$, $c_{j+1}=0$ and $J_j\subset(-\infty,-k]$, $J_{j+1}\subset[k,\infty)$. We refer to this as $(*)$.

\emph{Barriers.} Let $\gamma_{-j'}<\dots<\gamma_{j'}<\gamma'<\theta\gamma_{-j'}$ be a chain as in Definition~\ref{def:ridgeevents}~(2), with $j'\in\{j,j+1\}$. We claim that $W_i\subset\mathrm{Left}(\gamma_{i+1})$ for $0\le i<j'$, $i\le j$. The crossing $\gamma_0$ shows that $g_0$ exists. $W_0$ contains $\rho$, which is on $\gamma_0$ and hence in $\mathrm{Left}(\gamma_1)$, and omits the value $k$; so $W_0\subset\mathrm{Left}(\gamma_1)$.
Suppose the claim holds for $i$. Then $W_i$ is bounded to the right, and its front lies in $\mathrm{Left}(\gamma_{i+1})\cup\gamma_{i+1}$, hence in $\mathrm{Left}(\gamma_{i+2})$ if $i+2\le j'$. $W_{i+1}$ contains $g_{i+1}$, is nn-connected and omits the value $c_{i+2}$; so $W_{i+1}\subset\mathrm{Left}(\gamma_{i+2})$.

\emph{From $A_j$ to $Y$.} Let $j'=j$. By the claim, $\mathrm{Fr}_j$ (or $\rho$, if $j=0$) lies in $\mathrm{Left}(\gamma_j)\cup\gamma_j$, hence in $\mathrm{Left}(\gamma')$. $W_j$ contains $g_j$ and omits all heights of $J_j$, so $W_j\subset\mathrm{Left}(\gamma')$; in particular it is bounded to the right. Its front lies in $\mathrm{Left}(\gamma')\cup\gamma'$, and by $(*)$ in $\mathrm{Left}(\gamma')$. So $g_{j+1}<\gamma'$, and by the mirror image $\gamma'<\theta g_{-j-1}$. Hence $\mathcal{C}_j$ holds. The set $\gamma'^+$ is
disjoint from $W_j$, because its heights are at least $2k-1>k-1$ for even $j$ and at most $-k+1<1$ for odd $j$. $W_j$ contains an nn-crossing $\sigma$, found inside $g_j^+$, and $\sigma<\gamma'$. So $\gamma'\subset A_+$ by Lemma~\ref{ci:lem:front}~(d), and $\gamma'$ misses $\mathrm{Fr}_{j+1}$ by $(*)$. With the mirror image, $\gamma'\subset Y$.

\emph{From $Y$ to $A_j$.} Let $\mathcal{C}_j$ hold and let $\gamma'\subset Y$ be a vertical $*$-crossing with heights in $J_j$. Then $\gamma'\subset\mathrm{Right}(g_j)$, and the heights of $g_j$ and $\gamma'$ differ by at least $k\ge2$; so $g_j<\gamma'$, and in the same way $\gamma'<\theta g_{-j}$. The chain $g_{-j},\dots,g_j,\gamma'$ shows that $A_j(n,k)$ holds.

\emph{From $A_{j+1}$ to $Y$.} Let $j'=j+1$. By the claim with $i=j$, $W_j\subset\mathrm{Left}(\gamma_{j+1})$, so $W_j$ is bounded to the right, and its front lies in $\mathrm{Left}(\gamma_{j+1})\cup\gamma_{j+1}\subset\mathrm{Left}(\gamma')$. By $(*)$, $g_{j+1}<\gamma'$, and by the mirror image $\gamma'<\theta g_{-j-1}$. So $\mathcal{C}_j$ holds. Here $\gamma'^+$ has heights at most $1\le k-1$ for even $j$, and at least $k-1\ge1$ for odd $j$: if this nn-connected set met the cluster $W_j$, it would be contained in it,
while $\gamma'$ is disjoint from $W_j\subset\mathrm{Left}(\gamma')$. So $\gamma'^+$ is disjoint from $W_j$, and as before $\gamma'\subset Y$.

\emph{From $Y$ to $A_{j+1}$.} Let $\mathcal{C}_j$ hold and let $\gamma'\subset Y$ be a vertical $*$-crossing with heights in $J_{j+1}$. $W_j$ contains an nn-crossing $\sigma$, and $\gamma'\subset A_+\subset\mathrm{Right}(\sigma)$, so $\sigma<\gamma'$. $W_j$ is nn-connected and disjoint from $Y$, so $W_j\subset\mathrm{Left}(\gamma')$; its front lies in $\mathrm{Left}(\gamma')\cup\gamma'$, and by $(*)$ in $\mathrm{Left}(\gamma')$. Hence $g_{j+1}<\gamma'$, and by the mirror image $\gamma'<\theta g_{-j-1}$. The chain $g_{-j-1},\dots,g_{j+1},\gamma'$ shows that $A_{j+1}(n,k)$ holds.
\steps{GB.S57.13}
\end{proof}

It remains to connect the ends of the chain of events with $\mathcal{B}(\ell)$ and with $A(S,n,k)$.

\begin{lemma}[Intermediate values]\label{ci:lem:ivt}
Let $h$ be an integer-valued $1$-Lipschitz function on $\mathbb{L}$, let $\gamma^-<\gamma^+$ be vertical $*$-crossings with $h\le a$ on $\gamma^-$ and $h\ge b$ on $\gamma^+$, and let $a<\ell<b$ be integers. Then there is a vertical $*$-crossing on which $h=\ell$.
\steps{GB.S57.9}
\end{lemma}
\begin{proof}
Let $K$ be the $*$-cluster of $\{h\le\ell-1\}$ that contains $\gamma^-$. It has no vertex on $\gamma^+$, and none of its diagonal steps crosses one of $\gamma^+$, since the plaquette would carry nn-adjacent values $\le\ell-1$ and $\ge b\ge\ell+1$. So $K$ stays in $\mathrm{Left}(\gamma^+)$ and contains nothing far to the right. Let $A$ be the nn-component of $\mathbb{L}\setminus K$ that contains the far right. It is disjoint from $\gamma^-$, so it lies in $\mathrm{Right}(\gamma^-)$ and has finitely many boundary edges, all of which lead to $K$. Let $v\in A$ be the end of such an edge and $w\in K$ its
other end. Then $h(v)\le h(w)+1\le\ell$, and $h(v)\ge\ell$ because $v$ is adjacent to $K$ but not in $K$. So $h(v)=\ell$, and by Lemma~\ref{lem:parity} these ends contain a $*$-path from row $0$ to row $M-1$.
\steps{GB.S57.9}
\end{proof}

\begin{lemma}[First and last event]\label{ci:lem:firstlast}
\begin{enumerate}
\item[(a)] $\mathcal{B}(\ell')\subset\mathcal{B}(\ell)$ for $\ell'\ge\ell\ge2$.
\item[(b)] $\frac1N\PP[\mathcal{B}(nk)]\le\PP[A_0(n,k)]$ for $n\ge1$ and $nk\ge2$.
\item[(c)] $A_{n-1}(n,k)$ is contained in the union of the events $A(S,n,k)$ over at most $2^N$ sets $S$ of $2n$ vertices of row $0$ with $s_0=\rho$.
\end{enumerate}
\steps{GB.S57.15}
\end{lemma}
\begin{proof}
\emph{Lifting.} Let $\sigma,\sigma'$ be vertical $*$-crossings of the cylinder with $h=c$ on $\sigma$ and $|h-c|\ge2$ on $\sigma'$. Fix a lift $\tilde\sigma$ of $\sigma$. The curves of all lifts of $\sigma'$ are disjoint from that of $\tilde\sigma$; far-right lifts are to its right and far-left lifts to its left. Among the lifts of $\sigma'$ to the right of $\tilde\sigma$ let $\tilde\sigma'$ be the one whose start on row $0$ is left-most; it exists, because these lifts start to the right of the start of $\tilde\sigma$ (Lemma~\ref{ci:lem:curves}~(c)). The lift $\theta^{-1}\tilde\sigma'$ starts further to the left, so it is not to the right of $\tilde\sigma$; as the two curves are disjoint, $\theta^{-1}\tilde\sigma'<\tilde\sigma$, that is, $\tilde\sigma'<\theta\tilde\sigma$. Hence $\tilde\sigma<\tilde\sigma'<\theta\tilde\sigma$. No order between other lifts of $\sigma'$ is used.

(a) Let $\ell'>\ell$ and normalise the two heights to $0$ and $\ell'$. Lift the crossings such that the one with $h=0$ is on the left, and apply Lemma~\ref{ci:lem:ivt} with $0<\ell<\ell'$. The projection of the crossing obtained, together with the one of height $0$, shows $\mathcal{B}(\ell)$.

(b) On $\mathcal{B}(nk)$ let $s$ be the start of the lower crossing. So $\mathcal{B}(nk)$ is contained in the union over the $N$ vertices $s$ of row $0$ of the events that there are a vertical $*$-crossing that starts at $s$ and has constant height $h(s)$ and one of constant height $h(s)+nk$. By rotation invariance these events have the same probability. For $s=\rho$ the event is contained in $A_0(n,k)$ by the lifting argument.

(c) On $A_{n-1}(n,k)$ the starts of $\gamma_0,\gamma_1,\dots,\gamma_{n-1},\gamma',\theta\gamma_{-(n-1)},\dots,\theta\gamma_{-1}$ increase strictly from $(0,0)$ and stay to the left of $(N,0)$, the start of $\theta\gamma_0$. Their projections $s_0=\rho,s_1,\dots,s_{2n-1}$ are distinct and in cyclic order. The crossing number $i\le n-1$ has height $c_i$, and for $i\ge n+1$ it has height $c_{2n-i}=c_i$. Number $n$ is $\gamma'$ with heights in $J_{n-1}$, which is $[k,\infty)$ if $n$ is odd and $(-\infty,0]$ if $n$ is even. So $A(S,n,k)$ holds (the projection of a crossing of the lift may repeat vertices; it contains a vertical $*$-crossing with the same start, Section~\ref{ci:ssec:fold}), and $S\setminus\{\rho\}$ is a subset of
the other $N-1$ vertices of the row.
\steps{GB.S57.15}
\end{proof}

\subsection{The low region and the pieces}\label{ci:app:low}

\begin{lemma}[Choice of $X$]\label{ci:lem:X}
Let the parameters be as in Definition~\ref{def:params} and let $S$ maximise $\PP[A(S,n,k)]$. Then $\PP[A(S,n,k)]>0$, there is a set $X$ with $\PP[\mathcal{G}_X]>0$ that satisfies~\eqref{ci:eq:X}, and for every such $X$ all $s_{2i}$ lie in $X$ and all $s_{2x+1}$ are free. In particular the assumption~\eqref{geo:eq:H} of Section~\ref{sec:geo} is satisfied.
\steps{GB.S57.18}
\end{lemma}
\begin{proof}
Put $s'_i:=(\lfloor iN/(2n)\rfloor,0)$. Consecutive ones are at distance at least $\lfloor N/(2n)\rfloor\ge k$. Let $h(x,y)$ be the minimum of $k$ and the distance, on the cycle $\Z/N\Z$, from $x$ to the abscissae of $s'_0,s'_2,\dots,s'_{2n-2}$. This is a height function that equals $0$ on the columns of the $s'_{2i}$ and $k$ on those of the $s'_{2i+1}$. So
$\PP[A(S,n,k)]\ge\PP[A(S',n,k)]>0$. The existence of $X$ follows since $\PP[A(S,n,k)]=\sum_X\PP[A(S,n,k)\mid\mathcal{G}_X]\,\PP[\mathcal{G}_X]$. Now let $h_0\in A(S,n,k)\cap\mathcal{G}_X$. Then $h_0(s_{2i})\le0$, so $s_{2i}\in C(h_0)\subset X$; and $h_0(s_{2x+1})\ge k>2$, while $h_0\le2$ on $X$.
\steps{GB.S57.18}
\end{proof}

\begin{lemma}[The pieces exist]\label{ci:lem:cells}
The regions $\widetilde V_0,\dots,\widetilde V_{n-1}$ are distinct and crossed. For every $x$ and every ridge index $y$ the sets $U^{x,y}$, $Q^{x,y-1}$, $Q^{x,y}$, $Q^{x,y+1}$ exist and are not empty, and they are functions of $X$. Every nn-component of $U^{x,y}\cap\mathrm{Slice}_{y+1}$ that meets the highest row $T_y$ of the triple is valid, and so is every nn-component of $U^{x,y}\cap\mathrm{Slice}_{y-1}$ that meets the lowest row $B_y$.
\steps{GB.S57.21}
\end{lemma}
\begin{proof}
The first claim is contained in Lemma~\ref{lem:crossings}. If two of the regions coincided, a $*$-path of free vertices joining the two odd vertices would lift (plain path lifting) to a $*$-path of free vertices between lifts of both; but between lifts of two different odd vertices $s_{2x+1}$, $s_{2x'+1}$ there is a lift of an even one, and from it starts an nn-crossing contained in the lift of $X$; a $*$-path of free vertices cannot pass it. The triples and slices are bands, so $U^{x,y}$ and $Q^{x,y}$ exist by Theorem~\ref{thm:proper} and Proposition~\ref{prop:Qdomains}.

Let $W$ be an nn-component of $U^{x,y}\cap\mathrm{Slice}_{y+1}$ that meets $T_y$. Since $U^{x,y}$ is a component of $\widetilde V_x\cap\mathrm{Triple}_y$, $W$ is a domain of $\widetilde V_x\cap\mathrm{Slice}_{y+1}$. The connected set $U^{x,y}$ also meets $B_y$. A path in $U^{x,y}$ from $W$ to $B_y$ leaves $\mathrm{Slice}_{y+1}$ for the first time through its lowest row, and up to then it stays in $W$. So $W$ meets both rows and is valid. Since $U^{x,y}$ meets $T_y$, there is such a $W$, and $Q^{x,y+1}$ is not empty. For $y-1$ reflect.
\steps{GB.S57.21}
\end{proof}

\subsection{One fence}\label{ci:app:fences}

This section proves the statements on the exploration of the ridges and Lemma~\ref{ci:lem:onefence}. Throughout, $X$ is fixed as in Lemma~\ref{ci:lem:X}, and $\tau=\lfloor(1-c_0)k\rfloor\ge3$. By Lemma~\ref{lem:factor}~(a), $h\le2\le\tau$ on $X$ for every $h\in\mathcal{G}_X$.

\begin{lemma}[Revealing the ridges]\label{ci:lem:exp}
For every $x$ and every ridge index $y$ let $\mathrm{Exp}^{x,y}$ be the union of the nn-clusters, inside the hull of $Q^{x,y}$, of $\{h\le k-1\}$ that contain a vertex of the left layer, together with all vertices of the hull that are nn-adjacent to them. Let $\mathrm{Exp}$ be the union of the $\mathrm{Exp}^{x,y}$, with the heights on it. Given $\mathcal{G}_X$:
\begin{enumerate}
\item[(a)] whether $\mathrm{Exp}$ takes a given value $e$ depends only on $h$ on $X\cup e$; all heights on $\mathrm{Exp}$ are at most $k$; and $\mathrm{Exp}$ is contained in the slices $\mathrm{Slice}_y$, $y$ a ridge index;
\item[(b)] $\mathcal{R}^{x,y}$ holds if and only if $\mathrm{Exp}^{x,y}$ contains no nn-path with $h\le k-1$ from the left to the right layer. So $\mathcal{R}$ is a function of $\mathrm{Exp}$;
\item[(c)] given also $\mathrm{Exp}=e$, a value of positive probability, the law of $h$ off $X\cup e$ is the Lipschitz law with data $2$ on $X$ and the revealed heights, which are at most $k$, on $e\setminus X$.
\end{enumerate}
\steps{GB.S57.26, GB.S57.27}
\end{lemma}
\begin{proof}
(a) The hulls and layers are functions of $X$, and the clusters are found by looking only at their vertices and the neighbours of these. A vertex added to a cluster has $h\ge k$ and a neighbour with $h\le k-1$, so $h=k$. A hull is contained in its slice.

(b) Call a vertex of the hull low if $h\le k-1$ and high otherwise. The layers and $\partial Q^{x,y}$ are in $X$ (Lemma~\ref{geo:lem:layer}), hence low. So there is a low barrier if and only if the clusters attached to the left layer reach the right layer. If there is none, there is a high passage by the hull dichotomy (Lemma~\ref{lem:hulldichotomy}), and by its part (iii), as $k\ge4$ and $Q^{x,y}$ is a single domain, the passage lies in $Q^{x,y}$; so $\mathcal{R}^{x,y}$ holds. Conversely, on $\mathcal{R}^{x,y}$ there is a high passage, and then no low barrier.

(c) This is Lemma~\ref{lem:factor}~(d) with $E=X\cup e$.
\steps{GB.S57.26, GB.S57.27}
\end{proof}

By (b), $\PP[\mathcal{F}\mid\mathcal{R}\cap\mathcal{G}_X]$ is the average of $\PP[\mathcal{F}\mid\mathcal{G}_X,\mathrm{Exp}=e]$ over the values $e$ on which $\mathcal{R}$ holds, which was used in the proof of Lemma~\ref{lem:fences}. We now fix a fence piece $Q\in\{Q^{x,y-1},Q^{x,y+1}\}$ of a good pair $(x,y)$ and a value $e$ of $\mathrm{Exp}$ of positive
probability. The slice of $Q$ has the rows $\mathrm{lo},\dots,\mathrm{hi}$. It is not the slice of a ridge index, so the hull $\overline Q$ is disjoint from $e$. Recall that $\mathcal{D}^Q$ is the existence of a low barrier in $\overline Q$, with ``low'' meaning $h\le\tau$. A $*$-path with $h\ge\tau+1$ in a component of $Q$, from the lowest to the highest row of the slice, would be a high passage of the hull. So $\mathcal{D}^Q\subset\mathcal{F}^Q$ on $\mathcal{G}_X$.
\steps{GB.S57.26, GB.S57.28}

The \emph{free part} $Q^\circ:=\overline Q\setminus X$ of the hull is the domain in which the fence has to be built. Its boundary $\partial Q^\circ$, taken here in all rows of the cylinder, has a simple structure.

\begin{lemma}[The boundary of the free part]\label{ci:lem:freepart}
Let $S_b$ be the set of vertices directly below $\mathrm{Bottom}(Q)$, on row $\mathrm{lo}-1$, and $S_t$ the set of those directly above $\mathrm{Top}(Q)$, on row $\mathrm{hi}+1$.
\begin{enumerate}
\item[(a)] $Q^\circ$ is not empty, is disjoint from $X\cup e$, and its lift projects injectively to the cylinder.
\item[(b)] $\partial Q^\circ$ consists of vertices of $X$, on which $h=2$ for every $h\in\mathcal{G}_X$, and of free vertices in $S_b\cup S_t$.
\item[(c)] $S_b$ and $S_t$ are intervals of at most $\lfloor\delta r\rfloor$ vertices, and the end vertices of $\mathrm{Bottom}(Q)$ and $\mathrm{Top}(Q)$ lie in $X$.
\item[(d)] Let $c$ be the vertex set of an nn-path in $\overline Q$ from the left to the right layer. Every nn-component of $c\cap(Q^\circ\cup\partial Q^\circ)$ contains a vertex of $X\cap\partial Q^\circ$.
\end{enumerate}
\steps{GB.S57.29}
\end{lemma}
\begin{proof}
(a) $Q$ is not empty and free, and it is contained in the hull. The hull is disjoint from $e$, and it projects injectively by Theorem~\ref{thm:hullsdisjoint}.

(b) Let $w\in\partial Q^\circ$ be adjacent to $v\in Q^\circ$. If $w\in X$, it has a free neighbour, so $h(w)=2$ by Lemma~\ref{lem:factor}~(a). If $w$ is free, it is not in the hull. If it were in the rows of the slice, it would be outside the hull in the slice, and $v$, a vertex of the hull adjacent to it, would be in $X$ by Lemma~\ref{geo:lem:layer}: a contradiction. So $w$ is on row $\mathrm{lo}-1$ below $\mathrm{Bottom}(Q)$ or on row $\mathrm{hi}+1$ above $\mathrm{Top}(Q)$.

(c) The rows of the hull are intervals by Lemma~\ref{lem:hullrows}, and they are short because $Q$ is tight. The vertex next to an end of $\mathrm{Bottom}(Q)$ on its row is outside the hull, so the end is in $X$ by Lemma~\ref{geo:lem:layer}; the same holds for $\mathrm{Top}(Q)$.

(d) The ends of the path are in the layers, hence in $X$. If the component contains a vertex of $Q^\circ$, follow the path from there to the first vertex not in $Q^\circ$. It is in the hull, hence in $X$, and adjacent to $Q^\circ$. If the component contains no vertex of $Q^\circ$, it consists of vertices of the hull in $\partial Q^\circ$, and these are in $X$.
\steps{GB.S57.29}
\end{proof}

Let $d$ be the graph distance in the graph induced on $Q^\circ\cup\partial Q^\circ$, with $d=\infty$ between different components, and put
\begin{equation}\label{ci:eq:xi}
\xi(v):=\min\Bigl(k,\ 2+\min_{w\in X\cap\partial Q^\circ}d(v,w)\Bigr),\qquad v\in\partial Q^\circ .
\end{equation}
Among the data admissible on the graph induced on $Q^\circ\cup\partial Q^\circ$, these are the largest on $\partial Q^\circ$ that are at most $k$ and equal to $2$ on $X$. %
 The next lemma is the first inequality of~\eqref{ci:eq:fencechain}; it is the analogue of \cite[(4.6)]{DKMO}, where two units of height are lost. In it, and below, the vertices of $X$ in the hull count as low.

\begin{lemma}[Pushing for low heights]\label{ci:lem:pushlow}
$\PP[\mathcal{D}^Q\mid\mathcal{G}_X,\mathrm{Exp}=e]\ge\PP^{\xi}_{Q^\circ}[\mathcal{D}^Q]$.
\steps{GB.S57.30}
\end{lemma}

The idea is that of Proposition~\ref{prop:push}, applied to $g:=k-h$: a fence is a path on which $g$ is large, so forcing $|g|$ to be as small as possible on $\partial Q^\circ$ makes it less likely. We cannot quote the proposition, because the trace of a path on $Q^\circ\cup\partial Q^\circ$ may be disconnected. Lemma~\ref{ci:lem:freepart}~(d) replaces connectedness: every part of the trace touches $X$, where $g$ is positive.

\begin{proof}
Let $\mu$ be the law of Lemma~\ref{ci:lem:exp}~(c), $D'$ the set of vertices off $X\cup e$, and $B'=\partial D'$ the set of its data vertices. On $B'$ we have $g\ge0$, and $g=k-2>0$ on $X\cap B'$. Every vertex of $\partial Q^\circ$ is in $D'\cup B'$, and those in $X$ are in $B'$. For an nn-path in the hull from the left to the right layer let $c$ be its vertex set and $c^*:=c\cap(Q^\circ\cup\partial Q^\circ)$. The vertices of $c$ outside $c^*$ are in $X$, hence low. So, with $\kappa:=k-\tau\ge1$,
\[
\mathcal{D}^Q=\{\text{there is a path as above with }g\ge\kappa\text{ on }c^*\}.
\]
Let $|\mathcal{D}|$ be the same event for $|g|$ in place of $g$.

\emph{The sign.} The two events coincide. Indeed, if $|g|\ge\kappa\ge1$ on $c^*$, then $g$ has a constant sign on each nn-component of $c^*$, because a $1$-Lipschitz integer function cannot change sign without a zero; and each component contains a vertex of $X$, where $g>0$.

\emph{Forcing $|g|$ down.} Let $d'$ be the distance in the graph induced on $D'\cup B'$, and put
\[
\zeta(v):=\max\Bigl(0,\ \max_{w\in B'}\bigl(g(w)-d'(v,w)\bigr)\Bigr).
\]
Then $|g|\ge\zeta$ for every admissible $g$, and $\zeta$ is itself admissible. So the event
\[
\mathcal{Z}:=\{|g|=\zeta\text{ on }\partial Q^\circ\}=\{|g|\le\zeta\text{ on }\partial Q^\circ\}
\]
is decreasing in $|g|$ and has positive probability. The data of $g$ are non-negative and $t\le2^{-1/2}$, so positive association for $|g|$ (Proposition~\ref{prop:absfkg}) gives $\mu(|\mathcal{D}|)\ge\mu(|\mathcal{D}|\mid\mathcal{Z})$.

\emph{Back to $h$.} On $\mathcal{Z}$ we have $g=\zeta$ on $\partial Q^\circ$: where $\zeta\ge1$, the maximum gives $g\ge\zeta>0$, and where $\zeta=0$, $g=0$. So $\mathcal{Z}=\{h=k-\zeta\text{ on }\partial Q^\circ\}$. By the Markov property (Proposition~\ref{prop:markov}), $\mu(\mathcal{D}^Q\mid\mathcal{Z})=\PP^{k-\zeta}_{Q^\circ}[\mathcal{D}^Q]$.

\emph{Comparison of data.} On $X\cap\partial Q^\circ$ both $k-\zeta$ and $\xi$ equal $2$. At any other $v\in\partial Q^\circ$ we have $\zeta(v)\ge\max_{w\in X\cap\partial Q^\circ}(k-2-d'(v,w))$ and $\zeta(v)\ge0$, and $d'\le d$; so $k-\zeta(v)\le\xi(v)$. Since $\mathcal{D}^Q$ is decreasing in $h$, the comparison of data in Proposition~\ref{prop:fkg} gives $\PP^{k-\zeta}_{Q^\circ}[\mathcal{D}^Q]\ge\PP^{\xi}_{Q^\circ}[\mathcal{D}^Q]$.
\steps{GB.S57.30}
\end{proof}

\paragraph{From the absence of a fence to a high path.} Let $\mathcal{H}^Q$ be the event that there is an nn-path $\gamma$ in $Q^\circ$ from a vertex of $\mathrm{Bottom}(Q)$ to a vertex of $\mathrm{Top}(Q)$ such that $h\ge\tau-1$ on $\gamma$ and on the two vertices $v_b\in S_b$, $v_t\in S_t$ directly below its first and directly above its last vertex. These two extra vertices are the reason why the paths can be compared with those of a strip whose data are given on the rows $\mathrm{lo}-1$ and $\mathrm{hi}+1$.

\begin{lemma}[No fence, high path]\label{ci:lem:primal}
$\PP^{\xi}_{Q^\circ}[\mathcal{D}^Q]\ge1-\PP^{\xi}_{Q^\circ}[\mathcal{H}^Q]$.
\steps{GB.S57.31}
\end{lemma}
\begin{proof}
By the hull dichotomy, if $\mathcal{D}^Q$ fails there is a $*$-path with $h\ge\tau+1$ in the hull from $\mathrm{Bottom}(Q)$ to $\mathrm{Top}(Q)$. As $X$ is low, it lies in $Q^\circ$. Let $c$ be a common neighbour of the ends $u,w$ of a diagonal step. If $c$ were in $X$, it would be in $\partial Q^\circ$, with height $2$, while $h(c)\ge h(u)-1\ge\tau\ge3$. So $c$ is free. It is in the row of $u$ or of $w$, and it is in the hull, since otherwise $u$ would be in $X$ by Lemma~\ref{geo:lem:layer}. So $c\in Q^\circ$ and $h(c)\ge\tau$.
Adding these corners we obtain an nn-path $\gamma$ in $Q^\circ$ from $\mathrm{Bottom}(Q)$ to $\mathrm{Top}(Q)$ with $h\ge\tau$. The vertices $v_b$ and $v_t$ are adjacent to its ends and not in the hull; so they are in $\partial Q^\circ$, and $h\ge\tau-1$ there. Hence $\mathcal{H}^Q$ holds.
\steps{GB.S57.31}
\end{proof}

\paragraph{Comparison with a strip.} We work in the lift. Let $\mathrm{Strip}:=\Z\times\{\mathrm{lo}-1,\dots,\mathrm{hi}+1\}$, a strip of height $r+1$, and put on its two boundary rows the data
\[
\hat\xi(v):=\min\bigl(k,\ 2+\text{distance from $v$, along its row, to the complement of the slit}\bigr),
\]
the slits being $S_b$ on the lower and $S_t$ on the upper row.

\begin{lemma}[The strip data dominate]\label{ci:lem:dominate}
The data $\hat\xi$ are admissible. Let $\hat\zeta$ be the least height function on $\mathrm{Strip}$ that is at least $2$ and equal to $\hat\xi$ on the two rows. Then $Q^\circ\cup\partial Q^\circ\subset\mathrm{Strip}$, $Q^\circ$ does not meet the two boundary rows, and $\xi\le\hat\zeta$ on $\partial Q^\circ$.
\steps{GB.S57.32}
\end{lemma}
\begin{proof}
$\hat\xi$ is $1$-Lipschitz along each row with values in $[2,k]$, and the rows are at distance $r+1>k$; so $\hat\xi$ is admissible, and $\hat\zeta(x)=\max(2,\max_v(\hat\xi(v)-d_{\mathrm{Strip}}(x,v)))$ as in~\eqref{tl:eq:minext}, where $d_{\mathrm{Strip}}$ is the graph distance of $\mathrm{Strip}$; below, $d$ is again the distance in $Q^\circ\cup\partial Q^\circ$. $Q^\circ$ is in the rows $\mathrm{lo},\dots,\mathrm{hi}$. On $X\cap\partial Q^\circ$, $\xi=2\le\hat\zeta$. The other vertices of $\partial Q^\circ$ are in $S_b\cup S_t$ by Lemma~\ref{ci:lem:freepart}~(b). Let $v\in S_b$ be one of them; the case of $S_t$ is the same after reflection. The only neighbour of $v$ in the rows of the slice is the vertex $u$ above it, so $u\in Q^\circ$. Walk from $u$
along row $\mathrm{lo}$ towards the nearer end of $\mathrm{Bottom}(Q)$. This end is in $X$; let $w$ be the first vertex of $X$ on the way. The vertices before $w$ are in $Q^\circ$, so $w\in X\cap\partial Q^\circ$ and $d(v,w)\le1+i$, where $i$ is the number of steps from $u$ to $w$. If $v$ has distance $i'$ from the nearer end of $S_b$, then $i\le i'$, and
\[
\xi(v)\le\min(k,\,2+1+i)\le\min(k,\,2+(i'+1))=\hat\xi(v)=\hat\zeta(v),
\]
because the distance of $v$ to the complement of the slit is $i'+1$.
\steps{GB.S57.32}
\end{proof}

\begin{lemma}[Pushing to the strip]\label{ci:lem:tostrip}
$\PP^{\xi}_{Q^\circ}[\mathcal{H}^Q]\le\PP^{\hat\xi}_{\mathrm{Strip}}[\mathcal{H}^Q]$.
\steps{GB.S57.33}
\end{lemma}
\begin{proof}
The free part and its edges, including those to $\partial Q^\circ$, are the same in the cylinder and in the lift. For the vertices this is Lemma~\ref{ci:lem:freepart}~(a). For the edges let $\widetilde v$ be the lift, in the lifted hull, of a vertex $v\in Q^\circ$. An edge $vw$ of the cylinder has exactly one lift $\widetilde v\widetilde w$ at $\widetilde v$, and $\widetilde w$ lies on the row of $w$ and is free if and only if $w$ is. If $\widetilde w$ is free and in the rows of the slice, it is in the lifted hull, since otherwise $\widetilde v$ would be in $X$ by Lemma~\ref{geo:lem:layer}; so $\widetilde w$ is the lift of a vertex of $Q^\circ$, that is, $w\in Q^\circ$. In all other cases $w\in X$ or $w$ is outside the rows of the slice, and neither $w$ is in $Q^\circ$ nor $\widetilde w$ in its lift. So the edges with an end in $Q^\circ$ correspond one to one to those with an end in its lift, and boundary vertices correspond to boundary vertices. An edge with both ends in the boundary contributes only a constant factor to the weight. If a vertex of the cylinder has two lifts in the lifted boundary, both carry the same datum, and the bound of Lemma~\ref{ci:lem:dominate}, which was shown along paths in the lift, holds at each of them. Since $\mathcal{H}^Q$ is increasing, comparison of data gives $\PP^\xi_{Q^\circ}[\mathcal{H}^Q]\le\PP^{\hat\zeta}_{Q^\circ}[\mathcal{H}^Q]$, with data $\hat\zeta|_{\partial Q^\circ}$.

Let $\mathrm{Box}$ be the part of $\mathrm{Strip}$ in the columns $|x|\le w$, with $w$ so large that $Q^\circ\cup\partial Q^\circ$, $S_b$ and $S_t$ are in the columns $|x|\le w-k$. Give it the data $\hat\xi$ on the two rows and $2$ on the two outer columns. The least extension of these data that is at least $2$ is $\hat\zeta$. We apply Proposition~\ref{prop:push} in $\mathrm{Box}$ with $m=2$, with $B$ the set of the vertices of $\mathrm{Box}$ on its two rows and its two outer columns, $B'=B\cup\partial Q^\circ$ (the vertices of $\partial Q^\circ$ are outside $Q^\circ$ and inside $\mathrm{Box}$), threshold $\tau-1>2$, and the sets $\gamma\cup\{v_b,v_t\}$ of the definition of
$\mathcal{H}^Q$. These sets are nn-connected, and each contains $v_b\in B$; so the factor $2$ is absent. With the Markov property, $\PP^{\hat\zeta}_{Q^\circ}[\mathcal{H}^Q]\le\PP^{\hat\xi,2}_{\mathrm{Box}}[\mathcal{H}^Q]$. As $w\to\infty$ the right side converges to the strip probability by Proposition~\ref{prop:strip}, since $\mathcal{H}^Q$ depends on finitely many vertices.
\steps{GB.S57.33}
\end{proof}

\begin{lemma}[The threshold]\label{ci:lem:threshold}
Inequality~\eqref{ci:eq:threshold}, $\lfloor(1-c_0)k\rfloor-2\ge\lceil(1-c')(k-1)\rceil$ with $c_0=c'/2$, holds for every integer $k\ge1961$, and it fails for $k=1960$.
\steps{GB.S57.34}
\end{lemma}
\begin{proof}
The left side is greater than $(1-c_0)k-3$, and the right side is less than $(1-c')(k-1)+1$. The difference of these bounds is $c'k/2-3-c'$, which is positive for $k>2(3+c')/c'=2941.9\ldots$. For the remaining values of $k\ge1961$ the inequality, and at $k=1960$ its failure, were verified (all $k\le20\,000$ were examined; the last $k$ at which it fails is $1960$) by a computation in exact rational arithmetic. It uses the bracket $0.00204086725887<c'<0.00204086725888$, which follows from the signs of the decreasing function $(1-c)^4-486c$, whose zero is $c'$, at the two ends. Each of the two rounded expressions is a monotone function of $c'$, and for every $k\le20\,000$ each of them has the same value at both ends of the bracket; so this is its value at $c'$. At $k=1960$ the two sides are $1955$ and $1956$, at $k=1961$ both are $1956$.
\steps{GB.S57.34}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ci:lem:onefence}]
By Lemmas~\ref{ci:lem:pushlow}, \ref{ci:lem:primal} and~\ref{ci:lem:tostrip} it is enough that $\PP^{\hat\xi}_{\mathrm{Strip}}[\mathcal{H}^Q]\le1-c'$. Subtract $1$ from all heights and put $K:=k-1$. The data become $\min(K,1+\mathrm{dist})$, which are the data of Proposition~\ref{prop:slits} for the slits $S_b$ and $S_t$ in a strip of height $r+1$, and $\mathcal{H}^Q$ becomes a subset of the event that $S_b$ and $S_t$ are connected in the strip by an nn-path with heights at least $\tau-2$. Each slit is contained in an interval of
$\lfloor\delta(r+1)\rfloor+1$ vertices; enlarging the slits raises the data and enlarges the event, so by comparison of data (Proposition~\ref{prop:striptools}) we may assume that the slits are such intervals, at an arbitrary offset. Proposition~\ref{prop:slits} requires $K\ge\max(9,1/c')$, which holds since $1/c'<490$ and $K\ge1960$ (the height $n_{\mathrm s}:=r+1$ of the strip satisfies $n_{\mathrm s}>2k/\eta\ge K$), and a threshold of at least $\lceil(1-c')K\rceil$, which $\tau-2$ satisfies by Lemma~\ref{ci:lem:threshold}. It gives the bound $1-c'$. This corresponds to
\cite[(4.7)]{DKMO}.
\steps{GB.S57.35}
\end{proof}

\subsection{One ridge}\label{ci:app:ridges}

We now carry out the two parts of the proof of Lemma~\ref{lem:ridges}: the exploration of the fences, which separates the ridge pieces, and the bound for one of them.

\paragraph{Revealing the fences.} Let $\mathrm{High}:=\{h\ge\tau+1\}$ and let $(x,y)$ be a good pair. For a component $W$ of the upper fence piece $Q^{x,y+1}$ let $H_T(W)$ be the union of the $*$-components of $W\cap\mathrm{High}$ that meet the highest row $T_y$ of the triple. Let $L_T(W)$ be the set of the vertices of $W\setminus H_T(W)$ that are $*$-adjacent to $H_T(W)$ or lie on the row $T_y$. Put $E_T(W):=H_T(W)\cup L_T(W)$. For a component $W'$ of the lower fence piece $Q^{x,y-1}$ define $E_B(W')=H_B(W')\cup L_B(W')$ in the same way from the lowest
row $B_y$ of the triple. Let $D^{x,y}$ be the nn-component that contains $Q^{x,y}$ of $U^{x,y}$ minus all sets $E_T(W)$ and $E_B(W')$. This is well defined, because $Q^{x,y}$ is nn-connected and lies in $\mathrm{Slice}_y$, while the removed sets lie in the two other slices.
\steps{GB.S57.37, GB.S57.39}

\begin{lemma}[Between the fences]\label{ci:lem:between}
\begin{enumerate}
\item[(a)] Whether $E_T(W)$ takes a given value, with given heights on it, depends only on $h$ on this set; $h\le\tau$ on $L_T(W)$; and $W$ contains no $*$-path of $\mathrm{High}$ from the lowest to the highest row of its slice if and only if $H_T(W)$ does not meet the lowest row. The same holds for $E_B$, with the highest row. So $\mathcal{F}$ is a function of the sets $E_T$, $E_B$ and their heights.
\item[(b)] On $\mathcal{F}\cap\mathcal{G}_X$ every vertex of $\partial D^{x,y}$ is in $X$, in some $L_T(W)$ or in some $L_B(W')$; so its height is at most $\tau$. $D^{x,y}$ contains no vertex of the rows $B_y$ and $T_y$.
\item[(c)] Given $\mathcal{G}_X$ and all sets $E_T$, $E_B$ of all good pairs with their heights, on $\mathcal{F}$, the domains $D^{x,y}$ of the good pairs are determined and pairwise disjoint, and the restrictions of $h$ to them are independent with laws $\PP^{\zeta}_{D^{x,y}}$, where $\zeta\le\tau$ are the heights on $\partial D^{x,y}$.
\end{enumerate}
\steps{GB.S57.38, GB.S57.39, GB.S57.40}
\end{lemma}
\begin{proof}
(a) The search for $H_T(W)$ starts on the row $T_y$, moves through $\mathrm{High}$ by $*$-steps, and looks only at vertices of $E_T(W)$. A vertex of $\mathrm{High}$ that is $*$-adjacent to $H_T(W)$, or lies on the row $T_y$, belongs to $H_T(W)$. A path as in the claim lies in one $*$-component of $W\cap\mathrm{High}$, and this component meets $T_y$; conversely a component that meets both rows contains such a path.

(b) \emph{Rows.} A vertex of $U^{x,y}$ on the row $T_y$ is in a valid component $W$ of $U^{x,y}\cap\mathrm{Slice}_{y+1}$ by Lemma~\ref{ci:lem:cells}, and $E_T(W)$ contains all vertices of $W$ on this row. So it is not in $D^{x,y}$. The same holds for $B_y$. \emph{Boundary.} Let $v\in D^{x,y}$ and let $w\notin D^{x,y}$ be adjacent to $v$. If $w\in X$, then $h(w)=2\le\tau$. Otherwise $w$ is free and hence in the same region $\widetilde V_x$. As $v$ is not on the rows $B_y$, $T_y$, $w$ is in the triple, and so in
$U^{x,y}$. Therefore $w$ is in a removed set, say in $E_T(W)$. Suppose that $w\in H_T(W)$. If $v\in W$, then $v$ is in $H_T(W)$ or adjacent to it, so $v\in E_T(W)$: a contradiction. If $v\notin W$, then $v$ is not in $\mathrm{Slice}_{y+1}$, for otherwise it would be in the component $W$ of $w$; so $w$ is on the lowest row of $\mathrm{Slice}_{y+1}$, and $H_T(W)$ meets this row. By (a), $\mathcal{F}$ fails. So $w\in L_T(W)$, and $h(w)\le\tau$.

(c) By (a), the event that all these sets and heights take given values depends only on the heights on their union $E$; so Lemma~\ref{lem:factor}~(d) applies to $X\cup E$. The domains $D^{x,y}$ are functions of $X$ and $E$. For different $y$ they lie in different triples, for the same $y$ and different $x$ in different regions. $D^{x,y}$ is disjoint from $E$: the sets of its own pair were removed, and those of other pairs are in other regions or triples. By (b) all neighbours of $D^{x,y}$ are in $X\cup E$. So $D^{x,y}$ is a component of the complement of $X\cup E$, and Lemma~\ref{lem:factor}~(d) gives the claim.
\steps{GB.S57.20, GB.S57.24, GB.S57.38, GB.S57.39, GB.S57.40}
\end{proof}

\begin{lemma}[One ridge]\label{ci:lem:oneridge}
Let $(x,y)$ be a good pair and $\zeta\le\tau$ data on $\partial D^{x,y}$ as in Lemma~\ref{ci:lem:between}~(c). Then $\PP^\zeta_{D^{x,y}}[\mathcal{R}^{x,y}]\le2p_{k,r}$. The event $\mathcal{R}^{x,y}$ depends only on the heights in $Q^{x,y}\subset D^{x,y}$.
\steps{GB.S57.41, GB.S57.42}
\end{lemma}
\begin{proof}
Write $D=D^{x,y}$, and let $\mathrm{lo}=yr$ and $\mathrm{hi}=(y+1)r-1$ be the first and last row of $\mathrm{Slice}_y$.

The last claim holds by definition.

\emph{Constant data.} Put $K:=k-1-\tau$. This is an integer with $K\ge c_0k-1$, and $K\ge2$ because $c_0k\ge1961\,c_0>2$. The event $\mathcal{R}^{x,y}$ is increasing, so we may raise the data to the constant $\tau$:
$\PP^\zeta_D[\mathcal{R}^{x,y}]\le\PP^\tau_D[\mathcal{R}^{x,y}]$.

\emph{A nearest-neighbour path.} We show that under $\PP^\tau_D$ the event $\mathcal{R}^{x,y}$ is contained in the event that there is an nn-path in $Q^{x,y}$ from row $\mathrm{lo}$ to row $\mathrm{hi}$ with $h\ge k-1$. Take a $*$-path of $\{h\ge k\}$ in $Q^{x,y}$ from row $\mathrm{lo}$ to row $\mathrm{hi}$, and let $v$ be a common nn-neighbour of the ends $u$, $w$ of one of its diagonal steps. The vertex $v$ is in the row of $u$ or of $w$, so in $\mathrm{Slice}_y$, and it is nn-adjacent to $u$ in the domain $Q^{x,y}$; so $v$ is in $Q^{x,y}$ or in $X$. If $v$ were in $X$, it would be outside $D$ (the vertices of $D$ are free) and nn-adjacent to $u$ in $D$, so it would be in $\partial D$, with $h(v)=\tau$; but $h(v)\ge k-1=\tau+K>\tau$ by the Lipschitz condition. So $v$ is in $Q^{x,y}$, with $h(v)\ge k-1$. Adding all these vertices $v$ to the $*$-path gives an nn-path as claimed.

Subtracting $\tau$, we get
\[
\PP^\zeta_D[\mathcal{R}^{x,y}]\le\PP^0_D\bigl[\text{there is an nn-path in $Q^{x,y}$ from row $\mathrm{lo}$ to row $\mathrm{hi}$ with $h\ge K$}\bigr].
\]

\emph{Comparison with a strip.} No region wraps around the cylinder (Lemma~\ref{lem:crossings}), so $D$ can be viewed in the lift. Let $\mathrm{Strip}_y$ consist of the rows $(y-1)r,\dots,(y+2)r$, with data $0$ on its two boundary rows. By Lemma~\ref{ci:lem:between}~(b), $D$ is contained in the rows $(y-1)r+1,\dots,(y+2)r-2$; so it avoids the two boundary rows, and $\partial D\subset\mathrm{Strip}_y$. In a large box of $\mathrm{Strip}_y$ with data $0$ on its whole boundary, the least non-negative admissible data on $\partial D$ that agree with these are $0$. By Corollary~\ref{cor:push} with $m=0$ (there the set $\partial D$ is a part of the domain; so its domain is here $D\cup\partial D$, with the edges that have an end in $D$, and its set $\partial D$ is ours), followed by the limit of large
boxes (Propositions~\ref{prop:strip} and~\ref{prop:striptools}), the last probability is at most twice the probability of the same event under $\PP^0_{\mathrm{Strip}_y}$. The threshold $K$ is unchanged.

\emph{One more step.} Let the path end at $(x_1,\mathrm{hi})$. The vertex $(x_1,\mathrm{hi}+1)=(x_1,\mathrm{lo}+r)$ is an inner vertex of $\mathrm{Strip}_y$ adjacent to it, and its height is at least $K-1\ge c_0k-2$. So the vertices of $Q^{x,y}$ on row $\mathrm{lo}$ are connected to the row $\Z\times\{\mathrm{lo}+r\}$ by an nn-path with $h\ge c_0k-2$ inside the rows $\mathrm{lo},\dots,\mathrm{lo}+r$. These vertices are in $\mathrm{Bottom}(Q^{x,y})$, which is an interval of at most $\lfloor\delta r\rfloor$ vertices since the pair is good (Lemma~\ref{lem:hullrows}). We enlarge it to $\lfloor\delta r\rfloor+1$ vertices and translate it to $[0,\lfloor\delta r\rfloor]\times\{0\}$. Then $\mathrm{Strip}_y$ becomes $\Z\times[-r,2r]$, and the probability is at most $p_{k,r}$.
\steps{GB.S57.41, GB.S57.42, GB.S6.9}
\end{proof}

If the threshold had dropped by two units in the comparison with the strip, as it does for six-vertex heights in \cite[Corollary~2.7]{DKMO}, the definition of $p_{k,r}$ would have to be changed accordingly; here the comparison is free of loss.
\steps{GB.S57.42}
\space%
\section{Proofs for the golden point}\label{ba:app}

This appendix contains the computations and estimates left out of Section~\ref{ba:sec:main}, in the same order: the six-vertex matrices and fusion (\ref{ba:app:six}), the Bethe roots
(\ref{ba:app:roots}), the exchange relations (\ref{ba:app:aba}), the limit of small anisotropy (\ref{ba:app:small}), the continuum equation (\ref{ba:app:cont}), condensation
(\ref{ba:app:cond}) and small slopes (\ref{ba:app:halfline}). The notation is that of Section~\ref{ba:sec:main}; in particular $g=\pi/5$, $5g=\pi$, and $\zeta=4\pi/5$.

\subsection{The six-vertex matrices and fusion}\label{ba:app:six}

We first show that the six-vertex matrices have a well defined Perron eigenvalue in each sector, and that they commute; then we prove the fusion identity, Proposition~\ref{prop:fusion}~(i).

\begin{lemma}[Six-vertex matrices are primitive]\label{ba:lem:six}
Let every column $j$ of a periodic chain of $N\ge2$ sites have weights $a_j,b_j,c_j>0$, that is, let $R_{0j}$ be of the form \eqref{ba:eq:R} with these entries. Then in every sector $0\le M\le N$ the matrix $\operatorname{Tr}_0\prod_jR_{0j}$ has
non-negative entries and is primitive. In particular this holds for $t_s(u)$ whenever $\gamma,u>0$, $s\ge0$, $u+s+\gamma<\pi$ and $u+s<\pi$; so for $t_s(g)$, $s\in[0,g]$, and for $t_g(g),t_g(2g)$, all at $\gamma=g$. \steps{GA.10}
\end{lemma}
\begin{proof}
The entries are sums of products of weights, and the diagonal entries are positive: keep the auxiliary spin equal to $0$. It remains to show irreducibility, for which we move one down spin at a time.
Let there be a down spin at $j$ and an up spin at the next site $j'$ in the direction in which the auxiliary line runs (in $\operatorname{Tr}_0R_{01}\cdots R_{0N}$ the factor $R_{0N}$ acts first). The auxiliary path that is $1$ on the bond between $j$ and $j'$ and $0$ elsewhere uses $c_j,c_{j'}$ and otherwise weights $a$ and $b$; so
the move of the down spin from $j$ to $j'$ has positive weight.

These moves connect any two $M$-subsets of the ring. For $M=0,N$ there is one configuration. For $0<M<N$ lift the initial set to a strictly increasing sequence $(x_i)_{i\in\Z}$ of integers with $x_{i+M}=x_i+N$, and the target to $(y_i)$ with the same property and $y_i\ge x_i$ for all $i$ (add a multiple of $N$).
If $x\ne y$, there is $i$ with $y_i>x_i$ and $x_i+1\ne x_{i+1}$. Otherwise $y_i>x_i$ would imply $x_{i+1}=x_i+1$ and $y_{i+1}\ge y_i+1>x_{i+1}$, so by induction $x_{i+1}=x_i+1$ for all $i$, impossible for $M<N$. Move $x_i$ (and its translates) to $x_i+1$: the sum of $y_i-x_i$ over a
period drops by one. So the matrix is irreducible with positive diagonal, hence primitive. For the last statement, the arguments of the sines are among $g,2g,3g,4g$ at $u\in\{g,2g\}$, $s=g$, and at most $3g$ at $u=g$, $s\le g$. \steps{GA.10}
\end{proof}

\begin{lemma}[Commuting transfer matrices]\label{ba:lem:RTT}
For all complex $u,w,\gamma$,
\begin{equation}\label{ba:eq:YBE}
R_{12}(u-w)R_{13}(u)R_{23}(w)=R_{23}(w)R_{13}(u)R_{12}(u-w).
\end{equation}
Consequently, for auxiliary factors $a,b$ and all $\gamma,s,u,w$,
\begin{equation}\label{ba:eq:RTT}
R_{ab}(u-w)T_a(u)T_b(w)=T_b(w)T_a(u)R_{ab}(u-w)\qquad\text{and}\qquad t_s(u)t_s(w)=t_s(w)t_s(u).
\end{equation}
\steps{GA.11, GA.12}
\end{lemma}
\begin{proof}
The Yang--Baxter equation \eqref{ba:eq:YBE} is \cite[(2.7)]{KMT99} in another normalisation; the $64$ entries of the difference of the two sides, as Laurent polynomials in $e^{iu},e^{iw},e^{i\gamma}$, were verified to vanish by exact computer algebra (see the supplement\annot{, step \st{GA.11}}).
The first relation in \eqref{ba:eq:RTT} is \cite[(2.13)]{KMT99}: operators that share no factor commute, so $T_a(u)T_b(w)$ is the ordered product over $j$ of the brackets $R_{aj}(u+\theta_j)R_{bj}(w+\theta_j)$, and by \eqref{ba:eq:YBE} $R_{ab}(u-w)$ passes through each bracket, exchanging its two factors. The eigenvalues of $R(x)$ are $\sin(x+\gamma)$, twice, and
$\sin x\pm\sin\gamma$; so $R_{ab}(u-w)$ is invertible outside a discrete set of $u-w$. There multiply by the inverse and take the trace over $a,b$. By continuity the $t_s$ commute for all $u,w$. \steps{GA.11, GA.12}
\end{proof}

Now let $P^-$ and $P^+$ be the projections on the antisymmetric and the symmetric subspace of a pair of factors. The whole of fusion comes from
\begin{equation}\label{ba:eq:degenerate}
R(-\gamma)=-2\sin\gamma\,P^-,
\end{equation}
which is read off \eqref{ba:eq:R}: at $u=-\gamma$ the weight $a$ vanishes and $b=-c=-\sin\gamma$.

\begin{lemma}[Pairs of lines]\label{ba:lem:pairs}
For all $v,\gamma$:
\begin{enumerate}
\item[(i)] $P^-_{12}R_{01}(v)R_{02}(v+\gamma)P^+_{12}=0$. Hence at $s=\gamma$ the matrix $t_\gamma(u)$ maps $\mathrm{Sym}$ into itself for every $u$.
\item[(ii)] For one site $3$ and auxiliary factors $a,b$ let $Y:=R_{a3}(v)R_{b3}(v+\gamma)$. Then $P^-_{ab}YP^+_{ab}=0$ and $P^-_{ab}YP^-_{ab}=\sin v\,\sin(v+2\gamma)\,P^-_{ab}\otimes\mathrm{Id}_3$.
\end{enumerate}
\steps{GA.13, GA.14}
\end{lemma}
\begin{proof}
(i) By \eqref{ba:eq:degenerate}, \eqref{ba:eq:YBE} with $u=v$, $w=-\gamma$ reads, after renaming the factors $1,2,3$ as $0,2,1$,
$R_{02}(v+\gamma)R_{01}(v)P^-_{12}=P^-_{12}R_{01}(v)R_{02}(v+\gamma)$ (after cancelling the factor $-2\sin\gamma$, so for $\sin\gamma\ne0$; both sides of (i) and (ii) are entire in $\gamma$, so the identities extend to all $\gamma$). Multiply by $P^+_{12}$ on the right. At $s=\gamma$ the site pair $(2k-1,2k)$ contributes the factor $R_{0,2k-1}(u)R_{0,2k}(u+\gamma)$ to $T_0(u)$, which therefore preserves the symmetric subspace of the pair, and so does the trace.

(ii) Now use \eqref{ba:eq:YBE} on the factors $a,b,3$ with parameters $v$ and $v+\gamma$: $P^-_{ab}R_{a3}(v)R_{b3}(v+\gamma)=R_{b3}(v+\gamma)R_{a3}(v)P^-_{ab}$, and multiply by $P^+_{ab}$ on the right. For the last identity let $\omega=(|01\rangle-|10\rangle)/\sqrt2$ in $a,b$ and let
$\mathcal L_{\alpha\beta}(v)=\langle\alpha|R_{a3}(v)|\beta\rangle$ be the blocks of $R$, which are operators on site $3$:
\begin{equation}\label{ba:eq:blocks}
\begin{gathered}
\mathcal L_{00}(v)=\operatorname{diag}(\sin(v+\gamma),\sin v),\qquad \mathcal L_{11}(v)=\operatorname{diag}(\sin v,\sin(v+\gamma)),\\
\mathcal L_{01}=\sin\gamma\,|1\rangle\langle0|,\qquad \mathcal L_{10}=\sin\gamma\,|0\rangle\langle1|.
\end{gathered}
\end{equation}
Then $\langle\omega|Y|\omega\rangle=\frac12[\mathcal L_{00}(v)\mathcal L_{11}(v+\gamma)-\mathcal L_{01}\mathcal L_{10}-\mathcal L_{10}\mathcal L_{01}+\mathcal L_{11}(v)\mathcal L_{00}(v+\gamma)]$ is diagonal, and both of its entries are
$\frac12[\sin^2(v+\gamma)-\sin^2\gamma+\sin v\sin(v+2\gamma)]=\sin v\sin(v+2\gamma)$. \steps{GA.3, GA.13, GA.14}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fusion}~{\rm(i)}]
We write the product of two transfer matrices as one trace over a pair of auxiliary lines, and split the trace into its symmetric and antisymmetric parts; the antisymmetric part is a scalar. At $s=\gamma$,
\[
t_\gamma(v)t_\gamma(v+\gamma)=\operatorname{Tr}_{ab}\prod_{j=1}^{2W}Y_j,\qquad Y_j:=R_{aj}(v+\theta_j)R_{bj}(v+\gamma+\theta_j),
\]
because factors with different sites and different auxiliary spaces commute; for the same reason $Y_{2k-1}Y_{2k}=Z_k$. By Lemma~\ref{ba:lem:pairs}~(ii) each $Y_j$ preserves $\mathrm{Sym}(ab)$, tensored with the chain. So
the trace over $ab$ is the trace over $\mathrm{Sym}(ab)$ plus $\operatorname{Tr}_{ab}P^-Y_1\cdots Y_{2W}P^-$. Since $P^-Y_j=P^-Y_jP^-$, the latter product factorises:
\[
P^-Y_1\cdots Y_{2W}P^-=\prod_{j=1}^{2W}\bigl(P^-Y_jP^-\bigr)=\prod_{j=1}^{2W}\sin(v+\theta_j)\sin(v+\theta_j+2\gamma)\;P^-\otimes\mathrm{Id}.
\]
Half of the $\theta_j$ are $0$ and half are $\gamma$, and $\operatorname{Tr}_{ab}P^-=1$; this is the scalar in \eqref{ba:eq:fusion}. At $\gamma=v=g$ it is $(\sin g\sin2g\sin3g\sin4g)^W=(\sin g\sin2g)^{2W}=(5/16)^W$ by \eqref{ba:eq:five}. \steps{GA.15}
\end{proof}

\subsection{The Bethe roots: proof of Proposition~\ref{prop:betheroots}}\label{ba:app:roots}

The proof has three steps: the action $S$ of \eqref{ba:eq:YY} is strictly convex, it tends to infinity at least linearly in every direction, and its unique critical point has the stated properties.

\begin{lemma}[The Yang--Yang action]\label{ba:lem:YY}
Let $0<\gamma<\pi/2$, $0\le s\le\gamma$, $1\le M\le W$. Then $\nabla S=E$, the Hessian of $S$ is positive definite at every point of $\R^M$, and for every $d\in\R^M\setminus\{0\}$
\[
\lim_{r\to\infty}\frac{S(rd)}r\ \ge\ \gamma\,(W-M+1)\sum_j|d_j|>0 .
\]
\steps{GA.19, GA.20}
\end{lemma}
\begin{proof}
Since $\Phi_0$ is even, the derivative of the double sum in $x_j$ is $\sum_k\Theta(x_j-x_k)$, so $\nabla S=E$. The quadratic form of the Hessian is
\[
W\sum_j\psi'(x_j)v_j^2+\frac12\sum_{j,k}\Theta'(x_j-x_k)(v_j-v_k)^2 ,
\]
and $\Theta'>0$ because $\cot\gamma>0$, $\psi'>0$ because $\tan A_+>0$ and $\tan A_-\ge0$.

For the growth, $\psi(\pm\infty)=\pm(A_-+A_+)=\pm\gamma$ and $\Theta(\pm\infty)=\pm(\frac\pi2-\gamma)$, so the limit is
\[
W\gamma\sum_j|d_j|+\Bigl(\frac\pi2-\gamma\Bigr)\frac12\sum_{j,k}|d_j-d_k|+\pi\sum_jJ_jd_j .
\]
Let $d_{(1)}\le\dots\le d_{(M)}$ be the ordered entries. Then $\frac12\sum_{j,k}|d_j-d_k|=\sum_r(2r-M-1)d_{(r)}$, and by the rearrangement inequality $\sum_jJ_jd_j\ge\sum_rJ_{M+1-r}d_{(r)}=-\frac12\sum_r(2r-M-1)d_{(r)}$. The terms with $\pi/2$ cancel, and the limit is at least
$\sum_r[W\gamma|d_{(r)}|-\gamma(2r-M-1)d_{(r)}]$. As $|2r-M-1|\le M-1$, the claim follows. \steps{GA.19, GA.20}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:betheroots}]
(i) \emph{Existence.} A convex function with a positive linear growth rate in every direction has bounded sublevel sets: if $S(x_n)\le c$, $|x_n|\to\infty$ and $x_n/|x_n|\to d$, convexity gives $S(rx_n/|x_n|)\le(1-\frac r{|x_n|})S(0)+\frac r{|x_n|}c$ for fixed $r$, hence $S(rd)\le S(0)$ for all
$r$, contrary to Lemma~\ref{ba:lem:YY}. So $S$ attains its minimum, a zero of $E$. \emph{Uniqueness} is strict convexity. \emph{Order:} the function $y\mapsto W\psi(y)+\sum_k\Theta(y-x_k)$ is strictly increasing and takes the value $-\pi J_j$ at $x_j$, which is strictly decreasing in $j$. \emph{Symmetry:} $\psi$ and $\Theta$
are odd and $J_{M+1-j}=-J_j$, so $(-x_{M+1-j})_j$ is also a solution.

(ii) $E$ is real-analytic in $(x,\gamma,s)$, for $s$ also slightly outside $[0,\gamma]$, and its Jacobian in $x$ is the Hessian of $S$, which is invertible at the solution. The analytic implicit function theorem gives a local analytic branch of solutions, which is $x$ by uniqueness.

(iii) If $j\ne k$, then $u_j-u_k=iy$ with $y=x_j-x_k\ne0$; $\sin(iy)=i\sinh y\ne0$ and $\sin(iy\pm\gamma)$ has real part $\pm\sin\gamma\cosh y\ne0$. Next,
\begin{gather*}
\sin(u_j+\gamma)=\cos(A_-+ix_j),\qquad \sin(u_j+s+\gamma)=\cos(A_++ix_j),\\
\sin u_j=\cos(A_+-ix_j),\qquad \sin(u_j+s)=\cos(A_--ix_j),
\end{gather*}
and for $0\le A<\pi/2$ the number $\cos(A+ix)=\cos A\cosh x-i\sin A\sinh x$ is not zero and has argument $-\arctan(\tan A\tanh x)$. So
\[
\frac{\mathrm a(u_j)}{\mathrm d(u_j)}=e^{-2iW\psi(x_j)} .
\]
Likewise $\sin(\gamma+iy)$ has argument $\Theta(y)$, and
\[
\frac{\sin(iy-\gamma)}{\sin(iy+\gamma)}=-\frac{\sin(\gamma-iy)}{\sin(\gamma+iy)}=-e^{-2i\Theta(y)} .
\]
Therefore
\[
\frac{\mathrm a(u_j)}{\mathrm d(u_j)}\prod_{k\ne j}\frac{\sin(u_j-u_k-\gamma)}{\sin(u_j-u_k+\gamma)}=(-1)^{M-1}e^{-2i(W\psi(x_j)+\sum_k\Theta(x_j-x_k))}=(-1)^{M-1}e^{2\pi iJ_j}=1,
\]
because $E_j(x)=0$ and $e^{2\pi iJ_j}=(-1)^{M+1}$. This is \eqref{ba:eq:mult}. Finally, for real $u$ and $\beta:=\frac\pi2-\frac{\gamma+s}2$, $\sin(u-u_j)=\sin(u-\beta)\cosh x_j-i\cos(u-\beta)\sinh x_j$ vanishes only if $x_j=0$ and $\sin(u-\beta)=0$. \steps{GA.21, GA.22, GA.23}
\end{proof}

\subsection{Exchange relations and their consequence}\label{ba:app:aba}

The derivation is the usual one of the algebraic Bethe ansatz, carried out for the staggered chain. In the lectures \cite[(87)--(92)]{Fad96} the coefficients of the
unwanted terms other than the first are obtained from the commutativity of the $\mathcal B$'s; here we obtain all of them by induction. Put
\[
f(x):=\frac{\sin(x+\gamma)}{\sin x},\qquad h(x):=\frac{\sin\gamma}{\sin x}.
\]

\begin{lemma}[Exchange and vacuum relations]\label{ba:lem:exch}
$\mathcal B(u)\mathcal B(w)=\mathcal B(w)\mathcal B(u)$ for all $u,w$, and if $\sin(u-w)\ne0$,
\begin{align}
\mathcal A(u)\mathcal B(w)&=f(w-u)\,\mathcal B(w)\mathcal A(u)-h(w-u)\,\mathcal B(u)\mathcal A(w),\label{ba:eq:exA}\\
\mathcal D(u)\mathcal B(w)&=f(u-w)\,\mathcal B(w)\mathcal D(u)-h(u-w)\,\mathcal B(u)\mathcal D(w).\label{ba:eq:exD}
\end{align}
Moreover $\mathcal C(u)\Omega=0$, $\mathcal A(u)\Omega=\mathrm a(u)\Omega$ and $\mathcal D(u)\Omega=\mathrm d(u)\Omega$. \steps{GA.24, GA.25}
\end{lemma}
\begin{proof}
Let $a,b,c$ be the entries of $R(u-w)$. In \eqref{ba:eq:RTT} take matrix elements between auxiliary states. The element $\langle00|\cdot|11\rangle$ gives $a\,\mathcal B(u)\mathcal B(w)=a\,\mathcal B(w)\mathcal B(u)$, and continuity covers $a=0$. The element
$\langle00|\cdot|10\rangle$ gives $a\,\mathcal B(u)\mathcal A(w)=c\,\mathcal B(w)\mathcal A(u)+b\,\mathcal A(w)\mathcal B(u)$; divide by $b$ and exchange the names $u,w$ to get \eqref{ba:eq:exA}. The element $\langle10|\cdot|11\rangle$ gives
$c\,\mathcal B(u)\mathcal D(w)+b\,\mathcal D(u)\mathcal B(w)=a\,\mathcal B(w)\mathcal D(u)$, which is \eqref{ba:eq:exD}. On $|0\rangle$ the block $\mathcal L_{10}$ of \eqref{ba:eq:blocks} vanishes, so on $\Omega$ the matrix $T_0(u)$ is a product of upper triangular matrices with diagonal entries $\sin(u+\theta_j+\gamma)$ and
$\sin(u+\theta_j)$; half of the $\theta_j$ are $0$ and half are $s$. \steps{GA.24, GA.25}
\end{proof}

\begin{lemma}[Action on a product of creation operators]\label{ba:lem:AD}
Let the sines of all pairwise differences of $u,v_1,\dots,v_M$ be non-zero. With $\Phi:=\mathcal B(v_1)\cdots\mathcal B(v_M)\Omega$ and $\Phi_j:=\mathcal B(u)\prod_{k\ne j}\mathcal B(v_k)\Omega$,
\begin{align*}
\mathcal A(u)\Phi&=\mathrm a(u)\prod_kf(v_k-u)\,\Phi-\sum_jh(v_j-u)\,\mathrm a(v_j)\prod_{k\ne j}f(v_k-v_j)\,\Phi_j,\\
\mathcal D(u)\Phi&=\mathrm d(u)\prod_kf(u-v_k)\,\Phi-\sum_jh(u-v_j)\,\mathrm d(v_j)\prod_{k\ne j}f(v_j-v_k)\,\Phi_j .
\end{align*}
\steps{GA.26}
\end{lemma}
\begin{proof}
Induction on $M$; $M=0$ is the vacuum relation. Let $X:=\prod_{k\ge2}\mathcal B(v_k)\Omega$. By \eqref{ba:eq:exA},
$\mathcal A(u)\mathcal B(v_1)X=f(v_1-u)\mathcal B(v_1)\mathcal A(u)X-h(v_1-u)\mathcal B(u)\mathcal A(v_1)X$; insert the formula for $M-1$ factors into both terms. The coefficients of $\Phi$ and of $\Phi_1$ each come from one term only and are as claimed. For $j\ge2$ (where one uses that the $\mathcal B$'s commute, Lemma~\ref{ba:lem:exch}, to order them) the
coefficient of $\Phi_j$ is $\mathrm a(v_j)\prod_{k\ge2,k\ne j}f(v_k-v_j)$ times
\[
-f(v_1-u)h(v_j-u)+h(v_1-u)h(v_j-v_1),
\]
and the claim is that this equals $-h(v_j-u)f(v_1-v_j)$. With $p=v_1-u$, $r=v_j-u$, multiplication by $\sin p\sin r\sin(p-r)/\sin\gamma$ turns this, up to an overall factor $-1$, into $\sin(p+\gamma)\sin(p-r)+\sin\gamma\sin r=\sin p\,\sin(p-r+\gamma)$, an instance of
$\sin X\sin(Y+\gamma)-\sin(X+\gamma)\sin Y=\sin\gamma\sin(X-Y)$. For $\mathcal D$, note that $f(u-v)$ and $h(u-v)$ are $f(v-u)$ and $h(v-u)$ with $\gamma$ replaced by $-\gamma$; so \eqref{ba:eq:exD} is \eqref{ba:eq:exA} with $\gamma\to-\gamma$, and the same induction applies with $\mathrm d$ in
place of $\mathrm a$. \steps{GA.26}
\end{proof}

In the proof of Theorem~\ref{thm:aba} the lemma is used with $v_k=u_k$, together with $f(u_k-u)=\sin(u-u_k-\gamma)/\sin(u-u_k)$ and $h(u_j-u)=-h(u-u_j)$.

\subsection{Small anisotropy: proof of Lemma~\ref{ba:lem:small}}\label{ba:app:small}

Here $W$, $M$ and $\sigma\in[0,1]$ are fixed, $s=\sigma\gamma$ and $\gamma\to0^+$. The three parts are independent except that (iii) uses the limit point of (i).

\begin{proof}[Proof of Lemma~\ref{ba:lem:small}~{\rm(i)}]
We rescale the Bethe equations so that they have a regular limit, and find that limit as the equation for a minimiser. On $U:=\{x_1>x_2>\dots>x_M\}$ let
\[
S^0(x):=W\sum_j\log\cosh x_j-\sum_{j<k}\log\sinh(x_j-x_k).
\]
Its Hessian is $W\operatorname{diag}(\operatorname{sech}^2x_j)$ plus the matrix of the form $\sum_{j<k}\sinh^{-2}(x_j-x_k)(v_j-v_k)^2$, so it is positive definite. From $\log\cosh x\ge|x|-\log2$, $\log\sinh y\le y-\log2$ and $\sum_{j<k}|x_j-x_k|\le(M-1)\sum_j|x_j|$ we get
$S^0\ge(W-M+1)\sum_j|x_j|-\mathrm{const}$, and on bounded sets $S^0\to\infty$ when two neighbouring coordinates approach each other. So $S^0$ has a minimiser $x^0\in U$, for which $W\tanh x^0_j=\sum_{k\ne j}\coth(x^0_j-x^0_k)$.

For $y\ne0$, $\Theta(y)=\frac\pi2\operatorname{sign}y-\arctan(\tan\gamma\coth y)$, and on $U$ the sign terms add up to $\frac\pi2((M-j)-(j-1))=-\pi J_j$, which cancels the constant in \eqref{ba:eq:BE}. So on $U$
\[
E_j(x)=W\psi(x_j)-\sum_{k\ne j}\arctan\bigl(\tan\gamma\,\coth(x_j-x_k)\bigr).
\]
Since $\arctan z$ is $z$ times an analytic function of $z^2$, the functions $E_j(x)/\gamma$ extend to real-analytic functions $e_j(x,\gamma)$ on $U\times(-1,1)$. As $\tan A_-/\gamma+\tan A_+/\gamma\to1$, at $\gamma=0$ they are
$W\tanh x_j-\sum_{k\ne j}\coth(x_j-x_k)=\partial S^0/\partial x_j$, with invertible Jacobian at $x^0$. By the implicit function theorem there is a continuous branch $\tilde x(\gamma)\in U$ of zeros of $e(\cdot,\gamma)$ with $\tilde x(0)=x^0$; for $\gamma>0$ it solves \eqref{ba:eq:BE} and equals $x(\gamma)$ by uniqueness.
\steps{GA.28}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ba:lem:small}~{\rm(ii)}]
As $\gamma\to0$, $R(c\gamma;\gamma)/\gamma\to c\,\mathrm{Id}+P$, with $P$ the exchange of the two factors. So the limit exists and is
\[
V^0=\operatorname{Tr}_0T^0,\qquad T^0=\prod_j(c_j+P_{0j}),\qquad c_j=1\ (j\text{ odd}),\quad c_j=1+\sigma\ (j\text{ even}).
\]
Its weights $(c_j+1,c_j,1)$ are positive, so $V^0$ is primitive by Lemma~\ref{ba:lem:six}, and its Perron eigenvalue is simple. To find it, let $\sigma^-_j:=|1\rangle\langle0|$ at site $j$ and $S^-:=\sum_j\sigma^-_j$. Each $P_{0j}$ commutes with $\sigma^-_0+\sigma^-_j$, so $T^0$ commutes with $\sigma_0^-+S^-$, and
taking $\operatorname{Tr}_0$ of $[T^0,S^-]=-[T^0,\sigma_0^-]$ gives $[V^0,S^-]=0$. Also $V^0\Omega=\bigl(\prod_j(c_j+1)+\prod_jc_j\bigr)\Omega=\rho_0\Omega$. Hence $V^0(S^-)^M\Omega=\rho_0(S^-)^M\Omega$. The vector $(S^-)^M\Omega$ is $M!$ times the sum of all configurations with $M$ down spins, a positive vector, so $\rho_0$ is
the spectral radius in the sector. \steps{GA.29}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ba:lem:small}~{\rm(iii)}]
$\mathcal B(u)=\langle0|T_0(u)|1\rangle$ is a sum over auxiliary paths from $0$ to $1$, where the indices of the blocks $\mathcal L_{\alpha\beta}=\langle\alpha|\cdot|\beta\rangle$ are read from left to right along the product (as an operator on the auxiliary factor, this entry has input $1$ and output $0$), and each change of the auxiliary state costs a factor $\sin\gamma$ by \eqref{ba:eq:blocks}. The number of changes is odd, so
\[
\mathcal B(u)=\sin\gamma\sum_j\Bigl[\prod_{i<j}\mathcal L_{00}^{(i)}\Bigr]\sigma^-_j\Bigl[\prod_{i>j}\mathcal L_{11}^{(i)}\Bigr]+O(\gamma^3),
\]
uniformly for $u$ in compact sets, where $\mathcal L^{(i)}$ is the block at site $i$ with parameter $u+\theta_i$. At $u=u_j\to\frac\pi2+ix^0_j$ the entries $\sin(u+\theta)$ and $\sin(u+\theta+\gamma)$ of the diagonal blocks all tend to $\cosh x_j^0$. Hence $\mathcal B(u_j)/\gamma\to(\cosh x_j^0)^{2W-1}S^-$; multiply the $M$
limits and apply them to $\Omega$. For $M\le2W$ the vector $(S^-)^M\Omega$ is not zero. \steps{GA.30}
\end{proof}

\subsection{The continuum equation: proof of Proposition~\ref{prop:rho}}\label{ba:app:cont}

The equation is solved by a Neumann series; for $q=\infty$ the Fourier transform gives the solution in closed form. We write $\hat f(\tau)=\int_\R e^{i\tau x}f(x)\,dx$, and give the formulas for all $s\in[0,g]$ at $\gamma=g$, with $\xi_s:=\psi'/(2\pi)$ and $\xi=\xi_g$; the general case costs nothing.
Recall that $\frac{d}{dx}\arctan(\tan A\tanh x)=\frac{\sin2A}{\cosh2x+\cos2A}$ for $0\le A<\pi/2$.

\begin{lemma}[Fourier transforms]\label{ba:lem:fourier}
At $\gamma=g$, for $s\in[0,g]$ and real $\tau$ (at $\tau=0$ by continuity),
\[
\hat k(\tau)=\frac{\sinh((\pi-2g)\tau/2)}{\sinh(\pi\tau/2)},\quad \hat\xi_s(\tau)=\frac{\sinh(g\tau/2)\cosh(s\tau/2)}{\sinh(\pi\tau/2)},\quad
1-\hat k(\tau)=\frac{2\cosh(\zeta\tau/2)\sinh(g\tau/2)}{\sinh(\pi\tau/2)} .
\]
In particular $k>0$ is even, $\|k\|_1=\frac35$ and $\int\xi=\frac15$. \steps{GA.39}
\end{lemma}
\begin{proof}
For $0<A'<\pi$ we claim
\begin{equation}\label{ba:eq:residue}
\int_\R\frac{e^{i\tau x}\sin A'}{\cosh x+\cos A'}\,dx=\frac{2\pi\sinh(A'\tau)}{\sinh(\pi\tau)} .
\end{equation}
Integrate $e^{i\tau z}/(\cosh z+\cos A')$ around the rectangle $[-R,R]\times[0,2\pi]$ and let $R\to\infty$. The upper side contributes $-e^{-2\pi\tau}$ times the lower one, and the poles inside, $i(\pi\mp A')$, have residues $\pm e^{-\tau(\pi\mp A')}/(i\sin A')$. Solving for the
integral gives \eqref{ba:eq:residue} for $\tau\ne0$. Replacing $x$ by $2x$,
\[
\int_\R\frac{e^{i\tau x}\sin A'}{\cosh2x+\cos A'}\,dx=\frac{\pi\sinh(A'\tau/2)}{\sinh(\pi\tau/2)} .
\]
Now $k(x)=\frac1\pi\frac{\sin(\pi-2g)}{\cosh2x+\cos(\pi-2g)}$, which is the case $A'=\pi-2g$; and $\xi_s$ is $\frac1{2\pi}$ times the sum of the cases
$A'=g\pm s$ (the term $A'=0$ is zero), and $\frac12[\sinh((g+s)\tau/2)+\sinh((g-s)\tau/2)]=\sinh(g\tau/2)\cosh(s\tau/2)$. The third formula is $\sinh X-\sinh Y=2\cosh\frac{X+Y}2\sinh\frac{X-Y}2$. At $\tau=0$, $\hat k=(\pi-2g)/\pi=\frac35$ and $\hat\xi=g/\pi=\frac15$. \steps{GA.39}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rho}~{\rm(i)}]
Let $k_qf(x):=\int_{-q}^qk(x-y)f(y)\,dy$. On $L^\infty(\R)$ and on $L^1(\R)$ its norm is at most $\|k\|_1=\frac35$. So $f=\xi+k_qf$ has the unique bounded solution $\rho(\cdot|q)=\sum_{j\ge0}k_q^{\,j}\xi$, and the series also converges in $L^1$. As $k,\xi>0$, every term is non-negative and
non-decreasing in $q$, and the term $j=0$ is $\xi$. The solution is continuous because $k*(f\mathbf 1_{[-q,q]})$ is continuous for bounded $f$, and even because $x\mapsto-x$ preserves the equation. The same proof applies with $\xi_s$ in place of $\xi$. \steps{GA.40}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rho}~{\rm(ii)}]
We show more: for $s\in[0,g]$ the solution of \eqref{ba:eq:Cq} with $q=\infty$ and source $\xi_s$ is
\[
\rho_s(x)=\frac1\zeta\cos\Bigl(\frac{\pi s}{2\zeta}\Bigr)\frac{\cosh(\pi x/\zeta)}{\cosh(2\pi x/\zeta)+\cos(\pi s/\zeta)},\qquad \hat\rho_s(\tau)=\frac{\cosh(s\tau/2)}{2\cosh(\zeta\tau/2)} .
\]
By \eqref{ba:eq:residue} with $A'=\pi/2$, $\int e^{i\tau y}/\cosh y\,dy=\pi/\cosh(\pi\tau/2)$, and shifting the line of integration by $i\beta$ with $0\le\beta<\pi/2$ gives $\int e^{i\tau y}/\cosh(y\pm i\beta)\,dy=e^{\pm\beta\tau}\pi/\cosh(\pi\tau/2)$. Moreover
\[
\frac1{\cosh(y+i\beta)}+\frac1{\cosh(y-i\beta)}=\frac{4\cos\beta\cosh y}{\cosh2y+\cos2\beta}.
\]
With $\beta=\pi s/(2\zeta)\le\pi/8$ and $y=\pi x/\zeta$, the stated $\rho_s$ is $\frac1{4\zeta}$ times this sum, and its transform is as stated. By Lemma~\ref{ba:lem:fourier}, $\hat\rho_s(1-\hat k)=\hat\xi_s$. So $\rho_s-k*\rho_s$ and $\xi_s$ are continuous integrable functions with the same transform, hence equal, and $\rho_s$, being bounded, is the solution by
uniqueness. For $s=g$, $\pi g/\zeta=\pi/4$ and $\pi/\zeta=5/4$, which is \eqref{ba:eq:rho}; the total mass is $\hat\rho(0)=\frac12$. For the envelope let $y\ge0$ and $c'=\cos(\pi/4)\in[0,1]$: $\cosh2y+c'\ge\frac12e^{2y}$ and $\cosh y\le e^y$ give the upper bound, and $\cosh2y+c'\le2\cosh^2y$ gives
$\cosh y/(\cosh2y+c')\ge1/(2\cosh y)\ge\frac12e^{-y}$. \steps{GA.41}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rho}~{\rm(iii)} and {\rm(iv)}]
Part (iii) is a consequence of the dressing identity in the form \eqref{ba:eq:dress1}, whose proof uses only part (i) and Lemma~\ref{ba:lem:fourier}. Integrate \eqref{ba:eq:dress1} over $\R$, with $r_q=\rho(\cdot|q)\mathbf 1_{|x|>q}$: since $\int k=\frac35$ and $\int\rho=\frac12$,
\[
\frac12-\int_\R\rho(\cdot|q)=\sum_{j\ge1}\Bigl(\frac35\Bigr)^j\int r_q=\frac32\int r_q ,
\]
and $\int_\R\rho(\cdot|q)-m(q)=\int r_q$; add. For the inequality, $m(q)\le\int_{-q}^q\rho=\frac12-2\int_q^\infty\rho$ by (i).

(iv) For $q<q'$, $m(q')\ge\int_{-q'}^{q'}\rho(\cdot|q)>m(q)$ since $\rho(\cdot|q)>0$ is monotone in $q$. For continuity at finite $q$,
\[
\rho(\cdot|q')-\rho(\cdot|q)=(1-k_{q'})^{-1}(k_{q'}-k_q)(1-k_q)^{-1}\xi ,
\]
where the inverses have norm at most $\frac52$ on $L^\infty$ and $\|k_{q'}-k_q\|\le2(q'-q)\max k$; so $\rho(\cdot|q)$ depends continuously on $q$ in the supremum norm, and with $\rho(\cdot|q)\le\rho$ and $\ell$ bounded and integrable, $m$ and $F$ are continuous on $[0,\infty)$. As $q\to\infty$, (iii) gives
$0\le\frac12-m(q)\le\frac52\int_{|x|>q}\rho\to0$, and $m(\infty)=\int\rho=\frac12$. A continuous strictly increasing bijection of compact intervals has a continuous inverse. \steps{GA.42, GA.43}
\end{proof}

\subsection{Condensation: proof of Proposition~\ref{prop:condensation}}\label{ba:app:cond}

The proof follows \cite[Section~2.1]{DKKMT}, with $(k,q)$-interlacement in the sense of \cite[Definition~7]{DKKMT} for $k=2$ and with the staggered $\psi$ in place of the homogeneous one. We give the details of two steps: the counting lemma for this even $k$, where cells have to be
halved at the ends (Lemma~\ref{ba:lem:halfcell}), and the choice of the bound $R$ on the roots, which must hold for the image under the map as soon as it holds for the argument (Lemma~\ref{ba:lem:R}).

\paragraph{Setting.} In this subsection $\gamma=s=g$, $N:=2W$, $1\le M\le W$, and $q\in(0,\infty]$ is defined by $m(q)=M/N$; $q=\infty$ if and only if $M=W$. We number the roots from left to right, $\lambda_i:=x_{M+1-i}$, and put $I_i:=i-\frac{M+1}2$. Then $\lambda_1<\dots<\lambda_M$, $\lambda_{M+1-i}=-\lambda_i$, and
\eqref{ba:eq:BE} becomes
\begin{equation}\label{ba:eq:BAE}
N\psi(\lambda_i)+2\sum_{j=1}^M\Theta(\lambda_i-\lambda_j)=2\pi I_i,\qquad i=1,\dots,M,
\end{equation}
which has no other solution in $\R^M$. Both $\psi$ and $2\Theta$ are odd, continuous and strictly increasing, with limits $\pm g$ and $\pm\frac{3\pi}5$ at $\pm\infty$, which are not attained. Integrating \eqref{ba:eq:Cq} over $[0,x]$ and using that $\rho(\cdot|q)$ is even,
\begin{equation}\label{ba:eq:integrated}
2\pi\int_0^x\rho(y|q)\,dy=\psi(x)+2\int_{-q}^q\Theta(x-y)\rho(y|q)\,dy,\qquad x\in\R.
\end{equation}
\steps{GA.44, GA.45}

\paragraph{Quantiles.} The function $H(x):=\frac{M+1}2+N\int_0^x\rho(y|q)\,dy$ is a strictly increasing continuous bijection of $\R$ onto an open interval $(M+1-z_0,z_0)$ with $M+\frac12\le z_0<\infty$: indeed $\rho(\cdot|q)>0$ has finite mass, and $H(q)=\frac{M+1}2+\frac M2=M+\frac12$, where $H(\infty):=\lim_{x\to\infty}H(x)$ if $q=\infty$. Let $\chi:=H^{-1}$ on this interval,
$\chi(z):=+\infty$ for $z\ge z_0$ and $-\infty$ for $z\le M+1-z_0$. Then $\chi$ is non-decreasing, $\chi(M+1-z)=-\chi(z)$, $\chi(\frac12)=-q$, $\chi(M+\frac12)=q$, and $\chi(z)$ is finite for $\frac12<z<M+\frac12$. Under the measure
\[
d\mu(y):=N\rho(y|q)\,dy
\]
the interval between $\chi(z)$ and $\chi(z')$ has mass $z'-z$ for $\frac12\le z\le z'\le M+\frac12$. A vector $\lambda'\in\R^M$ is \emph{interlaced} if $\chi(i-1)\le\lambda'_i\le\chi(i+1)$ for all $i$, and \emph{strictly interlaced} if both inequalities are strict. \steps{GA.46, GA.47}

The next lemma is the quantitative heart: for interlaced points and a monotone function, sum and integral differ by at most $\frac32$ of the total variation. It is a slightly weaker form of the monotone case of \cite[Lemma~9]{DKKMT} for $k=2$ (stated there for finite $q$).

\begin{lemma}[Half-cell count]\label{ba:lem:halfcell}
Let $\lambda'$ be interlaced and let $f:\R\to\R$ be non-decreasing and bounded, with $\inf f<f(z)<\sup f$ for every $z\in\R$. Put $V_f:=\sup f-\inf f$. Then
\[
D(f):=\sum_{i=1}^Mf(\lambda'_i)-\int_{-q}^qf\,d\mu\qquad\text{satisfies}\qquad |D(f)|<\tfrac32V_f .
\]
\steps{GA.48}
\end{lemma}
\begin{proof}
Write $\int_z^{z'}f\,d\mu$ for the integral over the interval between $\chi(z)$ and $\chi(z')$; the whole integral runs from $\frac12$ to $M+\frac12$. Let $M\ge2$. We compare each point with a cell to its right, for as long as there is one. For $1\le j\le M-2$,
$f(\lambda'_j)\le f(\chi(j+1))\le\int_{j+1}^{j+2}f\,d\mu$. For $j=M-1$ only half a cell is left, and $f(\lambda'_{M-1})\le f(\chi(M))\le2\int_M^{M+1/2}f\,d\mu$. For $j=M$ we use $f(\lambda'_M)<\sup f$. Summing,
\[
\sum_if(\lambda'_i)<\int_2^Mf\,d\mu+2\int_M^{M+1/2}f\,d\mu+\sup f,
\]
and subtracting the whole integral,
\[
D(f)<\int_M^{M+1/2}f\,d\mu+\sup f-\int_{1/2}^2f\,d\mu\le\tfrac12\sup f+\sup f-\tfrac32\inf f=\tfrac32V_f .
\]
The lower bound follows by applying this to $\tilde f(y):=-f(-y)$ and $\tilde\lambda_i:=-\lambda'_{M+1-i}$, which is interlaced by the symmetry of $\chi$; $D(\tilde f)=-D(f)$ and $V_{\tilde f}=V_f$. If $M=1$, $\mu$ has mass one on $[-q,q]$ and $D(f)$ is $f(\lambda'_1)$ minus an average of $f$, so
$|D(f)|<V_f$. \steps{GA.48}
\end{proof}

\paragraph{The map.} For $R>0$ let $K_R$ be the set of interlaced $\lambda'$ with $\lambda'_{M+1-i}=-\lambda'_i$, $\lambda'_i\le\lambda'_{i+1}$ and $|\lambda'_i|\le R$. It is compact and convex, and for $R>\chi(M)$ it contains $(\chi(1),\dots,\chi(M))$. For $\lambda'\in K_R$ put
\[
h_{\lambda'}(z):=\psi(z)+\frac2N\sum_j\Theta(z-\lambda'_j),
\]
and let $\mathcal T(\lambda')=\mu=(\mu_1,\dots,\mu_M)$ be defined by $h_{\lambda'}(\mu_i)=2\pi I_i/N$.

\begin{lemma}[The map is well defined and interlaces]\label{ba:lem:map}
For $\lambda'\in K_R$ each $\mu_i$ exists and is unique, $\mathcal T$ is continuous on $K_R$, $\mu_1<\dots<\mu_M$, $\mu_{M+1-i}=-\mu_i$, and $|H(\mu_i)-i|<\frac9{10}$ for all $i$. In particular $\mu$ is strictly interlaced. \steps{GA.47, GA.49}
\end{lemma}
\begin{proof}
$h_{\lambda'}$ is continuous and strictly increasing with limits $\pm(g+\frac MN(\pi-2g))$, and $|2\pi I_i/N|\le\pi(M-1)/N$ is smaller than this limit, since $\frac MN2g\le g$. So $\mu_i$ exists and is unique. If $\lambda'^{(n)}\to\lambda'$, then $h_{\lambda'^{(n)}}\to h_{\lambda'}$ pointwise, and $h_{\lambda'}(\mu_i-\varepsilon)<2\pi I_i/N<h_{\lambda'}(\mu_i+\varepsilon)$
gives $|\mu_i^{(n)}-\mu_i|<\varepsilon$ for large $n$. The order holds because one increasing function is used for all $i$ and the targets increase; the symmetry because $h_{\lambda'}$ is odd.

For the interlacement, multiply \eqref{ba:eq:integrated} at $x=\mu_i$ by $N$ and insert the definition of $\mu_i$, $N\psi(\mu_i)-2\pi I_i=-2\sum_j\Theta(\mu_i-\lambda'_j)$:
\[
2\pi[H(\mu_i)-i]=-2\sum_j\Theta(\mu_i-\lambda'_j)+2\int_{-q}^q\Theta(\mu_i-y)\,d\mu(y)=D(f_i),\qquad f_i(y):=-2\Theta(\mu_i-y).
\]
The function $f_i$ is non-decreasing, does not attain its supremum or infimum, and has variation $V_{f_i}=\frac{6\pi}5$. By Lemma~\ref{ba:lem:halfcell}, $2\pi|H(\mu_i)-i|<\frac{9\pi}5$. So $i-1<H(\mu_i)<i+1$, that is, $\chi(i-1)<\mu_i<\chi(i+1)$. \steps{GA.47, GA.49}
\end{proof}

At half filling interlacement does not bound the last root, because $\chi(M+1)=\infty$. The next lemma supplies the bound.

\begin{lemma}[A bounded invariant set]\label{ba:lem:R}
There is $R>\chi(M)$, depending on $W$ and $M$, such that $\mathcal T$ maps $K_R$ into the set of strictly interlaced $\mu\in K_R$ with $|\mu_i|<R$ for all $i$. \steps{GA.50}
\end{lemma}
\begin{proof}
A last root far to the right would feel almost the full repulsion of the others, and $h_{\lambda'}$ would exceed its target there. Let $\varepsilon:=g/(2N)$, choose $T>0$ with $\psi(T)\ge g-\frac\varepsilon2$ and $2\Theta(T)\ge\frac{3\pi}5-\frac\varepsilon2$, and put $R_0:=\chi(M)+T$, $R:=R_0+1$. Let
$\lambda'\in K_R$ and $\mu=\mathcal T(\lambda')$. For $i\le M-1$, $\mu_i<\chi(i+1)\le\chi(M)<R$ by Lemma~\ref{ba:lem:map}, and by symmetry $\mu_i>-R$ for $i\ge2$.

For $i=M$ let $\mu^*:=\max(\lambda'_M,R_0)\le R$. If $j\le M-1$ then $\lambda'_j\le\chi(j+1)\le\chi(M)$, so $\mu^*-\lambda'_j\ge T$; also $\Theta(\mu^*-\lambda'_M)\ge0$, and $\mu^*\ge R_0\ge T$ since $\chi(M)\ge\chi(\frac{M+1}2)=0$. Hence
\[
h_{\lambda'}(\mu^*)\ge g-\frac\varepsilon2+\frac{M-1}N\Bigl(\frac{3\pi}5-\frac\varepsilon2\Bigr)\ge g-\varepsilon+\frac{M-1}N(\pi-2g).
\]
This exceeds the target $2\pi I_M/N=\pi(M-1)/N$ if and only if $g\bigl(1-\frac{2(M-1)}N\bigr)>\varepsilon$, which holds because $M\le N/2$ makes the left side at least $2g/N=4\varepsilon$. As $h_{\lambda'}$ is increasing, $\mu_M<\mu^*\le R$; by symmetry $\mu_1>-R$. For $M=1$ this covers $i=1$. \steps{GA.50}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:condensation}]
\emph{The roots are interlaced.} With $R$ from Lemma~\ref{ba:lem:R}, $\mathcal T$ is a continuous map of the non-empty compact convex set $K_R$ into itself. By Brouwer's theorem it has a fixed point, which is strictly interlaced, and by the definition of $\mathcal T$ a fixed point solves \eqref{ba:eq:BAE}. By uniqueness it is
$\lambda$. So $\chi(i-1)<\lambda_i<\chi(i+1)$ for all $i$.

\emph{From interlacement to the estimate.} The intervals $c_i:=(\chi(i-\frac12),\chi(i+\frac12))$, $i=1,\dots,M$, are disjoint, have mass one under $\mu$, and cover $(-q,q)$ up to finitely many points. So
\[
\sum_if(\lambda_i)-N\int_{-q}^qf(y)\rho(y|q)\,dy=\sum_i\int_{c_i}[f(\lambda_i)-f(y)]\,d\mu(y).
\]
For $y\in c_i$ both $y$ and $\lambda_i$ lie in $(\chi(i-1),\chi(i+1))$, so $|f(\lambda_i)-f(y)|$ is at most the integral of $|f'|$ over this interval. A point $z\in\R$ lies in the $i$-th of these intervals only if $|H(z)-i|<1$, which holds for at most two integers $i$. Summing over $i$, the left side is at most $2\|f'\|_1$ in absolute value.
Divide by $N=2W$. \steps{GA.51, GA.52}
\end{proof}

\subsection{Small slopes: proofs of Lemmas~\ref{ba:lem:tails} and~\ref{ba:lem:halfline}}\label{ba:app:halfline}

We use the notation of Section~\ref{ba:ssec:smallslope}; in particular $a=\pi/\zeta=\frac54$, $\epsilon_q=\kappa_1e^{-aq}$, and $C$ is a constant that may change from line to line and does not depend on $q\ge0$ or $x\ge0$. The tails of $R_k$ and $\rho$ are read off closed formulas. For the dressed weight $G$ we shift the contour in its Fourier integral; the leading constant $8\pi/5$ is a residue. There is a closed formula for $G$ as well; it is derived in Remark~\ref{ba:rem:Gclosed} and gives a second proof of the estimate for $G$.

\begin{proof}[Proof of Lemma~\ref{ba:lem:tails}~{\rm(i)}]
The kernel $k$ is continuous, bounded, positive and even with $\|k\|_1=\frac35$, so $\|k^{*j}\|_1=(\frac35)^j$ and $\|k^{*j}\|_\infty\le(\frac35)^{j-1}\max k$. This gives the convergence, the continuity, the sign and the symmetry, and $\int R_k=\sum_{j\ge1}(\frac35)^j=\frac32$. By Lemma~\ref{ba:lem:fourier}, since $\pi-2g=3g$ and $\sinh3v=(1+2\cosh2v)\sinh v$,
\[
\hat R_k(\tau)=\frac{\hat k(\tau)}{1-\hat k(\tau)}=\frac{\sinh(3g\tau/2)}{2\cosh(\zeta\tau/2)\sinh(g\tau/2)}=\frac{1+2\cosh(g\tau)}{2\cosh(\zeta\tau/2)}>0 .
\]
In the proof of Proposition~\ref{prop:rho}~(ii) the transform of the function $\rho_s$ defined there was computed for $s\le g$. That computation uses only $\pi s/(2\zeta)<\pi/2$, so it holds for $0\le s<\zeta$, and it gives $\hat R_k=\hat\rho_0+2\hat\rho_{2g}$. Both sides are transforms of continuous integrable functions; hence, with $y=ax$,
\[
R_k(x)=\rho_0(x)+2\rho_{2g}(x)=\frac1\zeta\Bigl[\frac1{2\cosh y}+\frac{\sqrt2\cosh y}{\cosh2y}\Bigr]\le\frac{1+2\sqrt2}\zeta\,e^{-a|x|}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ba:lem:tails}~{\rm(ii)}]
\emph{The density.} Let $y=ax\ge0$ and $c'=\cos(\pi/4)$. By \eqref{ba:eq:rho},
\[
\frac{\rho(x)}{\kappa_1}-e^{-y}=\frac{\cosh y-e^{-y}(\cosh2y+c')}{\cosh2y+c'}=\frac{(\frac12-c')e^{-y}-\frac12e^{-3y}}{\cosh2y+c'} .
\]
The numerator is at most $e^{-y}$ in absolute value and the denominator is at least $\frac12e^{2y}$.

\emph{The transform of the dressed weight.} We compare $\ell$ with $\xi$. For $b\in[g,2g]$ let $u_b(x):=\frac1{2\pi}\frac{\sin2b}{\cosh2x+\cos2b}$. Then $u_g=\xi$, and since $2\pi u_b=\frac{d}{db}\bigl[-\frac12\log(\cosh2x+\cos2b)\bigr]$,
\[
\ell(x)=\frac12\log\frac{\cosh2x+\cos2g}{\cosh2x+\cos4g}=2\pi\int_g^{2g}u_b(x)\,db .
\]
By
\eqref{ba:eq:residue} with $A'=2b<\pi$, after the substitution of $2x$ for $x$, $\hat u_b(z)=\frac{\sinh(bz)}{2\sinh(\pi z/2)}$. Integrating over $b$ and dividing by $\hat\xi=\hat u_g$ we find
\[
\omega(z):=\frac{\hat\ell(z)}{\hat\xi(z)}=\frac{2\pi\,[\cosh(2gz)-\cosh(gz)]}{z\sinh(gz)} .
\]
The equations $G-k*G=\ell$ and $\rho-k*\rho=\xi$ give $\hat G=\hat\ell/(1-\hat k)$ and $\hat\rho=\hat\xi/(1-\hat k)$ on $\R$. So, by the formula for $\hat\rho=\hat\rho_g$ in the proof of Proposition~\ref{prop:rho}~(ii),
\[
\hat G(z)=\omega(z)\,\hat\rho(z),\qquad \hat\rho(z)=\frac{\cosh(gz/2)}{2\cosh(\zeta z/2)} .
\]

\emph{The shift of contour.} The right side extends to a meromorphic function. At $z=0$ the numerator and the denominator of $\omega$ both vanish to second order, so $\omega$ is regular there. In the lower half-plane the poles of $\hat\rho$ are simple and lie at $-ia,-3ia,-5ia,\dots$, and the poles of $\omega$ are among $-5i,-10i,\dots$. For $|\operatorname{Re}z|\to\infty$, uniformly in every strip of bounded $\operatorname{Im}z$,
\[
\hat G(z)=O\bigl(e^{(g/2-\zeta/2+g)|\operatorname{Re}z|}\bigr)=O\bigl(e^{-g|\operatorname{Re}z|/2}\bigr).
\]
Hence $\hat G$ is integrable on $\R$. By Lemma~\ref{ba:lem:dressing}, $G$ is continuous and integrable, so that
\[
G(x)=\frac1{2\pi}\int_\R e^{-izx}\,\hat G(z)\,dz\qquad\text{for every }x\in\R .
\]
For $x\ge0$ we move the line of integration down to $\operatorname{Im}z=-4$. Since $3a=\frac{15}4<4<5$, only the poles $-ia$ and $-3ia$ are crossed.
The integral over the new line is at most $Ce^{-4x}\le Ce^{-3ax}$, and the residue at $-3ia$ contributes a multiple of $e^{-3ax}$. The residue at $-ia$ contributes $\omega(-ia)$ times what it contributes to the corresponding formula for $\rho$, and by the first part of the proof that is $\kappa_1e^{-ax}$. Finally $ga=\frac\pi4$, so
\[
\omega(-ia)=\frac{2\pi\,[\cos(ga)-\cos(2ga)]}{a\sin(ga)}=\frac{2\pi}a\cdot\frac{\cos\frac\pi4-\cos\frac\pi2}{\sin\frac\pi4}=\frac{2\pi}a=\frac{8\pi}5 .\qedhere
\]
\end{proof}

\begin{remark}[A closed form of the dressed weight]\label{ba:rem:Gclosed}
For every $x\in\R$,
\begin{equation}\label{ba:eq:Gclosed}
G(x)=\operatorname{artanh}\Bigl(\frac{\cos(\pi/8)}{\cosh(5x/4)}\Bigr).
\end{equation}
To see this, use $\cosh2v-\cosh v=2\sinh\frac{3v}2\sinh\frac v2$ and $\sinh v=2\sinh\frac v2\cosh\frac v2$ with $v=gz$, and $\zeta=4g$. The formula $\hat G=\omega\hat\rho$ of the preceding proof becomes, for real $z\ne0$,
\[
\hat G(z)=\frac{2\pi\sinh(3gz/2)}{z\cosh(gz/2)}\cdot\frac{\cosh(gz/2)}{2\cosh(2gz)}=\frac{\pi\sinh(3gz/2)}{z\cosh(2gz)}=\pi\int_0^{3g}\frac{\cosh(sz/2)}{2\cosh(\zeta z/2)}\,ds=\pi\int_0^{3g}\hat\rho_s(z)\,ds .
\]
Here $\rho_s$ is the function in the proof of Proposition~\ref{prop:rho}~(ii); as noted in the proof of part~(i), its formula and that of $\hat\rho_s$ hold for $0\le s<\zeta$, hence on $[0,3g]$. The functions $\rho_s$ are positive, have integral $\frac12$, are continuous in $(s,x)$ and are bounded uniformly in $s\in[0,3g]$. So, by Fubini's theorem, $\pi\int_0^{3g}\rho_s\,ds$ is a continuous integrable function with the transform $\hat G$, and it is equal to $G$, which is
continuous and integrable too. Now put $y=ax$ and $\beta=\pi s/(2\zeta)$, which runs from $0$ to $3\pi/8$. Since $\cosh2y+\cos2\beta=2(\cosh^2y-\sin^2\beta)$,
\[
G(x)=\int_0^{3\pi/8}\frac{\cos\beta\,\cosh y}{\cosh^2y-\sin^2\beta}\,d\beta=\operatorname{artanh}\Bigl(\frac{\sin(3\pi/8)}{\cosh y}\Bigr),
\]
because with $\sigma=\sin\beta/\cosh y$ the integrand is $d\sigma/(1-\sigma^2)$. As $\sin(3\pi/8)=\cos(\pi/8)$, this is \eqref{ba:eq:Gclosed}.

The estimate for $G$ in Lemma~\ref{ba:lem:tails}~(ii) follows once more. Let $x\ge0$ and $\sigma_0:=\cos(\pi/8)/\cosh y\le\cos(\pi/8)<1$. Then $\sigma_0=2\cos(\pi/8)\,e^{-y}/(1+e^{-2y})$ differs from $2\cos(\pi/8)\,e^{-y}$ by at most $2e^{-3y}$, and $0\le\operatorname{artanh}\sigma_0-\sigma_0\le\sigma_0^3/(3(1-\sigma_0^2))\le Ce^{-3y}$. As $\kappa_1=\cos(\pi/8)/\zeta$, the leading constant is $2\cos(\pi/8)/\kappa_1=2\zeta=8\pi/5$. The closed form was proposed in the second referee report named in Appendix~\ref{app:produced}.
\end{remark}

The proof of the half-line limit is by coercivity. In $L^2(0,\infty)$ the operator in \eqref{ba:eq:halflimit} is the identity plus a non-negative operator. A small exponential weight changes this little, so that the weighted equation can be solved with a bound that does not depend on $q$; the weight is what turns convergence in $L^2$ into convergence in $L^1$.

\begin{proof}[Proof of Lemma~\ref{ba:lem:halfline}]
\emph{The equation for $f_q$ is a small perturbation of \eqref{ba:eq:halflimit}.} By Proposition~\ref{prop:rho}~(i) and the upper bound in \eqref{ba:eq:rho}, $0\le f_q(x)\le\rho(q+x)/\epsilon_q\le2e^{-ax}$. With Lemma~\ref{ba:lem:tails}~(i) the last integral in \eqref{ba:eq:half} is therefore between $0$ and $Ce^{-2aq}e^{-ax}$; and by Lemma~\ref{ba:lem:tails}~(ii), $|\rho(q+x)/\epsilon_q-e^{-ax}|\le2e^{-2aq}e^{-3ax}$. As $e^{-2aq}=\epsilon_q^2/\kappa_1^2$, equation \eqref{ba:eq:half} reads
\begin{equation}\label{ba:eq:halfpert}
f_q(x)+\int_0^\infty R_k(x-y)f_q(y)\,dy=e^{-ax}+\eta_q(x),\qquad|\eta_q(x)|\le C\,\epsilon_q^2\,e^{-ax}.
\end{equation}

\emph{Coercivity.} Let $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$ be the norm and the scalar product of the real space $L^2(0,\infty)$, and for $0\le\delta<a$ let $\mathsf R_\delta$ be the operator on it with kernel $e^{\delta(x-y)}R_k(x-y)$. If $v\in L^2(0,\infty)$ is extended by zero to $\R$, Plancherel's theorem gives
$\langle\mathsf R_0v,v\rangle=\frac1{2\pi}\int_\R\hat R_k\,|\hat v|^2\,d\tau\ge0$. Moreover
\[
\|\mathsf R_\delta-\mathsf R_0\|\le\int_\R|e^{\delta x}-1|\,R_k(x)\,dx ,
\]
because the norm of a convolution operator is at most the $L^1$-norm of its kernel. By Lemma~\ref{ba:lem:tails}~(i) and dominated convergence the right side tends to $0$ as $\delta\to0$. Fix $\delta\in(0,a)$ for which it is at most $\frac12$. Then $\langle(1+\mathsf R_\delta)v,v\rangle\ge\frac12\|v\|^2$ for all $v$, and by the Lax--Milgram theorem $1+\mathsf R_\delta$ is invertible with an inverse of norm at most $2$.

\emph{The limit.} The function $e^{\delta x}e^{-ax}$ is square integrable. Let $v$ be the solution of $(1+\mathsf R_\delta)v=e^{\delta x}e^{-ax}$ in $L^2(0,\infty)$, and put $f_\infty:=e^{-\delta x}v$. Multiplication of \eqref{ba:eq:halflimit} by $e^{\delta x}$ shows that $f_\infty$ solves it, for almost every $x$; as $R_k$ is bounded and continuous and $f_\infty$ is integrable, the integral in \eqref{ba:eq:halflimit} is continuous in $x$, and
we change $f_\infty$ on a null set so that it is continuous and the equation holds for all $x>0$. Subtract \eqref{ba:eq:halflimit} from \eqref{ba:eq:halfpert} and multiply by $e^{\delta x}$. Since $e^{\delta x}f_q$ is square integrable, this gives
\[
(1+\mathsf R_\delta)\bigl[e^{\delta x}(f_q-f_\infty)\bigr]=e^{\delta x}\eta_q,\qquad\text{so}\qquad\bigl\|e^{\delta x}(f_q-f_\infty)\bigr\|\le2\,\|e^{\delta x}\eta_q\|\le C\,\epsilon_q^2 ,
\]
and by Cauchy--Schwarz $\int_0^\infty|f_q-f_\infty|\,dx\le\|e^{-\delta x}\|\,\|e^{\delta x}(f_q-f_\infty)\|\le C\epsilon_q^2$.

\emph{Signs.} As $\epsilon_q\to0$ for $q\to\infty$, $f_\infty$ is the limit in $L^1(0,\infty)$ of the non-negative functions $f_q$, so it is non-negative. It is not zero, because the right side of \eqref{ba:eq:halflimit} is not. Hence $A$ and $B$ are positive, and they are finite because $f_\infty$ is integrable.
\end{proof}
\space%
\section{Notation}\label{app:notation}

The table lists the notation by the part of the paper in which it is introduced. A dagger ($\dagger$) marks a symbol that has another meaning in another part; these symbols are collected in Table~\ref{tab:clash}.
Letters used inside one proof only are not listed.

\begingroup\small
\setlength{\LTpre}{6pt}\setlength{\LTpost}{6pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}@{}}
\caption{Notation by part.}\label{tab:notation}\\
\toprule Symbol & Meaning & Where\\ \midrule\endfirsthead
\toprule Symbol & Meaning & Where\\ \midrule\endhead
\bottomrule\endfoot
\multicolumn{3}{@{}l}{\emph{Whole paper}}\\
$t$; $\phi$ & weight of a non-flat edge; golden ratio $(1+\sqrt5)/2$ & Def.~\ref{def:model}, Thm.~\ref{thm:G}\\
$h$, $N(h)$, $\xi$, $B$ & height function, number of non-flat edges, data, set that carries the data & Def.~\ref{def:model}\\
$\PP^\xi_G$, $\E^\xi_G$, $\PP^\xi_D$, $Z(G,\xi)$ & measure, expectation, measure of a domain, partition function & Def.~\ref{def:model}\\
$\partial D^\dagger$ & vertices of $D$ with a neighbour outside $D$ (inner boundary) & Def.~\ref{def:model}, \ref{def:boxes}\\
$\Lambda_n^\dagger$ & box $(-n,n)^2\cap\Z^2=\{|v|\le n-1\}$ & Def.~\ref{def:model}, \ref{def:boxes}\\
$O_{h\ge k}(n,N)^\dagger$ & circuit around $\Lambda_n$ in $\Lambda_N\setminus\Lambda_n$ with $h\ge k$ & Def.~\ref{def:boxes}\\
nn-path, path & nearest-neighbour path (``path'' in Sections~\ref{sec:rsw} and~\ref{fin:sec}) & Def.~\ref{def:model}\\
$*$-path & diagonal steps also allowed; in a face domain only inside its plaquettes & Def.~\ref{def:model}, \ref{def:facedomain}\\
$O_{N,M}^\dagger$, $Z^{[w]}_{N,M}$, $\PP^{(0)}_{O_{N,M}}$ & cylinder, partition function of winding $w$, balanced measure & Def.~\ref{def:cyl}\\
$T_w^\dagger$, $\Lambda_N(w)^\dagger$, $\Delta_t(\alpha)$ & transfer matrix, its Perron eigenvalue, tilt deficit & Lemma~\ref{lem:perron}, Def.~\ref{def:tilt}\\
$C_Q$, $\alpha_0$ & constants of the hypothesis on the tilt deficit & Hyp.~\ref{hyp:Q}\\
$C_A$, $C_1^\dagger$ & constants of Theorem~\ref{thm:A}; $C_1=19\log\phi$ & Thm.~\ref{thm:A}\\
\midrule\multicolumn{3}{@{}l}{\emph{Section~\ref{tl:sec:tools}, Appendices~\ref{tl:app:tools} and~\ref{tl:app:jordan}}}\\
$\mathrm w(d)$ & weight of an edge with height difference $d$: $1,t,0$ & \eqref{tl:eq:w}\\
$M(g)^\dagger$, $c(g)$, $a_e$, $\operatorname{cut}$, $\nu^\dagger$, $B_+$ & weight of $g=|h|$, number of free clusters, edge parameters, cut and cycle number, set of vertices whose clusters do not count (the data set $B$ in the application, arbitrary in Lemma~\ref{tl:lem:superm}) & Section~\ref{tl:ssec:abs}\\
$\zeta^\dagger$ & least height function that is $\ge m$ and extends the data & \eqref{tl:eq:minext}\\
$\mathcal C^\dagger$ & family of connected sets & Prop.~\ref{prop:push}\\
$\mathrm{Strip}_n$, $K^\dagger$, $\PP^\xi_{\mathrm{Strip}}$, $\PP^{\xi,\nu}_{\mathrm{Strip}}$ & $\Z\times\{0,\dots,n\}$, bound on the data, strip measure, the same with extra data $\nu$ on a finite set & Section~\ref{tl:ssec:strip}\\
$\operatorname{Fill}$, $E_F$, $\omega_{\mathrm{out}}$, $w_j$, $A_1,\dots,A_4$ & filled region, edges of a face domain, outer boundary walk, its vertices, arcs of a quad & Def.~\ref{def:facedomain}\\
$\mathcal U$, $T_s^\dagger$ & complement of $\operatorname{Fill}$, tracks & Lemmas~\ref{tl:lem:fill}, \ref{tl:lem:outer}\\
$\partial_{\mathrm e}S$ & edges with exactly one end in $S$ & Section~\ref{tl:app:parity}\\
$\mathcal K^\dagger$, $I(C)$, $X(C)^\dagger$ & closed polygon or bi-infinite curve; inside and outside of a polygon & Def.~\ref{tl:def:curve}, Thm.~\ref{thm:jordan}\\
$\mathrm{Left}$, $\mathrm{Right}$ & sides of a bi-infinite curve; used in all planar parts & Thm.~\ref{thm:jordan}\\
\midrule\multicolumn{3}{@{}l}{\emph{Section~\ref{sec:rsw} and Appendix~\ref{app:rsw}}}\\
$S(a,b)$ & slab $\Z\times\{a,\dots,b\}$; $S(0,n)=\mathrm{Strip}_n$ & Section~\ref{rsw:ssec:setting}\\
$\widehat\gamma$ & path from row to row with its two vertical rays & Section~\ref{rsw:ssec:setting}\\
$x^*$, $c'$ & root of $x=1-x^4/486$; $c'=1-x^*$ & Def.~\ref{def:rswconst}\\
$u^\dagger$, $\ell^\dagger$ & thresholds ``high'' and ``low'': $\lceil3k/4\rceil$, $\lfloor k/4\rfloor+1$ & Def.~\ref{def:rswconst}\\
$s^\dagger$, $I_j$, $\tilde I_j$, $L_j^\dagger$ & slit width, slits on the two rows, vertical lines & Section~\ref{rsw:ssec:slits}\\
$\mathcal E_{\ge u}$, $\mathcal E_{\le\ell}$, $\mathcal H_j$, $\mathcal S$ & slit events & Section~\ref{rsw:ssec:slits}\\
$c_0$, $\kappa^\dagger$, $\lambda^\dagger$ & $c_0\in(0,c']$, $\kappa=\lceil c_0k\rceil$, $\lambda=\lceil(\kappa+1)/2\rceil$ & Lemma~\ref{rsw:lem:bridge}, Thm.~\ref{thm:rsw}\\
$\mathcal B_{\ge p}(j)$, $\mathcal T$, $Q_m$, $\xi_3$ & bridging events, boxes, slit data of triple width & Lemma~\ref{rsw:lem:bridge}\\
$R^\dagger$, $S_L$, $S_R$, $\mathcal H(R)$, $\mathcal V_L$, $\mathcal V_R$ & rectangle, side squares, their crossing events & Section~\ref{rsw:ssec:annulus}\\
$c_1^\dagger$, $C_1^\dagger$; $c_R$, $C_R$, $K_R$ & constants of the theorem and of its corollary & Thm.~\ref{thm:rsw}, Cor.~\ref{cor:rswform}\\
\midrule\multicolumn{3}{@{}l}{\emph{Section~\ref{sec:geo} and Appendix~\ref{app:geo}}}\\
lift, $\mathbb L$ & periodic lift $\Z\times\{0,\dots,M-1\}$ of the cylinder; written $\mathbb L$ from Section~\ref{ci:ssec:fold} on & Section~\ref{geo:ssec:regions}\\
$\partial Q^\dagger$ & vertices outside $Q$ adjacent to $Q$ (outer boundary); inside the slice for hulls & Section~\ref{geo:ssec:regions}\\
$S=\{s_0,\dots,s_{2n-1}\}$, $A(S,n,k)$ & starting points; event of alternating crossings & Def.~\ref{def:ridgeevents}\\
$C(h)$, $X(h)$, $X^\dagger$, $h^*$ & explored low clusters, explored set, its fixed value, a fixed realisation & Def.~\ref{def:regions}\\
$\widehat C$, $\widehat X$ & preimages in the lift & Appendix~\ref{app:geo}\\
$\widetilde V_x$, $V$ & region; a lifted copy & Def.~\ref{def:regions}\\
$\mathrm{Slice}_j$, $\mathrm{Triple}_y$, $B_y$, $T_y^\dagger$ & slices, triples, first and last row of a triple & Def.~\ref{def:regions}\\
$U^{x,y}$, $Q^{x,y'\,\dagger}$ & pieces of a region in a triple and in its slices & Prop.~\ref{prop:Qdomains}\\
$\overline Q$, $\mathrm{Out}(Q)$, $\mathrm{Bottom}(Q)$, $\mathrm{Top}(Q)$ & hull, its outside, its extreme rows & Def.~\ref{def:hull}\\
$\Lambda_L(Q)^\dagger$, $\Lambda_R(Q)^\dagger$ & left and right layer of a hull & Def.~\ref{def:hull}\\
\midrule\multicolumn{3}{@{}l}{\emph{Section~\ref{sec:circuits} and Appendix~\ref{app:circuits}}}\\
$\theta^\dagger$, $L^\dagger$ & translation of the lift by one period; $\lceil\alpha N\rceil$ & Section~\ref{ci:ssec:fold}\\
$f_a$, $\mathcal B(\ell)$ & folding map; event of two crossings with heights differing by $\ell$ & Lemma~\ref{lem:fold}\\
$A_j(n,k)$, $c_i$, $J_j^\dagger$ & chain events, heights of the chain, target heights & Def.~\ref{def:ridgeevents}\\
$Y$, $\mathcal C_j$ & unexplored region, event on which it is defined & Lemma~\ref{ci:lem:explored}\\
$\mathrm{Fr}$, $W_i$, $g_i$, $A_+$, $A_-$ & right front, explored clusters, their crossings, right and left components & Appendix~\ref{ci:app:chain}\\
$c_0$, $\delta^\dagger$, $\eta$, $\tau^\dagger$, $\alpha^\dagger$ & $c'/2$, slit parameter, $\delta/12$, height of a fence, tilt $k/(\eta r)$ & Def.~\ref{def:params}\\
$\mathcal G_X$ & event $\{X(h)=X\}$ & Section~\ref{ci:ssec:low}, \eqref{ci:eq:X}\\
$\mathcal R$, $\mathcal F$, $\mathcal D^Q$, $\mathcal H^Q$ & ridge event, fence event, low barrier, high path in a hull & Sections~\ref{ci:ssec:cells}, \ref{ci:ssec:fences}\\
$\mathrm{Exp}$, $Q^\circ$, $\hat\xi$ & exploration of the ridges, free part of a hull, slit data & Section~\ref{ci:ssec:fences}\\
$D^{x,y}$, $p_{k,r}^\dagger$ & domain between two fences, crossing probability in a strip & Section~\ref{ci:ssec:ridges}\\
\midrule\multicolumn{3}{@{}l}{\emph{Section~\ref{fin:sec}}}\\
$|v|$, $|v|_1$, $d$ & sup-norm, $\ell^1$-norm, graph distance of $\Z^2$ & Def.~\ref{def:boxes}\\
$\partial\Lambda_n^\dagger$, $\PP^\xi_n$, $A(n,N)$ & outer boundary of the box (exception to $\partial D$), measure on the box with data there, annulus & Def.~\ref{def:boxes}\\
$\ell^\dagger$ & bound on the data & Thm.~\ref{thm:G}\\
$\mathrm{clip}$, $X_n^\dagger$, $v_n$ & truncation at $\pm1$; data with values in $\{-1,0,1\}$; least second moment & \eqref{fin:eq:vn}\\
$\mathrm{Ext}$, $E^\dagger$, $D_0$, $D_0'$ & region explored from outside, event, remaining domain, its interior & Section~\ref{fin:ssec:recursion}\\
$\delta^\dagger$, $R^\dagger$, $c_v$, $M_0$, $\varepsilon_t$ & constants of the recursion & Lemmas~\ref{fin:lem:dyadic}--\ref{fin:lem:small}\\
\midrule\multicolumn{3}{@{}l}{\emph{Section~\ref{gm:sec}}}\\
$\partial^+V$, $\overline V$ & outside neighbours of $V$ (outer boundary); $V\cup\partial^+V$ & Section~\ref{gm:ssec:statement}\\
$\mu^\dagger$, $\mathcal L$ & Gibbs measure on $\Z^2$; sublattice of rank two & Def.~\ref{gm:def:gibbs}\\
$R^\dagger$, $G_N$, $U$ & revealed set, event that the exploration misses $\Lambda_m$, unexplored domain & Section~\ref{gm:ssec:proof}\\
$H(h)^\dagger$ & lower limit of the averages of $h$ over boxes & Lemma~\ref{gm:lem:extremal}\\
$m_n$, $h^{(n)}$, $\Lambda_p$ & least height on $\partial\Lambda_n$, surface raised to a cone, box on which the cone is $\ge0$ & Lemma~\ref{gm:lem:cone}\\
$C^\pm(h)$, $T(h)^\dagger$ & infinite clusters of $\{h\ge0\}$ and $\{h<0\}$; filled set & Section~\ref{gm:ssec:coexist}\\
\midrule\multicolumn{3}{@{}l}{\emph{Section~\ref{ba:sec:main} and Appendix~\ref{ba:app}}}\\
$W^\dagger$, $n^\dagger$ & circumference and winding & Def.~\ref{def:golden}\\
$g^\dagger$, $\zeta^\dagger$, $\kappa^\dagger$ & $\pi/5$, $4\pi/5$, $\frac5{16}\phi^3$ & \eqref{ba:eq:const}\\
$\mathrm V$, $\mathrm D$, $G_{W,n}^\dagger$, $S_n^\dagger$, $\Lambda_G^\dagger$, $p_W^\dagger$ & vertical weights, half of the horizontal weights, golden matrix, row states, Perron eigenvalue, its normalised logarithm & Def.~\ref{def:golden}\\
$\operatorname{spr}$ & spectral radius & Section~\ref{ba:sec:main}\\
$\gamma^\dagger$, $u^\dagger$, $s^\dagger$, $\theta_j^\dagger$, $\sigma^\dagger$ & anisotropy, spectral parameter, stagger, column shifts, $s/\gamma$ & Section~\ref{ba:ssec:fusion}\\
$R(u)^\dagger$, $T_0(u)^\dagger$, $t_s(u)$ & $R$-matrix, monodromy, six-vertex transfer matrix & \eqref{ba:eq:R}, \eqref{ba:eq:T}\\
$\mathcal A,\mathcal B,\mathcal C,\mathcal D$; $\mathrm a(u)$, $\mathrm d(u)$; $\Omega$ & blocks of $T_0$; vacuum eigenvalues; vacuum & Section~\ref{ba:ssec:aba}, \eqref{ba:eq:ad}\\
$M^\dagger$, $x_j$, $u_j$, $Q(u)^\dagger$, $\Lambda_{\mathrm{BA}}^\dagger$, $\Phi$ & number of down spins, Bethe roots, their spectral form, their polynomial, Bethe eigenvalue and vector & Section~\ref{ba:ssec:roots}\\
$\psi$, $\Theta$, $J_j^\dagger$, $E_j^\dagger$, $S(x)^\dagger$ & functions in the Bethe equations, the equations, Yang--Yang action & \eqref{ba:eq:psi}--\eqref{ba:eq:YY}\\
$\xi(x)^\dagger$, $k(x)^\dagger$, $\rho(x|q)$, $m(q)^\dagger$, $F(q)$, $\ell(x)^\dagger$ & source, kernel, density, mass, free-energy integral, its weight & \eqref{ba:eq:ell}, \eqref{ba:eq:Cq}\\
$q_\nu$, $p(\nu)^\dagger$, $\kappa_1$ & end point for slope $\nu$, limiting free energy, constant of the density & \eqref{ba:eq:rho}, \eqref{ba:eq:p}\\
$H^\dagger$, $\chi(z)^\dagger$, $\lambda_i^\dagger$, $\mu_i$ & counting function, quantiles, ordered roots, frozen roots & Section~\ref{ba:ssec:cond}\\
$G(x)^\dagger$, $C_*$ & dressed weight, constant of the comparison & Lemmas~\ref{ba:lem:dressing}, \ref{ba:lem:G}\\
$a$, $\epsilon_q$, $R_k(x)^\dagger$ & decay rate $\pi/\zeta=5/4$, size $\kappa_1e^{-aq}$ of the density at the end point, resolvent kernel $\sum_{j\ge1}k^{*j}$ & Section~\ref{ba:ssec:smallslope}\\
$f_q^\dagger$, $f_\infty^\dagger$, $A$, $B$ & density seen from the end point, its half-line limit, mass and exponential moment of the limit & Section~\ref{ba:ssec:smallslope}, Lemma~\ref{ba:lem:halfline}\\
\end{longtable}

\begin{longtable}{@{}p{0.13\textwidth}p{0.82\textwidth}@{}}
\caption{Symbols with more than one meaning.}\label{tab:clash}\\
\toprule Symbol & Meanings\\ \midrule\endfirsthead
\toprule Symbol & Meanings\\ \midrule\endhead
\bottomrule\endfoot
$\partial$ & \emph{inner} boundary of a domain (Sections~\ref{sec:results}, \ref{tl:sec:tools}, \ref{fin:sec}); \emph{outer} boundary (Sections~\ref{sec:geo}, \ref{sec:circuits}, and $\partial\Lambda_n$ in Section~\ref{fin:sec}), written $\partial^+$ in Section~\ref{gm:sec}; set of cut edges in one proof of Appendix~\ref{tl:app:tools}, elsewhere there written $\partial_{\mathrm e}$\\
$O$ & cylinder $O_{N,M}$; circuit event $O_{h\ge k}(n,N)$\\
$\Lambda$ & box $\Lambda_n$; eigenvalues $\Lambda_N(w)$, $\Lambda_G$, $\Lambda_{\mathrm{BA}}$, always with arguments; layers $\Lambda_L(Q)$, $\Lambda_R(Q)$ of a hull\\
$c_1$, $C_1$ & constants of Theorem~\ref{thm:rsw}; $c_1=c_Rc_0/2$ (Section~\ref{sec:circuits}); $c_1(t,H)$ (Lemma~\ref{fin:lem:zerodata}); $C_1=19\log\phi$ (Theorem~\ref{thm:A})\\
$c_0$ & any number in $(0,c']$ (Section~\ref{sec:rsw}); $c'/2$ (Section~\ref{sec:circuits})\\
$\alpha$ & tilt; label $0,+,-$ of a slit event (Section~\ref{sec:rsw}); state of an auxiliary line (Section~\ref{ba:sec:main})\\
$\gamma$ & path or crossing; anisotropy\\
$\delta$ & slit width relative to the height; probability in the recursion (Lemma~\ref{fin:lem:dyadic}); vertical steps $\delta_j$ (Definition~\ref{def:golden})\\
$\zeta$ & least extension of data; other data and values of $|h|$; $4\pi/5$\\
$\theta$ & translation by one period; column shifts $\theta_j$\\
$\kappa$ & height $\lceil c_0k\rceil$; $\frac5{16}\phi^3$\\
$\lambda$ & height $\lceil(\kappa+1)/2\rceil$; ordered roots $\lambda_i$\\
$\nu$ & cycle number (Section~\ref{tl:ssec:abs}); data on a finite set of the strip (Section~\ref{tl:ssec:strip}); slope (Section~\ref{ba:sec:main})\\
$\xi$ & boundary data; $\psi'/(2\pi)$\\
$\rho$ & root vertex of the chain, a crossing, a ray count (planar parts); density of the Bethe roots\\
$\sigma$ & lattice symmetry or crossing; ratio $s/\gamma$; in $\sigma^-_j$ the lowering operator at site $j$ (Appendix~\ref{ba:app})\\
$\tau$ & height of a fence; shift $\tau_j$ of slit data (Section~\ref{sec:rsw})\\
$\chi$ & data on explored domains; quantiles $\chi(z)$; parity function $\chi_K$ (Appendix~\ref{app:geo})\\
$D$, $E$ & domain, edge set or data set; matrix $\mathrm D$, functions $E_j$; event $E$ (Section~\ref{fin:sec})\\
$f$ & fused vertex weight \eqref{ba:eq:nineteen}; the function $\sin(x+\gamma)/\sin x$ (Appendix~\ref{ba:app}); folding map $f_a$; densities $f_q$, $f_\infty$ on the half-line (Section~\ref{ba:ssec:smallslope}); otherwise a test function\\
$h$ & height function; the function $\sin\gamma/\sin x$ (Appendix~\ref{ba:app})\\
$G$ & graph; golden matrix $G_{W,n}$; dressed weight $G(x)$\\
$H$, $\mathcal H$ & height of a circuit (Lemma~\ref{fin:lem:zerodata}); average height $H(h)$ (Section~\ref{gm:sec}); counting function; crossing events $\mathcal H_j$, $\mathcal H(R)$, $\mathcal H^Q$\\
$K_R$ & constant of Corollary~\ref{cor:rswform}; the compact convex set of Section~\ref{ba:ssec:cond} (Appendix~\ref{ba:app})\\
$\mu$ & Gibbs measure (Section~\ref{gm:sec}); frozen roots $\mu_i$; the measure $d\mu$ (Appendix~\ref{ba:app})\\
$J_j$, $L$ & intervals of heights and Bethe numbers; $\lceil\alpha N\rceil$ and vertical lines $L_j$\\
$K$, $\mathcal K$, $k$ & bound on strip data, height, component; curve; height and kernel $k(x)$\\
$M$, $N$, $W$, $n$ & height and circumference of the cylinder; number of down spins $M$, circumference $W$, winding $n$ (Section~\ref{ba:sec:main}); $n$ also scale and half the number of crossings; $N=2W$ in the condensation argument (Appendix~\ref{ba:app}); $W_i$ explored clusters\\
$Q$ & box or bounding rectangle; piece of a region; polynomial $Q(u)$\\
$R$, $\mathcal R$ & rectangle; ratio of scales (Lemma~\ref{lem:vnrecursion}); revealed set (Section~\ref{gm:sec}); $R$-matrix $R(u)$; resolvent kernel $R_k(x)$; ridge event $\mathcal R$\\
$S$ & vertex set, starting points, slab $S(a,b)$; row states $S_n$, magnetisation $S^z$, action $S(x)$\\
$T$ & transfer matrix $T_w$, tracks $T_s$, last row $T_y$, filled set $T(h)$ (Section~\ref{gm:sec}), monodromy $T_0(u)$; event $\mathcal T$ (Section~\ref{sec:rsw}), map $\mathcal T$ (Appendix~\ref{ba:app})\\
$X$ & explored set; outside $X(C)$ of a polygon; data $X_n$\\
$g$ & value of $|h|$ (Section~\ref{tl:ssec:abs}); explored crossings $g_i$ (Section~\ref{sec:circuits}); $\pi/5$\\
$\ell$ & threshold ``low'' (Section~\ref{sec:rsw}); bound on the data; function $\ell(x)$\\
$m$ & lower bound of data; number of slices; scale; mass $m(q)$\\
$p$ & probability of a crossing; limiting free energy $p(\nu)$ and $p_W(n)$\\
$s$ & slit width; starting points $s_i$; stagger; sign (Lemma~\ref{fin:lem:law})\\
$u$ & threshold ``high''; spectral parameter; a vertex\\
\end{longtable}
\endgroup
\space%

\begin{thebibliography}{99}
\bibitem{AD78} R.~Ahlswede, D.~E.~Daykin, \emph{An inequality for the weights of two families of sets, their unions and intersections}, Z.\ Wahrsch.\ Verw.\ Gebiete \textbf{43} (1978), 183--185.
\bibitem{ABF84} G.~E.~Andrews, R.~J.~Baxter, P.~J.~Forrester, \emph{Eight-vertex SOS model and generalized Rogers--Ramanujan-type identities}, J.\ Stat.\ Phys.\ \textbf{35} (1984), nos.~3/4, 193--266.
\bibitem{Bab82} H.~M.~Babujian, \emph{Exact solution of the one-dimensional isotropic Heisenberg chain with arbitrary spins $S$}, Phys.\ Lett.\ A \textbf{90} (1982), 479--482, doi:10.1016/0375-9601(82)90403-0.
\bibitem{Bab83} H.~M.~Babujian, \emph{Exact solution of the isotropic Heisenberg chain with arbitrary spins: thermodynamics of the model}, Nucl.\ Phys.\ B \textbf{215} (1983), 317--336, doi:10.1016/0550-3213(83)90668-5.
\bibitem{BHM00} I.~Benjamini, O.~H\"aggstr\"om, E.~Mossel, \emph{On random graph homomorphisms into $\mathbb Z$}, J.\ Combin.\ Theory Ser.\ B \textbf{78} (2000), 86--114, doi:10.1006/jctb.1999.1931.
\bibitem{Bir57} G.~Birkhoff, \emph{Extensions of Jentzsch's theorem}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{85} (1957), 219--227, doi:10.1090/S0002-9947-1957-0087058-6.
\bibitem{BK89} R.~M.~Burton, M.~Keane, \emph{Density and uniqueness in percolation}, Commun.\ Math.\ Phys.\ \textbf{121} (1989), 501--505.
\bibitem{CAP20} O.~Cohen-Alloro, R.~Peled, \emph{Rarity of extremal edges in random surfaces and other theoretical applications of cluster algorithms}, Ann.\ Appl.\ Probab.\ \textbf{30} (2020), 2439--2464, doi:10.1214/20-AAP1562; arXiv:1711.00259.
\bibitem{CPST21} N.~Chandgotia, R.~Peled, S.~Sheffield, M.~Tassy, \emph{Delocalization of uniform graph homomorphisms from $\mathbb Z^2$ to $\mathbb Z$}, Commun.\ Math.\ Phys.\ \textbf{387} (2021), 621--647, doi:10.1007/s00220-021-04181-0; arXiv:1810.10124.
\bibitem{CW76} S.~T.~Chui, J.~D.~Weeks, \emph{Phase transition in the two-dimensional Coulomb gas, and the interfacial roughening transition}, Phys.\ Rev.\ B \textbf{14} (1976), 4978--4982, doi:10.1103/PhysRevB.14.4978.
\bibitem{dN85} M.~den Nijs, \emph{Corrections to scaling and self-duality in the restricted solid-on-solid model}, J.\ Phys.\ A: Math.\ Gen.\ \textbf{18} (1985), L549--L556.
\bibitem{dN85b} M.~den Nijs, \emph{String melting of the floating phase in antiferromagnetic clock models}, Phys.\ Rev.\ B \textbf{31} (1985), 266--275.
\bibitem{dN85c} M.~den Nijs, \emph{Antiferromagnetic restricted solid-on-solid model: Ising models on rough surfaces}, Phys.\ Rev.\ B \textbf{32} (1985), 4785--4788, doi:10.1103/PhysRevB.32.4785.
\bibitem{dN90} M.~den Nijs, \emph{Preroughening of crystal surfaces and energy differences between inside and outside corners}, Phys.\ Rev.\ Lett.\ \textbf{64} (1990), 435--438.
\bibitem{dNR89} M.~den Nijs, K.~Rommelse, \emph{Preroughening transitions in crystal surfaces and valence-bond phases in quantum spin chains}, Phys.\ Rev.\ B \textbf{40} (1989), 4709--4734.
\bibitem{DMS80} E.~Domany, D.~Mukamel, A.~Schwimmer, \emph{Phase diagram of the $Z(5)$ model on a square lattice}, J.\ Phys.\ A: Math.\ Gen.\ \textbf{13} (1980), L311--L320, doi:10.1088/0305-4470/13/9/007.
\bibitem{DP96} J.-D.~Deuschel, \'A.~Pisztora, \emph{Surface order large deviations for high-density percolation}, Probab.\ Theory Related Fields \textbf{104} (1996), 467--482, doi:10.1007/BF01198162.
\bibitem{Die} R.~Diestel, \emph{Graph Theory}, 6th ed., Graduate Texts in Mathematics \textbf{173}, Springer, 2025, Chapter~4, doi:10.1007/978-3-662-70107-2.
\bibitem{DS09} T.~C.~Dorlas, M.~Samsonov, \emph{On the thermodynamic limit of the 6-vertex model}, arXiv:0903.2657 (v1, 2009).
\bibitem{DGPS21} H.~Duminil-Copin, A.~Glazman, R.~Peled, Y.~Spinka, \emph{Macroscopic loops in the loop $O(n)$ model at Nienhuis' critical point}, J.\ Eur.\ Math.\ Soc.\ \textbf{23} (2021), 315--347, doi:10.4171/JEMS/1012; arXiv:1707.09335.
\bibitem{DHLRR} H.~Duminil-Copin, M.~Harel, B.~Laslier, A.~Raoufi, G.~Ray, \emph{Logarithmic variance for the height function of square-ice}, Commun.\ Math.\ Phys.\ \textbf{396} (2022), 867--902, doi:10.1007/s00220-022-04483-x; arXiv:1911.00092.
\bibitem{DKKMT} H.~Duminil-Copin, K.~K.~Kozlowski, D.~Krachun, I.~Manolescu, T.~Tikhonovskaia, \emph{On the six-vertex model's free energy}, Commun.\ Math.\ Phys.\ \textbf{395} (2022), 1383--1430, doi:10.1007/s00220-022-04459-x; arXiv:2012.11675. The theorem, section and equation numbers cited here are the same in the published version and in arXiv:2012.11675v2.
\bibitem{DKLM26} H.~Duminil-Copin, K.~K.~Kozlowski, P.~Lammers, I.~Manolescu, \emph{Gaussian free field convergence of the six-vertex model with $-1\le\Delta\le-\frac12$}, arXiv:2603.06268 (v1, 6 March 2026). Preprint.
\bibitem{DKMO} H.~Duminil-Copin, A.~Karrila, I.~Manolescu, M.~Oulamara, \emph{Delocalization of the height function of the six-vertex model}, J.\ Eur.\ Math.\ Soc.\ \textbf{26} (2024), no.~11, 4131--4190, doi:10.4171/JEMS/1436; arXiv:2012.13750. The section, theorem, equation, figure and footnote numbers cited here are the same in the published version and in arXiv:2012.13750v2; page numbers refer to arXiv:2012.13750v2.
\bibitem{DST17} H.~Duminil-Copin, V.~Sidoravicius, V.~Tassion, \emph{Continuity of the phase transition for planar random-cluster and Potts models with $1\le q\le4$}, arXiv:1505.04159 (v1, 2015); published as Commun.\ Math.\ Phys.\ \textbf{349} (2017), 47--107; we cite the arXiv version, which is the one we read.
\bibitem{DCT20} H.~Duminil-Copin, V.~Tassion, \emph{Renormalization of crossing probabilities in the planar random-cluster model}, arXiv:1901.08294 (v1, 2019); published as Moscow Math.\ J.\ \textbf{20} (2020), 711--740, doi:10.17323/1609-4514-2020-20-4-711-740; we cite the arXiv version, which is the one we read.
\bibitem{DCRT19} H.~Duminil-Copin, A.~Raoufi, V.~Tassion, \emph{Sharp phase transition for the random-cluster and Potts models via decision trees}, Ann.\ of Math.\ \textbf{189} (2019), 75--99, doi:10.4007/annals.2019.189.1.2; arXiv:1705.03104.
\bibitem{ES88} R.~G.~Edwards, A.~D.~Sokal, \emph{Generalization of the Fortuin--Kasteleyn--Swendsen--Wang representation and Monte Carlo algorithm}, Phys.\ Rev.\ D \textbf{38} (1988), 2009--2012, doi:10.1103/PhysRevD.38.2009.
\bibitem{EHMPS91} H.~G.~Evertz, M.~Hasenbusch, M.~Marcu, K.~Pinn, S.~Solomon, \emph{Stochastic cluster algorithms for discrete Gaussian (SOS) models}, Phys.\ Lett.\ B \textbf{254} (1991), 185--191, doi:10.1016/0370-2693(91)90418-P.
\bibitem{Fad96} L.~D.~Faddeev, \emph{How algebraic Bethe ansatz works for integrable model}, arXiv:hep-th/9605187 (v1, 1996); reprinted in: Fifty Years of Mathematical Physics, World Scientific, 2016, 370--439, doi:10.1142/9789814340960\_0031; we cite the arXiv version, which is the one we read.
\bibitem{FGK25} S.~Faulmann, F.~G\"ohmann, K.~K.~Kozlowski, \emph{Low-temperature spectrum of the quantum transfer matrix of the XXZ chain in the massless regime}, arXiv:2305.06679 (v3, 2025).
\bibitem{FKG71} C.~M.~Fortuin, P.~W.~Kasteleyn, J.~Ginibre, \emph{Correlation inequalities on some partially ordered sets}, Commun.\ Math.\ Phys.\ \textbf{22} (1971), 89--103.
\bibitem{FYF90} H.~Frahm, N.-C.~Yu, M.~Fowler, \emph{The integrable XXZ Heisenberg model with arbitrary spin: construction of the Hamiltonian, the ground-state configuration and conformal properties}, Nucl.\ Phys.\ B \textbf{336} (1990), 396--434.
\bibitem{FS81} J.~Fr\"ohlich, T.~Spencer, \emph{The Kosterlitz--Thouless transition in two-dimensional Abelian spin systems and the Coulomb gas}, Commun.\ Math.\ Phys.\ \textbf{81} (1981), 527--602.
\bibitem{GMW81} M.~Gaudin, B.~M.~McCoy, T.~T.~Wu, \emph{Normalization sum for the Bethe's hypothesis wave functions of the Heisenberg--Ising chain}, Phys.\ Rev.\ D \textbf{23} (1981), 417--419, doi:10.1103/PhysRevD.23.417.
\bibitem{GHZ25} A.~Glazman, M.~Harel, N.~Zelesko, \emph{Planar percolation and the loop $O(n)$ model}, arXiv:2508.20917 (v3, 2026).
\bibitem{GL25} A.~Glazman, P.~Lammers, \emph{Delocalisation and continuity in 2D: loop $O(2)$, six-vertex, and random-cluster models}, Commun.\ Math.\ Phys.\ \textbf{406} (2025), article~108, doi:10.1007/s00220-025-05259-9.
\bibitem{GM21} A.~Glazman, I.~Manolescu, \emph{Uniform Lipschitz functions on the triangular lattice have logarithmic variations}, Commun.\ Math.\ Phys.\ \textbf{381} (2021), 1153--1221, doi:10.1007/s00220-020-03920-z; arXiv:1810.05592 (v3, 2023).
\bibitem{Gri64} R.~B.~Griffiths, \emph{Magnetization curve at zero temperature for the antiferromagnetic Heisenberg linear chain}, Phys.\ Rev.\ \textbf{133} (1964), A768--A775, doi:10.1103/PhysRev.133.A768.
\bibitem{Gus80} E.~Gusev, \emph{Weak convergence of wave values in quantum Heisenberg model}, Rep.\ Math.\ Phys.\ \textbf{18} (1980), 399--410, doi:10.1016/0034-4877(80)90101-9.
\bibitem{HP96} M.~Hasenbusch, K.~Pinn, \emph{Computing the roughening transition of Ising and solid-on-solid models by BCSOS model matching}, arXiv:cond-mat/9605019 (v1, 1996).
\bibitem{Hol74} R.~Holley, \emph{Remarks on the FKG inequalities}, Commun.\ Math.\ Phys.\ \textbf{36} (1974), 227--231.
\bibitem{Kar23} A.~M.~Karrila, \emph{Logarithmic delocalization of random Lipschitz functions on honeycomb and other lattices}, arXiv:2309.14895 (v1, 2023).
\bibitem{Kes82} H.~Kesten, \emph{Percolation theory for mathematicians}, Birkh\"auser, Boston, 1982, doi:10.1007/978-1-4899-2730-9.
\bibitem{Kes86} H.~Kesten, \emph{Aspects of first passage percolation}, in: \'Ecole d'\'et\'e de probabilit\'es de Saint-Flour XIV, Lecture Notes in Math.\ \textbf{1180}, Springer, 1986, 125--264, doi:10.1007/BFb0074919.
\bibitem{KMT99} N.~Kitanine, J.~M.~Maillet, V.~Terras, \emph{Form factors of the XXZ Heisenberg spin-$\frac12$ finite chain}, Nucl.\ Phys.\ B \textbf{554} (1999), 647--678, doi:10.1016/S0550-3213(99)00295-3; arXiv:math-ph/9807020.
\bibitem{KR80} S.~Karlin, Y.~Rinott, \emph{Classes of orderings of measures and related correlation inequalities. I. Multivariate totally positive distributions}, J.\ Multivariate Anal.\ \textbf{10} (1980), 467--498.
\bibitem{KR87} A.~N.~Kirillov, N.~Yu.~Reshetikhin, \emph{Exact solution of the integrable XXZ Heisenberg model with arbitrary spin: I. The ground state and the excitation spectrum}, J.\ Phys.\ A: Math.\ Gen.\ \textbf{20} (1987), 1565--1585.
\bibitem{KST23} L.~K\"ohler-Schindler, V.~Tassion, \emph{Crossing probabilities for planar percolation}, arXiv:2011.04618 (v1, 2020); published as Duke Math.\ J.\ \textbf{172} (2023), 809--838; we cite the arXiv version, which is the one we read.
\bibitem{Kor82} V.~E.~Korepin, \emph{Calculation of norms of Bethe wave functions}, Commun.\ Math.\ Phys.\ \textbf{86} (1982), 391--418, doi:10.1007/BF01212176.
\bibitem{KT73} J.~M.~Kosterlitz, D.~J.~Thouless, \emph{Ordering, metastability and phase transitions in two-dimensional systems}, J.\ Phys.\ C: Solid State Phys.\ \textbf{6} (1973), 1181--1203.
\bibitem{Koz18} K.~K.~Kozlowski, \emph{On condensation properties of Bethe roots associated with the XXZ chain}, arXiv:1508.05741 (v2, 2017); published as Commun.\ Math.\ Phys.\ \textbf{357} (2018), 1009--1069; we cite the arXiv version, which is the one we read.
\bibitem{KRS81} P.~P.~Kulish, N.~Yu.~Reshetikhin, E.~K.~Sklyanin, \emph{Yang--Baxter equation and representation theory: I}, Lett.\ Math.\ Phys.\ \textbf{5} (1981), 393--403.
\bibitem{Lam22} P.~Lammers, \emph{Height function delocalisation on cubic planar graphs}, Probab.\ Theory Related Fields \textbf{182} (2022), 531--550, doi:10.1007/s00440-021-01087-9.
\bibitem{Lam23} P.~Lammers, \emph{A dichotomy theory for the height functions of the BKT transition}, arXiv:2211.14365 (v4, 2026).
\bibitem{LO24} P.~Lammers, S.~Ott, \emph{Delocalisation and absolute-value-FKG in the solid-on-solid model}, Probab.\ Theory Related Fields \textbf{188} (2024), 63--87, doi:10.1007/s00440-023-01202-y.
\bibitem{Lie67} E.~H.~Lieb, \emph{Residual entropy of square ice}, Phys.\ Rev.\ \textbf{162} (1967), 162--172, doi:10.1103/PhysRev.162.162.
\bibitem{Lie67F} E.~H.~Lieb, \emph{Exact solution of the $F$ model of an antiferroelectric}, Phys.\ Rev.\ Lett.\ \textbf{18} (1967), 1046--1048, doi:10.1103/PhysRevLett.18.1046.
\bibitem{Lie67K} E.~H.~Lieb, \emph{Exact solution of the two-dimensional Slater KDP model of a ferroelectric}, Phys.\ Rev.\ Lett.\ \textbf{19} (1967), 108--110, doi:10.1103/PhysRevLett.19.108.
\bibitem{Luck81} J.~M.~Luck, \emph{Finite-size lattice method and the roughening transition}, J.\ Physique Lett.\ \textbf{42} (1981), L-275--L-277, doi:10.1051/jphyslet:019810042013027500.
\bibitem{Mae84} R.~Maehara, \emph{The Jordan curve theorem via the Brouwer fixed point theorem}, Amer.\ Math.\ Monthly \textbf{91} (1984), 641--643.
\bibitem{McS34} E.~J.~McShane, \emph{Extension of range of functions}, Bull.\ Amer.\ Math.\ Soc.\ \textbf{40} (1934), 837--842, doi:10.1090/S0002-9904-1934-05978-0.
\bibitem{Meu17} A.~Meurer, C.~P.~Smith, M.~Paprocki et al., \emph{SymPy: symbolic computing in Python}, PeerJ Comput.\ Sci.\ \textbf{3} (2017), e103, doi:10.7717/peerj-cs.103.
\bibitem{MP15} P.~Mi{\l}o\'s, R.~Peled, \emph{Delocalization of two-dimensional random surfaces with hard-core constraints}, Commun.\ Math.\ Phys.\ \textbf{340} (2015), 1--46, doi:10.1007/s00220-015-2419-4; arXiv:1404.5895.
\bibitem{Nie90} B.~Nienhuis, \emph{Critical spin-1 vertex models and $O(n)$ models}, Int.\ J.\ Mod.\ Phys.\ B \textbf{4} (1990), 929--942.
\bibitem{NK97} J.~D.~Noh, D.~Kim, \emph{Extended universality of the surface curvature in equilibrium crystal shapes}, arXiv:cond-mat/9704177 (v1, 1997); published as Phys.\ Rev.\ E \textbf{56} (1997), 355--362, doi:10.1103/PhysRevE.56.355 (we cite the arXiv version, which is the one we read).
\bibitem{OS25} S.~Ott, F.~Schweiger, \emph{Quantitative delocalization for solid-on-solid models at high temperature and arbitrary tilt}, arXiv:2505.16804 (v2, 2025).
\bibitem{OAI26} OpenAI, \emph{Gaussian free-field limits of weighted integer Lipschitz heights}, preprint, 6 October 2026, \url{https://github.com/openai/math}.
\bibitem{Rus78} L.~Russo, \emph{A note on percolation}, Z.\ Wahrsch.\ Verw.\ Gebiete \textbf{43} (1978), 39--48, doi:10.1007/BF00535274.
\bibitem{SAA83} K.~Sogo, Y.~Akutsu, T.~Abe, \emph{New factorized S-matrix and its application to exactly solvable $q$-state model. I, II}, Prog.\ Theor.\ Phys.\ \textbf{70} (1983), 730--738, doi:10.1143/PTP.70.730, and 739--746, doi:10.1143/PTP.70.739.
\bibitem{Sog84} K.~Sogo, \emph{Ground state and low-lying excitations in the Heisenberg XXZ chain of arbitrary spin $S$}, Phys.\ Lett.\ A \textbf{104} (1984), 51--54, doi:10.1016/0375-9601(84)90588-7.
\bibitem{SW78} P.~D.~Seymour, D.~J.~A.~Welsh, \emph{Percolation probabilities on the square lattice}, Ann.\ Discrete Math.\ \textbf{3} (1978), 227--245, doi:10.1016/S0167-5060(08)70509-0.
\bibitem{She05} S.~Sheffield, \emph{Random surfaces}, Ast\'erisque \textbf{304} (2005).
\bibitem{STF79} E.~K.~Sklyanin, L.~A.~Takhtadzhyan, L.~D.~Faddeev, \emph{Quantum inverse problem method. I} (in Russian), Teor.\ Mat.\ Fiz.\ \textbf{40} (1979), 194--220; English translation: Theor.\ Math.\ Phys.\ \textbf{40} (1979), 688--706, doi:10.1007/BF01018718.
\bibitem{Tak82} L.~A.~Takhtajan, \emph{The picture of low-lying excitations in the isotropic Heisenberg chain of arbitrary spins}, Phys.\ Lett.\ A \textbf{87} (1982), 479--482, doi:10.1016/0375-9601(82)90764-2.
\bibitem{Sut67} B.~Sutherland, \emph{Exact solution of a two-dimensional model for hydrogen-bonded crystals}, Phys.\ Rev.\ Lett.\ \textbf{19} (1967), 103--104, doi:10.1103/PhysRevLett.19.103.
\bibitem{Tas16} V.~Tassion, \emph{Crossing probabilities for Voronoi percolation}, arXiv:1410.6773 (v2, 2015); published as Ann.\ Probab.\ \textbf{44} (2016), 3385--3398, doi:10.1214/15-aop1052; we cite the arXiv version, which is the one we read.
\bibitem{TdN86} T.~T.~Truong, M.~den Nijs, \emph{Exact solubility of the self-dual and the string melting points in the restricted solid-on-solid model}, J.\ Phys.\ A: Math.\ Gen.\ \textbf{19} (1986), L645--L650, doi:10.1088/0305-4470/19/10/016.
\bibitem{Tim13} \'A.~Tim\'ar, \emph{Boundary-connectivity via graph theory}, Proc.\ Amer.\ Math.\ Soc.\ \textbf{141} (2013), 475--480, doi:10.1090/S0002-9939-2012-11333-4; arXiv:0711.1713 (v2, 2011).
\bibitem{vB77} H.~van Beijeren, \emph{Exactly solvable model for the roughening transition of a crystal surface}, Phys.\ Rev.\ Lett.\ \textbf{38} (1977), 993--996, doi:10.1103/PhysRevLett.38.993.
\bibitem{YY66} C.~N.~Yang, C.~P.~Yang, \emph{One-dimensional chain of anisotropic spin-spin interactions. I. Proof of Bethe's hypothesis for ground state in a finite system}, Phys.\ Rev.\ \textbf{150} (1966), 321--327.
\bibitem{YY66b} C.~N.~Yang, C.~P.~Yang, \emph{One-dimensional chain of anisotropic spin-spin interactions. II. Properties of the ground-state energy per lattice site for an infinite system}, Phys.\ Rev.\ \textbf{150} (1966), 327--339.
\bibitem{ZF80} A.~B.~Zamolodchikov, V.~A.~Fateev, \emph{Model factorized $S$-matrix and an integrable spin-$1$ Heisenberg chain}, Sov.\ J.\ Nucl.\ Phys.\ \textbf{32} (1980), 298--303; Russian original: Yad.\ Fiz.\ \textbf{32} (1980), 581.
\end{thebibliography}
\end{document}